\documentclass[11pt]{article}

\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor,booktabs}
\usepackage{enumitem,needspace,etoolbox,hyperref,bookmark}
\definecolor{inklink}{RGB}{27,72,108}
\setlist{itemsep=2pt,topsep=5pt}
\newtheoremstyle{result}{8pt plus 2pt minus 1pt}{5pt plus 1pt}{\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\AddToHook{env/example/before}{\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{4\baselineskip}}
\AddToHook{env/theorem/before}{\Needspace{4\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace{5\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{5\baselineskip}}
\AddToHook{env/definition/before}{\Needspace{5\baselineskip}}
\AddToHook{env/proof/before}{\Needspace{2\baselineskip}}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\iso}{Iso}
\DeclareMathOperator{\tw}{tw}

\newcommand{\F}{\mathbb F}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newcommand{\cost}[1]{Q(#1)}
\newcommand{\Cost}[1]{Q_{\ast}(#1)}
\newcommand{\rw}{\operatorname{rw}}
\newcommand{\cl}{\operatorname{cl}}
\AddToHook{cmd/section/before}{\Needspace{7\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{7\baselineskip}}
\hypersetup{colorlinks=true,allcolors=inklink,bookmarksnumbered=true,bookmarksdepth=2,
  pdftitle={Graph isomorphism parameterized by rank-width, treewidth and leafage},
  pdfsubject={Graph isomorphism and width parameters, version 2},
  pdfkeywords={graph isomorphism, rank-width, treewidth, leafage, fixed-parameter algorithms, cut rank, permutation groups}}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\GL}{GL}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\Kcost}{2^{O(k\log k)}}
\newcommand{\sparse}{\mathsf B}
\newcommand{\ut}{\mathsf A}

\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}

\newcommand{\Ftwo}{\mathbb F_2}

\newcommand{\proofpart}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\parttitle}[1]{\clearpage\phantomsection
  \addcontentsline{toc}{part}{#1}\noindent{\Large\bfseries #1\par}\medskip}
\newcommand{\techpart}[2]{%
  \setcounter{section}{0}%
  \renewcommand{\thesection}{#1.\arabic{section}}%
  \renewcommand{\theHsection}{app#1.\arabic{section}}%
  \parttitle{Appendix #1. #2}}
\title{Graph isomorphism parameterized by rank-width, treewidth and leafage}
\author{Contributed by Radu Curticapean, with no claim of authorship}
\date{}
\begin{document}
\begin{center}
{\LARGE Graph isomorphism parameterized by\\[2pt]
rank-width, treewidth and leafage\par}
\medskip
\csname @author\endcsname\par
\smallskip{\small Version 2}
\end{center}
\begin{abstract}
We give a deterministic graph isomorphism algorithm with running time
$2^{O(k\log k)}N^{O(1)}$, where $N$ is the input length and $k$ is the
smaller rank-width, rounded up to at least two. The algorithm computes
the full isomorphism coset and its cardinality for vertex-colored graphs.
It requires no decomposition. We construct families of cuts preserved
by every isomorphism and compare their neighborhood labels by linear
maps. The graph problem reduces to comparisons of lists of at most
$2^m$ cosets in a binary matrix group of dimension $m=O(k)$.

Comparing pieces with shared names also gives running time
$2^{O(\log^2 p)}N^{O(1)}$ for treewidth $p$, for chordal graphs of
leafage $p$, and for graphs obtained by unknown flips of graphs of
small treewidth, with $p$ the sum of the treewidth and the number
of flip classes. Different components may use different parameters.
\end{abstract}

\section{Introduction}

Across a cut of binary rank $k$, each side sees at most $2^k$
different neighborhoods on the other. Choose a basis and each
neighborhood gets a name of just $k$ bits. An isomorphism can
change the basis in $2^{\Theta(k^2)}$ ways. Even at one cut this
is more than we can afford. There is also the problem of finding
the cut. Two optimal decompositions of the same graph can have
different tree shapes. In a clique, for instance, every binary
tree on the vertices has width one.

For a finite simple graph $G$, the cut rank of $S\subseteq V(G)$
is the binary rank of the adjacency matrix between $S$ and its
complement. A rank decomposition is a tree of maximum degree three
whose leaves are the vertices. Its width is the maximum cut rank
of the bipartitions induced by its edges. The minimum width is
the \emph{rank-width} $\rw(G)$~\cite{OS}, taken to be zero for
graphs of order at most one.

\begin{theorem}\label{thm:ordinary-rank}
For two vertex-colored simple graphs $G_1,G_2$ of total input
length $N$, put
\[
           k=\max\{2,\min(\rw(G_1),\rw(G_2))\}.
\]
In deterministic time $\Kcost N^{O(1)}$ one can decide whether
the graphs are isomorphic, count the isomorphisms exactly and,
when there is one, give a color-preserving isomorphism and
generators of $\Aut(G_1)$. Neither $k$ nor any decomposition
is required as input.
\end{theorem}

Thus, for example, on graphs of order $n$ the comparison is
polynomial in the written input length when the smaller width is
$O(\log n/\log\log n)$. The output gives all isomorphisms in
compressed form. We do not obtain a canonical labeling algorithm.

Version 1~\cite[Theorem~1.1]{Previous} established fixed-parameter
tractability, answering the question of Grohe and Neuen~\cite[\S6]{GN}
and the first part of Neuen's Question~6.2~\cite{NeuenSurvey}.
Its sharper bound was $2^{O(k^2)}N^{O(1)}$ using the ordinary
string theorem of Hajiaghayi and JafariRaviz~\cite[Proposition~7.2]{HJR}.
Here we replace both the construction of the cuts and the
comparison of their labels.

Grohe and Schweitzer~\cite[Theorems~7.2 and~9.3]{GS}
established polynomial-time isomorphism testing for each fixed
rank-width using canonical treelike decompositions. Grohe and
Neuen~\cite[Corollary~1.4]{GN} obtained an $n^{O(k)}$ bound and
canonization. Levet, Rombach and Sieger~\cite[Theorem~1]{LRS}
gave parallel canonization at fixed width.

\subsection{The common comparison}

Suppose that a graph splits into pieces and the names of their
boundary vertices can move. A comparison of two pieces tells us
which permutations of the names extend to an isomorphism of that
pair. When nonempty, this set is a coset. We have to pair the pieces
so that \emph{one} permutation belongs to all the corresponding
cosets. Even if every piece can be matched separately, this can fail.
For instance two pairs might force opposite images of the same name.

Section~\ref{sec:shared} formalizes this problem. In
Section~\ref{sec:product} the names belong to separately identified
sets of size at most $p$. Their permutations can depend arbitrarily
on one another. The running time is
\[
                        \cost{p}=2^{O(\log^2 p)}N^{O(1)} .
\]
Here and throughout, graphs are finite, simple and may have fixed
vertex colors, $N$ denotes explicit input length, logarithms are
binary and arguments below two in running-time estimates are
rounded up to two. The exponent of $N$ is absolute.

\paragraph{Part I.}
For rank-width the cost $\cost{2^k}$ would take us back to a
quadratic exponent. Instead we keep the vector spaces themselves.
At the first useful cut order we either distinguish regions by
a family of tests or complete the adjacencies between regions
by one low-rank matrix. In the first case even the tests can be
permuted. We control this permutation action by real point
configurations and a tree on their names. The resulting comparison
has many binary spaces, one for each of the tests at each ancestor
of a piece. The group can permute the spaces and correlate their
basis changes. We reduce this comparison to one small problem.

For $G\le\GL_m(2)$, match two multisets of at most $2^m$ tagged
cosets $xB_c$ by the same left multiplier in a prescribed coset
of $G$. The subgroup may vary with the tag $c$. Return the whole
transporter. Section~\ref{sec:assembly} specifies the encoding.

\begin{theorem}[Transfer]\label{thm:transfer}
If this short matrix problem has deterministic bit cost $2^{\sparse(m)}$
with $\sparse$ nondecreasing, the graph problem of
Theorem~\ref{thm:ordinary-rank} has cost
$2^{O(k\log k)+\sparse(Ck)}N^{O(1)}$ for an absolute $C$.
\end{theorem}

The reduction also allows external names whose orbits have size
at most $u$. Its final cost is
$2^{O(k\log(k+u)+\log^2 u)}N^{O(1)}$
(Corollary~\ref{cor:rank-records}). This lets us use the faster
algorithm inside other comparisons.

\paragraph{Part II.}
For treewidth we use a bag as the set of names. For a chordal
graph we use the traces of outside neighborhoods on a maximal
clique, grouped by cardinality. The following bounds give the
coset and count. A parameter bound on one input suffices. For
the last row require both inputs to be chordal.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Structure & Time & Result\\
\midrule
Treewidth $w$ & $\cost{w}$ & Theorem~\ref{thm:main}\\
$p$-flip of a graph of treewidth $w$ & $\cost{p+w}$ & Corollary~\ref{cor:flip-tw}\\
Chordal graph of leafage $\ell$ & $\cost{\ell}$ & Corollary~\ref{cor:ch-parameters}\\
\bottomrule
\end{tabular}
\end{center}

The main contribution of this revision is the improved rank-width
bound in Theorem~\ref{thm:ordinary-rank}. For completeness we retain
the treewidth and hypergraph results from version~1~\cite{Previous}.
Ye, Chu and Zhang~\cite[\S\S2.1 and~2.5]{YCZ} also obtain time
$\cost{w}$ for graphs of treewidth $w$ and $\cost{b}$ for
hypergraphs on $b$ vertices.

The recovery theorem for hidden flips now has a cubic exceptional
set (Theorem~\ref{thm:recover}). Theorem~\ref{thm:mixed} lets each
component attached to distinguished color classes use its own
parameter, counting only the names it touches.
Corollary~\ref{cor:prime-cost} makes the choice at each prime
quotient of a modular decomposition. Sections~\ref{sec:larger}--%
\ref{sec:homogeneous} extend the comparison to bounded composition
factors, with applications to degree, neighborhood covers and
homogeneous pairs. Part II can be read directly after
Section~\ref{sec:product}, using the rank-width bound as stated
for the mixed applications.

\subsection{Where the exponent comes from}

For ordinary graphs the rank-width proof has two intermediate costs.
Let $\ut(m)$ denote the log multiplier for coset lists of arbitrary
length in one binary space, with polynomial dependence on the
written length. Suppressing polynomial factors, the successive
bounds are
\[
\begin{aligned}
 \text{Graph comparison}\quad &2^{O(k\log k)+\ut(C_1 k)}
                        &&\text{by Part I and Appendix A},\\
 \text{One space}\quad &2^{\ut(m)}\le 2^{O(m\log m)+\sparse(C_2 m)}
                        &&\text{by Appendix B},\\
 \text{Short list}\quad &2^{\sparse(m)}\le 2^{O(m\log m)}
                        &&\text{by Appendix C}.
\end{aligned}
\]
The constants $C_1,C_2$ are absolute. No dimension multiplier is
iterated down the tree of graph pieces.

\proofpart{Appendix A}
We project the cosets to fewer spaces, carrying the remaining
constraints as decorations. A single calculation of the action on
one more coordinate (Lemma~\ref{lem:fiber}) also handles the lists
of Section~\ref{sec:product} and the reduction in Appendix B.
The local problem couples one matrix action to a permutation group.
An affine comparison ensures that the same correction works at
all positions.

\proofpart{Appendix B}
There may still be arbitrarily many cosets in the single matrix
comparison. To shorten the lists we find a necessary test on which
the target is nonconstant. This cuts down the current group.
The tests on classical groups use both vectors and covectors.

\proofpart{Appendix C}
For the sharper bound we reduce the short problem to vector
colorings. Refinement either restricts the group without branching
or pays for branching by a loss of dimension. An entropy estimate
controls small color classes. For large classes a Fourier argument
forces additional symmetry. Section~\ref{sec:charge} sums the
costs over all branches.

\paragraph{Group algorithms.}
We use the classification of finite simple groups and recent
preprints with the guarantees stated there. Ye, Chu and
Lin~\cite{YCL} supply the kernel algorithms and operations for
groups whose composition factors embed in a small symmetric group.
We use their 24 December version and the 25 December version of
Ye, Chu and Zhang~\cite{YCZ}, including the latter's comparison
of labeling cosets. This shortens the proof for products.
The earlier route via ordinary strings remains in
\cite[Appendix~A]{Previous}, giving
$\Cost{p}=2^{(\log p)^{O(1)}}N^{O(1)}$ with Babai's corrected
algorithm~\cite{BabaiCorrected}. For matrices we use the intersection
algorithm of Qiao and Zhang~\cite[Theorem~7.3]{QZ}.
Appendix~E of Chen and Li~\cite{CL} is the starting point for our
short comparison. We identify the arguments used and the changes
to them in Appendices B and C.

\paragraph{Contribution and use of AI.}
Radu Curticapean initiated and directed this work.
AI systems developed the mathematical arguments and drafted
the manuscript. No claim of authorship or priority is made.

\clearpage
\begingroup\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.8em}}
\renewcommand*\l@part[2]{\par\addvspace{.45em}\noindent
  {\bfseries #1\hfill #2}\par\nobreak}
\makeatother
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup
\clearpage
\section{A common permutation for many comparisons}\label{sec:shared}

Maps act on the left. A transporter consists of all permutations
in the permitted group taking one object to another. If $a$ works,
the transporter is $aK$ for the source stabilizer $K$. We return
a representative and generators, with a separate symbol for the
empty set. We use polynomial-time operations on permutations given
by generators, including orbits, pointwise stabilizers, orders,
membership, kernels and lifts in explicit actions~\cite[Theorem~3.1]{LM}.
Retaining only generators that enlarge the group generated so far
bounds their number by the logarithm of its order.

\begin{definition}[Shared names]\label{def:shared}
For $H\le\Sym(\Omega)$, give each vertex $v$ a record $L(v)\subseteq\Omega$
in addition to its fixed color. We seek the projected transporter
\[
 P_H(A,B)=
 \{h\in H:\ \exists f\colon A\cong B,\quad
                    L_B(fv)=hL_A(v)\text{ for all }v\}.
\]
Several records may use disjoint sorts of names. More generally
allow abstract records from an $H$-set specified by the full
transporters between the elements that occur, including pairs on
the same side. The equation then
requires membership in the indicated transporter. Identify different
copies of the names first by a fixed bijection.
\end{definition}

The pair $(h,f)$ is a witness. The projection of all witnesses to $H$ is a coset
when nonempty. For instance, suppose that two interchangeable
vertices have records $(x,u)$ and $(y,v)$, using names from two
separators. The projected group on these two pairs consists of
the identity and the simultaneous exchange, assuming that each
separator consists of the two indicated names and allows their swap. A single coset retains
the relation between the two permutations.

\subsection{Unordered lists}\label{ss:unordered}

Each possible match between two pieces specifies a coset on the
names. We now formalize the problem of choosing a matching whose
cosets have a common element.

Let $I,J$ be lists of occurrences, with repetitions kept separate.
A table specifies $E_{ij}\subseteq H$ for every $i\in I,j\in J$.
Each entry is empty or a coset of a subgroup of $H$.
The \emph{rectangle law} is
\begin{equation}\label{eq:rectangle}
       E_{i'j'}E_{i'j}^{-1}E_{ij}\ \subseteq\ E_{ij'}
       \qquad(i,i'\in I,\ j,j'\in J).
\end{equation}
It holds for projected transporters by composition of witnesses.
The same law occurs in~\cite[Definition~3.5 and Proposition~5.6]{YCZ}
with right actions.
We seek all $h\in H$ for which there is a bijection $\sigma\colon I\to J$
with $h\in E_{i,\sigma(i)}$ for every $i$. Composition around an
inverse works for the occurrence bijections too. Thus the answer
is closed under $zy^{-1}x$ and is a coset if nonempty.

\begin{lemma}[Encoding a table]\label{lem:rect}
The unordered problem is equivalent, by polynomial-time reductions,
to carrying a multiset of tagged cosets $(c,xP_c)$ to another by left
multiplication, with one $P_c\le H$ per tag. Individual occurrences
can be encoded using only the cross entries.
\end{lemma}
\begin{proof}
Two empty lists allow $H$. Reject unequal lengths or an isolated
occurrence in the bipartite graph of nonempty entries. By
\eqref{eq:rectangle} every component is complete bipartite. Give it
a tag. In one component choose a base entry $E_{00}=tP$ and elements
$a_i\in E_{i0}$, $b_j\in E_{0j}$, with $a_0=b_0=t$. Then
\[
                  E_{ij}=b_j P t^{-1} a_i .
\]
The right side is contained in the left by the rectangle through
$E_{00}$. Conversely $w\in E_{ij}$ gives $a_iw^{-1}b_j\in tP$.
Consequently the left keys $a_i^{-1}tP$ must be taken to the
right keys $b_jP$. Conversely the entry for keys $xP,yP$ of the
same tag is $yPx^{-1}$ and entries between different tags are empty.
\end{proof}

We also use \emph{compatible tables}. The rows in this case
are an explicit permutation set, identified between inputs. Each
entry $E_{ij}$ requires the indicated movement $i\mapsto j$ and
the table satisfies~\eqref{eq:rectangle}. A solution must lie in
$E_{i,hi}$ for all $i$. Once isolated rows have been rejected,
same-side entries can be recovered by composing through a common
neighbor, by Lemma~\ref{lem:rect}. The positions in a compatible
table may have a nontrivial kernel of movement, on which the
entries can impose further conditions.

\begin{lemma}[Operations]\label{lem:operations}
Ordinary string transport in an explicit action, coset intersection
in the acting group and transport of a table with prescribed index
action all reduce in polynomial time to the unordered problem.
The same holds for restricting a group of candidates by a given
coset on an invariant set of names. The last reduction uses the
product of the two groups on that set.
\end{lemma}
\begin{proof}
For a prescribed action require the movement $i\mapsto j$ in each
entry. These conditions alone with matching fixed colors give strings.
They are obtained by point stabilizers and orbit search. To intersect
two cosets as subsets of the group, make two nonempty entries at
the two diagonal positions of a table, one for each coset, with
empty off-diagonal entries. Thus additional compatible constraints can
be imposed by intersection. If $aU,bV$ are cosets of bijections on
some names, impose $au=bv$ under $U\times V$ by transporting the
diagonal to $\{(x,y):a(x)=b(y)\}$ and project to $U$. For an induced
permutation group, take the full preimage, retaining the entire kernel.
One may first align a prescribed subset by a string and use the same
procedure there.
\end{proof}

Whenever a union of cosets $x_iK_i$ is known to be one nonempty
coset, use a representative $x_1$ and the group generated by
the $K_i$ and $x_1^{-1}x_i$. Each trial can be represented on
the same initial domain before taking this union.

\begin{lemma}[Choice of a trial]\label{lem:trials}
Suppose an exact projected transporter is sought. Fix one auxiliary
choice, called a trial, on the source. List possible target trials.
For each, compute a coset of movements on the common names. Assume
every such movement lifts to a witness and every witness carries
the fixed trial to some listed trial with its movement admitted
there. Then the desired transporter is obtained by merging these
cosets.
\end{lemma}
\begin{proof}
The hypotheses give the two inclusions for the union. As a projection
of an actual transporter it is empty or a single coset, so the
generator rule above applies. The number of trials producing the same
map is immaterial.
\end{proof}

\paragraph{Recovering the coset and count.}
For ordinary graphs the projected test with trivial $H$ decides isomorphism.
Matching additional individual vertex colors yields a witness by
successively fixing images. On a successful pair, do the same on
the source against itself for every possible next image along a
pointwise stabilizer chain. The resulting transversals generate
the whole source group. Its order is the answer to the counting
problem. All structural choices can ignore these additional marks.
On success the original inputs are isomorphic, so a bound on either
input also holds for the source self-comparisons. The work increases
by a polynomial factor.

\subsection{Two ways to reduce the external group}

We can sometimes replace the initial action by a simpler one
before invoking any of the graph algorithms. One reduction removes
indistinguishable names and the other enumerates cosets once.

For concrete subset records, distinguish two names if some translate
of some record separates them. Compute the resulting partition by
starting from the membership patterns of the written records and
refining by generator images until stable. This gives the coarsest
invariant refinement. Indeed an invariant refinement distinguishes
every pair separated by a translated record, and equality of all
translated patterns is such a refinement. A successful comparison
gives equal partitions on the two sides, since the families of all
translates agree. Every record is a union of blocks, and the kernel
on the blocks is precisely the kernel on all translated records.
Use the induced group on blocks and lift the full answer. This
applies when the records carry all conditions on those names.

Alternatively let $U\le H$ be supplied with small index. Try the
cosets $aU$ once at the beginning, replacing target records by their
$a^{-1}$-translates. Put $a_i=1$ on the source and $a_i=a$ on the
target. An abstract entry $E_{ij}$ becomes $U\cap a_j^{-1}E_{ij}a_i$,
also for pairs on the same side. For a nonempty translate
$yP=a_j^{-1}E_{ij}a_i$, use the action on $H/U$ to find all
$p\in P$ taking $U$ to $y^{-1}U$. Then $yp$ ranges over the
required intersection. Restore $a$ on return and unite the answers. When the orbits of $U$
have size at most $t$, Theorem~\ref{thm:product} thus gives a
list comparison in time $[H:U]^{O(1)}\cost{t}$. The index is paid
once for all occurrences of the external action.

\section{Lists on many small sets}\label{sec:product}

A piece of a graph may have to respect names from many earlier
splits. The size of an individual set of names will enter the
parameter. Their total number will enter only the polynomial
factor. We isolate the calculation for one additional set, since
we will need exactly the same calculation for vector spaces.

\begin{theorem}[Products of symmetric groups]\label{thm:product}
Let $H\le\prod_i\Sym(V_i)$ be given by generators, with the $V_i$
separately named sets of size at most $b$. The unordered comparison
of Section~\ref{sec:shared} takes deterministic time $\cost{b}$
and returns the whole transporter. This includes all the operations
in Lemma~\ref{lem:operations}.
\end{theorem}

\subsection{Two list problems}

There are two distinct costs in the proof. Moving one key can
require an action on a large implicit orbit. After matching the
keys, their occupied set is explicit but each key can carry
constraints on all the other factors.

\begin{theorem}[One set of letters, {\cite[Proposition~8.5]{YCZ}}]
\label{list:theorem}
Two explicit colored multisets of cosets of subgroups of $\Sym(V)$,
with $|V|=b$, can be compared under left multiplication in time
$\cost{b}$. One may restrict to a prescribed coset in $\Sym(V)$.
\end{theorem}
Use the labeling-coset formulation of Ye, Chu and Zhang, inverting
maps for left actions. The last assertion follows by intersection.
For example represent a $j$-element subset by the coset of all
permutations taking the first $j$ letters to the subset, with
$j$ as a tag. More generally an injection on a named subset can
be extended arbitrarily on the unused letters, allowing all their
permutations in the right subgroup.

For the other cost, $H$ and its subgroups belong to
$\widehat\Gamma_b$, the class in which every composition factor
embeds in $\Sym(b)$, cyclic factors included. Here and below take
$b\ge5$ for this class. Thus coset intersection and compatible
tables with explicit movement cost $\cost{b}$ by
\cite[Proposition~3.6]{YCZ}, using~\cite[Corollary~24.12]{YCL}.
The size of the explicit row set is unrestricted.
In particular, once two lists of distinct keys have been aligned,
the surviving subgroup acts on the occupied keys. Use this
prescribed action to impose any attached transporter table on
the keys. We call such extra constraints \emph{decorations}.

Version 1~\cite[Appendix~A]{Previous} gives a different proof of the
one-set result including decorations on other bounded sets. Its local
work and number of ordinary string comparisons on $b^{O(1)}$ letters
are bounded by $\cost{b}$. It develops the subdivision technique
of Schweitzer and Wiebking~\cite[Lemma~15]{SW}. Together with the
fiber calculation below this allows the alternative cost $\Cost{b}$
using~\cite[Theorem~1.1.1]{BabaiCorrected}, or $\cost{b}$ using
\cite[Proposition~7.2]{HJR}. For comparison, Wiebking's canonization
of sets of labeling cosets~\cite[Theorem~22]{Wiebking} has a
list-length exponent depending on $b$.

\subsection{Comparing only the occupied cosets}

As in~\cite[\S\S6.3--6.4]{YCZ}, we keep only cosets that occur
and use coordinates relative to a parent. Here we compute all
pairs of subtree comparisons from the leaves upwards.

\begin{lemma}[Occupied cosets]\label{lem:occupied}
Let $G=G_0\ge\cdots\ge G_a=B$. For two multisets of $s>0$ cosets
in $G/B$, retain at level $i$ just the cosets of $G_i$ above a
listed position. Transport reduces to at most $(a+1)s^2$ pair
comparisons. Each internal comparison is an unordered table on
the occupied children under the parent stabilizer. Child answers
are used as entries, without further calls on their descendants.
\end{lemma}
\begin{proof}
Make one leaf per distinct key, colored by its multiplicity.
At each pair of nodes at equal depth compute all elements carrying
the first node and its decorated subtree to the second. At a leaf
use coset transport and the color. At a pair $xG_i,yG_i$ write
the candidate as $yh x^{-1}$, $h\in G_i$. Transform the child
entries by $E\mapsto y^{-1}E x$. Nonempty entries already require
parent movement. They form a rectangle table by composition of
witnesses. Matching its rows is necessary and sufficient, since $h$
carries all the children at once and their subtrees are disjoint.
There are at most $s$ nodes per level on either side. The same
proof allows extra leaf conditions satisfying the rectangle law
and including leaf movement.
\end{proof}

When convenient, first match the sets of children ignoring the
entries. The surviving group then acts on the occupied children,
so the entries become a compatible table with explicit movement.
One must retain the kernel, since a child entry can constrain it.

\subsection{One more coordinate}

Even when the acting group is a direct product, a right subgroup
may be diagonal. For instance, identify a coset of the diagonal
in $D^2$ by its unique representative $(1,z)$. Multiplication by
$(g,h)$ sends $z$ to $hzg^{-1}$. In general there can be several
choices for the normalizing element.

\begin{lemma}[Action in a fiber]\label{lem:fiber}
Let $B\le L$ and let $\pi_C,\pi_i$ be homomorphisms from $L$
to groups $D_C,D_i$. Consider the distinct projections of cosets
$xB$ onto the pair of coordinates, with common projection
$\pi_C(B)$ on the first. Put
\[
 B_i=\pi_i(B),\qquad U_i=\pi_i(B\cap\ker\pi_C)\triangleleft B_i.
\]
Write $g_i=\pi_i(g)$. Each key can be normalized by taking
$\pi_C(x)=1$, and is then determined by $x_i U_i$.
For any allowed left group $M\le L$ preserving the common projection,
use
\[
  \widehat M=\{(g,b)\in M\times B:\pi_C(g)=\pi_C(b)\}.
\]
It projects onto $M$ and acts by
\begin{equation}\label{eq:fiber}
               x_iU_i\longmapsto g_i x_i b_i^{-1}U_i .
\end{equation}
This is ordinary coset transport in $D_i\times B_i$.
\end{lemma}
\begin{proof}
Normalize by right multiplication in $B$. Two normalized representatives
of the same projected key differ in the last coordinate by exactly the
freedom $U_i$. After left multiplication by $g$ normalize again with
$b^{-1}$. Normality of $U_i$ makes the result independent of the lift.
The stabilizer of the base point in $D_i\times B_i$ is generated by
the diagonal of $B_i$ and $U_i\times1$. Represent the key by the
translate of this subgroup by $(x_i,1)$. To generate $\widehat M$
lift each generator of $M$ and adjoin the kernel in $B$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:product}]
Encode the table by Lemma~\ref{lem:rect}. Process tags separately
and intersect the answers. For a tag with subgroup $B\le H$
apply Lemma~\ref{lem:occupied} to $H$ with the chain $B N_i$,
where $N_i$ fixes the first $i$ sets pointwise. At each step
Lemma~\ref{lem:fiber} applies with $C$ the preceding sets and
the next set $V_i$ as new coordinate. Indeed, the parents are
exactly the projections to $C$ and the children the projections
to $C\cup V_i$.

The bare children are distinct keys on two copies of $V_i$.
Compare by Theorem~\ref{list:theorem}, restrict to the paired
image and lift. A surviving generator $(g,z)$ sends $x_i U_i$
to the unique occupied $y_i U_i$ with $y_i^{-1}g_i x_i z_i^{-1}\in U_i$.
Impose the child entries on the first component of the lift by
the compatible table algorithm in $\widehat\Gamma_b$. Project
back and undo the translations. All answers are compressed on the
initial domain, so the number of coordinates enters only the
polynomial factor.
\end{proof}

For the alternative using version 1, use its decorated one-set
algorithm directly at the two copies of $V_i$. The lifted group
retains all its other coordinates on separately named sets.
Intersection of two cosets in a product can itself be imposed
one coordinate at a time by matching the diagonal in $V_i^2$
under the paired group.

\subsection{Different groups in different rows}

We can dispense with a common partition into small sets if the
individual entries have small orbits. A single matched occurrence
provides a group in which to compare all the others.

\begin{corollary}\label{cor:local-groups}
Suppose every nonempty entry of a rectangle table is given as a
coset of bijections on a common set of letters, and each individual
subgroup has orbits of size at most $b$. The unordered comparison
takes time $\cost{b}$. No common partition into small sets is
required.
\end{corollary}
\begin{proof}
Identify the two letter sets first. Reject unequal list lengths and
isolated occurrences. Two empty lists allow all bijections.
In any one row $i$ the nonempty entries have the same right subgroup
$P_i$. Indeed $E_{ij'}E_{ij}^{-1}E_{ij}\subseteq E_{ij'}$ gives
one inclusion of the subgroups, and exchanging $j,j'$ gives the other.

Fix a row $i$ and try its match $j$ with $E_{ij}=aP_i$.
Delete this row and column. For a remaining entry $cP_k$ find all
$(u,v)\in P_i\times P_k$ with $au=cv$ by transporting the diagonal
on pairs of letters to $\{(x,y):a(x)=c(y)\}$. This is an ordinary
string test for the product on two separate copies of the letters.
Use Theorem~\ref{thm:product} and Lemma~\ref{lem:operations} on that
product, whose orbits in the original two copies have size at most
$b$. The action on pairs is explicit. Project to $u$.
The resulting entries in $P_i$ inherit the rectangle law since
the same $a$ cancels in every composition. Apply the product theorem
again to the remaining table, restore $a$ and take the union over
$j$. The trials cover exactly the permitted matchings, so the union
is the desired coset.
\end{proof}

For example, the groups in the rows may be generated by individual
transpositions on overlapping pairs. They can together generate a
symmetric group of arbitrary degree. The corollary still applies
with $b=2$.

\parttitle{I. Rank-width}
\section{Rank-width with shared names}\label{sec:assembly}

Here we give the complete graph algorithm subject to three results.
The first two concern the list problem of Section~\ref{sec:shared}.
The third finds intrinsic partitions. It is the only one that
needs to inspect the input graph.

\subsection{One small matrix}

Write $\sparse(m)$ for a nondecreasing upper bound on the logarithm
of the deterministic bit cost of the following problem. In a generated
group $G\le\GL_m(2)$ each tag $c$ specifies a subgroup $B_c\le G$.
The keys of this tag are cosets $xB_c$, $x\in G$. Find all $g$ in
a prescribed subcoset of $G$ taking one given multiset of tagged keys
to another by left multiplication. Return emptiness or the entire
coset. Each input has at most $2^m$ occurrences. Compress tags by
equality and generators to $O(m^2)$ per group, so the bit length is
$2^{O(m)}$. This is the \emph{short matrix problem}. The number of
possible keys may be much larger than the input.

By Lemma~\ref{lem:rect} we may equivalently use one-object
transporters, including the empty answers. Arbitrary length
matters even for one group, since the number of pieces of the
graph need not be bounded in terms of its rank-width.

\begin{theorem}[Length reduction]\label{thm:length}
For arbitrary lengths of these multisets, in binary dimension $m$,
the cost is at most
\[
  2^{O(m\log m)+\sparse(Cm)} L^{O(1)}
\]
for an absolute $C$, where $L$ is the written input length.
\end{theorem}

Appendix B proves Theorem~\ref{thm:length}. As in the
introduction, write $\ut(m)$ for the log multiplier for this
unrestricted problem.
We use Lemma~\ref{lem:operations} also for these groups. In particular
one can impose an explicit row movement by pairing each key with
its row and restricting its stabilizer by a point stabilizer.

\subsection{Moving families of linear maps}

A \emph{slot} is a copy of $\Ftwo^r$ with $0\le r\le O(k)$.
It has a name, and names are partitioned into separately identified
families. The ambient group permutes names of equal dimension
within a family and applies an invertible linear map on each
slot. We represent this action by permutations of the names and
of the disjoint union of vector spaces. There is no bound on
the number of slots.

Additionally allow separately named sets of at most $u$ letters
each, where $u\ge2$. The group may permute letters inside each
set, again with arbitrary correlations. We call these sets
\emph{fixed blocks}. Write $T$ for the joint action on
the slot names and on all letters of the fixed blocks. The latter
are the external records' names. They do not index slots.

We need two properties of the action on the slot names alone.
First it satisfies the \emph{Hall condition} at some
$d_0=k^{O(1)}$, $d_0\ge5$. At parameter $d\ge5$ this requires a
normal abelian Hall subgroup for the primes larger than $d$,
with every composition factor of the quotient embedding in
$\Sym(d)$. The full $T$ satisfies it at $d=\max(d_0,u)$. Indeed increasing $d$ moves
only abelian factors of orders at most $d$ into the quotient.
Products and subgroups preserve the condition by intersecting
with the normal Hall subgroup and using closure of
$\widehat\Gamma_d$ under sections.

Second, each slot family has an auxiliary rooted tree with a group acting on it
and a surjection from its leaves onto the names of the family.
The leaf action induces the given family action. We keep generators
with the induced images. At a node with $b$ children write $Q$ for
the induced group of the node stabilizer on the children. Use the
least of the available costs
\[
     \log |Q|,\qquad b,\qquad \log[Q:D]
        \quad\text{for a supplied abelian subgroup }D\le Q .
\]
The cost of a path is their sum. We require maximum path cost
$O(k\log k)$ in each tree. An action on the names themselves can
serve as its own cover. We may use trees built for a larger group,
taking preimages and restrictions. Tree construction and the
permutation representations count toward input size.

\begin{theorem}[Multiple matrix comparison]\label{thm:slots}
For a subgroup of this ambient group, transportation of arbitrary
multisets of tagged cosets, including an initial coset constraint,
costs
\[
         2^{O(k\log(k+u)+\log^2 u)+\ut(C'k)}L^{O(1)}
\]
for an absolute dimension multiplier $C'$. The same bound holds
for internal coset intersections and explicit strings.
\end{theorem}

The normal Hall group and the index used for the path cost play
different roles. A family may act by an isometry group of real
dimension polynomial in $k$, yet only have an affordable index
bound inside individual parts of its tree. Appendix A gives the proof.
The algorithm first divides among invariant families and fixed
blocks. Each fixed block is treated in one step by
Theorem~\ref{list:theorem}. Hence the
path bound is paid in just one family per path of the comparison.

\subsection{An intrinsic split}

Call data \emph{intrinsic} if every isomorphism transports them.
Names may move. We need only a coset of necessary name maps, computed
also for comparisons within a single input. The cosets must compose
and invert as above. Empty answers are allowed for incompatible
presentations. Intrinsic data can be computed with arbitrary choices
of pivots and other auxiliary information.

\begin{theorem}[Split]\label{thm:split}
Given a graph on at least two vertices and a trial bound $k\ge2$,
one can intrinsically fail or partition the graph into at least
two nonempty parts. Failure is impossible at rank-width at most $k$.
A successful partition carries one of the following descriptions.
\begin{enumerate}
\item A binary matrix of rank $O(k)$ agreeing with adjacency
between different parts in both directions.
\item A nonempty family of proper oriented cuts of rank $O(k)$.
Parts are the classes of equal membership across these cuts.
The names of the cuts have the two properties above, with
necessary name maps preserving the cut ranks.
\end{enumerate}
The construction and the comparison of the name data take
$\Kcost N^{O(1)}$ time before comparing any binary labels.
\end{theorem}
Sections~\ref{sec:search}--\ref{sec:names} prove the structural assertions, using the geometric
comparison of Section~\ref{sec:real}. A disconnected graph simply
uses its components and the zero matrix. For a connected graph
Proposition~\ref{prop:order} can fail only in the absence of a balanced
cut of order at most $k$. A subcubic rank decomposition of width at most $k$ has an edge
with at least a third of the leaves on each side, by taking a centroid
and its largest incident branch. Use the single edge for two leaves.
This also applies at every induced subgraph by restricting the tree.
The subsequent steps construct the two descriptions or
an individual proper cut, a special case of the second description.

In every cut family we finally impose equality of cut ranks as
colors on the names. This is a string comparison under
Lemma~\ref{lem:hall}. Passing to a subgroup preserves both
requirements, using the restricted cover. Two indices can give
the same cut. We keep separate slots if the indices are distinct.

\begin{example}
Suppose the crossing rows of a cut are $a,b,a+b$ for independent
binary rows $a,b$. The three labels can be $(1,0),(0,1),(1,1)$.
A column carries the pair of its entries in $a,b$. Choosing another
ordered basis changes all row labels together and changes the columns
by the inverse transpose. An unordered collection of cuts can also
permute these two-dimensional slots. Later constraints may force two
slots to use identical matrices, even when either is unrestricted
on its own.
\end{example}

\subsection{Comparing the trees}

\begin{corollary}[Rank-width with shared names]\label{cor:rank-records}
Take $k$ as in Theorem~\ref{thm:ordinary-rank} and suppose the
external group $H$ in Definition~\ref{def:shared} has orbits
of size at most $u$, $u\ge2$. One can compute $P_H$ in time
\[
             2^{O(k\log(k+u)+\log^2 u)}N^{O(1)}.
\]
\end{corollary}
For polynomial $u$ in $k$ this gives the same parameter dependence
as for ordinary graphs. For arbitrary $u$, it implies the previous
$2^{O(k^2+\log^2 u)}N^{O(1)}$ bound by $2k\log u\le k^2+\log^2 u$.

\begin{proof}[Reduction for Corollary~\ref{cor:rank-records} and
Theorem~\ref{thm:transfer}]

Iterate Theorem~\ref{thm:split} on induced parts until singletons
remain or a failure occurs. At a matrix split use one slot, with a
row vector and a column functional at each vertex from a full-rank
factorization of the matrix. At a cut split use one slot per cut.
Factor the rectangle from the distinguished side to its complement
at full rank, recording a side bit and a vector or functional at
each vertex. A permutation transporting the matrix or rectangle
preserves the dependencies of its spanning row family. It therefore
induces an invertible linear change and its contragredient on the
functionals. The factorization requires no invariant choice of basis.
At every node keep the kind of split as a fixed color.

Every true isomorphism matches the two trees with all these data.
Conversely a vertex bijection respecting the data is an isomorphism.
For two distinct vertices inspect the first node separating them.
The matrix there gives their adjacency or some cut separates them
and the vector-functional pairing gives their adjacency.

For each pair of nodes at equal depth, also on the same side, store
the joint coset of movements in $H$ and changes of ancestor
labels permitting a subtree match. Use the orbits of $H$ as the
fixed blocks throughout. Identify comparable presentations with a reference through
the computed cosets, rejecting incompatible sequences. Ancestors are
separately named, and their groups initially form a direct product.
At a leaf impose the fixed color, the record
transporter in $H$ lifted to the full product, and the condition
that all ancestor labels match.
The last condition is a string comparison on slot names and on the disjoint
union of vector and dual domains, marking the side bits and
indicated points. At an internal node adjoin the new family.
The comparisons for the children in this enlarged presentation
have already been made. They are true transporter entries by
composition and inversion of subtree witnesses. Compare the
unordered lists of children by Theorem~\ref{thm:slots}, then project
out the new family. For sufficiency, the witnesses in matched
children combine since their vertex sets are disjoint and the
movement in $H$ and all ancestor and current changes agree. This proves the stored invariant
inductively. The root answer therefore lies in $H$ and is exactly $P_H$.

A trial failing on just one input certifies nonisomorphism. If both
fail, increase the trial bound by one, starting at two. There are
fewer than twice as many tree nodes as vertices. Every stored answer
is compressed on its original permutation domain of size
$2^{O(k)}N^{O(1)}$. Thus neither the size of the presentation nor
the time bound is raised to a power depending on depth. Substituting
Theorem~\ref{thm:length} into Theorem~\ref{thm:slots} gives total time
\begin{equation}\label{eq:transfer}
             2^{O(k\log(k+u)+\log^2 u)+\sparse(C''k)}N^{O(1)} .
\end{equation}
For $H=1$ take $u=2$ and recover all isomorphisms and the count as
in Section~\ref{sec:shared}. Unequal orders, empty graphs and singletons
are immediate. This proves the transfer theorem. To conclude the
corollary and Theorem~\ref{thm:ordinary-rank}, use the short
comparison bound proved in Appendix C.
\end{proof}

\paragraph{Consequences.}
The same bounds hold with clique-width in place of rank-width,
by the inequality of Oum and Seymour~\cite[Proposition~6.3]{OS}.
Indeed, at the end of a subexpression using at most $k$ labels,
vertices with the same label will receive the same neighbors
outside it. Thus the binary union tree of the expression has
cut rank at most $k$ at every edge. The expression is unnecessary
as input.

Another consequence concerns graphs of twin-width at most two.
If such a graph excludes a semi-induced half-graph of order $t$,
its rank-width is $O(t)$ by Heinrich, Lichter, Pakhomenko
and Ra{\ss}mann~\cite[Lemmas~5.5--5.6 and Theorem~5.7]{HLPR}.
Indeed, set $k=2(t+6)+9$. Rank-width greater than $11k-5$
gives a well-linked set of that size by their Theorem~2.2.
Apply their Lemma~5.5 with $t+6$ in place of $t$ and then
Lemma~5.6 to obtain the forbidden pattern. Here the
excluded pattern consists of distinct vertices
$a_1,\ldots,a_t,b_1,\ldots,b_t$ with $a_i b_j$ an edge exactly
when $i\le j$, allowing arbitrary edges within each side.
Theorem~\ref{thm:ordinary-rank} therefore gives the same bounds
with $\max\{2,t\}$ in place of $k$ if either input has this property.
Section~\ref{sec:homogeneous} treats a different restriction on
graphs of variable twin-width.

\section{The first useful cut order}\label{sec:search}

We work on one connected induced graph with adjacency matrix $A$ and vertex set $V$ of size
$n\ge2$. Throughout Part I an order is a cut rank
$\lambda(S)=\rk A[S,V\setminus S]$. Write $\mu(S)=|S|/n$. The function
$\lambda$ is symmetric and submodular. Indeed, the columns $e_i,A[:,i]$
for $i\in S$ have rank $|S|+\lambda(S)$. We use polynomial-time
submodular minimization, including prescribed inclusions and exclusions
\cite[Theorem~2.3]{KO}. For later use, write
\[
 \cL(f)=\int_{\R}\lambda(\{x:f(x)\ge t\})\,dt
       =\max_{b\in B}b^t f,\qquad
 B=\{b\in\R^V:b(V)=0,\ b(S)\le\lambda(S)\text{ for all }S\}.
\]
Indeed, order the coordinates of $f$ decreasingly. The successive
increments of $\lambda$ on prefixes give an element of $B$ by diminishing
returns. Summing by parts proves optimality. In particular $\cL$ is
subadditive, $\cL(-f)=\cL(f)$ and every $b\in B$ has $|b_i|\le1$.

\begin{lemma}[Boolean combinations]\label{lem:boolean}
For sets $S_1,\ldots,S_l$, every Boolean combination has order at most
$\sum_i\lambda(S_i)$.
\end{lemma}
\begin{proof}
For a symmetric normalized submodular function $f$ and $S\subseteq V$ replace
$f(T)$ by
\[
 f'(T)=\tfrac12\sum_{Z\in\{S,\bar S\}}
    \big(f(Z\cap T)+f(Z\setminus T)-f(Z)\big).
\]
The result has the same three properties, is nonnegative, vanishes on
$S$, and satisfies $f(T)-f(S)\le f'(T)\le f(T)$. For the lower bound
use subadditivity on the two parts of $T$ and of $\bar T$.
For the upper bound apply submodularity to $S,T$ and to $S,\bar T$.
Starting with $\lambda$, do this once for each $S_i$. Old zeros persist,
and the final zero sets form a Boolean algebra by submodularity.
\end{proof}

\subsection{Hitting sets of prescribed rank}\label{sec:sample}

Our searches need samples which work for arbitrary sets of vertices of a
specified mass. Only the positions increasing a rank will be recorded.
We give details because guessing vertices at those positions would
introduce $k$ into the exponent of $n$.

\begin{lemma}\label{lem:sample}
Let $r$ be an integer-valued normalized monotone submodular rank,
with an evaluation oracle. Suppose $1\le p\le k$ and all flats of
rank below $p$ have mass at most $\alpha-\Delta$, where
$\alpha,\Delta$ are rationals of polynomial bit length with
$0<\Delta\le\alpha\le1$ and $\Delta^{-1}=O(k)$.
In $\Kcost n^{O(1)}$ time and oracle calls one can list subsets of
size at most $p$, each of rank at least $p$, such that every set of
mass at least $\alpha$ contains a listed subset.
\end{lemma}
\begin{proof}
The closure $\cl D=\{x:r(D+x)=r(D)\}$ has rank $r(D)$ by
submodularity. Flats are the closed sets. Take
$m=\lceil C k^4\rceil$ for a sufficiently large constant $C$ depending
only on the constant in $\Delta^{-1}=O(k)$. A sample is a sequence of
$m$ independent uniform vertices, allowing repetitions. For a fixed
mask of at most $p$ positions, record the sampled vertices at just
these positions. Count a hit at any other position if the preceding
record has rank below $p$ and its closure contains the new point.
Each conditional hit probability is at most $\alpha-\Delta$.

We produce a sample with fewer than $(\alpha-\Delta/2)m-p$ hits
for every mask. For any one prescribed $g\colon V\to[0,1]$ we can
simultaneously require $\langle g,q-\mu\rangle\le\xi=\Delta/16$ for
its empirical law $q$. Indeed a binomial tail on the remaining
unmasked trials, with the observed hits subtracted from the threshold,
is an upper estimator which does not increase in conditional expectation.
Initially each such tail is at most $\exp(-\Omega(m\Delta^2))$ by
Hoeffding's inequality. There are at most $(m+1)^p$ masks, so their
sum is less than $1/4$. Round $g$ up on a mesh of width at most $\xi/2$
and add the conditional probability of an excess above its rounded
mean by more than $\xi/2$. This probability is initially below $1/4$
and is computed by convolution of integer-valued variables on the
grid. At each position take a vertex leaving the sum no larger. At
the end there are no violations. These computations use rational
numbers of polynomial bit length for the parameters used here.

To cover all sets, start with $g_1=0$ and produce samples of laws
$q_i$ for $g_i$ in turn, setting
$g_{i+1}=[g_i+\xi(q_i-\mu)]_{[0,1]}$ by coordinatewise clipping.
For $b=\lceil4n/\xi^2\rceil$ and every $g\in[0,1]^V$, expansion
of $\|g_{i+1}-g\|^2$ gives
\[
 b^{-1}\sum_{i\le b}\langle g,q_i-\mu\rangle
 \le \xi+n/(2b\xi)+\xi <\Delta/2 ,
\]
using $\|q_i-\mu\|^2\le2$. Thus for $g=\one_{\bar S}$ and
$\mu(S)\ge\alpha$ some sample has $q_i(S)>\alpha-\Delta/2$.
Scan it, recording exactly those points of $S$ that strictly raise
the rank, until it reaches $p$. If the scan failed, these at most
$p$ marks give a mask for which all remaining occurrences in $S$
are hits, a contradiction. Enumerate the masks and keep the
records reaching the threshold. Only this proof chooses $S$.
\end{proof}

\subsection{Finding the balanced cuts or a list of smaller shores}

A balanced cut here has both shore masses at least $\delta=1/8$.
Fix
\[
 c=\delta/32,\qquad l=\lceil2/\delta\rceil+2,\qquad
 \eps=10^{-12}c^{2l+20},\qquad \Delta=\eps/(k+1).
\]
We inspect $p=1,\ldots,k$ in order. At entry every cut of
order $i<p$ has a shore of mass less than $(i+1)\Delta$. This holds
at $p=1$ by connectivity.

\begin{proposition}\label{prop:order}
In $\Kcost n^{O(1)}$ time one can either certify the absence of a
balanced cut of order at most $k$, or return one of the following
intrinsic data at an order $p\le k$ satisfying the entry condition.
\begin{enumerate}
\item A certificate that balanced order-$p$ shores exist and the
answers to all existence queries for such a shore prescribing
membership or nonmembership of at most three vertices.
\item The list of all small shores of largest mass $s$ at order $p$,
where $(p+1)\Delta\le s<\delta$ and no balanced order-$p$ cut exists.
\end{enumerate}
\end{proposition}
\begin{proof}
We implement a capped version of the tangle rank of
Grohe and Schweitzer~\cite{GST,GS}. When all cuts of order below
$j$ have a shore of mass less than $\delta$, set
\[
 r_j(D)=\min\big(\{j\}\cup
       \{\lambda(S):D\subseteq S,\ \mu(S)<\delta\}\big).
\]
It is monotone and normalized. It is submodular by monotonicity if
either argument reaches the cap. Otherwise use two optimizing shores.
Their intersection is small. Their union has mass less than $2\delta$,
so is small whenever its order is below $j$. For higher order the cap
suffices. This proves submodularity. Below the cap the closure is the
largest optimizing shore, since an optimizer containing the closure
must lie in the closure. In particular a flat below the cap has order
equal to its rank.

Use $r_1(D)=\one_{D\ne\varnothing}$. At stage $p$ apply
Lemma~\ref{lem:sample} to $r_p$ at mass $\delta$.
For each query pin one listed witness to each shore in all possible
ways, in addition to the query pins. No feasible cut has order below
$p$. Conversely some such pins work for any balanced order-$p$ cut.

If the pinned minimum is $p$, its minimizers form a lattice under
union and intersection. Outside the forced sets, group points of
identical membership and order the classes by implication, with
predecessors required whenever a class is present. The possible
sets of classes are precisely the ideals. In fact the least minimizer
containing a class gives its principal ideal, and ideals are unions of
principal ideals. All relations are tested by further pins. Check
the least and greatest minimizers and, if they straddle the interval
$[\delta,1-\delta]$, any maximal chain between them. A jump skipping
the interval adds one class of mass greater than $1-2\delta$.
Test the greatest minimizer omitting this class and the least one
containing it. Their masses are respectively below $2\delta$ and
above $1-2\delta$, so these two tests suffice. This decides the
query independently of all choices.

If there is no balanced cut, build $r_{p+1}$. Apply
Lemma~\ref{lem:sample} at mass $1-\delta$ to $r_p$. For a query
$D$ minimize $\lambda(S)$ subject to $D\subseteq S\subseteq V\setminus W$
for each listed $W$ disjoint from $D$, breaking ties by least mass.
Return the least order at most $p$ found with $\mu(S)<\delta$,
defaulting to $p+1$. Indeed the complement of a true optimizer
of order at most $p$ contains some listed $W$. A return of order
below $p$ for these pins has to be small since its complement contains
$W$ of $r_p$-rank $p$. At order $p$ the tie rule suffices. This
oracle uses just the new witness list and submodular minimization.
Thus its cost does not accumulate over the earlier oracles.

Apply the lemma to $r_{p+1}$ at mass $(p+1)\Delta$ with rank
threshold $p$. Close each listed set of rank exactly $p$. This
lists, after filtering and deduplication, every rank-$p$ flat at
or above that mass. A small shore of order $p$ at this mass has
rank $p$ by the entry condition, and taking its closure can only
increase its mass. Hence all largest shores occur on the list if
any qualify. If none qualify advance to the next order. The use of
a fixed number of nested sampling loops per order respects the bound.
\end{proof}

\section{Balanced minimum cuts}\label{sec:balanced}

Suppose the first outcome of Proposition~\ref{prop:order} occurs.
Write $\cF$ for the balanced shores. A signature is the membership
vector of a vertex in $\cF$. We have equality tests on signatures,
although their coordinates may be too numerous to write. Our goal
is to represent part of this information by a distance function.
The algorithm will use spectral projections of this distance function
when points concentrate. When they spread out we use low-rank
completion instead.

\subsection{Chains and separating cuts}

First dispose of a large signature class. In any collection of members
of $\cF$ join two whose intersection has mass greater than $\eps$.
There are fewer than $m=\lceil2/\delta\rceil+1$ connected components,
since $m$ representatives from different components would cover mass
at least $m\delta-\binom m2\eps>1$. In each component take a connected
ordering. A prefix union leaving mass greater than $\eps$ outside has
order $p$. At each step the intersection and union have both shores
larger than $\eps$ and hence order at least $p$. Submodularity gives
equality. A signature class is an intersection of shores by complement
closure. Apply this argument to their complements. Each class of mass
greater than $5\eps$ has order at most $mp$. If there are any, take
all of them as proper tests. They have bounded cardinality as a family,
so we can allow all permutations preserving their orders.

Otherwise put $x\preceq_r y$ when no member of $\cF$ contains
$r,y$ and omits $x$, using one representative per signature.
This is inclusion of the sets of cuts separating the two signatures
from the root $r$. It is a partial order with least element $r$.
These orders use only the three-pin queries. Call a semimetric $d$
on signatures admissible if
\[
  \sum_{i=1}^t d(x_{i-1},x_i)\le2
    \qquad(r=x_0\prec_r x_1\prec_r\cdots\prec_r x_t).
\]
Throughout the proof we pull distances back to vertices. Every balanced
minimum cut gives such a semimetric with bound one, by taking its
separation indicator.

\begin{lemma}\label{lem:strip}
Put $a=\delta^2/4096$. There is an explicit $K=O(p)$ such that
for every admissible $d$ there exists $U$ with
$\lambda(U)\le K$, $\mu(U)\le10^{-6}$, with the following property.
If all pairs in $X\times Y$ have distance greater than $a$ and
$X,Y\subseteq V\setminus U$, then a cut of order at most $K$
separates $X$ from $Y$.
\end{lemma}
\begin{proof}
We first cover almost every point by a bounded number of strips.
For $Z$ of mass $u\ge 100\eps/c$ some order-$p$ cut splits $Z$
into portions of mass at least $cu$. Orient each cut in $\cF$ to
the smaller intersection with $Z$. If no cut works directly, these
intersections have mass below $cu$ and cover $Z$ except possibly
one signature. In the grouping above, some component covers at
least $(u-5\eps)/m>2cu$ of this mass. The first connected prefix
reaching $cu$ covers less than $2cu$, and thus has order $p$.

While $u>10^{-6}$ take one shore $B_0$ of such a cut.
Split $Z\cap B_0$ by the same rule with shore $D$ oriented so
$\mu(\bar B_0\cap\bar D)\ge\mu(\bar B_0)/2$.
Then $A_0=B_0\cap D$ has order $p$ by submodularity, using the
mass bounds on $A_0$ and $B_0\cup D$. When
$\mu(B_0\setminus A_0)\ge\delta/2$, replace $B_0$ by $A_0$ and
repeat the inner split. At most $l$ trials are needed as each
rejection decreases the mass by $\delta/2$ or more. At all steps
the masses required for splitting are at least $10^{-6}c^{l+1}>100\eps/c$.
The resulting strip $B_0\setminus A_0$ has mass below $\delta/2$,
covers at least $c^{l+1}u$ of $Z$, and leaves both $A_0$ and
$\bar B_0$ of mass greater than $2\eps$.
Starting with $Z=V$ remove each chosen strip from $Z$. At most
$h=\lceil16 c^{-l-1}\rceil$ strips leave a remainder $U$ as required,
of order at most $2hp$ by Lemma~\ref{lem:boolean}.

The minimizers between $A_0$ and $B_0$ all have order $p$. Consider
the poset on the strip given by their ideals as in the proof of
Proposition~\ref{prop:order}. Every $F\in\cF$ restricts to an ideal
or a filter. Indeed, the two-by-two array of masses given by $F,\bar F$
against $A_0,\bar B_0$ has all row and column sums greater than
$2\eps$. Its entries exceeding $\eps$ contain a perfect matching.
Orient $F$ to have $F\cap A_0$ and $\bar F\cap\bar B_0$ of mass
greater than $\eps$. Uncross $F$ first with $A_0$ and then
$F\cup A_0$ with $B_0$. The two mass bounds imply order at least
$p$ on each intersection and union. Thus $(F\cup A_0)\cap B_0$
is a minimizer. In particular every poset class is within a signature,
and along any chain each cut changes at most once.

Give each class the largest length of a chain ending there, using $d$.
After suppressing repetitions, every chain is ordered from its first
signature in the corresponding rooted order. Heights are therefore
at most two. Comparable classes differ in height by at least their
distance. Group classes by height rounded down in units of $a$.
In each level take the downward closure within the level of classes
meeting $X$. It misses $Y$ and is convex in the full order.
Every convex set is the difference of two ideals, each completed
with $A_0$ to an order-$p$ cut. The level choice costs at most $2p$.
Assign each covered vertex to the first strip containing it and use
that strip's decision. Lemma~\ref{lem:boolean} gives the assertion with
$K=(2+2(1+\lfloor2/a\rfloor))hp$. None of these strips or choices
has to be computed.
\end{proof}

\subsection{Finding a metric without choosing a cut}

We implement a weak separation procedure. It uses three types of
constraints which are cheap to separate and one type tested only
in directions needed to extract cuts. Every update commutes with
vertex permutations.

Take variables $x$ on unordered distinct pairs of signatures, with diagonal zero and box
constraints $0\le x\le1$. For any such vector write
\[
     C(x)=\mathbf1\mathbf1^{\mathsf T}-2x,\qquad
     G(x)=J\,C(x)^\uparrow J,\qquad
     J=I-\mathbf1\mathbf1^{\mathsf T}/n.
\]
Here $C(x)$ is on the signatures and the upward arrow duplicates entries to the original
vertices. A single cut $F\in\mathcal F$ gives a feasible benchmark $x^*$ of separation bits. It
satisfies

\begin{itemize}
\item all triangle inequalities and the chain constraints with right side one,
\item $C(x^*)\succeq 0$ and $G(x^*)_{ii}\ge4\delta^2$ for all vertices $i$,
\item the inequality
\begin{equation}\label{eq:metric-B}
          b^{\mathsf T}G(x^*)b\le4p^2
             \qquad(b\in B),
\end{equation}
where $B=\{b:b(V)=0,\ b(S)\le\lambda(S)\text{ for every }S\}$.

\end{itemize}
Indeed $C(x^*)$ is a sign Gram matrix and $G(x^*)$ centers these signs, whose centered
magnitudes are at least $2\delta$. Since $\lambda$ is symmetric, $|b(F)|\le p$ for each base
vector, so its scalar product with the signs has magnitude at most $2p$. The algorithm need
never pick $F$ or test all of~\eqref{eq:metric-B}.

Set $\gamma=10^{-6} n^{-8}$. Test the triangle, chain and diagonal inequalities at $x$ to
tolerance $\gamma$. For triangles or diagonals average the violated inequalities exceeding
tolerance within one class. For chains maximize the path length over the rooted orders by
dynamic programming. If the maximum exceeds $1+\gamma$, return the average inequality over
\emph{all} attaining chains. This is obtained by longest-path counts, keeping also the sum of
incidence vectors of edges on attaining paths. Counts have polynomial bit length since each
chain is a subset with a fixed induced order, and there are at most $n$ roots. Fix the priority
between different classes of failures.

If the least eigenvalue of $C(x)$ is below $-\gamma$, let $P$ be the orthogonal projection onto
that eigenspace and round each entry down on a grid of step at most $\gamma/(8n^2)$ to get
$\widehat P$. Return the inequality
\[
             -\operatorname{tr}(\widehat P C(x))\le\gamma/8 .
\]
It is valid for $x^*$ because the trace error on any box point is at most $\gamma/8$. The
violation exceeds $\gamma/2$. Computing a rounded eigenspace projection is discussed below.

After these tests pass, define $d$ between distinct signatures by
\[
       d=(1-4\gamma)x+2\gamma
\]
and keep the diagonal zero. Now $C(d)=(1-4\gamma)C(x)+4\gamma I$ is positive semidefinite. The
same adjustment repairs every triangle inequality and increases each geodesic length by at most
$2n\gamma$, so the chain bound holds. The matrix $G=G(d)$ has diagonal entries in
$[3\delta^2,4]$. The lower bound follows from the tested diagonal inequality and the added
positive semidefinite term. The upper bound follows by centering unit vectors. Use
\[
                   \eta=1/(10^5K).
\]
If every closed ball of radius $8a$ has mass at most $\eta$, retain this $d$ and apply
Section~\ref{sec:completion}. Otherwise try the spectral calculation below. It returns cuts or a
further inequality of type~\eqref{eq:metric-B}, violated at $x$ by more than $\gamma/2$.

For completeness here is the weak feasibility iteration with these tests. Every returned linear
inequality $w\cdot x\le b_0$ has coefficient $\ell_1$ norm bounded by $L_0=16n^3$. For example
every base vector has entries in $[-1,1]$ by symmetry and the singleton rank bound. Use
$b^{\mathsf T}J=b^{\mathsf T}$ in~\eqref{eq:metric-B} to see that its coefficient norm is at
most $2n^2$ even after grouping repeated signatures. The spectral projection has entries bounded
by one before rounding. Take $s=\gamma/2$, start from the zero vector, and on a violation update
$x\leftarrow x-sw/L_0^2$. Clip to the box and round each coordinate down to a fixed
reciprocal-integer grid of step at most $s^2/(100n^2 L_0^2)$. Before rounding the squared
distance to $x^*$ decreases by at least $s^2/L_0^2$, by expanding the square and then using box
feasibility. Rounding loses at most half the decrease because $|u^2-v^2|\le2|u-v|$ on $[-1,1]$.
Thus only polynomially many iterations and polynomial bit sizes occur. All choices of linear
inequalities, coordinates and rounding rules commute with simultaneous permutation of the
signatures and original vertices.

\subsection{A heavy ball gives a test or a violated inequality}

Here we use the centering and cost constraints simultaneously. Let $\tau=\delta^2\eta/8$. Let
$H$ here denote the part of $G$ at eigenvalues at least $n\tau$. We have
\[
  0\preceq H\preceq G,\qquad H\mathbf1=0,\qquad
  \rk H\le 4/\tau .
\]
At a ball of mass greater than $\eta$, take the probability vector $z$ uniform on that ball. The
centered Gram vectors have length at least $\sqrt{3}\delta$ and their distance from the center
vector is at most $2\sqrt{8a}$. Consequently
\[
       z^{\mathsf T}H z
          \ge(\sqrt{3}\delta-2\sqrt{8a})^2-n\tau\|z\|_2^2
          \ge\delta^2 .
\]
Some diagonal entry of $H$ is therefore at least $\delta^2$.

For each distinct retained eigenvalue $\theta$, let $P_\theta$ be its exact orthogonal
projection. Round each $\theta(P_\theta)_{ij}$ down on the same rational mesh of step at most
$\delta^2/(128 n^3)$ before addition to obtain $H'$ with entrywise error at most
$\delta^2/(128n^2)$. The point label of $i$ is the tuple of $P_\theta e_i$. A pair of these
labels determines $H'_{ij}$ by inner products within each eigenspace. These calculations are
polynomial-time exact sign tests in one algebraic number at a time. Indeed if $q$ is the
square-free part of the characteristic polynomial, evaluate $q(t)/((t-\theta)q'(\theta))$ at the
matrix, dividing by $t-\theta$ as polynomials before substituting. Standard univariate root
isolation and sign determination suffice. The powers used are at most $n$, so determinant and
polynomial multiplication bounds give polynomial coefficient bit lengths. This also supplies the
single projection rounding above.

To compare these tuples, first match the ordered eigenvalues and
their ranks. On each projection compare its distinct columns by
Section~\ref{sec:real}, preserving squared norms. The product of
the resulting actions preserves each inner product and hence
the rounded entries. Impose the occupied tuples with their
multiplicities by the sparse multiset procedure of
Section~\ref{sec:real} on the direct sum.
An individual entry requires the prescribed images of all the
columns of a tuple and equality of multiplicity. This uses only
the written tuples. The action on distinct tuples has a faithful
orthogonal representation on the sum of the retained spaces,
since every column occurs. The same procedure applies whenever we
use several spectral projections as one name.

We make explicit a tie rule used here and below. On an optimal face
of a bounded rational linear program with permuted coordinates,
minimize the maximum of the unfixed coordinates. Fix to this level
all coordinates tight throughout the resulting face and repeat there.
At least one is fixed at each step, by averaging witnesses to strictness.
One can keep one auxiliary upper bound variable per round. Each attained
optimum is then specified by tight inequalities of an extended polytope
with the original coefficient bounds, together with coordinate comparisons
and equalities. This gives polynomial bit lengths by the determinant
bound. Rational optimization with separation suffices~\cite{GLS}.
For $B$ separate by minimizing $\lambda(S)-b(S)$.
Apply the rule only to the desired coordinates, so auxiliary
representations never affect the answer.

For each label with $H'_{ii}\ge 3\delta^2/4$, test $\cL(H'_{i,:})\le8p$. If the test fails,
choose an equivariant maximizing $b$ over the base using this rule. Separation of the base uses
minimization of $\lambda(S)-b(S)$ by submodular minimization. For each such failure,
\[
  7p < b^{\mathsf T}H e_i
       \le \sqrt{b^{\mathsf T}H b}\sqrt{H_{ii}}
       \le 2\sqrt{b^{\mathsf T}G b}.
\]
The strict lower bound follows from the rounding error and the singleton bound. Hence
$b^{\mathsf T}G b>49p^2/4$. The difference between evaluating this linear functional of the
metric at $x$ and at $d$ is at most $4n^2\gamma$, using $Jb=b$. Return the average
of~\eqref{eq:metric-B} over all failing vertices as a separating inequality at $x$. This still
has violation more than $\gamma/2$.

Otherwise for each selected label take the smallest by inclusion among minimum-order upper level
sets of its row at levels in $[\delta^2/4,\delta^2/2]$. It is a nonempty proper cut by the
diagonal and row-mean bounds. The integrated cost gives order at most $32p/\delta^2$. At least
one such label occurs. The exact point-label movement, including all true maps, is supplied by
Section~\ref{sec:real}. This completes the heavy case.

\section{Completing the distant entries}\label{sec:completion}

A matrix of rank $O(K)$ can often be found by choosing a nonsingular
minor. Such a choice can break symmetries. We use a minor only to
bound the cost of a sequence of canonical subspaces, then select
whole rows by a vote.

\begin{lemma}\label{lem:completion}
Let $d$ be a rational semimetric, $D_t(x)$ its closed balls and $K\ge1$.
Suppose either
\begin{enumerate}[label=(\alph*)]
\item the separator conclusion of Lemma~\ref{lem:strip} holds with
parameters $a,K,U$, or
\item $d$ gives the separation probabilities of a distribution on
cuts of order at most $q\le K$, and every rectangle whose cross
distances exceed $a$ has rank at most $K$.
\end{enumerate}
Suppose every $8a$-ball has mass at most $\eta$, where
$\eta=1/(10^5K)$ in case (a) and $\eta=a/(10^5K)$ in case (b),
with $0<a<1$. In polynomial time one can compute an intrinsic
matrix $H$ of rank at most $28K$ such that the components of
the undirected support of $A+H$ have mass at most $1/4$. Here
either orientation suffices for an edge. In case (b) the algorithm
also gives a set $F$ covered by $144K$ balls of radius $4a$, with
$H_{xy}=A_{xy}$ when $d(x,y)>a$ unless both indices are in $F$.
\end{lemma}

\subsection{Interpolation and optimal subspaces}

We prove the lemma in three steps. Set $U=\varnothing$ in case (b).
Work first on $V\setminus U$, interpreting all balls and complements
in the following paragraph relative to this set.

Grow a nonsingular submatrix $A[I,J]$ with all its cross distances greater than $a$ by adjoining
one row and one column whenever possible. Its size is at most $K$. Write $D=\bigcup_{z\in I\cup
J}D_a(z)$ and $F_0=\bigcup_{z\in I\cup J}D_{2a}(z)$. On $(V\setminus F_0)\times(V\setminus D)$
use the interpolation
\[
      P_{xy}=A[x,J]A[I,J]^{-1}A[I,y],
\]
using zero at size zero. For $d(x,y)>a$ this is correct by the Schur complement test, since
otherwise the pair could be adjoined. On $(V\setminus F_0)\times D$ use $A$ itself. This
rectangle has rank at most $K$ by the triangle inequality. Zero all remaining entries of $P$. Thus
\[
         \operatorname{rk}P\le2K,\qquad
         P_{xy}=A_{xy}\quad(x\notin F_0,\ d(x,y)>a).
\]
Neither the minor nor $P$ is computed by the algorithm.

Return to the full space. Extend by the true rectangle from
$V\setminus U$ into $U$, and zero the rows of $U$. Add $U$ to $F_0$.
This gives rank at most $3K$.

For the actual construction use the weights
\[
 W=\{z\ge0:z(D_{2a}(v))\le1\ (v\in V),\
 z(X)\le\lambda(X)+10^6K\mu(X)\ (X\subseteq V)\}.
\]
In case (b) omit the constraints indexed by $X$. This is a
downward closed polytope in the unit cube. Separation reduces to
submodular minimization. In both cases $z(F_0)\le4K$.
In $\mathbb F_2^V$ write $E_v$ for the vectors supported on $D_a(v)$ and $C_v=E_v+\langle
A[v,:]\rangle$. For a row subspace $R$ define
\[
 \begin{aligned}
 b_v(R)&=1_{\{A[v,:]\notin R+E_v\}},\\
 c_v(R)&=\dim C_v-\dim E_v-\dim(C_v\cap R)
        =b_v(R)-\dim(E_v\cap R),\\
 f(R,z)&=2\dim R+\sum_v z_v c_v(R).
 \end{aligned}
\]
The identity distinguishing $b_v=0$ and $b_v=1$ follows by passing to $C_v/E_v$. For every subspace $S$,
\[
            \sum_v z_v\dim(E_v\cap S)\le\dim S.
\]
Indeed, project injectively on $\dim S$ coordinate positions. Each intersection is supported
there only on the chosen positions in $D_a(v)$. A chosen position contributes weight at most one. Hence
\begin{equation}\label{eq:completion-D}
        \dim R+\sum_v z_v b_v(R)\le f(R,z),\qquad
          \min_R f(R,z)\le f(\operatorname{row}P,z)\le10K,
\end{equation}
since $z(F_0)\le4K$.

Use the largest minimizer of $f(\cdot,z)$. It exists uniquely because $\dim(C_v\cap R)$ is
supermodular in $R$ and dimension itself modular. We only use weights with common denominator
$Q$ polynomially bounded in value. To find the minimizer, put $M=n+1$ and maximize
\[
            \sum_v M Q z_v\dim(C_v\cap R)-(2M Q-1)\dim R.
\]
This first minimizes $f$ and then maximizes the dimension. The optimizer is spanned by its
intersections with those $C_v$ for which $z_v>0$, since shrinking it to that span would
otherwise improve the objective. From the direct sum of $M Q z_v$ copies of each $C_v$ to $2M
Q-1$ copies of the ambient space, take the matrix space spanned by individual inclusions from
one source copy into one target copy. For a source subspace $U$, let $R$ be the sum of its
projections to the copies, viewed in the ambient space. The image span is the direct sum of the
indicated copies of $R$. At maximum deficiency (source dimension minus image-span dimension),
$U$ consists of the entire direct sum of the corresponding intersections with $R$. This proves
equivalence. Padding by zero source or target coordinates only adds a fixed constant to the
maximum deficiency. Use Ivanyos, Qiao and Subrahmanyam~\cite[Corollary~8(2)]{IQS} over the
binary field. For all-zero weights take $R=0$ directly.

\subsection{One sequence for all weights}

Take the largest minimizing subspace at each successive weight.
We require its average cost to be small even at a weight chosen
after seeing the entire sequence.
Use
\[
       T=16n^4,\qquad \alpha=(4n^3)^{-1},\qquad Q=100n^5.
\]
Begin at $z_1=0$. Given $z_j$, use the largest minimizer $R_j$ above. Form $y=z_j+\alpha
c(R_j)$. Project to $W$ in Euclidean distance, to accuracy $2\sqrt n/Q$, always returning a
vector $z_{j+1}\in W$ with denominator $Q$.

For an equivariant implementation, minimize the sum of the piecewise linear interpolants of
$(x_v-y_v)^2$ over the grid $0,1/Q,\ldots,1$ in each coordinate on $W$. This is a linear program
by taking the upper envelope of the linear pieces. Each interpolant dominates its quadratic and
differs by at most $1/(4Q^2)$. Choose an invariant point of the optimum face by successively
minimizing the maximum among yet unfixed weight coordinates. Fix to that level every such
coordinate tight throughout the new face and repeat there. Some coordinate is fixed at each step
by averaging witnesses to strictness. All decisions use linear optimization. Polynomial bit
lengths follow, for instance, by keeping one auxiliary bound variable per step. Every
intermediate optimal face is given by universal tight inequalities of the corresponding extended
polytope. The bounds and equalities linking coordinates to earlier bound variables have
polynomial-size coefficients. Thus vertex determinant bounds for the extended polytope apply to
every attained optimum level. Round weights down to the grid, preserving $W$ by nonnegativity.
Before rounding the Euclidean error from the exact projection is at most $\sqrt n/(2Q)$, by the
projection inequality and the objective error, so the claimed accuracy holds after rounding.

For any $z\in W$ the projection inequality and the rounding error give
\[
  \begin{aligned}
 \|z_{j+1}-z\|^2
 &\le\|y-z\|^2+4n/Q\\
 &\le\|z_j-z\|^2+2\alpha c(R_j)\cdot(z_j-z)+\alpha^2 n^3+4n/Q.
  \end{aligned}
\]
Both approximating and exact points are in the unit cube and $|c_v|\le n$. Sum over $j$, using
$\|z_1-z\|^2\le n$. The average of $f(R_j,z)-f(R_j,z_j)$ is at most
\[
            \frac{n}{2\alpha T}+\frac{\alpha n^3}2+
                             \frac{2n}{\alpha Q}<1.
\]
Thus the average cost at any $z$ is at most $10K+1\le11K$, and each $\dim R_j\le10K$
by~\eqref{eq:completion-D}. Every minimizer, face operation and rounding rule commutes with
simultaneous row and column permutations.

\subsection{From subspaces to a partition}

At each vertex we compare candidate rows with $A$ only off its
$a$-ball. Take the unique matching vector in $R_j$ at $v$ when it exists, and otherwise abstain.
A consensus row needs $3T/4$ votes. Let $F$ be the set lacking consensus. Give it zero rows in
the consensus matrix $H_0$. Outside $F_0$, every error against $P$, including an abstention,
occurs when $b_v(R_j)=1$ or $E_v\cap(R_j+\operatorname{row}P)\ne0$. Indeed under a successful
fit, subtracting two possible answers or a matching answer and the private row gives the needed
nonzero vector. Their total weight in response $j$, including $F_0$, is at most
\[
       f(R_j,z)-\dim R_j+\dim R_j+3K+4K.
\]
Since every $v\in F$ has error frequency at least $1/4$, we have
\begin{equation}\label{eq:completion-E}
                    z(F)\le 72K\qquad(z\in W).
\end{equation}
A basis of rows of $H_0$ has at least three quarters of its size present in an average response,
so $\operatorname{rk}H_0\le14K$. With $J_F$ the diagonal projector on $F$, define
\[
                     H=H_0+J_F H_0^{\mathsf T}.
\]
Its rank is at most $28K$. It agrees with $A$ when the distance exceeds $a$ unless both indices
are in $F$. This includes both orientations by symmetry of $A$.

\proofpart{Covering the exceptions}

A useful consequence of~\eqref{eq:completion-E} is a cover of $F$ by at most $144K$ closed
$4a$-balls and a set $Y$ satisfying
\[
                      \lambda(Y)+10^6K\mu(Y)\le288K .
\]
In case (b) take $Y=\varnothing$ and all $r_X=0$ below. In either case use the dual of the
linear program maximizing $z(F)$ on $W$. Nonnegative weights $q_v$ on the $2a$-balls and $r_X$
on the sets $X$ cover every member of $F$ to weight at least one, at total cost
\[
        \sum_v q_v+\sum_X r_X(\lambda(X)+10^6K\mu(X))\le72K .
\]
This uses only finite linear programming duality. Put $f=\sum_X r_X\mathbf1_X$. By the Lovász
extension formula and subadditivity of the support function in Section~\ref{sec:search},
\[
    \int_0^\infty \left(\lambda(\{f\ge t\})+
                    10^6K\mu(\{f\ge t\})\right)dt
            \le\sum_X r_X(\lambda(X)+10^6K\mu(X)).
\]
Choose $Y=\{f\ge t\}$ at a level $t\in[1/4,1/2]$ attaining at most $288K$. For every $v\in
F\setminus Y$, the $q$-weight within distance $2a$ is at least $1/2$. For a maximal set of such
vertices at mutual distances greater than $4a$, these $2a$-balls are disjoint. The maximal set
has at most $144K$ vertices, and its $4a$-balls suffice. No dual solution or covering center is
computed.

\proofpart{Bounding a component}

Make the components of the undirected support graph of $A+H$ the parts, taking an edge if either
orientation is nonzero. Across distinct components $H$ agrees with $A$ in both orientations. We
claim every component has mass at most $1/4$.

For the proof put $B=U\cup Y$, so $\lambda(B)\le289K$ and $\mu(B)\le289/10^6$. Suppose a
component of mass greater than $1/4$ exists. Outside $B$ and the closed $7a$-balls around the at
most $144K$ covering centers, take a maximal collection $S$ in the component at mutual distances
greater than $8a$. The component has mass at most
\begin{equation}\label{eq:completion-F}
           289/10^6+(144K+|S|)\eta .
\end{equation}
For each $s\in S$, follow a path in the component to a vertex outside $D_a(s)$, which exists by
the ball mass bound. Stop at the first vertex in $B$ or outside $D_a(s)$, whichever comes first.
Before the stop every vertex is outside $F$ since it is outside $B$ and farther than $6a$ from
each center. Thus each step, including the last one, has length at most $a$. Each stopped path
lies in $D_{2a}(s)$ and distinct paths are mutually at distances greater than $4a$.

On paths stopped in $B$ choose the last edge. Each such edge crosses $B$. For distinct such
paths the mixed entries in the crossing rectangle of $A+H$ vanish, since the endpoints outside
$B$ are outside $F$ and the mixed pairs are distant. The selected edges with a nonzero
orientation into $B$ give a permutation submatrix, and the other orientation gives a second one.
There are at most $2(289K+28K)$ such paths.

Every other stopped path avoids $B$ and also avoids $F$, since its end is farther than $5a$ from
the centers. The set of starts and the set of ends of these paths are cross-distant by more than
$a$. In case (a) use the separating cut of Lemma~\ref{lem:strip}, of order at most $K$, between
these two sets. Select one crossing residual edge from each path and apply the same
permutation-submatrix argument in both orientations. There are at most $2(K+28K)$ such paths.
Thus $|S|\le(634+58)K=692K$, and~\eqref{eq:completion-F} is at most $(289+8360)/10^6<1/4$, a
contradiction.

In case (b), instead of the separating cut, take a random cut
from the given law. Each path has its endpoints separated with
probability greater than $a$. For each realization at most $2(q+28K)$
paths have separated endpoints, by choosing a crossing edge on
each such path and using the same two diagonal minors.
Hence $|S|\le58K/a$ in this case, and~\eqref{eq:completion-F} again contradicts
the assumed mass. This proves Lemma~\ref{lem:completion}.
\hfill$\square$

In particular the light-ball branch in Section~\ref{sec:balanced}
can use this partition with $K=O(p)$. Different components have all
their mutual entries read correctly by $H$. This finishes the
balanced case.

\section{When the largest small shores tie}\label{sec:tied}

We now have the second outcome of Proposition~\ref{prop:order}.
Take a uniform random member $T$ of the returned list and put
$f(x)=\Pr[x\in T]$. Its mean is $s$ and $\cL(f)\le p$. If
$\min f<s/2$, take the smallest minimum-order upper level set
at levels between $s/2$ and $3s/4$. Otherwise, if $\max f>2s$,
use the interval $(s,2s)$. The set is proper and nonempty, of order
at most $4p/s=O(k)$. A single test suffices in either case.

\subsection{Amplification and a bound on distant rectangles}

We may therefore suppose $s/2\le f\le 2s$. Let $d$ denote the
probability of separation under $T$. Take the symmetric difference
of $L_0=\lceil1/s\rceil$ independent draws, each activated by an
independent fair coin. By Lemma~\ref{lem:boolean} the order is at most
$q=L_0p=O(k)$. The separation probabilities $d_*$ satisfy
\[
 d_*=\tfrac12(1-(1-d)^{L_0}),\qquad
 s d_*\le d\le16s d_*,\qquad
 \E_y d_*(x,y)\ge\beta=1/16 .
\]
Indeed $d\le4s$, so use the chord of $1-e^{-u}$ on $[0,4]$,
Bernoulli's inequality and $\E_y d(x,y)\ge s$. Only the original
list and these rational probabilities are computed.

\begin{lemma}\label{lem:gauss}
Suppose every cross pair of two sets is separated with probability at
least $a>0$ by a law on cuts of order at most $q$. The crossing
rectangle has rank $O((q/a)\sqrt{\log(2q/a)})$.
\end{lemma}
\begin{proof}
Take a nonsingular $u$-minor, $u\ge1$, with row set $X$, column
set $Y$, and put $Z=X\cup Y$. On $Z$ minimize the cut order over
extensions of each subset. This gives another symmetric normalized
submodular function $\lambda_Z$, by taking unions and intersections
of optimal extensions, and $\lambda_Z(X)\ge u$.
Denote its Lov\'asz extension by $F$. It is submodular on the
coordinate lattice, by integration over levels.

If centered Gaussian vectors $G,H$ satisfy
$\E(G_i-G_j)^2\ge\E(H_i-H_j)^2$ for all pairs, then
$\E F(G)\ge\E F(H)$. For clarity, smooth $F$ by convolution with
a centered spherical Gaussian of variance $\varepsilon^2$ to get $g$.
The lattice inequality gives $g_{ij}\le0$ for the mixed derivatives
at $i\ne j$. The Hessian has zero row sums by invariance under
constant shifts. Take independent copies and write
$W_t=\sqrt{t}G+\sqrt{1-t}H$ and $M=\operatorname{Cov} G-\operatorname{Cov} H$.
Gaussian integration by parts on the underlying independent normal
variables gives, for $0<t<1$,
\[
 \frac{d}{dt}\E g(W_t)
 =\tfrac12\sum_{ij}M_{ij}\E g_{ij}(W_t)
 =-\tfrac12\sum_{i<j}(M_{ii}+M_{jj}-2M_{ij})\E g_{ij}(W_t)\ge0 .
\]
Lipschitz continuity gives bounded derivatives after smoothing
at fixed positive variance, continuity at the endpoints and passage
to $\varepsilon\downarrow0$.

For $m=\lceil32\ln(2u)/a\rceil$ some $m$ draws separate every
cross pair at least $ma/2$ times, by the binomial tail bound
$e^{-ma/8}$ and a union bound. Write $S_j$ for the draws restricted
to $Z$. With independent standard normals compare
$G=m^{-1/2}\sum_j g_j\one_{S_j}$ to $H=\sqrt{a/2}\,g_0\one_X$.
Subadditivity of $F$ gives $\sqrt{a/2}\,u\le \sqrt m\,q$
after cancellation of $\E|g_0|$. Solving the inequality proves
the lemma. No Gaussian sampling is used by the algorithm.
\end{proof}

Set
\[
 b=\frac{\beta^2}{64\cdot4^{64}},\quad a=b/64,\quad
 \alpha=1/24,\quad c_0=\alpha b/10^6,\quad
 \xi=\alpha c_0/1000,\quad \tau=\xi/1000,\quad
 t=\lceil k^{1/12}\rceil .
\]
Use balls in $d_*$ until the end of Part I. Take $K\ge q$ from
Lemma~\ref{lem:gauss} at threshold $a$, so $K=O(k\sqrt{\log k})$.
For example one may take $K=4C\lceil\sqrt{\log(4C)}\rceil$
with $C=\lceil20q/a\rceil$, using $u\le C\sqrt{\log(2u)}$.

\subsection{Obtaining a set with many close pairs}

Call a nonempty set $Y$ crowded with parameter $R$ if every
nonempty subset $X\subseteq Y$ contains a point with at least
$|X|/R$ points of $X$ in its $b$-ball. We seek $R=O(K)$.
A cover by $R$ balls of radius at most $b/2$ suffices. Another
example is the set of centers of balls of radius $8a$ of mass
greater than $\eta=a/(10^5K)$, if nonempty. Indeed for any
subset of these centers the average number of their balls
containing a vertex is at least $\eta$ times the size of that
subset. Use $R=\lceil1/\eta\rceil$.

If there are no such centers, apply Lemma~\ref{lem:completion}(b).
Write $r=\rk H\le28K$. If $r\le8q/\xi$, use the component split
with matrix $H$, as $r=O(k)$. Otherwise we must avoid passing this
larger rank to a matrix group. If $F\ne\varnothing$, it is crowded
with $R=144K$. Thus suppose $r>8q/\xi$ and $F=\varnothing$. The residual $A+H$ is supported
entirely on distances at most $a$. A vertex is \emph{hit} by a cut if a nonzero residual entry
in either orientation joins it across the cut. For each vertex $x$ let $h_x$ be its probability
of being hit by the original random $T$, computed from the explicit list. Put
\[
                           C=\{x:h_x\ge\tau s\}.
\]
If nonempty this set is covered by $O(K)$ balls of radius $2a$, so again use its crowded-set
construction in Section~\ref{sec:names}.

To prove this, any amplified cut hits vertices covered by at most $4(q+r)$ balls of radius $a$.
Each orientation of the crossing residual rectangle has rank at most $q+r$. Basis rows cover its
nonzero columns by their $a$-balls and basis columns cover its nonzero rows. Moreover the
amplified hit probability at each $x\in C$ is at least $\tau/4$. For each original cut let $Z$
be the vector of its separation bits on the incident residual edges at $x$, so $\Pr[Z\ne0]=h_x$.
Condition on the $L_0$ sampled cuts before activation. If any of their incident vectors is
nonzero, fixing all activation coins except the first such vector's coin leaves two different
parity vectors, at least one of which is nonzero. Thus the amplified hit probability is at least
\[
          \tfrac12\big[1-(1-h_x)^{L_0}\big]
                      \ge\tfrac12(1-e^{-\tau})\ge\tau/4 .
\]
Every subset of $C$ at mutual distances greater than $2a$ therefore has at most $16(q+r)/\tau$
elements by averaging the amplified number hit. A maximal such subset gives the claimed cover.
This argument uses no explicit listing of amplified cuts.

\subsection{Reducing to a quotient of the row space}

We now have $h_x<\tau s$ for every vertex. Write $W$ for the row space of $H$, of dimension $r$.
For each original $T$, call the unhit vertices good and use shores numbered $0,1$. Let
$E_{T,i}\le W$ be the span of rows of good vertices of shore $i$. We have
\begin{equation}\label{eq:tied-T1}
              \mathbb E_T\dim(E_{T,0}\cap E_{T,1})\le2p+\tau s r .
\end{equation}
Indeed, project onto the coordinates of the good vertices. A vector in that intersection
restricts on the good vertices of shore $0$ to a combination of rows from shore $1$, and
similarly in reverse. Each crossing rectangle equals the corresponding rectangle of $A$ and has
rank at most $p$. The kernel of this projection on $W$ has dimension at most the number of hit
vertices in a fixed column basis of $H$, since restriction to the full column basis is
injective. This number has expectation at most $\tau s r$.

Choose the largest maximizer $U\le W$ of the supermodular function
\[
          \Phi(U)=\mathbb E_T\big[
              \dim(U\cap E_{T,0})+\dim(U\cap E_{T,1})\big]
                              -(1+\xi s)\dim U .
\]
As in Section~\ref{sec:completion}, the largest maximizer is unique and computable by the matrix
space maximum deficiency algorithm over $\mathbb F_2$. For a list of length $m$ let $D$ be a
common denominator of $1/m$ and $1+\xi s$. Maximize the integer score $(r+1)D\Phi(U)+\dim U$,
where the final term breaks ties. Use $(r+1)D/m$ copies of each source space and $(r+1)D(1+\xi
s)-1$ ambient target copies in the construction there. This is polynomial in the given list and
the graph because the list is uniform, $s$ is a vertex fraction and $\xi$ is an absolute rational.

By~\eqref{eq:tied-T1} and $\Phi(U)\ge\Phi(0)=0$,
\[
            \dim U\le (2p+\tau s r)/(\xi s)
                         \le 2q/\xi+(\tau/\xi)r<r .
\]
Write $\bar W=W/U$ and $\bar E_{T,i}=(E_{T,i}+U)/U$. For \emph{every} $D\le\bar W$,
\begin{equation}\label{eq:tied-T2}
     \mathbb E_T\big[
          \dim(D\cap\bar E_{T,0})+\dim(D\cap\bar E_{T,1})\big]
                         \le(1+\xi s)\dim D .
\end{equation}
Indeed subtract $\Phi(U)$ from the value on the inverse image of $D$. Each intersection
dimension increases by the corresponding quotient intersection dimension.

Give each vertex $x$ the label $v_x=H[x,:]+U$, and retain the nonempty set $Y=\{x:v_x\ne0\}$.
This set and the labeled linear arrangement are intrinsic. If $x,y\in Y$ have equal labels, then
\begin{equation}\label{eq:tied-T3}
                            d_*(x,y)\le\xi+3\tau .
\end{equation}
Apply~\eqref{eq:tied-T2} on their line. Whenever $x$ is good at least one summand there is one.
When both vertices are good and separated, both summands are one. Thus $1+\xi s\ge1-\tau
s+d(x,y)-2\tau s$, proving~\eqref{eq:tied-T3} by the amplification inequalities.

\subsection{Packing sets by rank}

The hereditary inequality~\eqref{eq:tied-T2} lets us charge an entire cluster
according to the rank of the labels in it.
For $Z\subseteq Y$ write $r(Z)=\dim\langle v_x:x\in Z\rangle$.
For disjoint nonempty sets $Z_j\subseteq Y$, with all cross
distances at least $\delta'\ge c_0$ and each diameter at most
$\alpha\delta'/10^5$, we claim
\begin{equation}\label{eq:cluster}
  \sum_j r(Z_j)^{1+\alpha}
       \le 2r\big(\textstyle\bigcup_j Z_j\big)^{1+\alpha}.
\end{equation}
Maximize the ratio of the two rank expressions over subfamilies
and arbitrary nonempty restrictions of their sets. Let the maximum
be $M$, let $Z$ be the resulting union and put $m=r(Z)$,
$m_j=r(Z_j)$ for the restricted sets. Suppose $M>2$.
Deleting a set leaves rank greater than $m/2$ by maximality, since
its numerator contribution is at most $m^{1+\alpha}$. By~\eqref{eq:tied-T3}, $m\ge2$.
Choose a basis using at most $3m/4$ marks per set. If one set
exceeds this, augment the outside portion by an outside label and
exchange an inside label, until $\lfloor3m/4\rfloor$ marks remain
in that set. There are now at least $m^2/8$ cross-set basis pairs.

Write $Z^i$ for the good vertices of $Z$ on shore $i$ of $T$, and
put $x_i=r(Z^i)/m$, $z=x_0+x_1$. By~\eqref{eq:tied-T2}, $\E z\le1+\xi s$.
Counting missing basis members gives $\E(1-z)_+\le\tau s$, so
$\E(z-1)_+\le(\xi+\tau)s$. Each cross-set basis pair is separated
and good with probability at least $(\delta'-2\tau)s$. Therefore
$\E x_0x_1\ge(\delta'-2\tau)s/8$.
Using $x^\alpha\le1-\alpha(1-x)$ and $z\le2$ yields
\[
 \sum_i x_i^{1+\alpha}
 \le1+(1+2\alpha)(z-1)_+-2\alpha x_0 x_1,\qquad
 \E\sum_i x_i^{1+\alpha}\le1-\alpha\delta' s/5 .
\]
In each $Z_j$ fix a center and a basis. Each member fails to be
good on the center's shore with probability at most
$(16\alpha\delta'/10^5+\tau)s$. The tangent inequality at one
for $x^{1+\alpha}$ therefore gives
\[
 \E\sum_i r(Z_j\cap Z^i)^{1+\alpha}
 \ge(1-\alpha\delta's/100)m_j^{1+\alpha}.
\]
Yet the sum over $j$ for each $i$ is at most $M r(Z^i)^{1+\alpha}$.
This contradicts the preceding expectation bound and proves
\eqref{eq:cluster}.

If every $c_0$-ball centered in $Y$ has rank at least $t$ on $Y$,
take a maximal set of centers at mutual distances greater than $b/2$.
Their $c_0$-balls meet the hypotheses with $\delta'=b/3$, so at
most $2(r/t)^{1+\alpha}=O(k)$ centers suffice to cover $Y$ by
$b/2$-balls. This gives the crowded outcome without constructing
the cover.

Otherwise take all centers of $c_0$-balls of rank below $t$.
Partition them by equality of the nonzero binary labels. By~\eqref{eq:tied-T3}
each class has diameter at most $\xi+3\tau$. A maximal collection
of centers at mutual distances greater than $c_0$ has size at most
$2r^{1+\alpha}$ by \eqref{eq:cluster} on singletons. Its $c_0$-balls
cover the centers, each with fewer than $2^t$ labels. Thus the
distinct labels have rank at most $r$, number $2^{O(t)}$, and
a cover by at most $2r^{1+\alpha}$ sets of rank at most $t$.
We call this the short list. For use below, the union of the
classes belonging to one covering ball has diameter at most
$2c_0+2(\xi+3\tau)$. Again the cover only witnesses a bound.

\section{Indexing the tests}\label{sec:names}

We must keep the actual binary cuts at order $O(k)$ even though
the intermediate rank bound $K$ can be larger. A second constraint
is that each family of names should admit a tree with the path
bound in Section~\ref{sec:assembly}. We achieve this using two
projections. The first gives a common real space for the names.
The second controls the dimension used in an individual comparison.

\subsection{The common real space}

For the random amplified cut use its signs, with the mean over
vertices subtracted, as real vectors $v_x$ in the probability space
of the experiment. These vectors now replace the binary labels in
the notation. They sum to zero and
\[
  2\beta\le\|v_x\|\le2,\qquad
  \|v_x-v_y\|^2=4d_*(x,y).
\]
The lower bound follows from the mean absolute value, twice the
mean separation from $x$. Their Gram matrix $G$ is rational by
centering the matrix with entries $1-2d_*(x,y)$.
For any vector $z$ in this space the row $h(y)=\langle z,v_y\rangle$
satisfies $\cL(h)\le 2q\|z\|$. Indeed, for each outcome the vector
of centered signs has cost at most $2q$, so use subadditivity
and Cauchy--Schwarz.

In the crowded case use its set $Y$ and $P=R$. For a short list
take $Y$ to be the union of the label classes and
$P=\lceil 2r^{1+\alpha}\rceil$. In either case some $|Y|/P$ or
more vertices have diameter at most $\beta^2/2$. Let $B_Z$
have columns $v_x$ for $x\in Z$. For each eigenvalue
$\theta\ge\beta^2|Y|/P$ of $G[Y,Y]$ with projector $E_\theta$
let $U_\theta=B_Y E_\theta B_Y^t/\theta$. The sum $U$ is an
orthogonal projector of rank at most $4P/\beta^2$ by trace.
The average of $v_x$ on the small-diameter set has squared norm
at least $3\beta^2$ by pair variance. Projecting it off $U$ leaves
squared norm at most $\beta^2$, by the eigenvalue threshold.
Thus some $x$ has $\|Uv_x\|^2\ge2\beta^2$. All of this uses only
\begin{equation}\label{eq:common}
 B_V^t U_\theta B_V=G[V,Y]E_\theta G[Y,V]/\theta .
\end{equation}
In the crowded case retain the nonempty subset $Y'$ with
$\|Uv_x\|^2\ge\beta^2$ after rounding each summand down with total
error at most $\beta^2/32$. The condition defining crowded sets is
hereditary.

\subsection{Obtaining local sets of small dimension}

We partition a nonempty intrinsic subset of $Y'$ into blocks $Z$.
Each block will have at least $|Z|/P_Z$ points of diameter at most
$\beta^2/8$, with a specified $P_Z=O(k)$. Block permutations will
be controlled either by one real configuration of dimension $O(k)$
or by a symmetric group of degree at most $R$. Write $d_*$ for the
metric throughout and put $L=\lceil\sqrt{\log(2+R)}\rceil$.
We have $R/L=O(k)$.

Start with $X=Y'$, $m=|X|$. Whenever a required vertex statistic is
unequal on $X$, restrict to the class of its least value and restart,
updating $m$. Use lexicographic order on lists. All restrictions
are intrinsic. Impose equal sorted distance lists within $X$. Every
$b$-ball in $X$ now has size at least $m/R$. At each threshold
$r'=b4^j$ for $0\le j\le64$ form the graph joining pairs at
distance at most $r'$, including loops. If any ball has size at least
$mL/R$, take one block $X$ with parameter $\lceil R/L\rceil$.
If there are at least $L$ components at some threshold, take
the components of smallest size as blocks. There are at most $R$,
each of size at most $m/L$, containing a ball of size at least $m/R$.
Use the same parameter. Take the first applicable test in a fixed order.

Otherwise choose the first $r'$ before the last scale with ratio
of $4r'$-ball to $r'$-ball size at most $L^{1/64}$, by telescoping.
In the threshold graph write $B_i(x)$ for graph balls and impose
equal sizes $b_i$ at every vertex, so components have equal sizes.
Put $H=\max(2,\lceil L^{1/64}\rceil)$. Then $b_2\le Hb_1$ and
$b_{i+1}\le H b_i$ for $i\ge1$. Indeed count adjacent pairs from
$B_i(x)$ to $B_{i+1}(x)$ at graph distance at most two, allowing
distance zero. Every point in the latter ball has at least $b_1$
such partners by taking the ball about a point at distance at most
$i-1$ on a shortest path.
Use the normalized adjacency $P$ of the relation of graph distance at most two, with loops. It
has $\operatorname{tr}P^2=m/b_2\le R$. Enforce constant diagonal for \emph{every} eigenspace
projector, again by rigid restriction if needed. The eigenvalue $1$ has multiplicity the number
of components, less than $L$.

Put $u=H^{-4}$ and $M=L H^{12}$. For all sufficiently large $R$, the sum of multiplicities of
eigenvalues satisfying
\begin{equation}\label{eq:names-N}
              \lambda\ne1,\qquad |\lambda|>u,\qquad
              f_\lambda\le R/L
\end{equation}
exceeds $2M$. Here $f_\lambda$ denotes the multiplicity.

Let $E$ be the set of eigenvalues $\lambda\ne1$ with $|\lambda|>u$ and $f_\lambda>R/L$. Its
cardinality $h$ is at most $LH^8$ by trace. Every $\lambda\in E$ satisfies
\[
                  1-\lambda\ge\gamma=(10^5 H L^2)^{-1}.
\]
Indeed use the unit vectors $v_x=\sqrt{m/f_\lambda}\,P_\lambda e_x$, where $P_\lambda$ is the
orthogonal projector. Then
\[
       \sum_{z\in B_2(x)}\|v_x-v_z\|^2=2b_2(1-\lambda),
         \qquad
       \sum_z\langle v_x,v_z\rangle^2=m/f_\lambda.
\]
Averaging through the $b_1$ common two-step neighbors gives squared distance at most
$8H(1-\lambda)$ for every edge of the threshold graph. If the gap bound failed, every vector on
$B_{16L}(x)$ would be within $1/2$ of $v_x$, so $b_{16L}\le4m/f_\lambda<4Lm/R$. For large $R$
this is less than $m/L$, while each component has more than $m/L$ points. Along a geodesic of
length $16L$ take centers every three steps through position $16L-1$. Their more than $4L$
disjoint $B_1$ lie in $B_{16L}(x)$, a contradiction.

With $\ell=\lceil10(h+1)\log_2(2/\gamma)\rceil$ use
\[
          Q(z)=z^\ell\prod_{\lambda\in E}\frac{z-\lambda}{1-\lambda}.
\]
If the multiplicity sum in~\eqref{eq:names-N} were at most $2M$, the upper bound would be
\[
      \|Q(P)\|_F^2\le L+2M(2/\gamma)^{2h}
                          +R u^{2\ell-2}(2/\gamma)^{2h}.
\]
Only the large-dimensional eigenspaces are annihilated. The others of magnitude greater than $u$
are paid for by their whole dimension even after the factor $(2/\gamma)^{2h}$. Every row sums to
one and is supported in a $B_{2(\ell+h)}$, giving the lower bound
\[
                   \|Q(P)\|_F^2\ge R/(L H^{2(\ell+h)}).
\]
The logarithm of $L H^{2(\ell+h)}$ is $o(\log R)$, as is that of $L+2M(2/\gamma)^{2h}$, because
$LH^8=O((\log R)^{9/16})$. The ratio of the last upper term to the lower bound is at most
$LH^{-6\ell+8+2h}(2/\gamma)^{2h}=o(1)$. This proves the claimed multiplicity sum.

\proofpart{Every child has a crowded ball}

Choose the eigenvalues in~\eqref{eq:names-N} of one sign whose total multiplicity exceeds $M$,
using positive first in a tie. In numerical order take just enough of these spaces to reach
dimension at least $M$, obtaining total dimension
\[
                        M\le f\le M+R/L=O(R/L).
\]
If no sign qualifies, use a single block with parameter $R$. The proof above guarantees $R$
bounded in this event. This fallback makes the algorithm independent of a cutoff value.

The first-level names are the distinct tuples of selected projection
columns. Compare them as in Section~\ref{sec:balanced}, in total
dimension $f$. Exact arithmetic uses one eigenspace at a time.

For the analysis put $v_x=\sqrt{m/f}\,(P_\lambda e_x)_\lambda$ using all selected projections.
These vectors have norm one. The choice of a common sign gives
\[
   \left| b_2^{-1}\sum_{z\in B_2(x)}\langle v_x,v_z\rangle\right|
         =\left|\sum_\lambda f_\lambda\lambda/f\right|\ge u,
    \qquad
   \sum_z\langle v_x,v_z\rangle^2=m/f .
\]
Thus for each $x$ at least $ub_2/2$ neighbors in $B_2(x)$ have absolute inner product at least
$u/2$. In all of $X$ at most $4m/(fu^2)$ points have such an inner product with a fixed vector $v_x$.

For a block $Z$ where the tuple is constant, all these neighbors therefore belong to the
\emph{same} set of at most $4m/(fu^2)$ points. For centers of $Z$ at mutual distances greater
than $4r'$ their $B_2$ are disjoint by the triangle inequality. Hence their number is at most
\[
                 \frac{8m}{f u^3 b_2}
                     \le\frac{8R H^{12}}f\le\frac{8R}L .
\]
A maximal such set covers $Z$ by balls of radius $4r'$ and diameter at most $8r'\le\beta^2/8$.
Hence take $P_Z=\lceil8R/L\rceil$.

\subsection{Reading cuts and comparing their names}

For a block $Z$ take orthogonal projectors $F^Z_\phi$ of $G[Z,Z]$
at eigenvalues $\phi\ge \beta^2|Z|/(16P_Z)$. Their total rank is
at most $64P_Z/\beta^2$. For $x\in Z$ put
\[
         w_{Z,x,\phi}=B_Z F^Z_\phi e_x,\qquad
         w_{Z,x}=\sum_\phi w_{Z,x,\phi}.
\]
The individual summands are orthogonal and $\|w_{Z,x}\|\le\|v_x\|\le2$. Equal tuples of local
columns $(F^Z_\phi e_x)_\phi$ give equal summands. Use one auxiliary index $i$ per distinct
tuple within each $Z$. Its test name and row are
\[
        a_i=(U_\theta w_{i,\phi})_{\theta,\phi},\qquad
        h_i(y)=\langle U w_i,v_y\rangle,\qquad y\in V.
\]
Here $w_i=w_{Z,x}$, and the $\phi$ coordinates are padded by zeros using the ordered union of
the local spectra. All entries of $a_i$ lie in the same space $\operatorname{im}U$.

For a set $D$ of the promised size and diameter in $Z$ put $v=|D|^{-1}\sum_{x\in D}v_x$ and
$w=|D|^{-1}\sum_{x\in D}w_{Z,x}$. Pair variance gives
\[
        \|Uv\|^2\ge\beta^2-2\operatorname{diam}(D)\ge 3\beta^2/4.
\]
The omitted local eigenvalues give $\|w-v\|\le\sqrt{\beta^2|Z|/(16P_Z|D|)}\le\beta/4$. Thus the
average of $h_{Z,x}(y)$ over $x,y\in D$ is at least
\[
                  \|Uv\|(\|Uv\|-\beta/4)\ge\beta^2/4 .
\]
This argument needs no choices of the witnesses in the construction.

For each name compute the row by rounding each $(\theta,\phi)$ contribution separately down on a
common rational grid so that the total error per entry is at most $\beta^2/(128|V|^2)$. Mark the
indices whose rounded row has maximum at least $\beta^2/8$. Equal names necessarily agree on
their rounded rows and marks. Some index is marked. For each distinct marked name take the
smallest by inclusion upper level set of its rounded row minimizing cut rank for levels in
$(\beta^2/32,\beta^2/16)$. The row has unrounded mean zero, so this set is proper and nonempty.
The Lovász cut cost is at most $4q$ before rounding, since $\|Uw_i\|\le2$. It increases by at
most $\beta^2/(128|V|)$ by the Lipschitz bound in Section~\ref{sec:search}. Integration on that
interval proves the required rank bound $O(q)$.

In the short-list case use a single index per label. For its class
$C_i$ take $w_i$ to be the average of $v_x$ over $C_i$, with only
one local component. Use the same names, rows and marking rule.
For the class of a point with $\|Uv_x\|^2\ge2\beta^2$ we have
$\|Uw_i\|\ge\sqrt2\beta-\beta/5>\beta$ by~\eqref{eq:tied-T3}. The row averages
more than $\beta^2$ over this class.

In the crowded case form the preliminary group on the auxiliary indices from the first split
followed by independent local geometric comparisons. The first split has either a geometric
group in dimension $O(k)$, a subgroup of a symmetric group of degree at most $R$, or no
movement. Each local group is an image of a geometric group of dimension $O(k)$ on the
individual projections, preserving occupied local tuples with multiplicities. More explicitly,
compare all pairs of terminal sets by their local data, color first-level names by the resulting
types and allow all independent lifts through the stored transporters. A terminal set is a block
of the auxiliary indices. Impose the mark colors and the joint Gram colors on ordered pairs of
indices by the block comparison in Section~\ref{sec:real}. The hypotheses concern the top and
each local image separately at this stage.

In both cases a pair $i,j$ has as color the entire array
\[
             \left(\langle U_\theta w_{i,\phi},
                           U_\theta w_{j,\psi}\rangle
             \right)_{\theta,\phi,\psi}.
\]
Cross terms at different $\theta$ vanish. The \emph{cross terms at different local eigenvalues}
$\phi,\psi$ are included. In the crowded case a color entry from $x\in Z$ and $y\in Z'$ is the
$x,y$ entry of
\[
         F^Z_\phi G[Z,Y] E_\theta G[Y,Z']F^{Z'}_\psi/\theta .
\]
Equality of colors and equivalence of names by squared distances use only these entries. Each
entry involves at most three individual real algebraic roots, each of degree and bit complexity
polynomial in the given rational data. The separate row contributions use just two roots by
\eqref{eq:common}. Arithmetic, comparison and rational rounding are polynomial time by real
algebraic arithmetic in a fixed number of roots. For example represent each projector as a
polynomial in its matrix whose coefficients are rational functions of its tagged root, as in
Section~\ref{sec:balanced}. Comparisons between two instances can be performed as sign tests in
at most six variables with the individual real roots specified by rational isolating intervals.
The grids may use the common graph size to bound the number of terms. No sum of unboundedly many
independent algebraic roots is tested.

Every true isomorphism obeys these conditions by construction. Each allowed map now acts by a
single linear isometry on the span of the marked components, since all their mutual scalar
products are preserved. In particular it induces a bijection on distinct marked names. A
permutation acting trivially on these names fixes all their components and hence that span
pointwise. Conversely the identity isometry fixes every name. Thus the group induced on distinct
marked names has the faithful real representation of dimension $O(P)$. The induced transporter
coset and its cover are obtained by permutation group images. Actual incidence of the named cuts
and vertex boundary labels is tested later in the hierarchy comparison.
In the short case use the class averages in \eqref{eq:common} for the
same calculation. In both cases also preserve the ranks of the tests
as colors. For comparison of real point systems, including the first
level, see Section~\ref{sec:real}.

There is one more constraint for the short list. In addition to
testing the colors on single labels and pairs by string isomorphism,
impose all binary dependencies on its original labels. List the
supports of all evaluations by linear functionals on their span.
These at most $2^r$ sets form the row space, whose orthogonal
complement is exactly the dependency space. A permutation matches
the sets if and only if it preserves the dependencies. Apply
Theorem~\ref{list:theorem} to
these subsets of a domain of size $2^{O(t)}$. The exponent is
$O(t^2+r)$ beyond polynomial input. Keep the action on the marked
labels and its quotient on the distinct names. In particular
the former is linear on the span of those labels.

\subsection{The path estimate for short lists}\label{sec:shortnames}

For the crowded case it suffices to keep the two levels just built,
with the marked indices mapping onto the distinct names.
At a symmetric top pay its degree, at most
$R=O(k\sqrt{\log k})$. At a geometric top or a local group in
dimension $O(k)$ use the abelian subgroup of
Section~\ref{sec:jordan} at log index $O(k\log k)$.
A path uses each level only once. The geometric case of
Section~\ref{sec:balanced} uses the same estimate with one
level. The larger common space of dimension $O(P)$ is used
only for the Hall condition.

For the short case we construct a different tree. Let $T_0$ be the
action on the marked labels, $T$ its image on the names. The labels
have a cover by $P=O(r^{3/2})$ sets each of rank at most $t$.
Use upper bounds $r=O(k\sqrt{\log k})$ and $t=\lceil k^{1/12}\rceil$
even when the dimensions are smaller.

Split into $T$-orbits as rigid sets. On each transitive orbit take a maximal proper block
system, allowing singleton blocks, and propagate the recursive choices from one block to all its
translates. The resulting tree has primitive local groups. All vertices at a level are
equivalent under $T$. In particular their branching degrees $b_i$ are uniform, and the product
of these degrees is the orbit size. The node stabilizer acts transitively on its underlying
leaves. Each level uses the smaller of the charges $\log|Q_i|$ and $O(b_i)$ in
Section~\ref{sec:assembly}. The tree and these choices use only polynomial permutation operations.

We use Mar\'oti's theorem~\cite[Theorem~1.1]{Maroti}. At levels with
$\log|Q_i|=O(\log^2(2+b_i))$ the sum of charges is $O(t^2)$, covering the sporadic exceptions.
Every other level has
\[
       A_{c_i}^{a_i}\le Q_i\le S_{c_i}\wr S_{a_i},
                  \qquad b_i=\binom{c_i}{j_i}^{a_i},
                  \qquad 1\le j_i\le c_i/2 ,
\]
on products of $j_i$-subsets. Only this existence theorem is used. Because $A_{c_i}$ is a
section of $\operatorname{GL}_r(2)$ through the original $T_0$, its order divides that of the
matrix group. Thus
\[
 \lfloor c_i/3\rfloor\le \nu_3(c_i!)
     \le \nu_3(|\operatorname{GL}_r(2)|)
     =\sum_{\ell=1}^{\lfloor r/2\rfloor}(1+\nu_3(\ell))
     \le 3r/4 .
\]
The equality follows from $\nu_3(4^\ell-1)=1+\nu_3(\ell)$ by cubing and then using powers
coprime to three. Hence $c_i=O(1+r)$. Also $a_i\le\log b_i=O(t)$.

\emph{Controlling all the large levels together.} Let $\mathcal L$ be the set of
distinct marked binary labels. Intersect each cover set with $\mathcal L$.
Put $w=\lceil t\log(2+|\mathcal L|)\rceil=O(t^2)$.
For any one resulting set $D$, its pointwise stabilizer in $T_0$ has
index at most $2^w$, by fixing a basis of $D$. This remains true upon intersecting with the
stabilizer of \emph{any node} of the orbit tree. In particular at every node at level $i$ the
image of this intersection in $Q_i$ has index at most $2^w$, and fixes every child containing a
member of the projection of $D$. There is no need for the center of the covering set to belong
to the node.

Consider levels with $c_i>k^{1/4}$, for sufficiently large $k$ so $c_i>4w$. Intersect the above
image with each individual $A_{c_i}$ in turn. Its index there is at most $2^w$. Any subgroup of
$A_c$ of such index has a letter orbit of size at least $c-w$ when $c>4w$. Indeed, if all orbits
have size at most $c/2$, a union of orbits has size from $c/4$ to $3c/4$ by greedy addition.
Stabilizing this set has index at least $2^{c/4}$ by the binomial coefficient bound. When an
orbit has size greater than $c/2$, stabilizing its complement of size $u$ has index $\binom
cu\ge 2^u$, hence $u\le w$.

A fixed $j_i$-subset can use only the letters outside that large orbit, since $j_i\le c_i/2$.
Therefore the fraction of children touched by $D$ at any such node is at most
\[
             \left(\frac{\binom{w}{j_i}}{\binom{c_i}{j_i}}\right)^{a_i}
                 \le (w/c_i)^{a_i j_i}.
\]
Every node of the level has the same number of children and the bound holds simultaneously at
all nodes. Multiplying the fractions over the indicated levels bounds the fraction of the leaves
touched by $D$. The $P$ sets cover the orbit after projection. Hence
\[
                \prod_{i:c_i>k^{1/4}} (c_i/w)^{a_i j_i}\le P.
\]
The sum of $a_i j_i$ there is $O(1)$, since $c_i/w=\Omega(k^{1/12})$ and $P$ is polynomial in
$k$. When $a_i j_i=1$ use balanced bisections at cost $O(c_i)=O(1+r)$ each. Otherwise $c_i\le
w\sqrt P=O(k^{11/12}\log^{3/4} k)$, and charging the log order of the wreath product costs
$O(k^{11/12}\log^2 k)$ altogether. On the other product-action levels $c_i\le k^{1/4}$, so
\[
       \sum_i \log |Q_i|
          \le O\left(k^{1/4}\log k\sum_i a_i\right)
          =O(k^{1/3}\log k).
\]
The total is $O(r+k^{11/12}\log^2 k)=O(k\log k)$.

This accounts for all outcomes of Proposition~\ref{prop:order}.
The use of an auxiliary cover in the crowded case is justified in
Section~\ref{sec:projection}. The real representation there bounds
the permutation group on the actual names, while the two levels
control the cost of successively restricting it.

\parttitle{II. Treewidth, leafage and combinations}
\section{A direct algorithm for treewidth}\label{sec:tree}

Even with many nested separators, one bag at a time suffices as
the set of moving names for ordinary treewidth. External records
can be carried alongside it.

\begin{theorem}[Treewidth]\label{thm:main}
Let $G_1,G_2$ be explicitly given finite simple graphs, possibly
with vertex and edge colors, of total input length $N$. Put $k=\max\{2,\min_i\tw(G_i)\}$, taking the
treewidth of the empty graph to be zero. In deterministic time
\[
                   2^{O(\log^2 k)}N^{O(1)}
\]
one can compute the number of color-preserving isomorphisms and,
if it is positive, an isomorphism and generators of $\Aut(G_1)$.
Neither $k$ nor decompositions are required as input.
\end{theorem}

Wiebking~\cite[Theorem~43 and \S8]{Wiebking} obtained a running time
$n^{\operatorname{polylog} k}$ and asked whether one could move
all dependence on treewidth out of the exponent of $n$ while keeping
the parameter factor quasipolynomial. His question uses the larger
of the two treewidths. Theorem~\ref{thm:main} gives this bound with
the smaller one. In particular the running time is polynomial
whenever the smaller treewidth is at most a fixed power of $\log n$.

Lokshtanov, Pilipczuk, Pilipczuk
and Saurabh~\cite{LPPS} had established fixed-parameter tractability,
including canonization. Grohe, Neuen, Schweitzer and Wiebking
\cite[Theorem~1]{GNSW} gave a test in time
$2^{k\operatorname{polylog} k}n^{O(1)}$.

The treewidth bound answers Wiebking~\cite[\S8]{Wiebking}.
Applied to incidence graphs, it also answers Babai's question
on hypergraphs~\cite[\S12]{ICM}. Ye, Chu and Zhang~\cite[\S\S2.1 and~2.5]{YCZ}
obtain the same running times by excluding a topological clique
for treewidth and by transporting sets of subsets for hypergraphs.
Their method also admits the smaller input parameter for
our output convention, as detailed in the proof of
Corollary~\ref{cor:flips}. Ganz~\cite[Theorem~A and Corollary~9.2]{Ganz}
gives canonization in time $n^{O(\log h)}$ under exclusion of
a subdivision of $K_h$ and $n^{O(\log k)}$ at treewidth $k$.

\subsection{One moving bag}

Following~\cite{LPPS,ES,GNSW,Wiebking}, add edges forced by small
treewidth and split along clique separators into maximal pieces
called atoms. In a noncomplete atom distinguish one ordered
nonedge. Section~\ref{sec:bags} then constructs a rooted decomposition
with bags of size $O((k+1)^5)$ respecting all isomorphisms that
preserve the seed. Where~\cite[Lemmas~7--8 and Theorem~9]{GNSW}
allow exponentially large bags, we separate boundary vertices
using shortest paths or remove a small set of heavy vertices.
The family of~\cite[Theorem~5.5]{LPPS} has polynomial bag size but
can contain exponentially many bags in $k$. Here the number of
bags and the construction time are polynomial in graph size.

In Section~\ref{sec:assemble}, the branches at a bag constrain
only its own permutation and the external names. Thus a single
list comparison combines them independently of the depth.

\subsection{Hypergraphs and string comparisons}

Babai~\cite[\S12, p.~3351]{ICM} asked for an isomorphism
test quasipolynomial in the number of vertices and polynomial in
the number of edges. For $b$ vertices and $M$ edges,
Neuen~\cite[Corollary~1.2]{Neuen} gives a test in time
$(b+M)^{\operatorname{polylog} b}$, and
Wiebking~\cite[Theorem~15]{Wiebking} gives canonization at that rate.

\begin{corollary}\label{cor:hyper}
Isomorphism of two hypergraphs on $b$ vertices with at most $M$
explicitly listed edges each can be decided in deterministic time
\[
            2^{O(\log^2 b)}(M+1)^{O(1)} .
\]
The algorithm can also count the vertex isomorphisms.
\end{corollary}
\begin{proof}
Use Theorem~\ref{list:theorem} on the edge multisets, with the
vertex permutations as the acting group. Alternatively the colored
incidence graph has treewidth at most $b$~\cite[pp.~3--4, 48]{Wiebking}.
Use one bag of all vertices and attach a copy with one edge node
added for each edge. Divide the resulting graph count by the product
of factorials of the multiplicities of the distinct edges.
\end{proof}

Luks~\cite{Luks} reduced bounded-degree isomorphism to actions on
strings. Ye, Chu and Lin~\cite{YCL} give a classical fixed-parameter
algorithm for degree and Arunachalam, Dutt and Schatzki~\cite{ADS}
a quantum one. General graph tests of Hajiaghayi and
JafariRaviz~\cite[Theorem~1.1]{HJRgeneral} and Chen and
Li~\cite[Theorem~1.1]{CL} report $2^{o(\log^2 n)}$ time.
Here comparisons must respect a supplied group. The alternative in~\cite[Appendix~A]{Previous}
reduces the list problem to ordinary string comparisons on small
domains.

\section{An invariant decomposition with polynomial bag size}
\label{sec:bags}

A tree decomposition assigns a vertex set, called a \emph{bag}, to
each node of a tree. The bags cover the vertices and every edge has
both ends in a bag. For each vertex the nodes whose bags contain it
induce a connected subtree. The width is the largest bag size minus
one, and treewidth is the least possible width. The intersection
of adjacent bags is their \emph{adhesion}. A clique separator is a
clique whose deletion leaves at least two components. Write $N(Z)$
for the neighbors outside a set $Z$.

We call a graph \emph{$k$-improved} if every nonadjacent pair has a
separator of at most $k$ other vertices. This property passes to
induced subgraphs. Throughout this section $k\ge2$, $K=k+1$
and $Q=16K$. We may cap $k$ at the order of the input graph.
An invariant construction respects all isomorphisms of its input,
including any distinguished data. For a tree decomposition this
means that every such isomorphism induces a rooted tree isomorphism
carrying all bags to the corresponding bags. Children are unordered.

\begin{theorem}\label{thm:decomp}
Given a connected $k$-improved graph $B$ without a clique separator
and a distinguished nonedge, there is an invariant polynomial-time
algorithm that either correctly reports $\tw(B)>k$ or constructs a
rooted tree decomposition having $O(|B|)$ nodes, bags of size
$O(K^5)$ and adhesions of size $O(K^3)$. Its root bag consists of
the two distinguished vertices.
\end{theorem}

We follow the nonedge rooting of Elberfeld and Schweitzer
\cite[Lemma~4]{ES}. We grow a bag from the boundary $S$ of a
connected region. When $S$ is small, cuts between pairs of its
vertices suffice. When $S$ is large, adding these cuts could make
the next boundary still larger. We need to find cuts for which
every new boundary has size at most $|S|$.

\subsection{Taking several cuts at once}

A useful feature of minimum cuts is that one can use many of them
in a single bag and still control the adhesions. We recall the
weighted argument of~\cite[Lemma~7]{GNSW}, extending
\cite[Lemma~3.2]{LPPS}.

An $L$--$R$ cut for disjoint $L,R$ meets every path between
them and may contain terminals. With positive integer vertex weights
use the \emph{leftmost} minimum cut. Split each vertex into an
in-vertex and an out-vertex with an arc of its weight. Replace each
edge by both out-to-in arcs and attach the source at the inputs of
$L$ and the sink at the outputs of $R$, using capacities larger
than the total weight for all these connections. In the residual
network of any maximum flow the vertices reachable from the source
form a minimum source side contained in every other such side.
The split arcs leaving it therefore give an invariant minimum cut.

\begin{lemma}\label{lem:simultaneous}
Let $S$ be a vertex set, and let $T_i$ be minimum cuts for pairs
$L_i,R_i\subseteq S$ with respective weights $w_i$. Suppose
$w_i\le w$ on $S$ and $w_i=w$ off $S$. For
$D=S\cup\bigcup_i T_i$, every component $Z$ outside $D$ satisfies
$w(N(Z))\le w(S)$.
\end{lemma}
\begin{proof}
Add the cuts one at a time. Let $Z$ be part of an old component
$Z_0$ after adding $T_i$. Partition the vertices outside $T_i$ into
two sides with no edges between them, the surviving terminals of
the two sets on their respective sides. Call the side containing
$Z$ the near side and the other one $F$. The neighbors of $Z$ can
gain at most $T_i\cap Z_0$ and lose at least $N(Z_0)\cap F$.
Replacing $T_i\cap Z_0$ in the cut by $N(Z_0)\cap F$ still cuts
$L_i$ from $R_i$. Indeed there are no terminals inside $Z_0$ and
a path using the restored vertices could only enter or leave
$Z_0$ on the near side. Thus
\[
  w(T_i\cap Z_0)=w_i(T_i\cap Z_0)
    \le w_i(N(Z_0)\cap F)\le w(N(Z_0)\cap F).
\]
The initial neighborhoods are contained in $S$, proving the claim.
\end{proof}

\subsection{Spreading the boundary by shortest paths}
\label{sec:lengths}

We next choose vertex lengths that put many terminals far from each
terminal. The update is a version of multiplicative reweighting for
shortest paths~\cite{GK,AHK}. Averaging over ties is essential here,
since the lengths will determine the bag.

\begin{lemma}\label{lem:spread}
Let $J$ be a connected graph on $m$ vertices, with $s>0$ terminals
$S$. In polynomial time one can invariantly produce
positive rational vertex lengths $x_v$ summing to $Q$ such that
\begin{equation}\label{eq:spread}
         |\{t\in S:d(c,t)\ge1\}|\ \ge\ s/4
                      \qquad(c\in S),
\end{equation}
or correctly report $\tw(J)>k$. Distance is shortest path length
including both endpoints, with $d(c,c)=x_c$.
\end{lemma}
\begin{proof}
If $\tw(J)\le k$, some set $X$ of at most $K$ vertices leaves at
most $s/2$ terminals in each component of $J-X$. Indeed assign
each terminal to any one bag containing it in a width-$k$
decomposition. Take a bag at a centroid of this weighted tree.
The bags meeting a connected component outside this bag form a
subtree in one branch. We use $X$ only in the analysis.

Start with $w_v=1$. At each test set $W=\sum_v w_v$ and
$x_v=Qw_v/W$. Return the lengths if~\eqref{eq:spread} holds.
Otherwise form the following distribution on paths.
Choose a violating $c$ uniformly, then choose $t$ uniformly among
the more than $3s/4$ terminals at distance less than one from $c$,
and route one unit from $c$ to $t$, splitting flow equally among
successors on shortest paths to $t$. Include both endpoints.
Let $a_v$ be the mean flow through $v$. Update all vertices by
\[
                        w_v\gets w_v(1+a_v).
\]
No randomness is used by the algorithm.

Since $\sum_v x_v a_v<1$, the growth factor of $W$ is less
than $1+1/Q$. For any violating $c$, at most $s/2$ choices of
$t$ allow a path avoiding $X$. Hence $\sum_{v\in X}a_v\ge1/4$.
Using $\ln(1+a)\ge a/2$ on $[0,1]$, after $T$ unsuccessful tests
we would have
\[
  T/8\le\sum_{v\in X}\ln w_v\le K\ln W\le K\ln m+T/16 .
\]
Thus $32Km$ unsuccessful tests certify $\tw(J)>k$.

Use Dijkstra's algorithm from each target, charging vertices on
entry, including the target. For that target shortest paths strictly
decrease distance. Propagate flow in this order. The denominator of
each path probability divides the product of the positive outdegrees
in this acyclic graph, at most $m^m$. Thus each round uses invariant
averages of polynomial bit length independently of earlier denominators.
Products over all rounds still have polynomial bit length.
\end{proof}

\subsection{A large ball or a cut at the heavy vertices}

We use the lengths in two different ways. A ball with many terminals
gives a pair of well-separated sets. If all balls have few terminals,
a packing argument bounds how many terminals can remain connected
after we remove the long vertices.

\begin{lemma}\label{lem:advance}
Let $J-S$ be nonempty and connected with $N(V(J)\setminus S)=S$.
Suppose $s=|S|>32Q^2$. In invariant polynomial time, either report
correctly that $\tw(J)>k$ or find a bag $D$ such that
\[
   S\subsetneq D,\qquad |D|\le(1+2Q)s,\qquad
   |N(Z)|\le s\quad\text{for every component $Z$ of $J-D$}.
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:spread}. For each $c\in S$ put
\[
   L_c=\{t\in S:d(c,t)\le 1/2\},\qquad
   R_c=\{t\in S:d(c,t)\ge 1\}.
\]
The triangle inequality holds by concatenation. Thus each
$L_c$--$R_c$ path has length at least $1/2$. At most $2Q$ such
paths can be vertex-disjoint. By Menger's theorem there is a cut
of size at most $2Q$, counting terminals as available for deletion.

\proofpart{Some $|L_c|>2Q$}
For \emph{every} such center add the leftmost minimum cardinality
cut between $L_c$ and $R_c$ to $S$, forming $D$. Both terminal sets
are larger than the cut, by~\eqref{eq:spread}. A surviving terminal
on either side has a neighbor in the connected interior, so the cut
must enter the interior. There are at most $s$ cuts. The neighborhood
bound follows from Lemma~\ref{lem:simultaneous} with unit weights.

\proofpart{All $|L_c|\le2Q$}
Set $H=\{v:x_v\ge1/16\}$, so $|H|\le16Q$. We claim that every
component $U$ of $J-H$ contains at most $16Q^2$ terminals. This
uses a packing of the kind in the proof of~\cite[Lemma~6.3]{FHL}.
If $U$ has more than $2Q$ terminals, take a maximal collection of
them at pairwise distances greater than $1/2$, using distances in
$J$. Their sets $L_c$ cover $U\cap S$. For each selected $c$ take
a simple path \emph{inside $U$} to a terminal outside $L_c$. Stop
as soon as the accumulated length reaches $1/8$. The initial
segment has length less than $3/16$, since all its vertices are
outside $H$. Segments for different centers are disjoint, as a
common vertex would give distance less than $3/8$. There are at
most $8Q$ segments, proving the claim. These choices only prove
the bound and need never be made by the algorithm.

Take $D=S\cup H$, of size at most $s+16Q\le(1+2Q)s$.
If $H\subseteq S$, all terminals outside $H$
belong to one component of $J-H$ through the connected interior.
But $s-16Q>16Q^2$, which is impossible. Finally each component
of $J-D$ has neighbors only in $H$ and among terminals of its own
component of $J-H$. Their number is at most $16Q+16Q^2\le s$.
\end{proof}

For example, take the $s>32Q^2$ leaves of a star as terminals.
Their lengths are equal by invariance. Every path between distinct
leaves has length at least one by~\eqref{eq:spread}. Each half-ball
therefore contains just its center. The star center has length at
least $1-2Q/s$ and is the unique heavy vertex.

\subsection{Constructing the rooted decomposition}

We can now alternate the two rules for small and large boundaries.
The reason this gives polynomial bag size is that only the first
rule can increase the boundary.

\begin{proof}[Proof of Theorem~\ref{thm:decomp}]
Use the distinguished nonedge as root bag. Process each remaining
component $C$ with boundary $S=N_B(C)$. At every step $S$ is
contained in the parent bag and is not a clique. Indeed that bag
contains a nonedge, so if $S$ were a clique there would be a
vertex of the bag outside $S$. The clique would separate it from
$C$ in $B$. In particular $S$ is nonempty. Use $J=B[S\cup C]$.

Write $s_0=32Q^2$. For $|S|\le s_0$ we use the small-boundary
rule of~\cite[Lemma~8]{GNSW}. Take all ordered nonedges
$(u,v)$ in $S$. For each, use the leftmost minimum cut with weight
$K$ on $u,v$ and one elsewhere. There is a cut of weight at most
$k$ avoiding the endpoints by improvement. Every minimum cut
therefore avoids them, and it meets $C$ because there is a path
from $u$ to $v$ through $C$. Let $D$ be $S$ together with all these
cuts. Then $|D|\le s_0+ks_0^2$. Lemma~\ref{lem:simultaneous}, with
common weight $K$ on $S$ and one elsewhere, gives
$|N_J(Z)|\le K s_0$ for every component left over.

If $|S|>s_0$, use Lemma~\ref{lem:advance}. A failure is valid by
monotonicity of treewidth under induced subgraphs. Otherwise this
step never increases the boundary. In both cases use $D$ as the
next bag. Recurse on every remaining component $Z$ with its full
neighborhood, which is the same in $J$ and $B$ and lies in $D$.
The new bag still contains a nonedge. Thus the boundary bound
$K s_0$ holds throughout. The two bag bounds are $O(K^5)$ and
$(1+2Q)K s_0=O(K^4)$.

A step removes at least one new vertex and distinct branches have
disjoint interiors. This gives the node bound and polynomial
construction time. Each edge is covered when its last endpoint is
introduced, and a vertex passed to a descendant is present at every
intervening bag. These facts give the tree decomposition. The
boundary rules and the unordered recursion commute with every
isomorphism of the marked input.
\end{proof}

\section{Comparing graphs by their bags}\label{sec:assemble}

We will process pieces of the graph and subtrees of bags inside
each atom. Both use the same operation on a set of names. At a bag
these names are vertices. For chordal graphs they will be sets of
vertices, and the same operation will apply to cliques of unbounded
size.

\subsection{Matching children along interfaces}\label{sec:interfaces}

The children use possibly overlapping subsets of the names at
the parent. The following rule keeps all constraints on their
intersections.

\begin{lemma}[Interfaces]\label{lem:interfaces}
Let the external group $H$ have orbits of size at most $b$.
At a node introduce a set $A$ of names partitioned into fixed sorts
of size at most $b$. Write $U(A)$ for the product of their symmetric
groups. Each child $i$ has a subset $Y_i\subseteq A$ with the
induced sorts. Between $i$ and a child $j$ on the other side we
are given a coset of pairs
\[
             (h,p),\qquad h\in H,\qquad
             p:Y_i\longrightarrow Y'_j
\]
with $p$ a sort-preserving bijection, or an empty entry. Assume
the entries satisfy~\eqref{eq:rectangle} with the indicated sources
and targets. In time $\cost{b}$ one can find all $(h,q)$ on the
external and parent names admitting a child matching in which every
matched pair uses $(h,q|_{Y_i})$.
\end{lemma}
\begin{proof}
Reject unequal sizes of corresponding sorts and identify them.
Extend each nonempty entry to $H\times U(A)$ by all sort-preserving
bijections on the complements. Extend its representative arbitrarily,
its source generators by the identity and add the symmetric groups
on the complementary sorts. In a rectangle of extended entries each
map and its inverse take the indicated subset to the next one.
Hence the rectangle law holds by restriction, and
Theorem~\ref{thm:product} applies.
\end{proof}

We may impose extra strings, prescribed movements and additional
lists in the same group by Lemma~\ref{lem:operations}. In particular
one can prescribe $qX=X'$ and retain only $(h,q|_X)$ by projection.
Every such step keeps the same bound.

\subsection{Improvement and atoms}

We first add edges that preserve the width bound. Clique separators
then divide the improved graph into pieces whose boundaries fit
inside the bags used for comparison.

We use the improvement operation of~\cite[Lemmas~2.5--2.6]{LPPS}
with threshold $k+1$. For a trial integer $k\ge2$, join every
nonadjacent pair with more than $k$ internally vertex-disjoint
paths in the original graph. Give the added edges their own color,
preserving all old colors. The isomorphisms are unchanged, and the
operation takes polynomial time by vertex cuts. A surviving nonedge
has a separator of size at most $k$ in the original graph. The same
separator works after improvement, since no new edge joins distinct
components outside it.

If the original graph has treewidth at most $k$, so does the improved
graph. In a width-$k$ decomposition contract adjacent bags whenever
one contains the other, keeping the larger one. Adjacent bags now
intersect in at most $k$ vertices. Two vertices in no common bag
are separated by an adhesion between their disjoint subtrees of bags,
so all added edges are covered.

Work in one connected component $G$ of the improved graph. An
\emph{atom} is an inclusion-maximal vertex set inducing a connected
graph without a clique separator. We will need only the sets of atoms, even though
their existence proof uses a tree.

\begin{lemma}\label{lem:atoms}
The atoms of $G$ can be listed in polynomial time.
For an atom $B$, every component $C$ of $G-B$ has a clique
neighborhood $X=N_G(C)\subsetneq B$. Some atom contains $X$ and
meets $C$.
\end{lemma}
\begin{proof}
Use the clique separator decomposition of Tarjan and
Leimer~\cite{Tarjan,Leimer}, in the form of~\cite[Theorem~4.1]{LPPS}.
For a connected graph with at least two vertices it gives in
polynomial time a tree decomposition whose bags are precisely
the atoms and whose adhesions are cliques. A singleton is itself
an atom.

Root this tree at $B$. The bags meeting $C$ form a connected
subtree in one branch. Thus $X$ lies in its first adhesion and
is a proper subset of $B$ by maximality. The subtree meeting $C$
and the bag subtrees of the vertices of $X$ pairwise intersect,
so some bag meets $C$ and contains $X$. Here and below we use the
fact that pairwise intersecting subtrees have a common node.
A deepest among their top nodes belongs to every subtree.
In particular every clique is contained in some bag of every
tree decomposition.
\end{proof}

\subsection{The table of pieces}

We use the entire family of atoms. The auxiliary tree that listed
them can be discarded. For each $G$ store the whole component and
every \emph{piece}
\[
       G[X\cup C],\qquad C\text{ a component outside an atom},
       \quad X=N_G(C).
\]
Mark the boundary $X$ setwise. For the whole component take
$X=\varnothing$ and $C=V(G)$. Compare pieces across the two
inputs in order of increasing size, rejecting unequal sizes.
Keep all colors of the improved graph.

\paragraph{Trials for a piece.}
Use every atom $B$ containing $X$ and meeting $C$. At least one
exists by Lemma~\ref{lem:atoms}. Each lies inside the piece
since $X$ is a clique separating $C$ from the exterior. These are
exactly the atoms of the piece containing $X$ and meeting $C$,
since any enlargement meeting the exterior would be separated by $X$.

Every component $D$ of the piece outside $B$ is a global component
outside $B$, as $X\subseteq B$ and $C$ has no other exterior
neighbors. Its boundary $Y_D=N_G(D)$ is a proper clique subset of
$B$. Thus the \emph{exterior child} $G[Y_D\cup D]$ is a strictly
smaller piece already in the table.

For a complete $B$ use one bag. Otherwise use every ordered nonedge
as a seed for Theorem~\ref{thm:decomp}, marking its vertices
individually. We choose the parameter below so all decompositions
exist. Mark $X$ setwise and \emph{reroot at the highest bag
containing $X$}. This bag exists and is unique since the bags
containing a clique form a nonempty connected subtree. For empty
$X$ the root stays put. In the new rooting assign each exterior
child to the highest bag containing its boundary. Every piece
isomorphism carries this entire family of trials to the other one,
including the assignments.

\subsection{The table inside a pair of atoms}\label{sec:bag-step}

For a piece store the pairs $(h,p)$ witnessed by an isomorphism
with external movement $h$ and boundary map $p$. For a bag store
the analogous answer on its adhesion to its parent, using $X$ at
the root. A bag witness must respect the entire rooted subtree of
bags, its marks and the assignment of exterior pieces, with an
isomorphism on each such piece. These are the boundary cosets
of~\cite[\S7.2]{GNSW} and~\cite[\S7]{Wiebking} with a common
$H$-coordinate.

Process bags upwards in each trial pair. At a bag $A$ use the
vertices of $A$ as one sort of names in Lemma~\ref{lem:interfaces}.
There are two kinds of children, distinguished by tags.
\begin{itemize}
\item A child bag uses its adhesion to $A$ and the inner table.
\item An exterior piece assigned here uses its clique boundary
and the table of smaller pieces.
\end{itemize}
The entries obey~\eqref{eq:rectangle} by composition of witnesses.
Require the bag bijection $q$ to carry the interface to its
counterpart and match colors, marks, records and the edge-colored
adjacency matrix. Use the prescribed action on vertices and ordered
pairs, imposing the record entry at each vertex under $h$.
Project to $h$ and the restriction of $q$ to the interface.

A child meets the rest only in its interface. Distinct interiors
are disjoint and nonadjacent by the tree decomposition and the
definition of exterior pieces. Thus child witnesses agreeing with
$q$ on the interfaces and using the same $h$ glue, even with empty
interiors after rerooting. Restriction proves necessity.

At the root apply Lemma~\ref{lem:trials} with one fixed source
trial and every target trial. Every piece isomorphism sends that
trial to an eligible trial, and each root witness gives a piece
isomorphism with the recorded $(h,p)$. Hence the union is the full
projected answer on $H$ and $X$. This proves both table invariants.

\begin{example}
Fix a colored triangle pointwise. At its red vertex attach two
identical children, each a new neighbor with two new leaves.
There are $2!\,2^2=8$ extensions and just one movement of the
triangle. Projected answers can coincide, so we count by recovering
the group on vertices.
\end{example}

\subsection{Choosing the parameter and recovering the answer}
\label{sec:bag-records}

\begin{corollary}[Treewidth with shared names]\label{cor:bag-records}
Let $k=\max\{2,\min_i\tw(G_i)\}$. For graphs with the records
of Definition~\ref{def:shared} under an explicit group $H$ with
orbits of size at most $u$, one can compute $P_H$ in time
$\cost{k+u}$.
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:bag-records}]
Empty graphs and unequal orders are immediate. Before comparing
any permutations, for $a=2,3,\ldots$ improve both graphs at
parameter $a$ and list the atoms, ignoring colors and records.
Require complete atoms to have size at most $a+1$ and
Theorem~\ref{thm:decomp} to succeed at $a$ for every nonedge
in every other atom. These tests are invariant. Reject if exactly
one graph passes and increase $a$ if neither passes. A graph of
treewidth at most $a$ passes by improvement, the clique bound and
Theorem~\ref{thm:decomp}. Thus we stop by $a=k$. Earlier
success supplies all the decompositions and size bounds we need.

On joint success use the tables of Section~\ref{sec:bag-step}
and match connected components under $H$. There are polynomially
many entries since each piece, trial and bag pair is processed
once and all answers use shortened generators. Apply
Lemma~\ref{lem:interfaces} with $b=\max\{u,O((k+1)^5)\}$.

For trivial $H$ the single-bag version of
Theorem~\ref{list:theorem} suffices throughout, using
Lemma~\ref{lem:rect}. The recovery argument of
Section~\ref{sec:shared} gives the ordinary coset and count.
\end{proof}

\Needspace{11\baselineskip}
\section{Recovering a sparse graph after unknown flips}\label{sec:flips}

Complementing some pairs of parts of an unknown partition can
hide a sparse graph. We recover it up to a polynomial number of
exceptional vertices while preserving every isomorphism.

Write $G$ as a \emph{$k$-flip} of $F$ when, on the same vertex set,
a map $\tau\colon V(G)\to[k]$ and a symmetric binary matrix $B$
of order $k$ give
\begin{equation}\label{eq:mask}
 G(x,y)=F(x,y)\oplus B_{\tau(x),\tau(y)}\qquad (x\ne y).
\end{equation}
Here graphs denote their adjacency matrices, and $\oplus$ is addition
modulo two. A diagonal one in $B$ complements the edges within a
part. A graph is $d$-degenerate if every nonempty subgraph has a
vertex of degree at most $d$.

\begin{theorem}[Equivariant recovery]\label{thm:recover}
There is a deterministic polynomial-time transformation $G\mapsto T(G)$
to vertex-colored graphs containing distinguished copies of the input
vertices. For every $G,G'$ restriction to those vertices is a bijection
\[
             \iso(T(G),T(G'))\longrightarrow\iso(G,G').
\]
For every representation of $G$ as a $k$-flip of a $d$-degenerate
graph $F$, deleting $O((1+k+d)^3)$ vertices of $T(G)$ leaves an
induced subgraph of $F$, with colors ignored. The algorithm takes
only $G$ as input.
\end{theorem}

Gajarsk\'y and Kr\'al'~\cite[Algorithm~1 and Lemma~11]{Recover} recover
a sparse graph up to a bounded exceptional set in this model.
We use their idea of remembering approximate rows and charging errors
to vertices still present near the end. For isomorphism we need to
make the choices on the two inputs correspond. Our version groups
centers of overlapping balls, removes all matching rows together
and keeps every match. Each group of centers contributes three
vertices to the output, regardless of how many rows it represents.

A related recovery theorem of Dreier, Gajarsk\'y and
Pilipczuk~\cite[Theorem~1]{DGP} gives a colored graph of bounded
expansion from which the input can be interpreted for classes of
structurally bounded expansion. Here we require a bijection on
isomorphisms and a quantitative bound on the number of vertices
outside the recovered induced subgraph.

\subsection{Rows and their majority vectors}

The following bound controls the \emph{sum} of the errors in a
batch of majority vectors. We will also use it for the separate
matrices in Section~\ref{sec:pairs}.

\begin{lemma}\label{lem:row-clusters}
In a finite family of binary rows choose some indices as centers.
Join centers at Hamming distance at most $2p$, where $p\ge0$.
For each component take the union $X_i$ of the radius-$p$ balls of
its centers among all rows. These unions are disjoint. If at most
$m$ centers can have mutual distances greater than $2p$, there are
at most $m$ unions and their diameters satisfy
\[
                        \sum_i\delta_i\le4pm.
\]
Every row of $X_i$ is within $2\delta_i$ of its majority vector.
\end{lemma}
\begin{proof}
Intersecting balls have adjacent centers. For each $X_i$, join
centers covering two farthest rows by a shortest path of $a_i$
vertices. Then $\delta_i\le 2p+2p(a_i-1)$. Every other vertex
on each path, starting with the first, gives across the paths
a packing of at least $\sum_i a_i/2$ centers. Taking one center
per component also gives a packing. Finally, each coordinate in
which a row differs from the majority contributes at least
$|X_i|/2$ to its sum of distances from the other rows.
\end{proof}

Write $W$ for the current set of vertices and $r_x$ for the row
of $x$ on $W$, with a zero at $x$. Distances count differing
coordinates on $W$. Every stored vector has the domain $W$ at the
time it was made. Restrict it to the current $W$ when computing
distances. Use strict majority, with ties giving zero.

Try $p=1,\ldots,\max(1,|V(G)|)$ in order, starting each trial
with the whole vertex set and no stored vectors. Keep the first
successful trial. Time within a trial is the step number. Put
$R=80p^2$. At each step perform the first applicable operation.

\begin{description}[leftmargin=1em,style=nextline]
\item[Finish.] If $|W|\le 4p^3$, mark $W$ as the remainder and
end the trial successfully.
\item[Remove.] For $x\in W$ let $J(x)$ be the set of indices $i$
of stored vectors $P_i$ satisfying $\operatorname{dist}(r_x,P_i)\le R$.
If any of these sets is nonempty, remove all vertices with nonempty
$J(x)$ from $W$. Record their removal time and their entire sets $J(x)$.
\item[Insert.] Otherwise call $x$ a center if at least $|W|/p$
rows of $W$ have distance at most $p$ from $r_x$. Join centers
at distance at most $2p$. For each connected component take the
union $X_i$ of the radius-$p$ balls of its centers. Store its
columnwise majority vector $P_i$, the set $X_i$ and the creation time.
These simultaneous insertions count as one step. Abandon the trial
if there is no center or if this would be the $(p+1)$st insertion step.
\end{description}

A packing as in Lemma~\ref{lem:row-clusters} has disjoint balls
of size at least $|W|/p$, so $m=p$ suffices. At every insertion
\[
        \#\{i\}\le p,\qquad \sum_i\delta_i\le4p^2,\qquad
        \operatorname{dist}(r_x,P_i)\le2\delta_i\quad(x\in X_i).
\]
Thus all of $X_i$ is removed at the next step. There are polynomially
many steps, and the last trial, if reached, finishes immediately.

\subsection{Encoding the common choices}

The transformation must be reversible from the colored graph alone.
Three incidences per stored vector will record everything needed
to undo a change of adjacency.

Give the remaining vertices removal time $\infty$ and empty match
sets. For distinct $x,y$ define a symmetric bit $M(x,y)$ as follows.
Two remaining vertices give zero. Otherwise order the pair so that
$x$ is removed no later than $y$. Take
the conjunction of $P_i(y)$ over all $i\in J(x)$. If $x,y$ are
removed together, include also all $P_j(x)$ with $j\in J(y)$
in the conjunction. Every bit read was defined at its creation time.

Keep on the original vertices the graph $G\oplus M$, coloring them
by their original color and removal time. For each index $i$ add a
path $a_i b_i c_i$ on three fresh vertices. Color them by three
new sorts and the creation time of $i$. Their neighborhoods among
the original vertices are, in order,
\[
           X_i,\qquad \{x:i\in J(x)\},\qquad
           \{y\in\operatorname{dom}(P_i):P_i(y)=1\}.
\]
This completes $T(G)$. Every input isomorphism preserves all steps,
including the successful trial number. Its extension to the paths
is unique because the nonempty sets $X_i$ of a step are disjoint.
Conversely an output isomorphism preserves the paths, their three
incidences and all the times, so it preserves $M$. Its restriction
therefore transports $G$. This proves the bijection.

\subsection{How many vectors are needed?}

To bound the first successful trial we use the hidden representation
only in the analysis. We show that once the trial parameter is large
enough, each insertion step accounts for a previously unseen type.

Fix an arbitrary representation~\eqref{eq:mask}. Write $b=2d+1$
and $L_a(z)=B_{a,\tau(z)}$. For sets $A,C$, possibly overlapping,
let $e(A,C)$ count ordered pairs $(x,z)\in A\times C$ on which
the input bit differs from $L_{\tau(x)}(z)$. Then
\begin{equation}\label{eq:error}
                        e(A,C)\le b(|A|+|C|).
\end{equation}
Successive deletion bounds the number of edges of $F[A\cup C]$
by $d|A\cup C|$. Each contributes at most twice, and the extra
term allows for diagonal disagreements.

If $Y$ consists of at least $4b$ rows of type $a$, its majority
vector disagrees with $L_a$ on at most $4b$ columns. In fact for
the set $C$ of these columns, $|Y||C|/2\le e(Y,C)$.
At any insertion with
\begin{equation}\label{eq:enough}
                            |W|>4kpb
\end{equation}
each $X_i$ has at least $|W|/p$ rows. Some type $\alpha_i$ occurs
in at least $4b$ of them. A row of that type is within
$2\delta_i$ of both the majority over that type in $X_i$ and
the majority of $X_i$, giving
\begin{equation}\label{eq:vector}
   \operatorname{dist}(P_i,L_{\alpha_i}|_W)\le
      A_i=4\delta_i+4b\le A_0=16p^2+4b .
\end{equation}
This bound persists as $W$ shrinks. The assignment $i\mapsto\alpha_i$
is used only in the proof.

Consider $p\ge\max(4k,8d+2)$. Inequality~\eqref{eq:enough}
holds whenever an insertion is needed. At least half the vertices
of $F[W]$ have degree at most $4d$. Some type accounts for at least
$|W|/(2k)$ such vertices. Their input rows have mutual distance
at most $8d+2$, allowing for the diagonal. Thus centers exist.
Furthermore every type $\alpha_i$ used in an insertion is new
relative to all preceding insertions. Otherwise each row in $X_i$
would have matched the earlier vector of that type, since
$8p^2+2A_0\le80p^2$. There are at most $k$ insertions. Consequently
the first successful $p$ satisfies $p\le\max(4k,8d+2)$, also when
this upper bound exceeds the order of the graph.

\subsection{The exceptional vertices}

The first successful trial can use a smaller $p$ than the one in
the analysis above. To cover this possibility, declare exceptional
the first remaining set $W$ of size at most $\max(4p^3,4kpb)$.
Only earlier vectors affect pairs outside this suffix. For those
vectors mark every erroneous column in~\eqref{eq:vector}.
Lemma~\ref{lem:row-clusters} bounds their number per insertion by
$\sum_i A_i\le16p^2+4pb$, and there are at most $p$ insertions.

A row of type $a$ might match a vector assigned a different
type $c$. Put $D=4(R+A_0)$ and write
\[
       C_W(a,c)=\{z\in W:L_a(z)\ne L_c(z)\}.
\]
These sets shrink with $W$. We account for small and large
differences separately.

\proofpart{Small differences}
Maintain a forest on the $k$ types, initially empty. At each step,
for every pair with $|C_W(a,c)|\le D$ still in distinct components,
join those components by the edge $ac$ and mark its differing columns.
At most $(k-1)D$ columns are marked. For any close pair the path
joining it now certifies agreement on all unmarked columns of $W$.
Indeed each edge of the path was added on a superset of $W$.
The forest, like the hidden types, is needed only for the analysis.

\proofpart{Large differences}
Fix an ordered pair $a,c$ and write $C_W=C_W(a,c)$.
If $|C_W|>D$ ever holds, choose $D$ columns $C$ from the
\emph{last} such set. They belong to every earlier $C_W$. Let $Y$ consist of the type-$a$ vertices
outside the exceptional suffix removed at such steps with a match
to some vector assigned type $c$. On $C$ their rows are within
$R+A_0$ of $L_c$ by the matching rule and~\eqref{eq:vector}.
Since $L_a$ differs from $L_c$ throughout $C$, we obtain
\[
                \tfrac34D|Y|\le e(Y,C)\le b(|Y|+D).
\]
Thus $|Y|\le2b$ since $D\ge16b$. Declare these rows exceptional.

Do this for every ordered pair of types and make all marked columns
exceptional. For a surviving pair of
vertices take its first removed endpoint $x$. For each matched
vector, the case of more than $D$ differing columns would have
made $x$ exceptional. In the other case the second endpoint lies
outside the exceptional differing columns. It also lies outside
the errors in~\eqref{eq:vector}. Every bit read therefore agrees
with $B_{\tau(x),\tau(y)}$. This holds in both directions for a
tie, so the conjunction is correct. The residual graph agrees
with $F$ outside the exceptional set. Including the added paths,
the number of vertices to delete is at most
\[
 \begin{aligned}
 &\max(4p^3,4kpb)+p(16p^2+4pb)+(k-1)D+2bk^2+3p^2\\
 &\hspace{18em}=O((1+k+d)^3).
 \end{aligned}
\]
This completes the proof of Theorem~\ref{thm:recover}.

\subsection{Sparse graphs with a dense binary alteration}

Adding back the exceptional vertices costs little for two parameters.
For treewidth we add them to the bags. For an excluded subdivision
we charge them to branches of a putative clique subdivision.

\begin{corollary}[Hidden flips of small treewidth]\label{cor:flip-tw}
If either input is a $k$-flip of a graph of treewidth at most $w$,
ordinary isomorphism, with the full coset and count, takes time
$\cost{k+w}$. With records and a name group whose orbits have size
at most $u$, the projected answer takes time $\cost{k+w+u}$.
\end{corollary}
\begin{proof}
A graph of treewidth $w$ is $w$-degenerate. In any nonempty
subgraph restrict the bags, remove redundant leaf bags contained
in their neighbors, and take a vertex exclusive to a leaf, or any
vertex of the sole remaining bag. Its neighbors lie in that bag.
By Theorem~\ref{thm:recover}, on the promised side we can delete
$s=O((1+k+w)^3)$ vertices from $T(G)$ to leave treewidth at most $w$.
Inserting these vertices into every bag gives treewidth at most
$w+s$, using one bag if the remainder is empty. The deletion set
serves only to bound the width. Apply Theorem~\ref{thm:main} or
Corollary~\ref{cor:bag-records} directly to the two outputs.
Retain all original colors and records on the distinguished vertices,
using trivial records elsewhere. Restriction preserves the answer
by the bijection in Theorem~\ref{thm:recover}.
\end{proof}

\begin{corollary}\label{cor:flips}
Suppose either input graph is a $k$-flip of a graph excluding a
subdivision of $K_h$, $h\ge3$. The full isomorphism coset and its
cardinality can be computed deterministically in time $\cost{k+h}$
using the excluded-topological-minor theorem of
Ye, Chu and Zhang~\cite[Theorem~1 and \S9]{YCZ}. The parameters and
representations need not be supplied.
\end{corollary}
\begin{proof}
The average degree bound of Bollob\'as--Thomason and
Koml\'os--Szemer\'edi, in the form of~\cite[Theorem~2.1]{NeuTop},
gives degeneracy $O(h^2)$ by application to all subgraphs.
If deleting $s$ vertices leaves a graph excluding a subdivision
of $K_h$, then the graph excludes a subdivision of $K_{h+s}$.
Indeed discard each deleted branch, and for each lost internal
vertex discard an endpoint of its path. This removes at most $s$
branches~\cite[Lemma~2.3]{YCZ}.

Apply Theorem~\ref{thm:recover}. On the promised side the transformed
graph excludes a subdivision of a clique of order polynomial in $k+h$.
Use the fixed colors directly, as allowed after~(1.2) and in
\S9.2 of~\cite{YCZ}. Replace them by common integer names first.

For clarity, the following change to the stopping rule of~\cite{YCZ}
suffices for a bound on either input. Try their structural tests
with $b=2,4,8,\ldots$ and $t=b^5$, stopping at the first success
on either side. By their Lemmas~4.8 and~9.1 the search is
polynomial, and the chosen $b$ is at most a constant times the
excluded order on the promised side. Success at fixed parameters
is invariant, so success on only one side certifies an empty coset.
On joint success their comparison in \S9.2 applies to the actual
trees with cost $\cost{b}$. Restrict the representative and
generators to the original vertices. This preserves the order
by the bijection of Theorem~\ref{thm:recover}.
\end{proof}

\proofpart{An alteration of binary rank $r$}
Suppose $G$ is obtained from $F$ by adding a symmetric matrix
of binary rank at most $r$ to the adjacency matrix and ignoring
the diagonal. Equal rows partition this matrix into at most $2^r$
types with constant blocks. For $r$ successive complementations
within arbitrary subsets, membership patterns give the same bound.
Corollary~\ref{cor:flips} thus gives
$2^{O(r^2+\log^2 h)}N^{O(1)}$ time when $F$ excludes a subdivision
of $K_h$.

Alternatively, every cut increases in rank by at most $r$.
On a rank decomposition of $F$ this gives
$\rw(G)\le \rw(F)+r$. Thus for $a=\max\{2,\rw(F)+r\}$
Theorem~\ref{thm:ordinary-rank} also gives
$2^{O(a\log a)}N^{O(1)}$ time. Either bound needs only the altered
graphs. When both apply we may run the two procedures in parallel.

\begin{example}
Take any number of disjoint planar grids, append private leaves to
vertices of one bipartition class, and make that entire class a single
clique across all copies. The sparse graph is planar. The dense graph
uses two types and one complemented diagonal block. Corollary~\ref{cor:flips}
gives polynomial time with no partition, grid coordinates or assignment
of leaves supplied.
\end{example}

\section{Traces on cliques in chordal graphs}\label{sec:chordal}

A graph is \emph{chordal} if every cycle of length at least four has
a chord. At a clique $C$ consider the \emph{traces} $N(v)\cap C$ of
vertices $v$ outside $C$. We use the distinct traces as names.
The vertices of $C$ can then be compared as an unordered list, each
entry recording which names contain that vertex. A single permutation
of the names couples this comparison to all components outside $C$.

For a family $\mathcal A$ of distinct sets put
\[
   \mathcal A_i=\{a\in\mathcal A:|a|=i\},
   \qquad
   \mu(\mathcal A)=\max\bigl\{1,\max_{i\ge 0}|\mathcal A_i|\bigr\}.
\]
Let $w(G)$ be the maximum of $\mu(\{N(v)\cap C:v\notin C\})$
over maximal cliques $C$ of $G$, with $w(G)=1$ for the empty graph.

\begin{theorem}\label{thm:chordal}
For two vertex-colored chordal graphs $G,G'$ with records as in
Definition~\ref{def:shared}, put $k=\min\{w(G),w(G')\}$.
If every orbit of $H$ on the external names has size at most $u$,
one can compute $P_H(G,G')$ in deterministic time $\cost{u+k}$.
In particular one can compute the full color-preserving isomorphism
coset and its cardinality for ordinary graphs in time $\cost{k}$.

All bounds hold also with the polynomial-time
computable parameter $w_*$ of~\eqref{eq:ch-opt} in place of $w$.
\end{theorem}

\subsection{The states and the choice of clique}

A state records a component and the clique from which it was
separated. We can list all states in polynomial time and choose
the next clique to minimize the largest set of names encountered.

For a chordal graph the atoms of Lemma~\ref{lem:atoms} are exactly
the maximal cliques. Indeed in a noncomplete connected chordal graph,
take an inclusion-minimal separator of two nonneighbors. Each vertex of
the separator sees both endpoint components. If two separator vertices
were nonadjacent, shortest paths joining them through the respective
components would form a chordless cycle. Thus the separator is a
clique, as in Dirac's proof~\cite{Ch-Dirac}. Conversely a clique
admits no clique separation. We can therefore list all maximal cliques
in polynomial time. This also tests chordality, since the vertices of
any induced chordless cycle of length at least four lie in an atom.

A state $(C,R)$ consists of a maximal clique $C$ or the empty set,
and a connected component $R$ of $G-C$. We identify components with
their vertex sets. Write
\[
   S=N_G(R)\subseteq C,\qquad A_v=N_G(v)\cap C\quad(v\in R),
   \qquad \mathcal A=\{A_v:v\in R\},
\]
where $N_G(R)$ is the exterior neighborhood. The old names
$\mathcal A$ include the empty trace whenever it occurs. Use primes
for the corresponding objects in the second graph.

For a pair of states the stored answer consists of all pairs $(h,p)$
with $h\in H$ and $p:\mathcal A\to\mathcal A'$ a size-preserving
bijection admitting a color-preserving isomorphism
$f:G[R]\to G'[R']$ with $h\in E_{v,f(v)}$ on the external records
and $p(A_v)=A'_{f(v)}$ for every $v\in R$. The map $p$ need not
come from a vertex map on $C$. These are interface entries in the
sense of Lemma~\ref{lem:interfaces}, with sorts given by trace size.
The rectangle law follows by composing witnesses.

\begin{lemma}\label{lem:ch-step}
The unique largest old name is $S$. Let $D$ be any maximal clique in
the graph induced by $\{v\in R:A_v=S\}$. Then $B=S\cup D$ is a maximal
clique of $G$, and each component $T$ of $G[R-D]$ is a component of
$G-B$.
\end{lemma}

\begin{proof}
Choose $v$ maximizing $|A_v|$. For $s\in S\setminus A_v$ take a
shortest path from $v$ in $R$ to a neighbor of $s$ and append $s$.
This path is induced. Each $a\in A_v$ sees both ends, hence every
vertex of the path, since a gap between consecutive neighbors along
the path would give an induced cycle of length at least four.
The penultimate vertex would then have trace containing
$A_v\cup\{s\}$. Thus $A_v=S$.

In particular $D$ is nonempty. Every vertex outside $B$ adjacent to
all of $B$ would be in $R$ and have trace $S$, contradicting the
choice of $D$. All exterior neighbors of $T$ belong to $S\cup D$,
as required.
\end{proof}

For each choice of $D$ the new names are
\[
     b_v=N_G(v)\cap B=A_v\cup(N_G(v)\cap D)\quad(v\in R-D),
     \qquad \mathcal B=\{b_v:v\in R-D\}.
\]
The states $(B,T)$ in the lemma have old name families
$\mathcal B_T=\{b_v:v\in T\}\subseteq\mathcal B$. Define
\begin{equation}\label{eq:ch-opt}
 \begin{split}
   r(C,R)&=\min_D\max\bigl(\{\mu(\mathcal A),\mu(\mathcal B)\}
                \cup\{r(B,T):T\text{ a component of }G[R-D]\}\bigr),\\
   w_*(G)&=\max\bigl(\{1\}\cup
          \{r(\varnothing,R):R\text{ a component of }G\}\bigr).
 \end{split}
\end{equation}
List all $D$ by applying the same clique algorithm on the indicated
induced graph. There are $O(n^2)$ states and every child
has smaller interior, so the recurrence takes polynomial time.
It ignores colors and records and is isomorphism invariant.
Each family counted at a nonempty clique is contained in the full
trace family there, and at the empty clique there is only one name.
Thus $w_*(G)\le w(G)$.

\subsection{Comparison with two families of names}

The old names describe how vertices see the previous clique.
The new ones must preserve this information and also describe the
edges to the vertices just exposed. We compare both families in
one group.

\begin{proof}[Proof of Theorem~\ref{thm:chordal}]
Reject unequal values of $w_*$. At each state keep every minimizing
$D$ in~\eqref{eq:ch-opt} as a trial. To see that state witnesses
preserve this family, first consider all eligible $D$. A witness
takes $S$ to $S'$ under $p$ by Lemma~\ref{lem:ch-step}, so $f$
bijects the eligible choices. For $D'=f(D)$ it induces a single
map $q$ of all new names,
given by
\[
      q(b_v)=p(A_v)\cup f(N_G(v)\cap D)=b'_{f(v)}
                                        \qquad(v\in R-D).
\]
The two parts on each side are disjoint and can be read off from the
name. Thus the rule is well defined, bijective and size preserving.
On each component $T$ of $G[R-D]$, the restriction of $q$ to
$\mathcal B_T$ supplies the name map for the child witness.
Induction on $|R|$ now shows that the cost of each choice in
\eqref{eq:ch-opt} is preserved, hence also the minimizing family.
This uses only the abstract bijection $p$ on old names.

Fix a minimizing source trial $D$ and try every minimizing
target trial $D'$. Use $U$ from Lemma~\ref{lem:interfaces}.
Identify the two old families and the two new families by arbitrary
size-preserving bijections, rejecting incompatible sizes.
Solve for $(h,p,q)\in H\times U(\mathcal A)\times U(\mathcal B)$
subject to three simultaneous tests.

\begin{enumerate}
\item Match the graph of $b\mapsto b\cap S$ on the new names.
It is a list of pairs in $\mathcal B\times\mathcal A$ with
prescribed point images. Thus $q(b)\cap S'=p(b\cap S)$.
\item Match $D$ to $D'$ as lists of vertices with fixed colors,
external records and the extra record
$\{b\in\mathcal B:x\in b\}$ at $x\in D$, moved by $q$.
Also require $p(S)=S'$, the old name condition on $D$.
\item Match the components $T$ of $G[R-D]$ to their counterparts
by Lemma~\ref{lem:interfaces} on $\mathcal B$.
Each $T$ uses the subset $\mathcal B_T$ and the stored answer for
the state $(B,T)$. Leave $p$ free in this test.
\end{enumerate}
The second test uses ordinary subset transport within sorts and
the given record transporters. Apply Theorem~\ref{thm:product}
and Lemma~\ref{lem:operations} to intersect the three answers.

Necessity follows from the induced map $q$. Conversely take the
clique bijection and the component witnesses for a common triple.
For $v\in T$ the child transports $b_v$ by $q$. The second test
realizes membership in that name for each $x\in D$, checking all
edges and nonedges across the cut. The first test restores $A_v$.
Since $D$ is a clique and distinct components have no edges
between them, this proves sufficiency, including when $D=R$.
Project to $(h,p)$ and apply Lemma~\ref{lem:trials}. The initial
states at $C=\varnothing$ have just the empty trace, so match the
connected components under $H$.

Compute only states reachable by minimizing choices. All such
states satisfy $r(C,R)\le w_*(G)$ on both sides. Every new sort
therefore has size at most $w_*(G)\le k$. The polynomially many
state and trial comparisons add their costs since we store each
answer once. For trivial $H$ use the recovery procedure in
Section~\ref{sec:shared}, which leaves $w_*$ unchanged.
\end{proof}

\begin{example}
Let the maximal cliques be $\{0,1,2\}$, $\{0,1,3\}$, $\{0,3,4\}$
and $\{1,3,5\}$. This is a chordal graph, as one sees by first
eliminating $2,4,5$. At $C=\{0,1,2\}$ the vertices $3,4,5$ have
traces $\{0,1\}$, $\{0\}$ and $\{1\}$, respectively. Give $4$ and
$5$ singleton records $\{a\}$ and $\{b\}$, with empty records
elsewhere and $H=\Sym(\{a,b\})$. Comparing this state with itself
gives exactly two pairs $(h,p)$. One fixes all names, the other
interchanges $a,b$ and simultaneously interchanges the singleton
traces. The state coset retains this dependence.
\end{example}

\subsection{Asteroidal number, leafage and anchor width}

The number of names of one size is controlled by how many
incomparable traces there can be. This relates the algorithm to
three familiar parameters of chordal graphs.

An \emph{asteroidal set} is an independent set $I$ such that for each
$x\in I$ any two other members can be joined in $G-N[x]$, where
$N[x]=\{x\}\cup N(x)$. Write $\operatorname{an}(G)$ for the maximum
size of such a set. The \emph{leafage} $\ell(G)$ is the least number
of leaves of a tree admitting a representation of $G$ as the
intersection graph of subtrees~\cite[\S1]{Ch-LMW}. Fixed-parameter
tractability of isomorphism for this parameter was established by
Arvind, Nedela, Ponomarenko and Zeman~\cite[Theorems~1.1 and~1.2]{Ch-ANPZ}
and by A\u{g}ao\u{g}lu \c{C}a\u{g}{\i}r{\i}c{\i} and
Hlin\v{e}n\'y~\cite[Theorem~4.1 and Corollary~4.2]{Ch-AH}.

At a nonempty clique $C$ count the distinct nonempty intersections
of traces on $C$, including $C$ as the empty intersection. The maximum
over all such cliques is the \emph{anchor width}
$\operatorname{aw}(G)$ of Bergold, Hochst\"attler and
Mayer~\cite[\S3, p.~5]{Ch-BHM}, who bound it by
$n^{\ell(G)}$~\cite[Theorem~7]{Ch-BHM}. In their discussion
\cite[\S5]{Ch-BHM} they suggest bounding anchor width in terms
of asteroidal number, finding examples attaining the order of the
bound, and testing isomorphism at bounded anchor width. The next
corollary and example address these suggestions.

\begin{corollary}\label{cor:ch-parameters}
For every nonempty chordal graph on $n$ vertices,
\[
 \begin{aligned}
  w_*(G)\le w(G)&\le\operatorname{an}(G)\le\max\{2,\ell(G)\},\\
            w(G)&\le\operatorname{aw}(G)
                 \le\sum_{j=0}^{\operatorname{an}(G)}\binom{n}{j}.
 \end{aligned}
\]
In particular Theorem~\ref{thm:chordal} applies with
$k=\min\{a(G),a(G')\}$ for any $a$ among asteroidal number, leafage
and anchor width. None of these quantities is required as input.
\end{corollary}

\begin{proof}
Compare the antichain argument for simplicial neighborhoods
in~\cite[Lemma~6]{Ch-LMW}. At any clique $C$, vertices outside $C$ with pairwise incomparable
traces form an asteroidal set. Indeed, if two were adjacent, taking
one vertex from each difference of their traces would complete an
induced four-cycle. For each chosen $x$, all the others have
neighbors in the clique $C\setminus N(x)$ and hence are connected
in $G-N[x]$. Distinct traces of the same size are incomparable,
giving the first bound on $w$. The leafage inequality for sets
of size at least three is due to Lin, McKee and
West~\cite[Theorem~1]{Ch-LMW}.

Each nonempty trace itself contributes to the anchor count. The
empty trace contributes at most one name of its size, giving the
second bound on $w$. In any nonempty intersection keep only the
distinct inclusion-minimal traces used. Choosing one representative
vertex of each gives an asteroidal set by the same argument. Thus
each intersection is specified by at most $\operatorname{an}(G)$
vertices, allowing zero for the whole clique. Counting the subsets
gives the claimed upper bound.
\end{proof}

\begin{example}
Here is a family where the algorithm uses only $a$ as its parameter
and the trace intersections can be counted exactly. For $a\ge2$,
partition a clique $C$ into $a$ ordered
groups of $m\ge 1$ vertices each. For every group add $m$ vertices
whose neighborhoods are $C$ with the first $1,\ldots,m$ members
of that group omitted, respectively. All added vertices together
form an independent set and can be eliminated first, so the graph
is chordal. At $C$ the traces omitting one vertex give an asteroidal
set of size $a$. No asteroidal triple contains a clique vertex,
since deleting its closed neighborhood leaves an independent set.
Nor can it contain two added vertices of the same group, since
deleting the closed neighborhood of the one with larger neighborhood
isolates the other. Hence the asteroidal number is $a$. The traces
at $C$ give $(m+1)^a-1$ nonempty intersections on $n=2am$ vertices
by independently omitting a prefix of each group.
\end{example}

\section{Combining the width bounds}\label{sec:combination}

Every width algorithm returns the full projection $P_H$.
Consequently we can use different algorithms for different
components and even for different modules of a connected graph.

\subsection{Arbitrary edges across a distinguished cut}\label{ss:rank-mixed}

Let $s\ge2$ bound the sizes of the name orbits. Write
$r=\max\{2,\rw(F)\}$ and measure the graph contribution on
a logarithmic scale,
\begin{equation}\label{eq:local-cost}
 \begin{split}
 \rho(F,s)=\min\bigl\{&
        r\log(r+s),\ \log^2(1+\tw(F)),\ \log^2 w_*(F),\\
        &\min_{F\text{ a }k\text{-flip of }B}
                          \log^2(k+\tw(B))\bigr\}.
 \end{split}
\end{equation}
Omit $w_*$ off the chordal graphs. The rank term depends on $s$
because the name action interacts with the binary changes of basis.
As usual we round logarithm arguments below two up to two.
Only the underlying graph enters the definition. Since
$r\log(r+s)=O(r^2+\log^2 s)$, all the bounds below imply their
counterparts in~\cite{Previous}.

\begin{lemma}[Choice of comparison]\label{lem:local-cost}
For $H$ with orbits of size at most $s$, the projected comparison
of $F,F'$ with records takes time
\[
  2^{O(\log^2 s+\min\{\rho(F,s),\rho(F',s)\})}N^{O(1)} .
\]
\end{lemma}
\begin{proof}
Test chordality as in Section~\ref{sec:chordal}, rejecting a mismatch.
Run Corollaries~\ref{cor:rank-records}, \ref{cor:bag-records}
and~\ref{cor:flip-tw} in parallel, adding
Theorem~\ref{thm:chordal} on chordal inputs. Interleave one
step at a time until the first completes. Each algorithm returns
the entire projected answer. In particular the recovery theorem
holds on all inputs, even when the only useful representation is
the trivial flip. Each bound can use the better of the two inputs.
\end{proof}

\begin{theorem}[Different parameters on different components]\label{thm:mixed}
Suppose $X_i$ is distinguished in each $G_i$ and partitioned into
fixed color classes of size at most $b$. Allow arbitrary edges
in $X_i$ and across its cut. For shared names with orbits of size
at most $u$, put $s=\max\{2,b,u\}$. For each component $C$ of
$G_i-X_i$ let $Y_C=N_{G_i}(C)\subseteq X_i$ and put
\[
  s_C=\max\bigl(\{2,u\}\cup
      \{|Y_C\cap L|:L\text{ a color class in }X_i\}\bigr),\qquad
  P=\min_{i=1,2}\ \max_C\rho(C,s_C),
\]
with empty component maximum zero. The projected comparison takes
time $2^{O(\log^2 s+P)}N^{O(1)}$. For the ordinary coset and
count use $u=2$.
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:interfaces} on $A=X_i$, with the color classes
as sorts. Require the candidate bijection on $X_i$ to respect
the graph, colors and external records there by the prescribed
vertex and pair actions.

A component $C$ uses just the names $Y_C$. Give its vertices
the extra records $N(v)\cap Y_C$. Reject a component pair
with different interface sizes in any sort. Otherwise align
the interfaces and apply Lemma~\ref{lem:local-cost} under
$H\times U(Y_C)$. The two values of $s_C$ agree, and at least
one component in every cross pair has $\rho(C,s_C)\le P$.
No comparison on just the other input is necessary.

The entries satisfy~\eqref{eq:rectangle} by composition.
Matching components under the common action on $X_i$ checks
exactly the crossing edges, since all other vertices of $X_i$
are nonneighbors of $C$. Thus the component witnesses glue and
the interface rule gives the claimed cost. Project to $H$ and
use Section~\ref{sec:shared} for the ordinary coset and count.
\end{proof}

For instance, take any number of distinguished pairs in $X$, each
with its own color. Attach a graph of rank-width $r$, a chordal
graph of leafage $\ell$ and a $k$-flip of a graph of treewidth
$w$, each connected and each with arbitrary incidence to the
pairs. For $r\ge2$ the running time is
\[
          2^{O(r\log r+\log^2(\ell+k+w))}N^{O(1)} .
\]
An attachment can force exchanges in many pairs to occur
simultaneously. The comparison retains these correlations without
enumerating all subsets of pairs.

\subsection{Substitution into vertices}\label{sec:modules}

We can also let the comparison algorithm vary from one module to
another. Each module supplies the record for a single vertex of
the quotient at its parent.

A module is a vertex set seen uniformly by each vertex outside it.
A module is strong if every module intersecting it either contains
it or is contained in it. The nonempty strong modules of a nonempty graph form a
canonical rooted tree. Its leaves are singletons and the maximal
proper strong submodules of any internal node partition that node.
Each pair of children is completely joined or nonadjacent. By
Gallai's theorem the resulting quotient is complete, edgeless or
prime, where a prime quotient has only trivial modules. Use the complete or edgeless case at order
two. These data
are computable in polynomial time~\cite[Theorem~2 and \S3]{HP}.
Take the tree on the underlying graph, ignoring the records.

\begin{proposition}\label{prop:modules}
Let the group of shared names have orbits of size at most $u$.
The projected comparison on the graphs uses polynomially many
comparisons of prime quotients with abstract records under this
group and $\cost{u}$ additional work.
\end{proposition}
\begin{proof}
Process cross pairs of equal-sized nodes in increasing order of
size. At leaves test colors and records. Reject different node
kinds or arities. Use the previously computed child answers as a
cross table, with empty entries for unequal sizes. The entries
satisfy~\eqref{eq:rectangle} by composition. Reject an isolated
occurrence. Lemma~\ref{lem:rect} then gives each child a tagged
coset $xP_c$. These are abstract records for the two quotients.
Within a tag the transporter from $xP_c$ to $yP_c$ is $yP_cx^{-1}$,
and across tags it is empty. This supplies even the same-side
entries required by Definition~\ref{def:shared} and reproduces
the given cross entries. At a complete or edgeless quotient
use Theorem~\ref{thm:product} to match the
children. At a prime quotient compare the recorded graphs by
Lemma~\ref{lem:local-cost}.
The quotient checks all edges between children, and the witnesses
glue under the common $h$. Conversely each isomorphism induces
such a map of the quotients by invariance of the tree.
The answer remains a single coset in $H$ when nonempty.
There are quadratically many pairs of nodes and the group stays
the same at every level.
\end{proof}

\begin{corollary}[Choice at prime quotients]\label{cor:prime-cost}
In Lemma~\ref{lem:local-cost} and Theorem~\ref{thm:mixed} one
can replace $\rho(F,s)$ by
\[
   \min\left\{\rho(F,s),\
     \max_{D\text{ a prime quotient of } F}\rho(D,s)\right\},
\]
again with empty maximum zero. In Theorem~\ref{thm:mixed}
use $s_C$ in this replacement independently for each component.
\end{corollary}
\begin{proof}
Run the direct comparison and the modular comparison in parallel.
In the modular comparison every invocation of Lemma~\ref{lem:local-cost}
on prime quotients uses one from each input, even on a negative
instance. Its parameter is therefore bounded by the smaller of
the two maxima. Proposition~\ref{prop:modules} requires only
polynomially many calls with the original name group.
Taking the first completed answer proves the claim.
\end{proof}

If no set $X$ is supplied, one can take all fixed color classes
of size at most $b$ and try every threshold $b=0,\ldots,n$ in
parallel. Each choice is invariant. When recovering witnesses
use the original colors for this choice. The smallest resulting
time bound holds up to a polynomial factor.

\section{Actions with bounded composition factors}\label{sec:larger}

Fixing a root limits local permutations, but an orbit far from
the root can be large. For example, the automorphism group of a
rooted perfect binary tree is a $2$-group transitive on its leaves.
We use the class $\widehat\Gamma_t$ of Section~\ref{sec:product}
with $t\ge5$. Its definition bounds both the composition width
of Babai and Luks~\cite[\S3.3]{Pa-BL} and the prime divisors of
the group order by $t$. It is closed under extensions, products
and sections~\cite[Definition~3.3 and Lemma~3.4]{YCZ}.

Alongside the string, table and intersection algorithms
of~\cite[Proposition~3.6]{YCZ}, we need one more operation in
$\widehat\Gamma_t$. Transporting a set of explicitly listed subsets
costs $\cost{t}$ by~\cite[Proposition~3.8]{YCZ}. These operations
use~\cite[Corollary~24.12]{YCL}. For an unfaithful action adjoin a
copy of the original domain, unused in the subsets, and restrict
the answer to that copy.

\subsection{Expressions on moving names}\label{ss:expressions}

A set of neighborhoods is itself a possible label. We need to
compare sets of such labels before we know which labels correspond.
Ganz~\cite[Corollary~7.1]{Ganz} canonizes acyclic expressions in
time $N^{O(\log t)}$. We process values in the same order of height
and use the two operations above for transport.

\begin{lemma}\label{lem:expression}
Let $H\in\widehat\Gamma_{t}$ act on names. Form two expressions from names
and fixed symbols by taking ordered tuples and multisets, with
tags distinguishing the constructors. Expressions are represented
by acyclic lists of instructions with shared references and one
output per list. The transporter of the outputs in $H$ can be
computed in time $\cost{t}$ with the two cited propositions.
\end{lemma}
\begin{proof}
Discard unreachable instructions. Give atoms height zero and
each composite height one plus the maximum height of its arguments,
using height one for empty constructors. On each side identify
equal values at each height by sorting lists of argument identifiers,
respecting order for tuples. Match the sets of occupied atoms under
$H$, checking fixed symbols separately.

After aligning all smaller heights, the current group has a known
action on the distinct lower values. Represent a tuple by its set
of pairs of a position and a lower value. For a multiset use the
set of pairs of a lower value and its positive multiplicity.
Include a separate symbol for the constructor and tag. Each height
asks for transport of a set of distinct subsets on this explicit
domain. Pull back by the current representative and apply
Proposition~3.8 to the action, taking the full preimage in the
current group. Lookup now supplies the action on the values at
this height. Keep the original names throughout.

Every map of the outputs carries each set of distinct reachable
values onto its counterpart, since tuple positions and multiset
occurrences match recursively. Conversely there is a unique reachable
value at the top height, namely the output. Reject different heights.
The number of values and the size of every domain are polynomial
in the written input length, even when expanding all references
would duplicate large subexpressions.
\end{proof}

\section{Rooted actions and component neighborhoods}\label{sec:rooted}

We will obtain candidate maps by fixing one vertex on the
bounded-degree side of a cut. When components across the cut
have few distinct neighborhoods of each size, we can compare
them once and reuse the answers for every root image.

\subsection{Exposing vertices by refinement}

We need a set on which fixing a single root bounds the possible
permutations. Use the closure of Neuen~\cite[\S3]{NeuTop} with
the joint stopping rule of Ye, Chu and Zhang~\cite[Definition~4.2
and Lemma~4.3]{YCZ}.

Give each prescribed root a distinct additional mark. Refine by
appending to each color the counts of neighbors in each current
color. At stability split every class of size between two and
$t$ into singletons. Repeat until neither rule changes the
partition. The final singleton set is the \emph{closure}.
For binary relations use the ordered pair version. Include loops
in the initial vertex colors and count all other vertices by
color and the membership bits of the two ordered pairs in each
relation. Thus even nonneighbors contribute.

\begin{lemma}[Refinement histories]\label{lem:refine}
With a prescribed root correspondence one can find a coset of
bijections of the closures containing every restriction of an
isomorphism respecting the roots, or certify no such isomorphism
exists. Its group lies in $\widehat\Gamma_t$ and the cost is
$\cost{t}$. The cosets may be chosen to compose and invert.
\end{lemma}
\begin{proof}
Apply~\cite[Proposition~4.4]{YCZ} to the fixed root map. To see the
composition property, keep exactly the maps of the recorded color
histories. Initially check the fixed colors and class sizes.
At refinement transport the set of new names under the old action.
A name records its old color, count vector and class size, encoded
as a subset of a polynomial-size set of tagged names and integers.
Use~\cite[Proposition~3.8]{YCZ}. The induced action on new names
is forced. At a split allow all bijections of corresponding small
classes. Lift generators by arbitrary numberings and adjoin the
independent symmetric groups on the split classes. The new group
is an extension by a product of symmetric groups of degree at most
$t$, followed by projection. Projecting the exact history maps to
the final singletons gives the assertion.
\end{proof}

\subsection{From candidates to exact comparisons}\label{sec:root-tests}

We will use refinement on a sparse structure and then test the
original data on the resulting candidates.

\begin{lemma}[Testing candidates]\label{lem:test-core}
Let the group $K$ on the external names belong to $\widehat\Gamma_t$.
Given a coset $aL$ of candidate vertex maps with
$L\in\widehat\Gamma_t$, find all $(g,\ell)$ in $K\times L$
for which $a\ell$ respects the original colors, binary relations
and external records under $g$. This takes time $\cost{t}$.
\end{lemma}
\begin{proof}
Identify the target by $a$. Compare colors and relations by strings
on vertices and ordered pairs. For records with transporters $E_{xy}$
use the table
\[
  T_{xy}=\{(g,\ell)\in K\times L:a\ell x=y,\ g\in E_{xy}\}.
\]
Each entry is given by point transport, strings for subsets, full
preimages for abstract records and intersection. Both conditions
satisfy~\eqref{eq:rectangle}. After alignment, $\ell$ prescribes
the index movement. Apply Proposition~3.6 of~\cite{YCZ} throughout,
retaining all constraints on the kernel.
\end{proof}

\begin{corollary}[A connected auxiliary structure]\label{cor:connected-root}
Suppose every desired map carries a given auxiliary colored
structure of binary relations to its counterpart, and its undirected
union is connected. In each relation, require that from each vertex
at most $d$ successors and at most $d$ predecessors have any one
specified color. For an external group $K\in\widehat\Gamma_u$ the projected answer
takes time $\cost{d+u}$. Without external records one may keep the exact
vertex coset for each root image separately.
\end{corollary}
\begin{proof}
Fix a source vertex and try every image. At threshold
$t=\max(5,d)$ one root gives full closure. Indeed after a vertex
is a singleton, each of its neighbors lies in a fixed color and
a specified successor or predecessor set of size at most $d$
within that color. Refinement separates that set and the size
rule splits it into singletons. Follow paths from the root.
Lemma~\ref{lem:refine} therefore gives candidate cosets on all
vertices, each with group in $\widehat\Gamma_t$. Apply
Lemma~\ref{lem:test-core} with parameter $\max(t,u)$, including
the root marks. Project to $K$ and unite the answers as in
Lemma~\ref{lem:trials}. Every witness occurs in the trial for
its root image and every success checks the original structure.
\end{proof}

\begin{corollary}[One graph constrains a family]\label{cor:layers}
Suppose two unordered lists of graphs are given, with a common vertex
set on each side. If one graph on one side is connected of maximum
degree at most $d$, simultaneous transport of the two multisets by
one vertex bijection takes time $\cost{d}$. The other graphs can be
arbitrary.
\end{corollary}
\begin{proof}
Take a connected graph minimizing the maximum degree over both lists,
interchanging sides if necessary. Fix a vertex and try all images
of the graph and root. Keep the vertex coset of
Corollary~\ref{cor:connected-root} for each pair of images,
using the chosen graph itself as the auxiliary structure.
Compare the remaining multiset of edge sets in this coset by
Lemma~\ref{lem:expression}, writing each edge as an unordered
pair. For colored graphs include the fixed colors with their vertices
or edges in the expressions and check them on the chosen occurrence
as well. The union gives exactly the desired coset. Empty vertex
sets are immediate.
\end{proof}

\subsection{One common action across a cut}\label{sec:cut}

Let $D$ be a distinguished set of vertices of $W$. We call $D$
the core. A permutation of $D$ prescribes where each subset of
$D$ goes. It may still leave many choices for matching components
of $W-D$ that meet exactly the same vertices of the core.
Ye, Chu and Zhang~\cite[Corollary~5.4, Lemma~5.5 and Proposition~5.6]{YCZ}
group components by these boundary sets. We also allow a family
of subsets as the boundary data and retain the shared action
throughout the matching.

For a component $C$ of $W-D$ put
\[
 q_v=N_W(v)\cap D\quad(v\in C),\qquad
 S_C=\bigcup_{v\in C}q_v,\qquad P_C=\{q_v:v\in C\}.
\]
Thus $P_C$ contains the empty set if it occurs, and repetitions
are discarded. Define
\[
 b_D(C)=\min\left\{|S_C|,\ \max_{j\ge0}|\{q\in P_C:|q|=j\}|\right\}.
\]
The \emph{incidence test} at threshold $t$ requires $b_D(C)\le t$
for every component. Use the representation attaining the minimum
for $C$ in the following list, breaking ties in favor of the first.
\begin{enumerate}
\item Use $S_C$ as the set of names. The record of $v$ is $q_v$.
\item Use $P_C$ as the set of names, partitioned by cardinality.
The record of $v$ is the singleton $\{q_v\}$.
\end{enumerate}
The \emph{profile} of $C$ consists of the choice of representation
and the actual set $S_C$ or $P_C$ in it. Thus each profile $F$
has a set of names $Z_F$ with specified parts, one part in the
first case and one per occurring cardinality in the second.
Write $V_F$ for the product of the symmetric groups on the parts.
Each part has size at most $t$ when the test succeeds. For example,
the neighborhoods in one component can form a chain of arbitrary
length under inclusion. In the second representation all its
names then have different sizes.

\begin{lemma}[Reusing comparisons]\label{lem:reuse}
Let $W,W'$ have distinguished cores $D,D'$ passing the incidence
test at threshold $t\ge5$. Suppose we have polynomially many cosets
$aU$ of bijections $D\to D'$ with $U\in\widehat\Gamma_{t}$, together covering
all core maps of isomorphisms. Let the inherited name group $H$
have orbits of size at most $u$. The projected comparison uses at
most one comparison per cross pair of components under a name
group of orbit sizes at most $\max(t,u)$. In addition to these
comparisons and obtaining the candidates, the cost is $\cost{t+u}$.
\end{lemma}

\begin{proof}
\proofpart{Before choosing a core map}
Group components by equal profiles. For a profile pair $F,F'$
of the same kind and part sizes, identify their name sets by a
single part-preserving bijection. Compare every component pair in
these groups once under $H\times V_F$, with both the inherited and
the incidence records. Match the lists of components under this
common action by Theorem~\ref{thm:product}. Undo the identification
to obtain a coset $Q_{FF'}$ of pairs $(h,p)$ where
$p:Z_F\to Z_{F'}$. Incompatible profiles give empty entries.
Both levels of tables satisfy~\eqref{eq:rectangle} by composition
of component maps and of matchings.

\proofpart{Within a core trial}
First transport the set of distinct profiles in $aU$ by
Lemma~\ref{lem:expression}. Each profile consists of a tag and
a set of vertices or set of sets of vertices, including any empty
sets. On success write $a_0U_0$ for the remaining coset. Apply
Lemma~\ref{lem:test-core} to the core in this coset under the
inherited $H$. For $f=a_0g$ sending $F$ to $F'$, let $f_F$ be
the induced map of names, acting on subsets in the second
representation. Impose also the table
\[
  T_{FF'}=\{(h,g)\in H\times U_0:
           a_0gF=F',\ (h,(a_0g)_F)\in Q_{FF'}\}.
\]
Use orbit search for the first condition. Within this coset
the profile stabilizer acts on $Z_F$. Pull back $Q_{FF'}$ after
alignment by one representative, intersect in $H\times V_F$ and
take the full preimage. These induced maps preserve composition
and inverse, so $T$ inherits the rectangle law. After alignment
by $a_0$ the profile movement is prescribed by $g$. Thus
Proposition~3.6 of~\cite{YCZ} applies in $H\times U_0$, a group
in $\widehat\Gamma_{\max(t,u)}$ even for large orbits of $U_0$.

Intersect with the core constraint, project to $H$ and unite the
trial answers. A global witness induces all required matchings.
Conversely a success gives a common $f$ on the core, a common $h$
and disjoint component witnesses. In either representation the
witness taking $v$ to $v'$ gives $q_{v'}=f(q_v)$, checking every
crossing edge and nonedge. The answers are therefore exact.
All domains have polynomial size and the component calls precede
the trials, so each cross pair is used at most once.
\end{proof}

\section{Treewidth on one side and degree on the other}\label{sec:degree-mixed}

We encode the treewidth side by expressions over the vertices of
the bounded-degree side. The length of an expression will account
for the cost of ordering the bags.

\begin{theorem}\label{thm:degree-mixed}
Suppose $X$ is distinguished in both graphs, $G[X]$ is connected
of maximum degree at most $d$, and $G-X$ has treewidth at most $w$.
Allow all edges across the cut. The full coset and count can be
computed with Propositions~3.6 and~3.8 of~\cite{YCZ} in time
\[
           2^{O(\log^2 d+(1+w)^5\log w)}N^{O(1)} .
\]
\end{theorem}
\begin{proof}
Apply Corollary~\ref{cor:connected-root} to $G[X]$ itself,
retaining the vertex coset separately for each root image.
In each surviving trial pull the target back by its
representative. Regard $X$ as a set of moving names with the
remaining group in $\widehat\Gamma_{\max(5,d)}$. Every vertex outside $X$
carries its neighborhood in $X$ as a multiset of distinct names.

Use the successful common structural test of
Section~\ref{sec:assemble} on the graphs outside $X$ and put
$s=O((1+w)^5)$ for its bag size bound. Build the following expression.
For each piece and ordering of its boundary, mark the boundary
vertices with their indices. Take the multiset of \emph{all}
eligible initial atoms and all ordered seed trials within them,
using a single trial for a complete atom. The value of a trial is
the value of its root bag. Tags distinguish the kinds of trials.

Reroot as in Section~\ref{sec:assemble}. For each bag and each
ordering of its interface (the piece boundary at the root), take
the multiset over all bag orders inducing that order. A term of the
multiset is a tuple containing the following data.
\begin{itemize}
\item Include the positions of the interface, the ordered
bag colors, marks, adjacency with all edge colors (including the
color of added edges), and vertex records. Boundary and seed
marks are carried at every occurrence of a marked atom vertex.
\item Include the multiset of children. Each child records its kind,
its boundary positions in increasing order and a reference to its
value with the corresponding boundary order. Use the highest-bag
assignment for exterior children.
\end{itemize}
The output is the multiset of component values with empty boundary.
Use a shared reference whenever a piece with a given boundary
order or a bag in a fixed trial with a given interface order recurs.

An isomorphism carrying the records takes the entire collection
of trials and orders to the corresponding collection. Conversely,
given equality after one movement of the names, pick a source trial
and a matching target trial. Do the same for an order at the root
and then match the children. The recorded positions give agreement
of the vertex maps on every boundary, and the proof in
Section~\ref{sec:bag-step} glues them to an isomorphism with the
required records. Thus expression transport gives the exact
restriction on $X$.

The number of states before listing orders is polynomial. Each
state and all its references cost at most $(s!)^{O(1)}$ times a
polynomial, since the incoming order and bag order each involve
at most $s$ positions. This factor is paid once in the length of
the acyclic description. Apply Lemma~\ref{lem:expression} in
each root trial, and use matched individualizations to recover the
full coset and count.
\end{proof}

The same construction applies to a $k$-flip on the treewidth side.
Transform this induced graph by Theorem~\ref{thm:recover}, retaining
the neighborhoods in $X$ on the original vertices. In the displayed
bound replace $w$ by $O((1+k+w)^3)$.

When the incidences at $X$ pass the test of
Section~\ref{sec:cut} at threshold $t$, we also obtain
$\cost{d+t+w}$ for treewidth and $\cost{d+t+k+w}$ for its
$k$-flip variant. Indeed, use Lemma~\ref{lem:refine} on $X$ at
threshold $\max(5,d)$ and apply Lemma~\ref{lem:reuse} to these
root trials with threshold $\max(5,d,t)$. Compare the components
by Lemma~\ref{lem:local-cost} with the added records. Each
component of a $k$-flip is itself a $k$-flip of an induced
subgraph of the original graph.

\section{Neighborhood covers for individual color pairs}\label{sec:pairs}

Consider a graph with fixed vertex colors. Two vertices can have similar
neighborhoods in one color class and quite different neighborhoods in
another. We allow a separate cover of the neighborhoods for each pair of
colors. The resulting partitions may cross. We give each part a name
and keep all these names in the shared action. Each vertex then records
all the parts to which it belongs.

The rooted comparison uses the operations of
Section~\ref{sec:larger}. Once the root choices are eliminated,
only the group on the shared names remains.
The inputs may have any number of explicitly given binary relations with fixed names.
Directions and loops are allowed. For each relation $R$ and each ordered
pair of color classes $C,D$, including $C=D$, write
\[
             M_{R,C,D}(x,y)=\mathbf{1}_{R}(x,y)
             \qquad (x\in C,\ y\in D).
\]
The colors can include any isomorphism-invariant coloring computed in
polynomial time.

\begin{theorem}\label{thm:pairs}
Let $b,d\ge 0$ and $k\ge 1$ be integers. Suppose that in at least one of
the two inputs, every matrix $M_{R,C,D}$ with $|C|,|D|>b$ satisfies the
following condition. Its rows can be covered by at most $k$ Hamming
balls of radius $d$, and so can its columns. The centers may be arbitrary
binary vectors, chosen independently for each cover.

For $H$ with orbits of size at most $u$, one can compute the
projected answer $P_H(A,B)$
of Definition~\ref{def:shared} in deterministic time $\cost{u+b+k+d}$,
including for abstract records. For ordinary isomorphism one can compute
the full isomorphism coset and its cardinality in time $\cost{b+k+d}$.
The algorithm needs neither the covers nor $b,k,d$ as input.
\end{theorem}

The construction uses the idea of switching a dense pair to its
complement, as in Babai and Luks~\cite[Proposition~4.5]{Pa-BL}.
For near-twin classes, Gajarsk\'y et al.~\cite[Corollary~5.3 and
\S5.2]{Pa-GHLOR} encode large pairs by a bit
and a sparse set of exceptions, and give individual names to the
vertices in small classes. We use a rectangular version of this
calculation separately in each matrix.

\subsection{A bit for each large rectangle}

A single bit can describe most entries of a large rectangle if
both its rows and its columns are close. We need the exceptions
to be sparse in both directions so that refinement can follow them.

\begin{lemma}\label{lem:pairs-majority}
Let $M$ be a binary matrix on $U\times V$, with $|U|,|V|>4s$ for
some $s\ge 0$. Suppose any two rows have Hamming distance at most $s$,
and likewise for columns. Let $\beta$ be one if more than half of
the entries are ones, and zero otherwise. Changing each entry $a$ to
$a+\beta$ in $\F_2$ leaves at most $3s$ ones in every row and column.
\end{lemma}

\begin{proof}
After the change, let $p_j$ be the fraction of ones in column $j$.
Their mean is at most $1/2$, and any two differ by at most $s/|U|$.
Thus $p_j\le 3/4$. The expected Hamming distance between two independent
uniform rows gives
\[
             \tfrac12\sum_{j\in V}p_j
              \ \le\ 2\sum_{j\in V}p_j(1-p_j)
              \ \le\ s .
\]
Some row has weight at most the mean $\sum_j p_j\le 2s$, and every
other row differs from it in at most $s$ positions. Transposition
gives the column bound.
\end{proof}

Set $s=4kd$. In a matrix with $|C|,|D|>b$, join two row indices if
their rows differ in at most $2d$ positions. Take connected components
as the row partition, and do the same for the columns. Test that each
partition has at most $k$ parts and that each part has Hamming diameter
at most $s$. These are polynomial-time tests. A cover as in
Theorem~\ref{thm:pairs} implies both bounds. Indeed apply Lemma~\ref{lem:row-clusters} with all indices as
centers and radius $d$. A family at pairwise distances greater
than $2d$ has at most one member per covering ball, so $m=k$
suffices. Each union $X_i$ is exactly its component.

Call a part large if its size exceeds $4s$. Give each large row part
one name and give each row index in the other parts its own name.
Do the same for columns. Use four separate sets of names per matrix,
distinguishing rows from columns and parts from individual indices.
There are at most $k$ names of parts and at most $4ks$ individual
names on each side.

For a large row part $U$ and a large column part $V$, record the bit
$\beta_M(U,V)$ of Lemma~\ref{lem:pairs-majority}. Define the residual
matrix by
\[
    M^*(x,y)=
    \begin{cases}
      M(x,y)+\beta_M(U,V) \pmod 2
         &\text{if } x\in U,\ y\in V \text{ for large } U,V,\\
      0  &\text{otherwise.}
    \end{cases}
\]
Restricting rows and columns to the rectangle only decreases their
distances. The lemma therefore bounds every row and column weight
of $M^*$ by $3ks$, summing over at most $k$ opposite parts.
For a matrix with a side of size at most $b$, give each index of
every such side its own name, leave any other side unnamed, and set
$M^*=0$. This treats arbitrary incidences at small color classes.

In each matrix record at a vertex the name assigned to its row or
the part containing its row, if present. Do the same for columns.
Record each name as a singleton set. At every row
index $x$ record also the set of individually named columns $y$ with
$M(x,y)=1$. At every column index record the corresponding set of
individually named rows. All fields are distinguished by matrix and
role. Thus a vertex can have names in many sets. Its own records
require every one of these names to move with it.

The residual matrices form relations $R^*$ on the original vertices.
Together with the fixed colors, the new records and the bit tables,
they determine all the original relations. For an individually named
endpoint use the record at the other endpoint. In every remaining
case add back the bit indexed by the two part names. All constructions
commute with isomorphisms, with the names carried by the induced
bijections.

\subsection{Comparing the residual components}

We first compare each connected component of the residual relations
under the full group on all the names. The same choice of name
permutation must then match the components and the stored bits.

\begin{proof}[Proof of Theorem~\ref{thm:pairs}]
Fix parameters for which both inputs pass the partition tests.
Reject unequal color multiplicities or unequal sizes of corresponding
name sets. Identify each target name set with the corresponding
source set by an arbitrary bijection, once for the whole comparison.
Use the group
\[
                    K=H\times\prod_S\Sym(S)
\]
where $S$ runs through the new name sets. The original records use the
$H$-coordinate. Impose all bit tables as strings on pairs of names by
Lemma~\ref{lem:operations}. Keep this constraint in $K$ until the
components have been matched.

Take connected components of the undirected union of the $R^*$,
including isolated vertices. Within each relation a vertex has
at most $3ks$ successors and at most $3ks$ predecessors of any
one color. Use Corollary~\ref{cor:connected-root} on each
component pair with the residual structure itself as auxiliary
structure, retaining all records under $K$. Match the components
under $K$ by Theorem~\ref{thm:product}, intersect with the
bit-table constraint and project to $H$. Indeed, the entries
satisfy~\eqref{eq:rectangle} by composition of component maps.
Every true map induces this matching. Conversely the witnesses
glue since all residual entries between components are zero.
The bit tables and the common name map restore the original
relations, including those between distinct components.

The orbits of $K$ have size at most $m=\max(5,u,b,k,4ks)$,
so $K\in\widehat\Gamma_m$. Each matrix contributes at most
$|C|+|D|$ names. All domains have polynomial size, and
$4ks=16k^2d$ gives cost $\cost{u+b+k+d}$.

For nonempty inputs of equal order $n$, try the triples with
$0\le b,d\le n$ and $1\le k\le n$ in increasing order of $b+k+d$.
Stop at the first triple passing the partition tests on either input.
If exactly one side passes, reject by invariance. If both pass,
the comparison just proved applies. A promised triple still gives
covers after capping all three parameters at $n$, since each matrix
has at most $n$ rows and columns. The search uses only polynomially
many partition tests and the chosen sum is no larger than the
promised one. Empty inputs and unequal orders are immediate.

For ordinary isomorphism take $H$ trivial. Impose extra matched point
colors only as constraints, retaining the structural partitions.
The recovery argument in Section~\ref{sec:shared} then gives the
full coset and count with the original bounds.
\end{proof}

\subsection{Consequences}

The next three applications supply covers without computing the
centers. In each, the external group has orbits of size at most $u$.

\begin{corollary}[Generalized color valence]\label{cor:pairs-valence}
If one graph has generalized color valence at most $c$, the time
bounds of Theorem~\ref{thm:pairs} are $\cost{u+c}$ with shared
records and $\cost{c}$ for ordinary isomorphism.
\end{corollary}

\begin{proof}
Schweitzer~\cite[\S7, Theorems~18 and~19]{Pa-Schweitzer} gives
polynomial-time algorithms for each fixed $c$. By the definition
of generalized color valence, after deleting color classes of size
at most $c$, each remaining vertex has at most $c$ neighbors or at
most $c$ nonneighbors in each remaining class. Thus the all-zero
and all-one vectors suffice as centers on both sides of each
remaining matrix. Take $b=c$, $k=2$ and $d=c+1$, allowing one
diagonal entry.
\end{proof}

\begin{corollary}[Low rank with sparse errors]\label{cor:pairs-rank}
Suppose that on one input each color-pair matrix of each relation
is the sum over $\F_2$ of a matrix of rank at most $r$ and a matrix
with at most $d$ ones in each row and column. The projected answer
can be computed in time
\[
             2^{O(r^2+\log^2(d+u))}N^{O(1)} .
\]
For ordinary isomorphism the full coset and count take time
$2^{O(r^2+\log^2 d)}N^{O(1)}$. The summands need not be given.
\end{corollary}

\begin{proof}
The first summand has at most $2^r$ distinct rows and at most $2^r$
distinct columns. They give the required centers with $b=0$.
\end{proof}

\begin{corollary}[First-order transductions]\label{cor:pairs-fo}
Fix a degree bound $\Delta$ and a first-order graph transduction
$\tau$ in the sense of~\cite[\S2]{Pa-GHLOR}. If at least one input
is an output of $\tau$ on a graph of maximum degree at most $\Delta$,
the full isomorphism coset and count can be computed in polynomial
time. With shared records the projected answer takes time $\cost{u}$.
The algorithm uses only the input graphs and any prescribed records
and action.
\end{corollary}

\begin{proof}
The transduction allows arbitrary interpretations of a fixed number
of unary predicates and a fixed number of copies, with predicates for
the copies and a relation identifying copies of the same vertex.
First-order formulas test a precondition, select the output vertices
and define adjacency.
By Gajarsk\'y et al.~\cite[Definition~4.3 and Theorem~6.4]{Pa-GHLOR},
there are constants $q,\ell$ depending only on $\Delta,\tau$ such
that in every output graph of order at least $q$ there is a set $S$ of at most
$q$ vertices with
\[
             \min_{w\in S}|N(v)\mathbin{\triangle}N(w)|\le \ell
             \qquad\text{for every vertex }v.
\]
For smaller graphs take all vertices as $S$.
The neighborhood vectors of the vertices in $S$ give row centers
for the adjacency matrix and, by symmetry, column centers as well.
Restricting to any color pair only decreases distances. Apply
Theorem~\ref{thm:pairs} with
$b=0$, $k=\max(1,q)$ and $d=\ell$.
\end{proof}

\section{Twin-width and homogeneous pair colors}\label{sec:homogeneous}

In their isomorphism algorithm for tournaments, Grohe and
Neuen~\cite[Lemmas~3.3 and~3.6]{Ho-GN} use the first contraction
across a partition to find pairs of vertices with similar neighborhoods.
We use this idea for undirected graphs.  We count how often each
column of the adjacency matrix witnesses a difference between two
such rows.  The most frequent witnesses give a sparse invariant
relation, even when each row has many similar rows.

Heinrich, Lichter, Pakhomenko and Ra{\ss}mann~\cite[Theorems~4.14
and~5.7]{HLPR} obtain a dimension bound for twin-width one and
a rank-width bound for graphs of twin-width at most two excluding
a fixed half-graph as a semi-induced subgraph. Our parameter here
uses the equivalence classes of a stable pair coloring.

We use the operations of Section~\ref{sec:larger} on a connected
auxiliary graph and Theorem~\ref{thm:product} to match blocks.

\subsection{The two parameters}

Twin-width supplies two vertices with similar neighborhoods.
The pair colors will let us propagate that local information
across the graph. We define both inputs on the underlying graph.

We use the partition description of twin-width
\cite[\S3]{Ho-BKTW} and the conventions of Grohe and
Neuen~\cite[\S\S 2.3--2.4]{Ho-GN} for contractions and pair refinement.
In this section $G$ is the underlying
simple graph on $V$, with $n=|V|$ and adjacency bit $e(x,y)$.
We ignore all fixed vertex colors and records when defining both parameters.

A \emph{contraction sequence} starts with the partition of $V$ into
singletons and merges two parts at a time until there is just one part.
At any stage two distinct parts $X,Y$ are \emph{red neighbors} if
$e$ is nonconstant on $X\times Y$.  The width is the maximum number
of red neighbors of a part at any stage.  The \emph{twin-width} of $G$
is the minimum width of a contraction sequence.

For two-dimensional Weisfeiler--Leman refinement ($2$-WL), give each
ordered pair $(x,y)$ the initial color recording equality and adjacency.
In round $i+1$ replace its color by the record
\[
  \left(\chi_i(x,y),\
     \{\!\{(\chi_i(x,z),\chi_i(z,y)):z\in V\}\!\}\right),
\]
where the second component is a multiset and $\chi_i$ denotes the
current coloring.  Rank the distinct records lexicographically in each
round, writing multisets as sorted lists.  Stop when the partition of
$V^2$ is unchanged.  This gives an isomorphism-invariant ordered palette
of stable colors $\chi$ in polynomial time, since each strict refinement
increases the number of colors and there are at most $n^2$.
Call $G$ \emph{$2$-WL-homogeneous} if the diagonal has one stable color.

Call a relation on $V$ a \emph{color relation} if it is a union of
stable colors.  A \emph{color equivalence} is a color relation that
is reflexive, symmetric and transitive.  It is proper if it differs
from $V^2$.  For $n\ge 2$ let $b(G)$ be the largest size of a class
of any proper color equivalence.  Equality is among the choices.
Thus $b(G)=1$ exactly when the pair coloring is primitive, meaning
that equality and $V^2$ are the only color equivalences.  For
$n\le 1$ set $b(G)=1$ and take the twin-width to be zero.

\begin{theorem}\label{thm:homogeneous}
Let $H$ act on the shared names with orbits of size at most $u$ in
Definition~\ref{def:shared}.  Suppose that at least one of the two
underlying graphs $G$ is $2$-WL-homogeneous, has twin-width at most $d$
and satisfies $b(G)\le b$.  Then $P_H(A,B)$ can be computed
deterministically in time $\cost{b+d+u}$, including for abstract
records.  For ordinary isomorphism the full coset and its cardinality
can be computed in time $\cost{b+d}$.  The algorithm needs neither
the bounds $b,d$ nor a contraction sequence as input.
\end{theorem}

We record three consequences of stability.  The color of $(x,y)$
determines the color of $(y,x)$, by induction on the rounds, reversing
both pairs and their order in each multiset entry.  It also determines,
for every two color relations $S,T$, the number of $z$ with
$(x,z)\in S$ and $(z,y)\in T$.  Thus color relations are closed under
Boolean operations, converse and relational product, hence also under
equivalence closure.  Finally, in a $2$-WL-homogeneous graph every
color relation has constant outdegree and constant indegree.  Indeed,
the multiset on $(x,x)$ determines both numbers at $x$.  The two
constants agree by counting ordered pairs.

\subsection{Finding a sparse relation}

We look for a connected relation of small degree. The other
possible output is a partition for which we can compare the
blocks separately and match them as an unordered list.

\begin{lemma}\label{lem:homogeneous-structure}
Let $G$ be $2$-WL-homogeneous on $n\ge 2$ vertices, of twin-width $d$,
and let $b=b(G)$.  A deterministic polynomial-time algorithm constructs
one of the following objects equivariantly under graph isomorphisms.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A connected graph on $V$ of maximum degree at most
      $2b+32b\max\{1,d\}\log_2 n$.
\item A partition of $V$ into blocks of common size at most $b$,
      with one common adjacency bit for all pairs in distinct blocks.
\end{enumerate}
\end{lemma}

\begin{proof}
Starting with equality, consider the stable colors in order.  For
each color, take the equivalence closure of its union with the
current relation and adopt the result if it is proper.  This gives a
maximal proper color equivalence $E$.  Indeed, a color skipped at any
stage would still give the universal relation if adjoined at the end.
In particular,
adding any symmetric color relation crossing the blocks to the cliques
on the blocks gives a connected graph.  Its component equivalence is
a color relation strictly containing $E$.

Write $C(v)$ for the block containing $v$.  The blocks all have the
same size $a\le b$ by regularity of $E$.  If there are just two
blocks, return the complete graph, of degree $2a-1$.  Otherwise, for
$C(v)\ne C(w)$ put
\[
 \begin{split}
 r(v,w)&=\bigl|\{z\notin C(v)\cup C(w):e(v,z)\ne e(w,z)\}\bigr|,\\
 q&=\max\bigl\{a,\ \min_{C(v)\ne C(w)} r(v,w)\bigr\}.
 \end{split}
\]
The color of $(v,w)$ determines $r(v,w)$, since the two colors
through $z$ give both block tests and both adjacency bits.

We have $q\le a\max\{1,d\}$.  To see this, take a width-$d$
contraction sequence and consider the first merge of parts in
different blocks.  Just before it every part is contained in one
block.  Choose $v,w$ in the two merging parts, one in each.
Each $z$ counted by $r(v,w)$ lies in a red neighbor of the new part.
There are at most $d$ such neighbors and each has size at most $a$.
This proves the bound using only the existence of the sequence.

\medskip\noindent
\emph{Positive differences.}
Let $R$ be the undirected graph of pairs in different blocks with
$1\le r(v,w)\le q$.  Suppose first that $R$ is nonempty and let $k$
be its common degree.  For $z\notin C(v)$ define
\[
 c(v,z)=\bigl|\{w\in R(v):z\notin C(w),\ e(v,z)\ne e(w,z)\}\bigr|,
\]
where $R(v)$ is the neighborhood in $R$.  Set $c(v,z)=0$ for
$z\in C(v)$.  These counts depend only on $\chi(v,z)$ by stability,
now using $w$ as the intermediate vertex.  Put $L=\max_{v,z}c(v,z)$.
We claim that
\[
 \sum_z c(v,z)=\sum_{w\in R(v)} r(v,w)\le kq,
 \qquad
 L\ge \frac{k}{16\log_2 n}.
\]
The first assertion counts the witnesses in two ways.  For the second,
mark each block independently with probability $1/2$.  Use the
unmarked vertices as rows of the adjacency matrix and the marked
vertices as columns.  Each edge of $R$ has a witness in a third block.
Fixing one such witness for each edge shows that the probability of
keeping both rows and distinguishing them on a marked column is at
least $1/8$.  The expected number of distinguished edges is therefore
at least $nk/16$.

For any marking, split the rows on a nonconstant marked column
and continue recursively within each side until all remaining
sets have identical rows on the marked columns.  At a split on
column $z$ with smaller side $S$, the number of edges of $R$ between
the two sides is at most
$\sum_{v\in S} c(v,z)\le L|S|$, since both endpoint blocks are
unmarked.  Each distinguished edge is separated at exactly one split.
The sum of the smaller sizes is at most $n\log_2 n$, since each
contributing row moves to a set at most half the previous size.
Thus $nk/16\le Ln\log_2 n$, proving the claim.

The color relation $c(v,z)=L$ is nonempty and crosses the blocks
since $L>0$.  Its outdegree is at most $kq/L\le 16q\log_2 n$, and
its indegree has the same bound.  Take its undirected edges together
with the cliques on the blocks.  This gives a connected graph of
degree at most $a-1+32q\log_2 n$.  The algorithm computes the counts
directly, so it makes no random choices.

\medskip\noindent
\emph{Zero differences.}
If $R$ is empty, the minimum in the definition of $q$ is zero.
Let $Z$ be the nonempty graph of pairs in different blocks with
$r(v,w)=0$.  If $Z$ is disconnected, its component equivalence is a
proper color relation, so its classes have size at most $b$.  Return
the union of the cliques on these classes and the cliques on the
blocks of $E$.  It is connected by maximality of $E$, and its degree
is at most $a+b-2$.

Suppose $Z$ is connected.  For a two-edge path $v,x,w$ of $Z$ with
$C(v)\ne C(w)$, the vertices $v,w$ agree outside the three blocks.
Thus $r(v,w)\le a\le q$, forcing $r(v,w)=0$ since $R$ is empty.
Consequently any shortest path of length at least two alternates
between two blocks, as each two-edge segment must have its endpoints
in the same block.  All vertices on this path agree outside the two
blocks.  If its endpoints are in different blocks they are therefore
adjacent in $Z$.  It follows that every pair in different blocks
is an edge of $Z$.

For any $z$, all vertices outside $C(z)$ now agree in their adjacency
to $z$.  For vertices in the same other block, compare each with
a vertex in a third block.  By symmetry the resulting bit at $z$
agrees with that at every vertex outside its block, hence is constant
on $V$.  Return the partition into the blocks of $E$.

All choices in the construction are determined by the ordered stable
colors and the graph.  Equivalence closures and all displayed counts
are computable in polynomial time.
\end{proof}

\subsection{Comparison with shared names}

The auxiliary graph controls the candidate vertex maps. We check
the original graph and the records together inside each candidate
coset.

\begin{proof}[Proof of Theorem~\ref{thm:homogeneous}]
Unequal orders give an empty answer.  For equal orders at most one,
check the unique vertex bijection, comparing any records directly in
$H$.  Otherwise, test homogeneity on both graphs.  If exactly one
passes, reject.  If neither passes, report that the procedure is
inapplicable.  When both pass, apply
Lemma~\ref{lem:homogeneous-structure} to both.  Reject different
output cases or unequal maximum degrees in case~(i).  In case~(ii)
require equal block sizes and equal bits between blocks.  All these
tests are invariant.  After they pass,
the bound on the degree or block size from the promised graph holds on
both sides.

In case~(i) apply Corollary~\ref{cor:connected-root} using
the invariant auxiliary graph, checking the original graph and
records. The degree bound $\Delta=O(b(1+d)\log n)$ gives the
claimed time since
\[
 \log^2(u+\Delta)
 =O\bigl(\log^2(u+b+d)+\log^2\log n\bigr)
\]
and $\log^2\log n=O(\log n)$.

In case~(ii) compare each block pair with all vertex bijections
by Lemma~\ref{lem:test-core}, using $\Sym(a)$ on a block of
size $a$ and $H$ on external names. Retain the projection to
$H$ and apply Theorem~\ref{thm:product} to the table of blocks.
The entries obey~\eqref{eq:rectangle} by composition. Every
isomorphism transports the partition, and block witnesses with
one common movement of the records glue by the common bit test.
The cost is $\cost{u+a}$.

These procedures use only the measured degrees and block sizes.
For ordinary isomorphism take $H$ trivial and use the recovery of
Section~\ref{sec:shared}, keeping the auxiliary construction
independent of the added colors.
\end{proof}

\begin{example}[Powers of cycles]
Let $p$ be an odd prime.  On $\mathbb Z/p\mathbb Z$ join distinct
vertices at circular distance at most $r$, where $1\le r<p/2$.
Translations give $2$-WL-homogeneity.  Each color equivalence has
equal class sizes dividing $p$, so $b(G)=1$.

The twin-width is at most ten.  Starting with singletons in cyclic
order, choose a starting point and in each round merge consecutive
pairs of parts in order, carrying a final unpaired part forward.
At the start of a round the parts have length $s$, a power of two,
except possibly a shorter last part.  During that round every part
has length between $s$ and $2s$ except possibly that last part.
For a part $X$ each red neighbor must meet one of the two translated
intervals $X-r$ and $X+r$.  Indeed, for disjoint parts $X,Y$ the
adjacency bit at $(x,y)$ tests whether $y-x$ belongs to the circular
interval $[-r,r]$.  Along consecutive steps in either coordinate of
$X\times Y$ it can change only if one endpoint has $y-x=\pm r$.
Each translated interval has length at most $2s$ and meets at most
five parts.  Apart from the first and last parts it meets and a
possible short part, each contributes at least $s$ vertices.
The theorem thus gives time $\cost{u}$ for these graphs with
shared records, with no cyclic order supplied.
\end{example}

\subsection{Combining the last two algorithms with the width bounds}

Use the same interface rule in Theorem~\ref{thm:mixed} for the
two preceding algorithms. On any component one may also minimize
the log cost in~\eqref{eq:local-cost} against $\log^2(b'+d+k)$
under the cover hypotheses of Theorem~\ref{thm:pairs}, or against
$\log^2(b'+d)$ under the homogeneity hypotheses of
Theorem~\ref{thm:homogeneous}, writing $b'$ for their local
parameter $b$. Both accept abstract records. Test homogeneity
before invoking the latter, and run the eligible comparisons
in parallel. The cover algorithm always terminates, since each
row and column can serve as its own center.

\section{Further questions}

The second part of Neuen's Question~6.2~\cite{NeuenSurvey}
asks for $n^{\operatorname{polylog} k}$ time on graphs of order
$n$. Theorem~\ref{thm:ordinary-rank} leaves this open.

The transfer theorem separates two possible improvements.
A faster algorithm for short matrix comparisons would reduce the
last term of~\eqref{eq:transfer}. A bound of $2^{O(k)}N^{O(1)}$
for graphs would also require reducing the $k\log k$ costs
elsewhere, including the treatment of the geometric names.
It would be useful to know whether individual names can be
handled within a single exponential budget without first paying
for a large part of their permutation group.

A second question is canonization with a fixed-parameter running
time. Intrinsic partitions alone do not provide this. For example,
the comparison algorithm selects a target object and tries
its possible sources. A canonization algorithm would have to
assign consistent names to the resulting alternatives.

\techpart{A}{Comparing many binary spaces}
\section{Permutation group operations}\label{sec:hall}

We first specify the external algorithms and the cost of using them.
Use $\widehat\Gamma_d$, $d\ge5$, as in Section~\ref{sec:product},
with the closure properties of Section~\ref{sec:larger}. We use
the polynomial operations of~\cite[Section~4, in particular
Proposition~4.17]{YCL}. Groups
may be quotients of permutation groups by specified normal
subgroups. Keep lifts on these covers, including kernel generators.
We use stabilizers and transporters of points, images, preimages,
chief series, normal closures, elementary sections in coordinates
and the decomposition of a minimal normal subgroup into simple
factors in a radical-free quotient. This convention excludes arbitrary
intersections. We use the bound on outer automorphism groups from
\cite[Lemma~4.20]{YCL} as an estimate. Section~\ref{sec:kernel}
explains how to avoid enumerating isomorphisms of simple factors
on a large permutation cover.
Representations of binary matrix groups on their vector domains
cost $2^{O(m)}$ in dimension $m$. For linear modules we use the
finite-field algebra algorithms of~\cite[Proposition~5.16]{YCL}.

In addition to the operations for $\widehat\Gamma_d$ in
Section~\ref{sec:product} we use affine point transport with
a permutation source. This asks for all elements
taking a specified point to another in an action by affine
transformations over a prime field. Only the linear part needs a
source. In the terminology of~\cite[Definition~7.14]{YCL}, one
starts with the conjugation action on an elementary abelian
section $E/R$ with $E,R$ normal in a permutation group. The degree
of this group is the source degree. The operations used below
include restriction to subgroups, passage to images through which
the action factors, subquotients, sums of copies and changes of
scalars. A source bounds the cost and need not be found.
For this use of~\cite[Proposition~7.40]{YCL} take ordinary transport
from their Theorem~24.11 and solve the short requests of their
Definition~4.23 by Corollary~24.12. The bounded wreath extensions
in the requests are still hatted with parameter polynomial in $d$.
The common time bound is $2^{O(\log^2 d)}N^{O(1)}$, where $N$
includes cover degrees, explicit domains, source degrees, written
data, $d$, and module characteristics by value.

\subsection{Finding a large abelian subgroup}\label{sec:jordan}
It suffices for the family action to be given as an image of a permutation group $L$ admitting a
faithful complex linear representation of dimension at most $h$. The representation need not be
computed. Collins's quantitative Jordan theorem~\cite{Collins} bounds the index of a normal
abelian subgroup of $L$ by $2^{O(h\log(2+h))}$. We give the algorithmic step as well.

Compute the Fitting group $F$ of $L$ as the intersection of the centralizers of all chief
factors of a chief series. For clarity, this intersection is nilpotent since successive
intersections with the chief series give a central series. Conversely the image of a nilpotent
normal subgroup at each chief factor centralizes that factor. Its intersection with the minimal
normal factor in the quotient is trivial or the full factor. In the former case the two normal
subgroups commute. In the latter the intersection with the center of the normal nilpotent image
is nontrivial, hence contains the whole minimal normal factor. Therefore $F$ contains every
nilpotent normal subgroup and has index at most the Jordan bound. These calculations are
deterministic polynomial permutation-group operations by \cite[Proposition~4.17]{YCL}. One may
take successive kernels of actions on the chief sections to form the intersection.

Inside $F$ start with $B=1$ normal and abelian. If $C_F(B)>B$, then $C_F(B)/B$ is a nontrivial
normal subgroup of the nilpotent quotient $F/B$. Take a minimal nontrivial normal subgroup of
$F/B$ contained in it by the same permutation operations. It is central of prime order. Adjoin
to $B$ a lift of its generator. The result remains abelian and normal in $F$. After at most
$\log |F|$ strict enlargements we have $C_F(B)=B$.

Restrict the faithful complex representation to $B$. Its at most $h$ distinct characters
separate $B$ by simultaneous diagonalization. Conjugation by $F$ permutes the characters since
$B\triangleleft F$. The kernel centralizes $B$, hence is $B$ itself. Thus $[F:B]\le h!$. The
image of $B$ in the desired family action is abelian of index at most $[L:B]\le 2^{O(h\log h)}$
for $h\ge2$. Its normality in the entire group is unnecessary.

\subsection{The Hall condition}

Consider faithful permutation groups $H$ with a normal abelian Hall subgroup $A$ for the primes
larger than $d$ and $H/A\in\widehat\Gamma_d$. This hypothesis is inherited by subgroups,
quotients and direct products, using intersections, images and products of the given normal
subgroups. The Hall subgroup is intrinsic. Compute it inside the Fitting group as above. For
every generator of that nilpotent group take the part of its order supported on primes above $d$
by powering, using the cycle orders. These parts generate the full product of the relevant Sylow
subgroups by nilpotence.

\begin{lemma}\label{lem:hall}
Under the Hall condition one can perform intersection, compatible-table comparison with explicit
row movement and affine point comparison with a permutation source, at cost
\begin{equation}\label{eq:groups-H}
                       2^{O(\log^2 d)} N^{O(1)} .
\end{equation}
\end{lemma}
These operations are on the given faithful groups, with any larger source used to justify the
module hypothesis. Initial coset shifts and whole preimages are retained.

\subsection{Intersections and compatible tables}

We use the following elementary rule. In a group $J$ with normal subgroup $B$ such that $J/B$ is
hatted, suppose the \emph{linear} part on a supplied affine space with a permutation source
factors through $J/B$. The translations by $B$ have image a subspace $L$ stable under $J$.
Compute it on generators. The affine action modulo $L$ now factors through the hatted quotient,
with inherited permutation source. Solve there by~\cite[Proposition~7.40]{YCL}. Adjust one
chosen lift and lifts of the stabilizer generators by the corresponding translations from $B$
and keep the whole translation kernel. These adjustments are always available by definition of
$L$, and use linear equations. The kernel is obtained one prime-field coordinate at a time by
permutation kernels in degree equal to the prime. This proves~\eqref{eq:groups-H} for this rule.

For intersection take the product of the two supplied cosets. Require equality of their two
entries modulo $A$ by hatted intersection with the diagonal, lifting to the whole preimage. Use
a descending $H$-normal series of $A$ with elementary factors, for example by prime-power
subgroups of its separate Sylow subgroups. At one stage on $A_-\ge A_+$ the candidate pairs
$(x,y)$ agree modulo $A_-$. They belong to the group with this property, acting affinely on
$A_-/A_+$ by
\[
                          [z]\longmapsto [xzy^{-1}].
\]
Agreement modulo $A_+$ is transport of zero to zero. The direction is given by conjugation by
the first coordinate, so comes from the permutation section and is trivial on the part in $A^2$.
Apply the elementary rule to the current subgroup and restore the shift. All factors together
impose equality. The number of steps is polynomial.

For a compatible table on a row set $I$ first suppose $A$ fixes all rows. Reject isolated rows
on either side and supply both same-side tables by composition. Use \cite[Lemmas~8.2--8.4]{YCL}
on the quotient chain up to $H/A$, using an elementary layer at a time. At $H/A$ use hatted
compatible tables. At each earlier step either the projected table fails somewhere, allowing one
descent, or \cite[Lemmas~10.2--10.3]{YCL} give the simultaneous correction equation modulo the
diagonal, with permutation source. No simplicity of the elementary layer is required in these
two lemmas. Its direction is acted on by row movement and conjugation on the layer. Both are
trivial on the surviving image of $A$. Apply the elementary rule, which works on the original
cover by taking preimages. If the equation fails somewhere this gives a proper necessary coset
or rejection. Otherwise apply the full-lifting part of Lemma 10.2. A proper restriction is
followed by a fresh search on the original group data with entries intersected with the
candidates and renormalized. The new large-prime Hall subgroup is the intersection with $A$, so
still fixes the rows. There are polynomially many searches and one continuing descent per layer.
This proves~\eqref{eq:groups-H} on fixed rows.

For general $I$ split into $H$-orbits, requiring simultaneous matches by intersection. On a
transitive orbit whose $A$-action is transitive, try all images of one row. Its stabilizer in
$A$ fixes every row because $A$ is abelian, and the preceding procedure applies after alignment.
In the remaining case use the $A$-orbits as blocks. For each cross pair compute the complete
transporter matching the entries in the first block to those in the second, with that block
movement. Align the pair by a representative and recurse within the block stabilizer on rows in
the source block. The entries thus obtained on block names are compatible by composition of
whole block matches. Since $A$ fixes the blocks, apply the fixed-row procedure there. At a
transitive split into $t>1$ blocks on $w$ rows the sum of child size squares is
$t^2(w/t)^2=w^2$. Orbit splits also respect this bound and the transitive abelian trials are
terminal. All covers and tables remain of polynomial size by compression and the depth is
polynomial. This proves~\eqref{eq:groups-H} with arbitrary row movement.

\subsection{An eigenvalue bound for permutation sources}

\begin{lemma}\label{lem:eigen}
On a module having a permutation source of degree $a$, every eigenvalue of any group element has
multiplicative order at most $a$. The element and the whole cyclic group it generates may have
larger order.
\end{lemma}
\begin{proof}

First consider a $p$-group $P$ acting faithfully on $a$ points and a permutation $s$ normalizing
it. We show the bound on every $s$-invariant elementary abelian section of $P$. The only use of
a section here is a quotient $B/C$ with $C\triangleleft B\le P$ and both $s$-invariant. Under
any $s$-invariant kernel $K\triangleleft P$ this section has a two-part filtration. The image of
$B\cap K$ gives the part coming from $K$, and the quotient by that image comes from $P/K$. Thus
it is enough to bound eigenvalues on these two parts separately.

Induct on $a$. The trivial $P$ case is empty. In the intransitive case filter first by the
kernels on unions of $P$-orbits forming one cycle under $s$. This reduces each constituent to
the image on such a union. Suppose there are $t$ orbits in the cycle, of size $b$. For $s^t$
filter by the kernels on the separate orbits. The eigenvalues of $s^t$ on the section now have
orders at most $b$ by induction on a permutation group of degree $b<a$, normalized by the
restriction of $s^t$. Each eigenvalue $\lambda$ of $s$ therefore has order at most $tb\le a$ by
taking the $t$-th power.

For transitive nontrivial $P$ take $Z$ to be the elements of order dividing $p$ in its center.
This is characteristic elementary abelian of order $p^r>1$ and semiregular since any central
element fixing a point fixes them all. The induced quotient on the $Z$-orbits uses fewer than
$a$ points. Its kernel $K$ centralizes the regular action of $Z$ on each orbit and acts by
translations there. It embeds as an $s$-module into
\[
                        \bigoplus_{O\in\Omega/Z} Z .
\]
Here $s$ permutes the orbits and applies its one conjugation action on $Z$ in every summand.
Every eigenvalue of this action on $Z$ has order at most $p^r-1$, by the degree of its minimal
polynomial over $\mathbb F_p$. On a cycle of $t$ summands the possible eigenvalues are products
of such eigenvalues and $t$-th roots of unity, by triangularizing the two tensor factors. This
requires no semisimplicity. Their orders are at most $t(p^r-1)\le a$. The kernel filtration
proves the claim on $P$.

Now let $E/R$ be an elementary abelian section normal in a permutation group of degree $a$, with
characteristic $p$, and let $s$ act there by conjugation. A Sylow $p$-subgroup $P$ of $E$ maps
onto $E/R$. By Sylow conjugacy one may multiply $s$ by an element of $E$ to normalize $P$. This
does not change conjugation on $E/R$ since that group is abelian. Apply the result above on
$P/(P\cap R)$. In~\cite[Definition~7.14]{YCL} the remaining operations are restrictions,
factoring through images, taking subquotients, sums of copies and changes of scalars. Each
preserves the bound. In particular restriction of scalars can add field-conjugate eigenvalues,
all of the same order. \end{proof}

\subsection{Affine comparison with a permutation source}

Let $H$ meet the Hall condition, and take an affine action on $V$ over $\mathbb F_p$ with a
source of degree $a$. We give the remaining operation of~\eqref{eq:groups-H}. Solve one simple
quotient of the linear module at a time by \cite[Lemma~7.3]{YCL}. This uses the quotient answer
to restrict to its stabilizer, translates by the matching representative and continues in the
discarded invariant subspace with adjusted offsets. There is one continuation and the dimension
decreases. The original source still applies. Thus assume $V$ simple. For trivial linear action
of $A$ use the elementary rule above.

Suppose $A$ acts nontrivially on $V$. Its Sylow $p$-subgroup acts trivially, by the nonzero
fixed space of a $p$-group and normality in $H$. Let $B$ be the product of the other Sylow
subgroups of $A$. Then $V^B=0$ by normality and simplicity. Averaging over $B$ gives an affine
fixed point and the linear fixed space shows it is unique. The point is fixed by all of $H$, by
normality again. Find it by equations on generators and change origin. The action is now linear.

Decompose $V$ into the isotypical summands of the abelian $p'$-group $B$. The summands are
permuted by $H$. They are computable by the matrix-algebra operations in
\cite[Proposition~5.16]{YCL}, since the algebra of $B$ is commutative semisimple. On each
summand $V_i$ the image of $A$ is a cyclic group of field scalars in the corresponding simple
algebra. Its order is at most $a$. Indeed a generator of that image has an eigenvalue of exactly
this order, to which Lemma~\ref{lem:eigen} applies.

Obtain a complement $H_0$ to $A$ in $H$ by the construction recalled below. It is hatted. Since
$A$ fixes the summands, the stabilizer of $i$ is $A(H_0)_i$. For a candidate pair of summands,
align the pair by an element of $H$ and pull the target vector back. Try each of the at most $a$
scalar images of $A$ on $V_i$, storing lifts by traversal. Within such a trial the remaining
comparison on $V_i$ is ordinary vector transport under $(H_0)_i$, by applying the inverse scalar
to the target. It is hatted affine transport with zero offset. Its source is inherited by
restriction and passage to the summand. Restore the chosen lifts and include the kernel of $A$
on $V_i$, found by traversal. Thus the whole transporter of the two individual values with their
summand movement is computed. All these entries form a compatible table under $H$. Use the
preceding table algorithm on this table to enforce one element for all the summands. These are
polynomially many calls to external algorithms, separate from the continuing simple quotients,
proving~\eqref{eq:groups-H}.

\proofpart{Constructing the complement}

For the elementary series above start with $J=H$, maintaining $JA=H$ and $J\cap A=A_-$. Write
$X=A_-/A_+$ and use conjugation on $X$. There is a crossed homomorphism
\[
       f(gh)= f(g)+g f(h),\qquad f(z)=[z]\quad(z\in A_-).
\]
Indeed write $P=H/A$ and take any section $s:P\to J$ of the quotient map. Use the average over
$v\in P$ of $[g s(v)s(\bar g v)^{-1}]$, which is defined as $|P|$ is prime to the characteristic
of $X$. Multiplication of these terms, conjugating the second by the first group element and
permuting the variable of summation, gives the crossed law.

Compute such a map by linear equations on a stabilizer chain. Use every transversal element and
its inverse from all levels as generators, with identity transversal at the fixed point. Give
them unknown values, impose the inverse rule and value zero at the identity, and evaluate a
normal form by the crossed law. At level $j$ impose this rule for the product of a generator
from level $j$ or deeper with a level-$j$ transversal, using the normal form of the result.
These equations suffice by induction upwards from the trivial stabilizer. Indeed write $g t=t'
h$ with $t,t'$ level-$j$ transversals and $h$ in the next stabilizer. For $g$ applied to a
normal form $t v$ the equation for $gt$ and the inductive rule for $hv$ prove the rule on all
forms. Include the required values on the normal forms of generators of $A_-$. This is a
polynomial system of linear equations, with a solution by the averaging argument.

Multiply each generator $g$ of $J$ on the left by a lift of $-f(g)$ in $A_-$ and adjoin
generators of $A_+$. The generated group lies in the zero subgroup of $f$, maps onto $P$, and
intersects $A$ exactly in $A_+$. Use this group for the next $J$, compressing generators. At the
end it is $H_0$. No iteration over the elements of $P$ is required.

\section{Geometric comparison}\label{sec:real}

\subsection{Groups on points and on blocks}

If a permutation group acts by isometries of a finite set of distinct points of dimension at
most $k$, $k\ge 2$, it embeds in $\GL_k(\mathbb C)$ by centering. Every nonabelian simple
section $T$ of such a group has
\begin{equation}\label{eq:geometry-G}
                              \mu(T)\le k^{O(1)},
\end{equation}
where $\mu$ denotes least faithful permutation degree.

Indeed take a finite subgroup $H$ surjecting to $T$, minimal among the subgroups doing so. Its
faithful linear representation gives a nontrivial projective representation of degree at most
$k$, $k\ge 2$, since a scalar group cannot surject onto $T$. By Feit--Tits in the formulation of
Harper and Liebeck~\cite[p.~1]{HL} either $T$ has a nontrivial complex projective representation
of degree at most $k$ or $T$ embeds in $\operatorname{Sp}_{2a}(2)$ with $2^a\le k$. The latter
gives permutation degree at most $k^2$ by the binary vector action.

In the former case conjugation on matrices gives a faithful ordinary linear representation of
degree at most $k^2$. For $T=A_m$ use the elementary abelian group of rank $\lfloor m/3\rfloor$
generated by disjoint three-cycles. A faithful complex representation needs that many dimensions
by simultaneous diagonalization, so $m=O(k^2)$. Sporadic groups cost an absolute constant. For
groups of Lie type of bounded rank the Landazuri--Seitz bounds as used in~\cite[Section~5]{BGGT}
imply $|T|\le k^{O(1)}$. This includes the exceptional families. We use the classification of
finite simple groups here.

For unbounded classical rank use~\cite[Lemma~21.3]{YCL}, whose character argument works in
characteristic zero as well. In a classical model of dimension $h$ over size $Q$ it gives $h\log
Q=O(\log k)$. Indeed the first-row subgroup in a large special linear section on an isotropic
subspace has order at least $Q^{h/8}$ and all its nonzero complex characters form a single
normalizer orbit. Faithfulness forces all these characters to occur. In type A one uses the
group on the natural space directly. The projective point action of the model has degree at most
$Q^h$, proving~\eqref{eq:geometry-G}.

Take $d=k^C$ for a sufficiently large absolute constant $C$.
By Feit and Thompson~\cite[Theorem~1]{FT}, for $p>2k+1$
every Sylow $p$-subgroup of a finite complex linear group of
degree at most $k$ is normal abelian. Thus the group on our points
satisfies the Hall condition. Even for $k^{O(1)}$ dimensions we
obtain a polynomial threshold.

We also need a group $J$ on an invariant partition into point
blocks. Suppose its image $P$ on the blocks and the image $L_i$
of each block stabilizer on that block satisfy the Hall condition.
The large-prime part of $P$ can move blocks, so we impose no such
condition on $J$. We claim that internal intersection and strings
on points or ordered pairs have cost~\eqref{eq:groups-H}.

Use the permutation case of Section~\ref{sec:kernel}, with no
auxiliary matrix homomorphism. Its local groups lie in a product
of $P$ with at most two $L_i$, so Lemma~\ref{lem:hall} supplies
all operations there, including affine comparison. This gives
intersection and compatible tables moving through $P$ with
entries that can be rebuilt under restriction.
For ordered pair colors take
ordered pairs of blocks as rows. Each entry requires the prescribed block movement and
comparison of the colors in the corresponding rectangle. Align the block pair by a transporter.
In the stabilizer the rectangle action factors through the product of the two individual block
groups, or just one for a repeated block. Compare the rectangle by Lemma~\ref{lem:hall} with the
full preimage. These entries are compatible by composition of actual rectangle comparisons. They
can be rebuilt in the same manner for any restricted group. A single block per row works for
point colors. This proves the assertion. During this computation the hypotheses persist since
all further groups on the same blocks are subgroups of the original ones.

\paragraph{Sparse data on geometric groups.}\label{par:sparse-real}
For a single geometric group we can also transport a sparse
multiset of arbitrary tagged keys. Compute a subgroup $D$
as in Section~\ref{sec:jordan} and try the cosets of $D$.
Within each trial work orbit by orbit on the occupied keys.
Choose one source key and try its occupied target images. A
nonempty individual transporter in $D$ is a coset of a subgroup
fixing the entire orbit since $D$ is abelian. Test its
representative on the whole occupied orbit, retain all successful
cosets by taking differences of representatives, then intersect
over orbits. Such orbits need only be found on the listed keys,
by testing each pair. The individual tests use Lemma~\ref{lem:hall}
on given transporter entries. This works also for joint actions
on several systems of points when the sum of their dimensions is
at most $k$, by passage to the direct sum representation.

\subsection{Successive spheres}

For rational coordinates Arvind and Rattan~\cite{AR} decide
point set congruence in time $k^{O(k)}N^{O(1)}$.
Our spectral projections can be irrational. We work directly
with distance comparisons and allow colors on ordered pairs.

\begin{proposition}\label{prop:real}
Given two finite sets of distinct points of real Euclidean dimension at most $k$, find the
entire coset of distance-preserving bijections, or prove emptiness, in deterministic time
\begin{equation}\label{eq:geometry-S}
                         \boxed{2^{O(k\log k)}N^{O(1)}} .
\end{equation}
Arbitrary fixed vertex colors and additional ordered pair colors are allowed. The algorithm
needs only a common coding of all distance equalities and comparisons, with $N$ the written
input length. No coordinates or ground field are required. The dimension promise is used for the bound.
\end{proposition}

The algorithm has a second input format for recursive calls. The points are partitioned into $m$
nonempty blocks. On every pair of blocks, including within each input, a given coset or empty
set specifies the allowed maps between them. The maps preserve distances on their blocks and
form a groupoid, meaning identities, inverses and composition are respected. We want all point
bijections transporting the block system by allowed maps and preserving every distance and color
of the full configuration. In the first call use singleton blocks. Repeated points from a
projected graph are represented by a single point with multiplicity or with links retained
separately for later comparison.

The key is to organize the recursive calls on \emph{blocks}. Points inside one block can be
arbitrarily close and there can be very many of them. The number of branches involving these
points is paid by disjoint subsets of the original points, even when their number dwarfs the
number of blocks.

\emph{Spheres.} In a recursive call all points lie on one sphere of positive radius. Upon
translating its center to zero and normalizing the radius to one, suppose the inner products
between points of \emph{different blocks} are at most $c$, where $0\le c\le1/2$. Then
\begin{equation}\label{eq:geometry-S1}
                          \log(2+m)=O(kc+\log k).
\end{equation}
Indeed take one point per block. In any spherical cap $u\cdot x\ge\sqrt c$ the projections on
$u^\perp$ have pairwise nonpositive inner products. There can be at most one zero projection.
For $r$ unit vectors with pairwise nonpositive inner products their Gram matrix $G$ satisfies
$\operatorname{tr}G^2\le2r$, because the square of a nonpositive entry is at most its negative,
and the sum of all entries is nonnegative. Hence $r\le2k$ by the trace-rank bound.

For $k\ge3$ a random unit vector in $\mathbb R^k$ has first coordinate density proportional to
$(1-t^2)^{(k-3)/2}$ on $[-1,1]$, by slicing the sphere. Its normalizing coefficient is at least
$1/2$. Integrate from $\sqrt c$ to $\sqrt c+1/(4k)$. On this interval $t^2\le c+1/k$ and is
bounded away from one, so the probability is at least $\exp(-O(kc))/O(k)$. Averaging cap sizes
proves~\eqref{eq:geometry-S1}. Embed smaller dimensions in $\mathbb R^{\max(k,3)}$ if necessary.
At $c=0$ the trace bound on the original points gives $m\le2k$ directly.

\subsection{Within one call}

Use a hierarchy of contacts with the input blocks as leaves. Between blocks take the minimum
distance of their points. Form connected components at increasing distance thresholds. An
internal node at threshold $\delta>0$ has children separated from one another by distances at
least $\delta$. Their graph of contacts at distance exactly $\delta$ is connected. The
construction is intrinsic for maps preserving the original blocks and all distances. The
one-call hierarchy has at most $2m-1$ nodes per input. It need not use the sphere centers.

Compute the isomorphism cosets for all pairs of nodes, including self-pairs, in increasing order
of size. Require equality of heights and numbers of children. Leaves use the input entries,
enforcing any further point and pair colors by string comparison. If a node has at most $d$
children, permit all permutations matching child types, with independent lifts by the child
cosets. This is a union of wreath product actions over the types, with nonempty cross maps
described by a representative. Impose every distance and color by string comparison. This
handles that pair exactly with no further recursion. A mismatch of child-type counts means
rejection for the pair.

At more than $d$ children, distinguish a first source child arbitrarily and try every target
image. Start with that pair's stored maps. Grow the known union $U$ by successive layers of
children contacting it, with $U'$ the corresponding target union. Maintain all isometries of the
current unions respecting the prescribed data, the first children and the layers. In particular
these maps act as genuine isometries on the points of $U$. The following three steps explain one
enlargement of this coset.

\subsection{Profiles of the new children}

Let $C$ be a child in the new layer. For $y\in C$ let
\[
                         r_y=(\operatorname{dist}(x,y))_{x\in U}.
\]
The profile of $C$ consists of its previously computed child type and the multiset of the words
$r_y$ for all its points. Names for equal distances are the same in both inputs. Match the
multiset of profiles by the current maps on $U$.

For an implementation, first match the set of occupied words. Individual word comparisons are
string comparisons on $U$. Compare their multiset, with each distinct word taken once, by the
abelian subgroup algorithm above. Now the known maps act explicitly on the occupied words. Match
the multiset of profiles as tagged multiplicity functions on this set using the same two
operations. All domains have polynomial size. The resulting group on $U$ acts on the set of
distinct profiles and preserves their multiplicities.

For a profile $\phi$, write $I_\phi$ for the children of that profile. For every candidate pair
$\phi,\psi$ of source and target profiles, restrict the old coset to the maps carrying $\phi$ to
$\psi$. Skip an empty restriction. Our next objective is a \emph{single coset on all the points of}
\[
                    U\ \cup\ \bigcup_{C\in I_\phi} C
             \quad\text{to}\quad
                    U'\ \cup\ \bigcup_{C'\in I_\psi} C' .
\]
It must extend these old maps, match the indicated child sets by their stored maps, and preserve
the full data on the enlarged unions. For at most $d$ children use the small permutation rule
from the contact hierarchy. Otherwise use the slice step.

\subsection{The recursive call for one profile}

Choose one word $v$ in $\phi$ which contains the value $\delta$, possible since each child
contacts $U$. For any target word $v'$ in $\psi$ reachable by the old restricted maps, further
restrict to $v\mapsto v'$ by a point transporter. Each child in $I_\phi$ has a nonempty slice
\[
                  C_v=\{y\in C:r_y=v\},
\]
and each target child has the analogous slice. Make a recursive input on just these slices, with
\emph{one block per slice}. For any two of the blocks use all previously stored child maps which
take the first slice onto the second, restricted to those slices. This works also for same-input
pairs. The entries are obtained by subset transport in the child group followed by projection,
and form a groupoid by composition of extensions. A child group is geometric, so the charge is
within~\eqref{eq:geometry-S}. Keep the original distances and colors on the points of the
slices. The new input needs no coordinates for the sphere.

Use the returned coset just for its induced action on the children via their nonempty slices. A
true map certainly induces this action. Extend the returned child permutations by independent
full stored child maps. The action on children is a quotient of a group of isometries of a point
set. Use the block algorithm above, taking $U$ as one additional fixed block. The top on the
children is geometric up to a quotient, and the action inside each child preserves its
distances. Concretely, lift a representative and generators by arbitrary compatible child maps
and add generators on the individual children. Take the product with the restricted old coset on
$U$ and impose all distances and colors on the enlarged unions by string comparison. This
enforces the full condition, including correspondence with every old point. It also forces the
slices to be carried to each other, since the maps on $U$ take $v$ to $v'$.

Combine over all $v'$ \emph{at this stage}. This returns precisely the isomorphism coset
requested in the profile step. In one direction the distance checks certify every retained map.
In the other direction every requested map carries $v$ to one of the tested words and its maps
on the slices are witnesses in that recursive call. In particular the requested set after union
no longer mentions a choice of $v$. It is a coset by composition around an inverse, so
generators and differences of representatives suffice to describe it. This reasoning does not
require the choice of $v$ to respect any symmetry.

\subsection{Combining all profiles without multiplying the choices}

Project the pair answer of the profile step onto $U$. This gives a compatible table on the
explicit profile action of the old coset. Indeed, maps on $U\cup\bigcup I_\phi$ and the
corresponding enlarged unions compose around any inverse when the two intervening profiles
agree, and all old maps live on the same $U,U'$ sets. Restriction to $U$ commutes with
composition. Use a single compatible-table comparison to obtain the old maps admitting
extensions for every profile.

To lift this answer, it suffices to find a compatible extension at each profile for each
generator and cross representative. For the representative just restrict each table witness on
the full enlarged union to the specified old point images, by permutation group operations. For
generators one can first transport target coordinates back by the assembled representative of
these local witnesses, then use the corresponding source entries. Indeed in these coordinates
each local witness coset contains the reference map whenever the profile is fixed, and
restricting to any surviving old generator gives a nonempty entry. Include also the independent
kernels fixing all old points in each fixed-profile answer. This describes exactly all lifts
satisfying the separate profile conditions, because different profiles have disjoint new points.

Projection to the old maps has kernel the product of those fixed-profile groups on the new
points. They are subgroups of isometry groups. Use the profile blocks and the fixed block $U$.
Each profile stabilizer acts by isometries on its new points, and the top acts through the old
group. Impose all remaining inter-profile distances and colors by a final string comparison.
This proves the claimed invariant in the contact hierarchy for the next layer.

Finish all layers, take the union over images of the first child, and compress the resulting
exact coset as in the slice step. This proves correctness by induction on the recursive calls
and on hierarchy size within a call. At no point does a current choice of child image cause a
new computation of a lower node of the \emph{same} hierarchy.

\subsection{Progress on the sphere}

The first recursive input lies on a sphere about any $x\in U$ at which $v$ takes the value
$\delta$. Its radius is $\delta$. Points of different slices come from different children, so
their mutual distances are at least $\delta$. Their normalized inner products are at most $1/2$.
The same holds on the other input. The first call need have no sphere promise.

Now take a call on a sphere with normalized cross-block dot products at most $c\le1/2$. Suppose
a merge of height $\delta$ requires recursion and the sphere radius is $R$. Write
\[
                          a=1-\delta^2/(2R^2).
\]
Different children of the merge contain points from different input blocks, so $a\le c$. If
$a\le0$, taking representatives in each child yields at most $2k$ children by the spherical
bound. Thus $a>0$ whenever the slice step is used.

Translate and normalize to the unit sphere. Selecting any contact coordinate $x$ of $v$, every
point $y$ in every slice satisfies $\langle x,y\rangle=a$. They lie on a sphere centered at $a
x$ of radius $\sqrt{1-a^2}$. Upon normalizing to that new sphere the cross-block bound becomes
\[
           \frac{\langle y,z\rangle-a^2}{1-a^2}
                      \le\frac{a}{1+a}\le\frac c{1+c}.
\]
This takes place in a subspace of dimension at most one less. Distinctness and all original
distance comparisons are unchanged. Only the proof needs a choice of $x$ or a center. At
recursive depth $j\ge1$ the bound is at most $1/(j+1)$. No branch goes farther than $k+1$
levels, also by dimension. Therefore~\eqref{eq:geometry-S1} gives
\begin{equation}\label{eq:geometry-S2}
             \sum_{\text{one path}}\log(2+m)
                     =O(\log(2+N)+k\log k).
\end{equation}

\subsection{Charging the point multiplicities}

There are polynomially many in $m$ node pairs, first-child trials, layers and profile pairs
within one call, including comparisons internal to each input. A factor polynomial in the
\emph{number of points} per depth would be a problem. The only other index of continuing calls
is $v'$ in the slice step. For a fixed profile pair and chosen $v$, each reached $v'$ has the
same multiplicity per child, and the number of children of the profiles agrees. The different
target slice unions are disjoint. Hence the sum of the \emph{combined sizes of both sides} of
these recursive inputs is at most twice the total number of points at this call, including when
a pair from one side is used. This is why the old maps must align the profiles first.

Count the tree of calls with weight the number of input points, both sides together. At any one
call the sum of child weights is at most $(2+m)^{O(1)}$ times the parent weight.
By~\eqref{eq:geometry-S2}, summing over recursive levels gives a total of $2^{O(k\log
k)}N^{O(1)}$ by multiplying the level bounds, or by charging each leaf the product along its
path. Every direct operation on a call has cost at most this same bound using the
\emph{original} $N$ and the compressed generators. All continuing inputs use subsets of the
original points and their labels, with a polynomial number of block-map cosets on these points.
There is no growth in representation depth. Multiplication of these two bounds
preserves~\eqref{eq:geometry-S}.

\section{Sparse lists with many slots}\label{sec:projection}

Write $G$ for the ambient group in Theorem~\ref{thm:slots},
$r=O(k)$ for the maximum slot dimension rounded up to at least
two and $L$ for the full input length. Use two kinds of coordinates.
The arrow at a slot records its target name and the linear map to
that target. A fixed block is one coordinate whose arrow is the
whole permutation on that block. Both the slot movement and all
fixed-block permutations are included in $T$. We first reduce the
problem to three operations, with all binary dimensions $O(k)$.
\begin{enumerate}
\item Comparison of a sparse list for one binary matrix, at cost
$2^{\ut(O(k))}L^{O(1)}$.
\item Internal intersection on $G$ and its square.
\item Matching a compatible table on a subgroup of $G$ or its
square when the row action factors through all name movements
and a given homomorphism to a binary matrix group of dimension
at most $2r$.
\end{enumerate}
Section~\ref{sec:kernel} reduces the last two operations to local
ones. All calls are on the current coset or are followed by
intersection with it. Temporary products treat the two copies as
separately named families.

\subsection{The projection invariant}

Use one tag and multiplicity class at a time, keeping the entire answer by intersection. Thus
the keys are distinct cosets of the form $xB$, with a common subgroup. We give the invariant for
all recursive calls.

The right subgroup $B\le G$ preserves the active coordinate set $A$ and the shared set $C$, disjoint.
A key represented by $x$ is the set of all restrictions of the maps in $xB$ to the arrows
\emph{with sources} in $A\cup C$. The slot image itself is part of each arrow. All keys on
either side have the same restriction on $C$ on that side. The initial sets are all coordinates active
and no shared coordinates. The allowed left group $H$ is an arbitrary subgroup of $G$. A key may carry
a decoration given by a rigid tag and one coset in $H$, compared by the same left element as the
key. Initially such decorations are unnecessary.

The subgroup stabilizing the base restriction on $U=A\cup C$ is $B G_{(U)}$, where the
parentheses fix every arrow on $U$. This is a subgroup since $B$ normalizes the arrow kernel.
The latter is the kernel on the corresponding union of blocks and vector domains with slot markers, inside
its setwise stabilizer, and can be found by successive point stabilizers. Therefore a fixed pair
of restricted keys gives one transporter coset in $G$. Intersect it with the allowed left group
and any fixed pair condition on the decorations by internal intersection. Empty and one-key
comparisons are immediate.

\proofpart{Projection to invariant sets}

For a proper partition $A=A_1\sqcup A_2$ into $B$-invariant sets group the keys by equality of
the restriction to $A_1\cup C$. These groups of keys will be called bundles. For every
equal-size cross pair of bundles compare the original decorated keys by recursion with $A_2$
active and $A_1\cup C$ shared, keeping $H$. Reject unequal distributions of bundle sizes.
Nonempty pair comparisons obey the rectangular law since matches compose and invert. Reject
isolates. Then all bundle comparisons are represented by one tag and one coset in $H$ per
bundle, by Lemma~\ref{lem:rect}.

Compare the \emph{distinct projected keys} on $A_1\cup C$ recursively, carrying this bundle
coset and tag as their new decoration. This final call is in the same format as the initial one.
Its answer is exact because a left element carries each entire bundle precisely when it meets
the attached comparison and the projected-key match. A single bundle only needs its cross
comparison. With all singleton bundles one may instead attach the original key comparison and
decoration to the projected key using the same rectangular construction on all cross pairs.

Passing the decorations downward is essential. Comparing the projected keys bare and then
imposing a table at this stage could require arbitrarily many matrix coordinates in the movement
of that table.

\proofpart{Decreasing the right subgroup}

For $B'\le B$ of index $z$, expand each key into its distinct restrictions of the cosets of $B'$
in that key, copying the decoration. Let $t\le z$ be the number of restricted pieces per key,
and $v\le t$ the corresponding projected index on $C$. These indices are independent of the
representative. Indeed the full right restriction groups on $A\cup C$ project homomorphically to
the restriction groups on $C$, with their respective subgroups for $B'$. Each of the $v$ new
shared restrictions occurs $t/v$ times above each old key on each side.

Fix one such shared restriction at the source, try all $v$ target counterparts, and in each
trial keep only the pieces above those chosen restrictions. Any old match survives one trial.
Conversely any piece recovers its parent by the same right expansion to $B$. Distinct old keys
have disjoint sets of pieces and every old key is represented. A trial match therefore gives an
old match including all decorations. Combine successful cosets by adjoining differences of
representatives to the stabilizer generators. This is exact because their union is the old transporter.

\subsection{Paying for one path}

Write $q=2^{O(k\log k)}$. First suppose the leaves are the names.
At $v$ let $b_v,Q_v$ denote the number of children and the
permutation group used for its cost in Theorem~\ref{thm:slots}.
First split into the slot families and the individual fixed
blocks. The latter already have one coordinate each. In one family start at its root. Maintain
the active set as all leaves of a current subtree or the union below a current invariant subset
of its children. The present right subgroup preserves its current node. To pay $\log|Q_v|$ fix
all children by going to the kernel and splitting. To pay $O(b_v)$ take the stabilizer of a
chosen half of the children at index at most $2^{b_v}$ and split along that half. Continue with
halves of the active subset until only one child remains. The log of these indices sums to
$O(b_v)$ by geometric decrease. For the abelian rule let $D_v\le Q_v$ be the supplied abelian
subgroup. First restrict to its preimage at index at most $[Q_v:D_v]$ and split into its orbits
of children. Within one transitive orbit of size $v_0$, fixing any one child fixes the whole orbit
at index $v_0$. This last index needs no charge. The subtrees of children in this orbit have equal
numbers of leaves, so along a path the product of those $v_0$ is at most the initial number of
leaves. Rigid splits simply separate the children. One may always pass over a unary node.

In any present right subgroup calculation, lift its map on this family to the group on the
auxiliary tree by taking the fiber product over the action on the distinct names. At the outset
use all lifts. Each restriction from a tree step is performed in the lifted permutation group
and projected back. Projection can only decrease the index. Retain the restricted lift for
subsequent steps on that path. If an additional right subgroup restriction is supplied, take the
full preimage in the current lift. This just lifts each new generator and adjoins generators for
the kernel, since the current lift maps onto the current right subgroup. Forming the initial
fiber product works identically by lifting each right generator in the auxiliary action and
adjoining the kernel acting trivially on the names. Transversals can be projected and duplicate
cosets discarded by ordinary permutation operations. The prescribed tree steps use orbits,
balanced set stabilizers and preimages of local abelian subgroups. The latter can also be taken
by orbit enumeration on the cosets of the prescribed local subgroup, paying its local index.
These are the only uses of the lift. The group operations requiring the Hall condition use the
actual projected actions.

Maintain a current invariant set of active names covered by the active index leaves. When a tree
step splits the index leaves into invariant parts, take their images on names intersected with
the current active set. Order the parts arbitrarily for this calculation, assigning each active
name to the first image containing it. These disjoint sets of names are invariant under the
projected subgroup, so the projection recursion on names can use them. A continuation within one
set has the corresponding subtree or collection of child subtrees as its covering set. An
individual index leaf covers at most one name. Ignore empty sets and allow steps that only
narrow a covering set. The uncharged product of geometric orbit sizes is still bounded by the
initial number of \emph{index} leaves, which is polynomial in the given data. Thus the sum of
the charged log indices is $O(k\log k)$ and the uncharged indices add $O(\log L)$, as in the
case of a bijection. The same proof applies to the bounded sparse comparisons with no matrix arrows.

\subsection{A single coordinate with arbitrary decorations}

For $A=\{i\}$ align the common $C$-restrictions by intersection,
pulling back the target and retaining the stabilizer. If $i$ is a
slot, group the keys by its target name. This is a single name per
key since $B$ fixes $i$. Use all possible names as rows, including
those with empty groups of keys. The allowed group moves these
rows through $T$. Compute the individual row transporters below,
requiring the indicated movement. These entries satisfy the
rectangle law by composition of witnesses, so operation 3 with
$a=0$ suffices. For a fixed block use just one row.

For two empty rows require only their movement. When just one row is empty, set this entry to empty. Otherwise, align the two target names
by an allowed left element and normalize the common data by the
inverse of a representative of one source key. Conjugate the acting
group by this inverse, translating all decoration constraints
accordingly. All representatives now preserve $C$ and fix the
coordinate $i$ as a set. Their common projection on $C$ is that
of $B$. The same holds for the allowed left group in the sense
that its projection is contained in the projection of $B$.

Apply Lemma~\ref{lem:fiber} on the stabilizer of these sets with
the restriction to $C$ and the single arrow at $i$. As in
Section~\ref{sec:product}, compare bare keys and then match
decorations under the resulting explicit movement. The two
cases differ only in the image of~\eqref{eq:fiber}.
\begin{itemize}
\item For a slot of dimension $r_i$, use operation 1 on the pair of
matrix arrows in dimension $2r_i$. To obtain individual
transporters take the translates of the base stabilizer in
Lemma~\ref{lem:fiber} and intersect with the actual image by
\cite[Theorem~7.3]{QZ}. Movement of the occupied keys factors
through these two arrows, so use operation 3 with $a=2r_i$.
\item For a fixed block, compare the bare keys on at most $2u$
letters by Theorem~\ref{list:theorem}, including restriction to
the actual image. Both permutations are already in the two copies
of $T$, so use operation 3 with $a=0$.
\end{itemize}
In both cases the lifted group is a subgroup of $G^2$. Pull the
decorations back on its first coordinate and intersect with
the prescribed movement using operation 2. Project the full
answer to the first coordinate and undo the normalizations.
This retains arbitrary dependence between the movement at $i$
and constraints on the other coordinates.

\subsection{Counting the comparisons}

Let $M$ be the number of distinct keys on one side at a call. At a projection let $b_j$ count
its bundles of size $j$ on each side and $b=\sum b_j$. If the distributions differ reject. For $1<b<M$,
\begin{equation}\label{eq:projection-P}
                     b^3+\sum_j b_j^2j^3\le M^3 .
\end{equation}
Indeed for bundle sizes $s_i$ the sum on the left is at most
$\sum_{i,l}\min(s_i,s_l)^3\le M\sum_i s_i^2$ before adding $b^3$.
The difference from $M^3$ is at least
\[
 M\sum_{i\ne l}s_i s_l\ge(b+1)(b-1)(b+2)\ge b^3.
\]
Use one unit per bundle and one extra unit. For $b=1$ or $b=M$
use the shortcuts above. Only cross pairs require recursion.

Right subgroup refinement costs $v(Mt/v)^3\le z^3 M^3$ in this measure. On every path the
product of those indices is at most $q$ times the maximum number of index leaves in one family,
by the path bound. The depth is polynomial in the size of the presentation, since projections
decrease the active size and the right subgroup chains have polynomial length, including any
steps on a cover. Thus the number of nodes is $q^{O(1)}L^{O(1)}$, and the same bound holds on
key counts and copies. Each decoration is just a rigid name and one coset, even at depth equal
to the full number of slots. Use shortened generators on the original covers, of degree
$2^{O(k)}L^{O(1)}$. All table sizes and all preimage data are polynomial in these cover sizes
and key counts.

The polynomial factors use the original input and $q$. All calls
to the three operations are terminal for this recursion. Their
answers consist of generators and representatives on the same
domains. Hence the cost of the most expensive operation occurs
as a single multiplier.

\subsection{A separate consequence for permutation groups}\label{sec:forest}

We will also need comparison of arbitrary sparse keys for a subgroup
$H\le U\times T$, where $U$ is a permutation $2$-group and $T$
has the Hall and path properties. The cost is $2^{O(k\log k+\log^2 u)}L^{O(1)}$,
independent of the matrix problem. Here $H$ satisfies the Hall
condition. Thus all internal intersections and compatible tables
with explicit movement are available by Lemma~\ref{lem:hall}.

For each tag let $B$ be the right subgroup, $N_C$ the kernel
on $U$ and $H_C=B N_C$. Between $H$ and $H_C$ use a chain of
index-two steps in the image on $U$. It can be built upwards
from the subgroup by taking a central series of the $2$-group
with order-two steps and adjoining its terms, discarding repetitions.
Apply Lemma~\ref{lem:occupied} to this chain with $B$ appended. At a pair of parents at level $H_C$ normalize their
representatives and use the preceding recursion with $U$ shared
and all name coordinates and fixed blocks active. A single
name carries just its image, so after aligning $U$ and any other
shared coordinates we need only a compatible table on names.
For a fixed block use the two-copy step above with
Theorem~\ref{list:theorem}. Lemma~\ref{lem:hall} on the lifted
subgroup of $H^2$ handles the decoration table directly.
Neither case invokes a matrix comparison. For higher pairs of parents try
both matchings of the at most two occupied children, intersect the
corresponding precomputed cosets and require the parent movement.
Merge successful trials. Above the last level the work is
polynomial times the cost of Lemma~\ref{lem:hall}. This proves the
claim, also for subgroups and a bounded number of copies of $T$.

\section{Reducing compatible tables to local actions}\label{sec:kernel}

The local algorithms used here are as follows. In a subgroup of
$\GL_{4r}(2)\times T'$ with $T'$ a product of at most two copies of
the name action, we need intersections, compatible tables with
explicit movement and a specified kind of affine comparison
described below. They are proved in Sections~\ref{sec:local}
and~\ref{sec:affine}. We give the reductions also for the
permutation blocks of Section~\ref{sec:real}. For those blocks
omit the auxiliary binary homomorphism, replace a single slot
group by its permutation group and use Lemma~\ref{lem:hall}
on the joint top and individual images. In that case the full
affine operation with a permutation source is already available.

\subsection{The kernel search}

Use a compatible table on an explicit row set $I$ in a current matrix-slot group $J$, a subgroup
on the same presentation as $G$ or of its square. Its entry $E_{xy}$ is a coset of elements
mapping $x$ to $y$ or empty. Require closure under all composable forward, inverse, forward
triples of arrows. The comparison asks for all $g$ satisfying $g\in E_{x,gx}$ everywhere.
Same-side tables are available by composition through incident cross entries, after rejecting isolates.

Suppose the row action factors through the joint homomorphism
\begin{equation}\label{eq:kernel-K}
             J\longrightarrow T'\times\GL_{a}(2),
                     \qquad a\le2r,
\end{equation}
where $T'$ records \emph{all} slot movement in the presentation, including every letter of every fixed block. The indicated matrix homomorphism is given on generators. Call the attained image $P$. The
kernel $K_0$ fixes all rows and all slots. For each slot $\alpha$ in this presentation let
$F_\alpha\triangleleft K_0$ be the kernel on its individual vector domain. The $F_\alpha$ are
permuted by $J$ and have trivial intersection. Inside the stabilizer of $\alpha$ the joint
action on $P$ and that slot is given, with kernel exactly $F_\alpha$. This also works for the
square by treating the two copies as separate slots. In the paired equality test below one may
alternatively take paired blocks.

\emph{Table lemma.} With the local algorithms, one can solve this comparison in the cost of
Theorem~\ref{thm:slots}, provided the original entries can be rebuilt under subgroup and coset
restrictions. General rebuilding takes internal intersections in the ambient moving group. We
first use the lemma in the intersection algorithm below with special entries that rebuild
without that intersection.

We apply the reductions of Ye, Chu and Lin~\cite[Chapters~8--10]{YCL}.
The degree bounds for these reductions may be polynomial in the size
of the actual permutation cover, including all primes by value. Only the reductions to local
table and affine requests are needed. In particular no invocation of their general running-time
bound at that degree is permissible here.

\begin{enumerate}
\item Work with the present $J$, $P$, $K_0$ fixed during one search. The object of that search
is either a whole answer or one necessary coset in a proper subgroup. In a quotient by a normal
subgroup inside $K_0$, project the four tables modulo a further suitable kernel layer. A nonfull
projection permits a single descent. A full projection uses the correction tests. If the
remaining kernel is trivial the comparison is just a table in $P$. New rows in a descent are
former rows, block names, or minimal normal subgroups of a quotient of $K_0$. They move through
$P$ since conjugation by the kernel preserves its own normal subgroups.
\item With nonzero solvable radical use \cite[Lemmas~10.1--10.6 and Proposition 10.7]{YCL}. An
elementary layer $S$ gives an affine module on a subquotient of $S^I$. Its linear part has the
permutation source obtained by simultaneous conjugation on the original covers and permutation
of the $I$ copies as in Lemma 10.3. Lemma 10.4 keeps a failing equation on a simple module
before changing the acting group. The separating projections of Lemma 10.6 use only the normal
subgroups $F_\alpha$, their conjugation rule and trivial intersection. In the residual simple-module case
after eliminating pure translations, their equation (10.6) and
Lemma 10.6 give vanishing of the projected offsets on the
corresponding kernels. Thus the local calls are affine transport with source in $P$ or
in the joint images of the slot stabilizers on $P$ and their own slot. These have total binary
matrix dimension at most $a+2r\le4r$, even with a paired slot. For binary slots we will work \emph{before}
this simplification. Offsets can then be nonzero. We quotient by
their image and correct the lifts below. The source survives restriction, subquotients and passage to the indicated
image. There is no assumption of a small \emph{dimension} of this affine module.
\item With trivial solvable radical use~\cite[Chapter~9]{YCL}, in particular Lemmas 9.2, 9.5,
9.11 and Proposition 9.13. The local requests are on subgroups of $J_D/C_D$ in the current
quotient, for one minimal normal subgroup $D$ of its kernel, with $J_D$ its stabilizer there and
$C_D$ its centralizer \emph{inside the kernel}. By Lemma 9.2 some original $F_\alpha$ maps
trivially modulo $C_D$. Take the full preimage of the requested subgroup in the original group
of this search and restrict to the stabilizer of $\alpha$. This costs at most the number of
slots in index, by orbit traversal. The joint image on $P$ and the slot has kernel contained in
the preimage of $C_D$. Thus the local table or string pulls back through this joint image, with
all kernels restored. The index trials are merged within that individual local calculation,
before the next request. Restrict its entries to these trials by point transport on the explicit
coset action of the slot stabilizer. This is the block implementation and needs no matrix
representation of the abstract automorphism group of a simple factor.
\item Each search makes only one continuing descent per step and there are at most $1+\log|K_0|$
steps. After a proper restriction pull back the target, rebuild entries, and restart on the
original problem with the restricted group. The row action still factors as
in~\eqref{eq:kernel-K}, now on this subgroup. There are at most $1+\log|J|$ searches. The
restricted table and affine computations return only compressed group answers on their original
presentations. The number of calls and local written sizes are polynomial in the original
permutation degrees and written input. The polynomial is independent of the runtime in the local
algorithms.
\end{enumerate}

\proofpart{Polynomial domains for the link calculation}

One implementation change in step 3 is required for the local work bound. Do \emph{not} use the
enumeration in \cite[Proposition~4.18 and Lemma 4.20]{YCL} at the degree of the actual
permutation cover. Its quasipolynomial cost in that degree may exceed our bound. We give a
polynomial substitute for all the domains $Y_D$ and isomorphism identifications
of~\cite[Lemmas~9.3, 9.8 and 9.11]{YCL}. The bound $|\operatorname{Out}(S)|\le3\log\mu(S)$ in
their Lemma 4.20 is used as a mathematical estimate only.

Use \cite[Proposition~4.17]{YCL} to obtain the simple direct factors $S$ of the selected minimal
normal subgroups as sections of the original permutation cover, of degree $n_0$. Conjugation by
each generator or its inverse gives explicit arrows between those factors. For Lemma 9.5 only
the quotient by $C_D$ and its row action are required. The subgroup $C_D$ is obtained by
centralizing a section, so no letter domain is needed then. In Lemma 9.8 the links are given by
subgroups which are graphs of isomorphisms of direct products. Their action on generators is
obtained by lifting in the graphs, and images of simple direct factors are identified by
subgroup equality. Thus \emph{all} additional arrows between simple factors used by the
propagation procedure are supplied, including their inverses. There is no need to test whether
unlinked copies are abstractly isomorphic.

At one simple factor of each connected class of arrows choose a proper nontrivial subgroup of
index at most $n_0$. Indeed, take its cover subgroup surjecting to $S$ and follow the stabilizer
chain of individual letters until its image first drops. The image after the drop has index at
most $n_0$. If it is trivial then $|S|\le n_0$ and any cyclic subgroup generated by a
nonidentity member suffices. Include inner conjugations by factor generators among the arrows.
Traverse the chosen subgroup along every arrow, retaining at each factor the distinct subgroups
so reached. Each arrow acts by a bijection of these lists, since its inverse is included. Each
list has size at most $3n_0\log n_0$. Indeed all paths to the same factor differ by
automorphisms, and each orbit of inner automorphisms has size at most the initial subgroup
index. Apply the outer order bound above. Computing images uses straight-line words on supplied
generators, with subgroup equality and compression on the original covers. Thus all lists take
polynomial time.

On each list the inner action is faithful by simplicity and nonnormality of the chosen subgroup.
An automorphism induced by a loop of arrows and fixing the whole list therefore centralizes all
inner automorphisms, so is trivial by the trivial center. Consequently equality of any two path
maps is exactly equality on the corresponding lists. Use their tagged disjoint unions as $Y_D$.
This gives the faithful letter tests of Lemma 9.11 with polynomial size and unchanged
composition and inversion rules. It gives the required implementation without enumerating any
large simple group or finding an abstract automorphism group.

This proves the table lemma under the cited reductions. Note the requirement that the artificial
matrix homomorphism in~\eqref{eq:kernel-K} be included in the coarse image. Omitting it when
rows move by matrix arrows would invalidate the fixed-row hypothesis for $K_0$.

\subsection{Internal intersection}

For two cosets use their product and require equality of the two movements in $T$, including
extra permutation coordinates, by the local algorithms. Normalize by a representative. The
remaining paired subgroup has common slot movement. Impose equality of the two matrix arrows at
every slot by the special table of \cite[Lemma~8.6]{YCL}, with positions the slots. Explicitly,
in a prescribed pair coset, after normalizing the shift the entry at $i\mapsto j$ requires the
two shifted arrows to be equal there. To rebuild it first fix that slot movement by a point
transporter. On the slot stabilizer the two arrows are a homomorphism to a pair of matrices of
dimension $2r$ in total. The shifted equality is a diagonal coset test in this pair. Impose it
by the local algorithms or by comparison of the diagonal relation on two copies of a faithful
vector set. Pull back the full answer. These entries are compatible by composition of the
original equality conditions.

Thus the kernel search applies with $a=0$ without invoking any prior moving-group intersection.
Projection to the common component gives exactly the desired intersection. General entries of
the table lemma can now be rebuilt on $G$ or its square. The same proof of intersection on
the square still uses only a pair of local matrices. After aligning its two overall movements,
its coarse group is a subgroup of $T^2$.

\subsection{The precise affine input}\label{sec:input}

Write $J$ again for the full group at the start of one search,
$P$ for~\eqref{eq:kernel-K}, and $K_0$ for its kernel. The slots on two copies
may be treated separately. It suffices to have affine transport
in a space
\begin{equation}\label{eq:kernel-4}
                   \left(\bigoplus_{i\in I}Y_i\right)/W,
\end{equation}
where the linear action permutes the summands, $W$ is invariant and the direction has a
permutation source. For the group $M\le\GL_{4r}(2)\times T'$ of the request put $C=\ker(M\to
T')$. Require that under every subgroup of $C$ all composition factors of $W$ as a module have
prime-field dimension at most $r^2$. For $Y_i$ require the same for subgroups stabilizing $i$.
Require also a permutation source on the whole moving sum and on each summand for its
stabilizer. It suffices to admit a constant multiple of $r^2$ if paired slots are joined.

Here is the verification. It changes step 2 of the kernel search, \emph{before} the passage to a
simple module in \cite[Lemma~10.4]{YCL}. We retain the special form of their original moving sum
throughout. Let $G_1=J/R$ be the group during a descent, $R\le K_0$, and $K=K_0/R$. In the
solvable-radical case take the elementary normal subgroup $S$ of $G_1$ inside $K$ minimal normal
in $G_1$. Thus $S$ is a simple module over its prime field for the conjugation action of $G_1$.
Its preimage in $J$ is $E\le K_0$, with $S=E/R$.

When the projected table modulo $S$ is full, \cite[Lemmas~10.1--10.3]{YCL} give the simultaneous
correction equation in an affine action through $G_1/S$ with direction
\begin{equation}\label{eq:kernel-5}
                      V=\left(\bigoplus_{i\in I} S/J_i\right)
                                \big/ \delta(S),
\end{equation}
where $\delta$ sends an element to its classes simultaneously, using one common sign on all
rows. Here $J_i$ are the individual kernels in $S$. They are permuted by conjugation according
to row movement, hence are $K$-invariant since $K$ fixes rows. The direction has the explicit
permutation source of Lemma 10.3. As in that proof we are left with an affine equation carrying
zero to a specified $w\in V$. A full equation is treated by lifting there. We deal with one that
fails somewhere.

\proofpart{Projections attached to the original slots}

Write $F_\alpha$ for the original kernel in $K_0$ on slot $\alpha$, using the same symbol for
its image acting on $S$. Since $K\triangleleft G_1$ and the images $F_\alpha\triangleleft K$,
the restriction of $S$ to $K$ and then to $F_\alpha$ is semisimple. Indeed the translates of a
simple submodule under the larger group span a nonzero invariant space, and one applies this to
each simple summand. Thus there is an intrinsic projection
\[
            p_\alpha:S\to S_\alpha=S^{F_\alpha}
                       \quad\text{along}\quad [S,F_\alpha].
\]
It commutes with $K$, and conjugation by $J$ transports $p_\alpha$ according to the movement of
$\alpha$. Every $K$-invariant subspace is preserved by $p_\alpha$, since it too splits as its
$F_\alpha$-fixed part and its difference part. In particular $p_\alpha$ descends through all
$J_i$ and then through $\delta(S)$ to a projection $\Pi_\alpha$ on $V$. Its image is
\begin{equation}\label{eq:kernel-6}
              V_\alpha =
                  \left(\bigoplus_{i\in I} S_\alpha / p_\alpha J_i\right)
                                      \big/ \delta(S_\alpha).
\end{equation}
For the last equality use the direct splitting on the original sum and on its diagonal subspace.

The projections $\Pi_\alpha$ separate $V$. To see this on the original cover, order the slots
and put $E_0=E$, $E_j=E_{j-1}\cap F_{\alpha_j}$ inside $K_0$. Then $E_b=1$ after all slots and
$[E_{j-1},F_{\alpha_j}]\le E_j$. Map this filtration to $S=E/R$. Every simple $K$-constituent is
centralized by some $F_\alpha$ because each successive section is. Now $V$ is a $K$-subquotient
of $S^I$ without movement of $I$, and hence is semisimple over $K$ with the same property. On
any simple $K$-summand the projection $\Pi_\alpha$ is identity if $F_\alpha$ centralizes it and
zero otherwise. This follows either from the fixed-space decomposition on $V$ itself or by
passing the two summands of the projection through the subquotient. Every such summand has an
identity projection. This is the separating part of \cite[Lemma~10.6]{YCL} without the
simple-module reduction. If there are no slots then $K_0=1$, so this situation does not arise.

\proofpart{Affine offsets on the kernel}

Use the full affine action on $V$, projected to the disjoint union of the spaces $V_\alpha$. If
its map on $V$ is $v\mapsto \rho(g)v+c(g)$, its map from $V_\alpha$ to $V_{g\alpha}$ is
\[
                    z\longmapsto\rho(g)z+\Pi_{g\alpha}c(g).
\]
The cocycle law and the covariance of the projections give an action. Thus form a compatible
table with rows the original slots, and compare the projected zero and $w$ entries, including
the two self tables. Underlying slot movement is through $P$. The whole projected test is
equivalent to the original equation on $V$ by separation. In particular there is still a failure
somewhere.

To calculate an individual entry first choose a carrier between the slots and reduce to the
stabilizer $J_\alpha$ on the original cover. The kernel of its joint image on $P$ and this slot
is $F_\alpha$. It acts trivially on the \emph{linear} space~\eqref{eq:kernel-6} by construction.
Its affine translations may be nonzero. Let $L_\alpha\le V_\alpha$ be their image. This is an
invariant subspace for the linear action of $J_\alpha$, since conjugation transports
translations by the linear action. The quotient affine action on $V_\alpha/L_\alpha$ factors through
\[
       M=\operatorname{im}\big(J_\alpha\to P\times
                                          \GL_{r_\alpha}(2)\big).
\]
The linear moving sum in~\eqref{eq:kernel-6} itself also factors through $M$, because $F_\alpha$
fixes all original rows and $S_\alpha$. Use as $W$ in~\eqref{eq:kernel-4} the full preimage of
$L_\alpha$ under the quotient onto $V_\alpha$. Thus it is an extension of $L_\alpha$ by the
image of $\delta(S_\alpha)$. One needs only the linear action on the unquotiented sum. The
source of~\eqref{eq:kernel-5} restricts to the stabilizer and passes to this subquotient and
image, as in \cite[Proposition~10.7]{YCL}.

Lift the answer by choosing a representative and generators upstairs and correcting the affine
images by translations from $F_\alpha$. This always succeeds after matching modulo $L_\alpha$,
by its definition. The correction homomorphism on $F_\alpha$ is computed on its generators by
the given affine action. Use linear equations for the corrections and retain the whole kernel of
this homomorphism. The latter is obtained one prime-field coordinate at a time by permutation
kernels on the prime-element set. This restores all lifts. The resulting entry descends to the
quotient required in the search as the action factors there, even though its auxiliary joint
image may use the original cover. Thus no claim that offsets on $F_\alpha$ vanish was needed.

\proofpart{Bounds for the constituents}

Take any subgroup of $C=\ker(M\to T')$ and lift to $J_\alpha$ by the full preimage. This
preimage fixes every slot separately, since $T'$ includes the original movements, even when the
extra binary projection in~\eqref{eq:kernel-K} moves some of the rows. If $B_1/B_2$ is an
elementary section of $K_0$ whose numerator and denominator are normalized by this preimage,
filter $B_1$ by the successive slot kernels as above and project to $B_1/B_2$. Each factor has
prime-field dimension at most $r^2$. Indeed before projection each successive index is bounded
by the order of the single matrix group on that slot, at most $2^{r^2}$. The filtration is
invariant because all slots are individually fixed. This is a dimension bound on every
composition factor with no bound needed on the total number of factors.

Apply this to $S=E/R$. Its subquotients include $S_\alpha$ and the diagonal image, and after
restricting to a row stabilizer also $S_\alpha/p_\alpha J_i$. Apply it again to the elementary
section of the original $F_\alpha\le K_0$ given by its homomorphism onto the translation space
$L_\alpha$. This is a module section by the conjugation law of translations. The claim for $W$
follows from the indicated extension. All these arguments apply to each subgroup of $C$
separately, proving the hereditary bounds in~\eqref{eq:kernel-4}.

The individual entries now use only the restricted affine operation~\eqref{eq:kernel-4}. As in
Proposition 10.7, a single continuing descent on the projected tables suffices. Their rows are
original slots acted on through $P$, and $S$ has disappeared in that quotient. Counts and
lengths in the kernel search are unchanged up to polynomial factors. This proves the claimed
weakening of the affine input.

For Section~\ref{sec:affine}, each local module $Y_i=S_\alpha/p_\alpha J_i$ at a row stabilizer
also has a permutation source. Use the conjugation section $E/R$ of the original permutation
cover, restrict to the stabilizer of $\alpha$ and the row, and take this subquotient and then
the image. This is the single-row version of Lemma 10.3. The direction in~\eqref{eq:kernel-4}
has the source on the whole moving sum already verified above.

\section{A single matrix and the action on the names}\label{sec:local}

Now let $M\le\GL_m(2)\times T$ where $m=\Theta(k)$,
padding to absorb the local dimension bounds of the kernel search.
Here $T$ may also stand for the paired action. We shall use the cost
\begin{equation}\label{eq:local-L}
          2^{O(\Xi)+\ut(Cm)} N^{O(1)}
\end{equation}
where $N$ measures written input including the source conventions
of Section~\ref{sec:hall}. Here and in the affine comparison use the budget
\[
  \Xi=m\log(m+u)+\log^2 u .
\]
In particular $\log^2d=O(\Xi)$ for the Hall parameter $d=\max(d_0,u)$.
When the top action is trivial take $u=2$.
For arbitrary sparse comparison in $M$ the difficulty is that
many entries can couple the two coordinates. We will compare
two families of orbits and, between them, ordered quadruples.

\subsection{Two facts on solvable groups}\label{sec:solvable}

\emph{Solvable radical.} A completely reducible solvable subgroup of $\GL_n(q)$ has order
$q^{O(n)}$. Here is an elementary proof by induction in projective degree. If $B$ is its
projective image, prove $\log_q |B|\le C(n-1)$. For a reducible module split off an invariant
complement, with at most $q-1$ scalar ratios in the kernel of the two projective actions. At an
irreducible module choose a minimal normal subgroup of the nontrivial projective image and take
its preimage $M$ in the given linear group. Restriction to $M$ is semisimple by the translate
argument. If there are $j>1$ isotypic components, the permutation image costs $O(j-1)$ since a
solvable permutation group of degree $j$ has log order $O(j-1)$. The kernel in the linear group
is normal and thus acts semisimply, also on each of the $j$ spaces. Apply induction there with
degree $n/j$ and charge at most $j-1$ scalar ratios. In the homogeneous case the generated
algebra $\mathbb F_q[M]$ is a full matrix algebra over a field of degree $e$. If $e>1$ the
action on the field costs at most $\log_q e$. Its kernel is completely reducible over the larger
field. In fact it is normal and completely reducible over $\mathbb F_q$, and every invariant
subspace for it is invariant under $M$ and hence under that whole field. The loss of scalars on
passing to projective degree $n/e$ costs at most $e-1$ in base $q$. The resulting bound is
$C(n-e)+e-1+\log_q e$.

When $e=1$ the matrix algebra yields a tensor splitting by the natural module and its
multiplicity space, since all automorphisms of a full matrix algebra are inner, over $\mathbb
F_q$ itself. If both dimensions are at least two, each projective factor has an irreducible
solvable linear lift, since a proper invariant subspace would give one of the original group.
Use the product of the two inductive bounds. Otherwise $M$ generates the full matrix algebra.
The elementary abelian minimal normal in the projective image has order at most $n^2$ by the
scalar commutator pairing. Its projective centralizer injects into the character group by scalar
commutators, and the remaining quotient has order $2^{O(\log^2(2+n))}$ by its action on that
elementary group. This closes induction, with degree one immediate.

For the permutation estimate induct using orbits or a proper
block system. For $a$ blocks of size $b$ the charges add as
$a(b-1)+(a-1)=ab-1$. A primitive solvable group has a regular
elementary abelian minimal normal subgroup, since it is abelian
and transitive. Hence the group is affine of log order
$O(\log^2 j)$, as required.

\begin{lemma}\label{lem:central}
Let $D$ be a perfect finite group having no nontrivial permutation representation on at most
$d^2$ points. Let it act linearly on a space $V$ of dimension $d$ over an algebraically closed
field, normalizing a finite solvable matrix group $R$ there. Assume $V$ is semisimple on
restriction to $R$. Then
\[
                                [D,R]=1 .
\]

\end{lemma}
\begin{proof}
Induct on the ordered pair $(d,|R|)$. Restriction of a semisimple representation to a normal
subgroup stays semisimple. Indeed in any simple summand a simple submodule for the normal
subgroup has translates which remain simple and span the whole summand. A sum of simple
submodules is semisimple. When $R$ consists of scalars the result is immediate. Otherwise take
the last nonscalar term $M$ of its derived series, so $[M,M]$ is scalar, and put $Z=Z(M)$.

If $Z$ is nonscalar, it has at least two distinct simultaneous characters occurring, since it is
normal abelian in $R$ and acts semisimply. Its weight spaces are permuted by $R$ and by $D$.
There are at most $d$ of them. Thus $D$ fixes each space. Let $R_0$ be the kernel in $R$ on
these spaces. It is normal in $R$, normalized by $D$, and contains $[D,R]$. On each space its
image acts semisimply, as a restriction to a submodule of the semisimple $R_0$-module. Induction
on the dimension shows that $D$ centralizes every such image, hence all of $R_0$.

If $Z$ consists of scalars, the distinct elements of $M/Z$ have representatives in
$\operatorname{End}(V)$ with distinct conjugation characters under $M$. Indeed commutators are
scalar and two characters agree exactly when the ratio of the representatives is central. These
operators are linearly independent. This uses only independence of simultaneous eigenvectors
with distinct characters. Therefore $|M/Z|\le d^2$. The group $D$ fixes all of $M/Z$, and fixes
$Z$ pointwise. On $M$ its automorphisms now multiply elements by central factors depending
homomorphically on their classes in $M/Z$. This is an abelian action and is trivial by
perfectness. Consequently $R_0=C_R(M)$ contains $[D,R]$. It is a proper normal subgroup since
the nonscalar $M$ is nonabelian in this case. It is normalized by $D$. Induction on $|R|$ shows
again that $D$ centralizes $R_0$.

In both cases $[D,R]\le R_0$ and $[D,R_0]=1$. For any $r\in R$, write $d r d^{-1}=u_d r$ with
$u_d\in R_0$. Multiplying two such equations gives $u_{de}=u_e u_d$, since $D$ centralizes
$R_0$. This antihomomorphism from a perfect group to a solvable group is trivial. \end{proof}

\subsection{Selecting classical factors}\label{sec:selection}

For an appropriate fixed $c\ge2$ write $m^c$ for an upper bound on the small constituent
dimensions needed later. Write $d$ for the width bound on $T$ and take $c$ large enough to have
$d\le(m+u)^c$. Only the top action uses the enlarged bound.
The constituent estimate is on the kernel of that whole action. Constant small values of $m$ can be handled by listing the full matrix
projection and reducing to $T$.

Take a composition series on the binary matrix space. Write
\[
     \pi:M\to Q,\qquad J=\ker\pi,\qquad A=\ker(M\to T).
\]
Here $Q$ is the simultaneous image on the composition layers of the binary matrix space and $J$
is a subgroup of a binary unitriangular group times $T$. In particular $J$ has the bounded
algorithms of Lemma~\ref{lem:hall} and Section~\ref{sec:forest}. Let $R$ be the solvable radical
of $Q$ and $\prod_i T_i$ the socle of $Q/R$. We claim
\begin{equation}\label{eq:local-2}
  \log|R|=O(m),\qquad \sum_i\log\mu(T_i)=O(m),\qquad
                   \sum_{i:T_i=A_{a_i}} a_i=O(m).
\end{equation}
Here $\mu(T_i)$ is minimum faithful permutation degree. For the first estimate apply the
solvable bound above. For the second, more generally let a subgroup of $\GL_n(2)$ surject onto a
product of $s$ nonabelian simple groups. In the irreducible case~\cite[Proposition~17.5]{YCL}
gives $2^{s/14}\max_i\log\mu(T_i)=O(n)$, which bounds the sum as desired. For a reducible space
split off an invariant subspace. The kernel on that subspace maps onto a subproduct by normality
and still surjects onto it in the action on the quotient space, since the common kernel is a
$2$-group. The action on the subspace surjects onto the complementary subproduct. Induct and add
the bounds. For the third estimate lift a product of disjoint $A_5$ subgroups in the alternating
factors and apply the second estimate to this product. The log cost above the socle is $O(\Xi)$ by
its trivial centralizer in $Q/R$, the permutation of factors and the outer order bound of
\cite[Lemma~4.20]{YCL}. Only the bound in that lemma is needed here.

Retain the nonalternating $T_i$ with
\begin{equation}\label{eq:local-3}
            \log |T_i|> L\log(m+u)\log\mu(T_i)
\end{equation}
for a sufficiently large constant $L$ depending on $c$. For the exact test one may round $L$ and
the two logarithms on the right up to integers. The discarded log orders sum to $O(\Xi)$
by~\eqref{eq:local-2}. For each retained group the simple group bounds
of~\cite[Proposition~5.7]{YCL} give
\[
       \mu(T_i)>(m+u)^{2c+2},\qquad
       a_i\log q_i=O(\log\mu(T_i)),\qquad a_i\ge L'\log(m+u)
\]
with $a_i,q_i$ the natural dimension and field size of a classical model. Use the full field in
the unitary case. Indeed $\log|T_i|\le C\log^2\mu(T_i)$, and for large ratio the natural models
have $\log|T_i|\le a_i^2\log q_i$. We can choose $L'$ arbitrarily large by increasing $L$.

Take the last derived subgroup $E_i$ of the preimage of $T_i$ in $Q$. These are commuting
quasisimple groups. Each $E_i$ centralizes $R$ by Lemma~\ref{lem:central} after scalar
extension, since an image of permutation degree at most $m^2$ would be trivial by the degree
bound and perfection. In this argument and below, the degree bound for simple sections of
permutation groups follows by taking a stabilizer chain down from a subgroup surjecting to the
simple section until its image first drops. The proper image has index at most the permutation
degree. Thus the solvable kernel in each perfect lift is central. Commutators of distinct lifts
are central and vanish by perfection. Put $E=\prod_i E_i\le Q$, allowing central overlaps. Thus
$E\triangleleft Q$ and
\begin{equation}\label{eq:local-4}
                         \log [Q:E]=O(\Xi).
\end{equation}

The retained classical groups have defining characteristic two. To see it, over the algebraic
closure of the binary field choose a simple summand of the restriction to $E_i$ of the faithful
graded representation, with nontrivial $E_i$ action. Such a summand exists by subnormality and
the translate argument for semisimplicity. On its endomorphisms the center acts trivially,
giving a nontrivial $T_i$-representation of dimension at most $m^2$, since a scalar image of the
perfect group would be trivial. In another defining characteristic the additive shears from the
last to the preceding coordinates in an adapted special linear group of rank $\Omega(a_i)$ give
a contradiction. Indeed these shears survive in the projective group. At least one nonzero
character occurs, and conjugation by the special linear group on the preceding coordinates gives
all $q_i^{\Omega(a_i)}-1$ such characters by trace duality. This exceeds $m^{2c}$ for our choice
of $L'$. Here the adapted special linear group in the formed case uses the inverse adjoint
action on the partners. Its shears have exactly the indicated order, since scalars intersect
this shear group trivially.

Since $Q/\pi(A)$ is a quotient of a subgroup of $T$, the bound on $\mu(T_i)$ gives $\pi(A)\supset E$. Define
\[
      D=(A\cap\pi^{-1} E)^{(\infty)},\qquad U=D\cap J ,
\]
using the last derived subgroup. Then $D\triangleleft M$ is perfect, $\pi(D)=E$, and $U$ is a
normal $2$-subgroup of $M$ of log order at most $m^2$. The group $D$ has no nontrivial
permutation representation of degree at most $m^{2c}$. Indeed the only possible nonabelian
simple factors are retained groups, and a solvable perfect image is trivial. The same proof
gives no nontrivial quotient in the class $\mathcal C$ defined below, where each nonabelian
simple factor must have $\mu\le d$ or be $A_{25}$-free. Every $T_i$ has an $A_{25}$ subgroup
inside the adapted special linear system.

For computation use the permutation algorithms of Section~\ref{sec:hall}, the minimum-degree
actions of~\cite[Theorem~1.2(a)]{LST} for simple quotients, and the natural recognition
of~\cite[Theorem~6.2]{KLM}, as in~\cite[Section~B.2.2]{CL}. A minimum action is primitive by
simplicity and minimality, and~\eqref{eq:local-3} supplies the required order versus degree
hypothesis. One may first handle all groups below the threshold for that recognition by the
ratio bound itself, including any bounded exceptions. Only the projective natural actions and
conversion on generators are used. All procedures here are on actual permutation presentations
and their sections with generator lifts. The number of points needed for each minimum-degree
model is at most $2^m$ by the degree argument above.

\subsection{The complete class}

Use the complete class $\mathcal C$ allowing nonabelian simple factors either of minimum
permutation degree at most $d$ or having no $A_{25}$ section. This contains the groups required
in the four-closure theorem~\cite[Theorem~1.1]{PSV} and is closed under sections and extensions.
For the degree assertion, given a subgroup of $S_d$ surjecting to a nonabelian simple group,
follow the stabilizer chain of individual letters until the image first becomes proper. Its
index in the simple group is then at most $d$, giving a faithful action by simplicity. Thus
every simple section of a group of degree at most $d$ again has such degree. For the other
assertion take sections of sections. Intersecting with a composition series and taking images
gives the inheritance for all groups in $\mathcal C$.
Consequently the four-closure of any permutation group in this
class also belongs to it. The four-closure consists of all
permutations preserving every orbit on ordered quadruples.
We use this conclusion on a potentially very large alphabet.

\subsection{Comparing sparse lists in the product}

We prove the bound~\eqref{eq:local-L} for sparse lists, compatible tables with
explicit movement and intersections. In this calculation write
$G=M$ and $K=\ker(G\to\GL_m(2))$. Then $A$ and $K$ commute.
For intersection take the product of the two supplied cosets.
Require equality of their matrix components by the one-matrix
algorithm on paired matrices, intersecting with the diagonal in
the ambient product. Lift the answer, then require equality of
the permutation components by Lemma~\ref{lem:hall}. This also
lets us restore shifts and restrict arbitrary individual cosets.
As in Section~\ref{sec:assembly} compatible tables reduce to
sparse lists.

\proofpart{Comparisons modulo $D$}
Every orbit comparison modulo $D$ uses a current group $H$ with $D\le H\le G$. We have
\[
                 [H:D(H\cap J)]\le [Q:E]\le 2^{O(\Xi)}
\]
from $\pi(D)=E$ and~\eqref{eq:local-4}. Enumerate these cosets on the original cover by
membership and traversal. For each representative translate the source, then compare the
occupied $D$-orbit names under $H\cap J$ alone. The extra factor $D$ acts trivially on these
names. An individual transporter upstairs for orbit names is the product of $D$ with a
transporter of representatives, by normality, and is restricted by internal intersection. The
same holds for any other objects with known individual transporters. Apply
Section~\ref{sec:forest} on $H\cap J$. Restore $D$, the shifts and the union of successes. Merge
that union to a single full coset \emph{before} continuing to any other stage. Thus the index in
this paragraph is paid additively in the local log cost, with no charge along unbranched restarts.

\proofpart{Individual comparisons}
Partition the occupied labels into $K$-orbits, keeping the whole ambient orbit as a name $R$
even though it can be too large to list. Equality of orbit names on occupied labels is tested by
intersecting their individual transporter with $K$. Write $f_R$ for the multiset of occupied
labels in $R$ with their original multiplicities and tags, and $z_R=(R,f_R)$. A group element
moves $K$-orbits coherently by normality of $K$. We use only nonempty $f_R$.

For any ordered tuple of at most four source entries $z_{R_j}$ and a target tuple of the same
length compute its full transporter in $G$. Choose one occupied label in each source member and
try all counterparts in the indicated target member. This takes at most $N^4$ trials. Intersect
the trial conditions in $G$ and normalize by any successful representative. In the current
stabilizer $J_1$, every element of $J_1\cap A$ now fixes all labels throughout the indicated
original $K$-orbits, since it fixes one point in each and centralizes $K$. Hence comparing the
remaining multisets separately at the marked coordinates is a sparse comparison through
$\operatorname{pr}_T J_1$. Individual transporter cosets there are the projections of the
original ones restricted to $J_1$. Their full preimages give the correct cosets because of this
kernel condition. Use Section~\ref{sec:forest} with position-in-tuple tags, lift and combine the
successes. The union is exactly the tuple transporter, so representative differences and the
returned stabilizer generators suffice.

The same procedure works in every subgroup of the original $G$, keeping the \emph{original}
orbits $R$. The group $K$ defining these orbits has not been required to survive restrictions.
All ambient orbit and point data in this operation use only their occupied occurrences.

\subsection{Two comparisons and the four-closure test}

First compare the multisets, one entry per occupied orbit, of
\[
                               D z_R .
\]
These are labels under $G/D$. Their pair transporters are precisely the images of the
single-entry transporters above. Use the comparison modulo $D$, retaining all preimages. If
successful, align by a representative and write $G'\ge D$ for the resulting stabilizer of the
common multiset. Put $K'=G'\cap K$.

Now use every ordered quadruple of occupied $R$'s, \emph{including repetitions}. Attach to it the label
\begin{equation}\label{eq:local-Q1}
                       K'(z_{R_1},z_{R_2},z_{R_3},z_{R_4}).
\end{equation}
Its movement is through $G'/K'\le\GL_m(2)$. Individual transporters are given as above in $G'$
and passage to this quotient. Every element of $K'$ fixes every $R$ as a set. Hence a match of
the multiset of labels~\eqref{eq:local-Q1} requires the correct movement of the four orbit
names, since the four names are part of each label. Compare these multisets by the single-matrix
algorithm, lifting the whole answer. Failure rejects. Otherwise normalize by a successful
representative. If the remaining group does not contain $D$, take this strict necessary
restriction and restart on the original lists.

Here is the key claim when $D$ is retained. For any one of the resulting aligned assignments
$f$, its whole multiset of labels is $D$-invariant. Indeed $D$ preserves~\eqref{eq:local-Q1} for
the source, and for the target as well by normality and the successful alignment. Thus $D$
permutes the occupied orbit names. For any $a\in D$ and any ordered quadruple of such names
there is \emph{one} $k\in K'$ with
\begin{equation}\label{eq:local-Q2}
                         z_{aR_j}=k a z_{R_j}\qquad(1\le j\le4).
\end{equation}

For each $D$-orbit of occupied names choose a base $R$. Form the abstract alphabet of all occurring values
\[
                       v(e,R)=(R,e^{-1}z_{eR}),\qquad e\in D .
\]
This alphabet need not be constructed. Crucially, $K'$ preserves it. To see this, for $k\in K'$
the first comparison guarantees $k z_{eR}=b z_S$ with $b\in D$ and some occupied $S$. Since $k$
fixes $eR$ as a name, $bS=eR$. Commuting $k$ past $e^{-1}$ gives
\[
                          k v(e,R)=v(b^{-1}e,R).
\]
This is where the first comparison is used. It would be insufficient to know only that ordered
quadruples of an arbitrary subset are sent within their ambient orbits.

For any four values $v(e_j,R_j)$ apply~\eqref{eq:local-Q2} at the names $e_j R_j$. Commutation gives
\[
                       v(ae_j,R_j)=k\,v(e_j,R_j)
                            \qquad(1\le j\le4).
\]
Thus $v(e,R)\mapsto v(ae,R)$ preserves equalities by repeated entries and has inverse induced by
$a^{-1}$. These permutations form an action of $D$ on the alphabet. It lies in the four-closure
of the induced $K'$ action. By the four-closure theorem that group is in $\mathcal C$. By the
selection argument this action of $D$ is trivial. Taking $e=1$ shows $z_{aR}=a z_R$ on each
orbit, and hence invariance under $D$ of the whole multiset as claimed.

The final exact comparison is now in the bounded quotient by $D$. Group the occupied labels by
their $D$-orbits using the available individual transporters. Each original multiset is constant
on each of its occupied $D$-orbits by the claim. Use one orbit name with that common
multiplicity as tag. Projecting the individual transporters to the quotient supplies all pair
transporters of these names. An exact quotient comparison and full lifting therefore finish the
problem.

On every strict restriction shift the original input, intersect
the original entries with the current group, and recompute the
selection. There are at most $\log |G|$ strict decreases and
one continuation at each step. The polynomial number of tuple
tests is measured in occupied entries. All cosets for the tests
are stored on the original covers. This proves~\eqref{eq:local-L}.

\subsection{Small constituents and short orbits}\label{sec:frames}

We call a module at $M$ small on $A$ if every prime-field composition factor under $A$ has
dimension at most $m^c$. This property passes to subgroups using their own kernels of the $T$
coordinate. It also holds with the same bound after restriction to $D$. No bound on
multiplicities or on the total dimension is intended.

\proofpart{Odd characteristic}

For an odd prime the action of $D$ on every such module is trivial. On a simple $D$-constituent,
extend scalars and take simple summands. The image of $U$ is semisimple by coprimality. It is
centralized by $D$ by Lemma~\ref{lem:central} and the permutation degree bound of the selection
argument. On each absolutely simple summand $U$ therefore acts by scalars. On its endomorphisms
the action factors through $E$. In fact it factors through $E/Z(E)$, since the preimage of
$Z(E)$ acts centrally on the original summand. To check this last point, an element over $Z(E)$
commutes with the image of $D$ up to scalar, and the scalar commutators define a homomorphism
from a perfect group. The resulting action of each $T_i$ is trivial by the same shear-character
estimate as in the selection argument, here in odd characteristic on endomorphisms of dimension
at most $m^{2c}$. Thus $D$ acts by scalars on the summand, hence trivially. Triviality on simple
constituents implies triviality on the full module by perfection.

\proofpart{Blocks in the graded image}

In every retained projective natural model take all three-coordinate special linear blocks in
adapted bases, acting by the inverse adjoint on partners when required. For each block take the
last derived subgroup of its preimage in $E_i$. This is a perfect group mapping onto the
projective block. Disjoint blocks with compatible complements commute in $E$ since their
commutators are central and the blocks are perfect. Use the elementary classical groups and
adapted systems of~\cite[Sections~E.2 and E.8, in particular E.8.2 and E.8.5]{CL}. The blocks
generate $E$ since their images contain the generating short roots of the elementary groups and
the remaining quotient would be both perfect and central. Use the same rule on the complements
after deleting blocks.

Put $b=\lfloor c\log_2 m\rfloor+1$. Increase $L'$ in the selection argument to allow $b$
deletions within any one factor, still leaving large rank. On an $E$-module with all composition
factors of dimension at most $m^c$, over any prime field, all products
\begin{equation}\label{eq:local-5}
                 F=(t_1-1)\cdots(t_b-1)
\end{equation}
vanish, where the $t_i$ lie in $b$ disjoint blocks. Indeed the restriction to these commuting
groups factors through their abstract direct product. A simple constituent after scalar
extension on which all $b$ act nontrivially would have dimension at least $2^b$, by tensor
decomposition and perfection. Each augmentation ideal is idempotent by perfection, and their
product in the direct product algebra is idempotent. Since this product sends every term of a
composition series into the preceding one, it annihilates the module. The argument works on
duals as well.

Three estimates will be used.

\begin{itemize}
\item Take the union of all elements of these blocks and their $Q$-conjugates and include the
identity. This is a $Q$-invariant generating list $\mathcal R$ of $E$. Its size is at most
$2^{O(\Xi)}$. Indeed there are $2^{O(m)}$ possible blocks by specifying three supported
coordinates and their partners or duals. Each block has at most $2^{O(m)}$ elements since the
kernel in $R$ has this bound. The union before taking $Q$-conjugates is invariant under $E$
and~\eqref{eq:local-4} applies.
\item All tuples in~\eqref{eq:local-5} can be enumerated in time~\eqref{eq:local-L}, including
their simultaneous conjugates under $Q$. Before closing under $Q$ use $2^{O(m)}$ possibilities
at each of $b=O(\log m)$ steps, keeping complementary data. Apply~\eqref{eq:local-4} \emph{once
to the whole tuple} after this enumeration. For disjoint compatible blocks their supporting
spaces can be removed in sequence, giving precisely the required tuple enumeration. These
calculations are on projective natural actions and their specified preimages.
\item Let $H$ be a nonzero $E$-module on which~\eqref{eq:local-5} vanishes. Start at a nonzero
vector, apply any moving block difference and remove its support, retaining the chosen
complement. After fewer than $b$ steps the remaining blocks all fix the current nonzero vector.
Their generated subgroup $E_0$ has
\end{itemize}
\[
                             \log[Q:E_0]=O(\Xi).
\]
Indeed, the projective image in each factor contains the elementary group on the complement.
Deleting $u_i$ blocks costs $O((1+u_i)a_i\log q_i)$ in log index there by fixing the deleted
vectors, partners or duals successively, at cost at most $q_i^{O(a_i)}$ per block, and retaining
the elementary group on the orthogonal or linear complement. For formed spaces the pointwise
stabilizer of a nondegenerate deleted system acts on the complement, where the elementary group
has index $q_i^{O(1)}$ in the full isometry group. Sum using $\sum a_i\log q_i=O(m)$ and $\sum
u_i<b$, and add~\eqref{eq:local-4} and $\log|R|$.

These statements concern the graded group. We require no bound on a conjugacy class of a lift in $D$.

\section{Affine comparison with a common correction}\label{sec:affine}

It remains to solve the affine problem of Section~\ref{sec:input}.
We first build equivariant tests on points. A test need only
reduce the allowed coset, provided the calculation makes just
one recursive continuation after that reduction.

\subsection{Affine readings}

Let $H\le\GL_m(2)\times T$ have the notation
\[
      A=\ker(H\to T),\quad \pi:H\to Q,\quad J=\ker\pi,\quad
      D\triangleleft H,\quad E=\pi(D),\quad U=D\cap J ,
\]
as in the selection proof. Let $X$ be an affine $H$-space with a permutation source on its
direction. All actions are on the left. Let $\mathcal Q$ be a nonempty explicit set of points of
$X$, fix $q_0\in\mathcal Q$ and take
\[
               Z=\langle h\cdot q-q_0:h\in H,\ q\in\mathcal Q\rangle.
\]
This is the direction of their invariant affine span. It is obtained by linear closure from the
differences $q-q_0$ and the displacements of $q_0$ under generators. Assume $Z\ne0$.

On an explicit $H$-set of positions $j$ consider linear readings $f_j:Z\to L_j$ with transported
kernels. Take $L_j$ to be the image. Transported kernels means $h\ker f_j=\ker f_{hj}$ for the
linear action. There are genuine affine arrows
\begin{equation}\label{eq:affine-R1}
             f_j(z)\longmapsto
                    f_{hj}\big(h z+h\cdot q_0-q_0\big).
\end{equation}
This just uses the quotient of $q_0+Z$ by the respective kernels. In particular stabilizers act
affinely and the direction on each stabilizer has a source by subquotient of the original direction.

Assign to each $q$ the position list with values $f_j(q-q_0)$. To compute the transporter
between two such lists, align each possible position pair and compare their values with their
given affine arrow on the stabilizer. The resulting four tables are compatible. Use the
comparison of Section~\ref{sec:local} to get the full transporter of the lists. Every actual
match of the two points survives. The criterion for detection is elementary. If all $h\cdot q$,
$h\in H,\ q\in\mathcal Q$, have identical lists, every $f_j$ vanishes on $Z$. Thus one nonzero
reading forbids that outcome.

\proofpart{Readings from a short frame}

Suppose
\begin{equation}\label{eq:affine-R2}
       (Z^*)^U\ne0,\qquad
       (t_1-1)\cdots(t_b-1)\,(Z^*)^U=0
\end{equation}
for the disjoint tuples of the block argument, $b=\lfloor c\log_2 m\rfloor+1$. Here $(Z^*)^U$ is
an $E=D/U$-module. By that argument choose a subgroup $E_0\le E$ of log index $O(\Xi)$ in
$Q$ fixing a nonzero vector there. If the selection is empty,
take $D=U=E=E_0=1$, since $\log|Q|=O(\Xi)$ in this case. Put
\[
       H_0=\pi^{-1}E_0,\qquad D_0=D\cap H_0,\qquad R_0=(Z^*)^{D_0}\ne0 .
\]
Use positions $j=h H_0$ with evaluations on $hR_0$. These kernels are transported because
$D_0\triangleleft H_0$. The linear action on $L_{H_0}=R_0^*$ is trivial on $D_0$.
With~\eqref{eq:affine-R1} the group $D_0$ acts by translations. Its image is an invariant
subspace, computed by the span of generator offsets.

To compare values at the base position, quotient by those translations. Since $H_0=J D_0$, the
induced affine comparison uses just $J$, a subgroup of a permutation $2$-group times $T$. Use
the bounded affine operation with the inherited source. Include $D_0$ on lifting that answer.
Then correct one lift of a representative and lifts of stabilizer generators by translations
from $D_0$, retaining the kernel of its translation homomorphism. The corrections exist by
definition and are found by linear equations. The kernel is obtained one prime-field coordinate
at a time by permutation kernels on the prime-element set. This gives the entire answer. All
position pairs reduce to this calculation by transporting to the base.

\proofpart{Full affine comparison on small constituents}

Suppose the direction of $X$ is small on $A$, meaning every composition factor under $A$ has
prime-field dimension at most $m^c$. Use $\mathcal Q=\{x,y\}$ with the two given points. If
$Z=0$ the whole group passes. Otherwise~\eqref{eq:affine-R2} holds. In characteristic two use
fixed vectors for the $2$-group $U$ on $Z^*$ and the disjoint-block annihilation on small
constituents, including duals. In odd characteristic the odd-characteristic calculation makes
$D$ trivial on the direction, so~\eqref{eq:affine-R2} holds as well.

The resulting comparison of lists gives rejection or a proper necessary coset. Indeed passing
everywhere would identify the lists of $h\cdot x$ with that of $y$ for all $h$, making the
common list $H$-fixed and also identifying all $h\cdot y$. This contradicts detection above.
Shift and repeat on the original points in the smaller subgroup. Smallness and sources persist,
recomputing the selection for the subgroup. There are at most $\log|H|$ strict returns, each
with a single continuation. This proves full affine comparison on small constituents.

\subsection{Readings on a moving sum}

Now suppose the direction of $X$ is $V/C$ with $V=\bigoplus_i Y_i$. Assume $C$ is small on $A$,
$Y_i$ small on $A\cap H_i$, and $U$ acts trivially on the \emph{linear} sum $V$ and its row
names. We put no hypothesis on affine offsets of $U$. In particular no lifts of the affine
action to the original sum are used. Take any explicit $\mathcal Q$ with $Z\ne0$ as above.

Use linear operators on $V$ of the form
\[
                         F=(t_1-1)\cdots(t_b-1)
\]
for the disjoint tuples of~\eqref{eq:affine-R2}. They are well-defined since $D$ acts linearly
through $E$ on $V$. They kill $C$ by the block argument. Each therefore defines a linear map
$\overline F:V/C\to V$. All these tuples and their $Q$-conjugates can be listed at log cost
$O(\Xi)$ by Section~\ref{sec:frames}. All conjugates still kill $C$.

If every $\overline F$ vanishes on $Z$, then~\eqref{eq:affine-R2} holds. Indeed $U$ acts
trivially linearly, and on the dual take inverse elements, reversing the product. Apply the
short-frame readings directly.

Otherwise take positions given by all conjugates of a detecting tuple, together with a row $i$.
Use the readings
\[
                            f_{F,i}=\mathrm{pr}_i\overline F|_Z .
\]
Some reading is nonzero and the kernels are transported by simultaneous conjugation of the tuple
and movement of the row. At each position stabilizer the linear image is small on its top kernel
by inclusion in $Y_i$ and has a source by quotient from $Z$. Thus~\eqref{eq:affine-R1} gives the
individual comparisons by the \emph{full} small-constituent operation above. The comparison of
lists then uses the comparison of Section~\ref{sec:local}, as before. In both cases the
detection criterion above holds for the whole family $\mathcal Q$.

\subsection{Projecting to subsets of rows}

Write
\[
     M\le\GL_m(2)\times T,\qquad A=\ker(M\to T).
\]
Say that a module is small on $A$ when all prime-field composition factors on restriction to $A$
have dimensions at most $m^c$ for a fixed $c$. Write $I$ for a finite explicit $M$-set and
\[
                  V=\bigoplus_{i\in I}Y_i,\qquad W=V/C
\]
for modules over a prime field. The linear action on $V$ permutes the summands according to $I$,
with $C$ invariant. The action on $W$ may be affine with this linear part. In particular we need
no cocycle on $V$ lifting the given cocycle on $W$. Assume

\begin{itemize}
\item $W$ has a permutation source as in \cite[Definition~7.14]{YCL}.
\item $C$ is small on $A$, and $Y_i$ is small on $M_i\cap A$ at its row stabilizer $M_i$.
\end{itemize}

\emph{Claim.} Full affine point transport on $W$ takes time
\[
                          2^{O_c(\Xi)+\ut(C_0 m)}N^{O(1)} ,
\]
including arbitrary written length $N$, with prime and source degree counted by value. In
particular neither $\dim C$ nor $|I|$ needs any bound depending on $m$. The single-matrix input
is unrestricted sparse comparison alone.

\subsection{A comparison with precomputed local entries}

For any union $B\subseteq I$ put
\[
       V_B=\bigoplus_{i\in B}Y_i,\qquad C_B=\mathrm{pr}_B C,\qquad
       W_B=V_B/C_B .
\]
A point $x\in W$ projects to $x_B\in W_B$. Every $g$ induces an affine arrow from $W_B$ to
$W_{gB}$. Indeed the kernel of projection from $W$ is the image of the sum outside $B$, and its
linear image under $g$ is the corresponding kernel for $gB$. These arrows compose with no
ambiguity. Compute the offset by projecting the given offset. For a singleton abbreviate
$B=\{i\}$ by $i$.

Use a strengthened recursive input. For two given points $x,y$ suppose the four arrays of
cosets, allowing empty entries, are already supplied.
\begin{equation}\label{eq:affine-A2}
         L^{uv}_{ij}=\{g\in M:g i=j,\ g\cdot u_i=v_j\},
                     \qquad u,v\in\{x,y\}.
\end{equation}
There is \emph{no} size condition on the composition factors of the ambient $Y_i$ in this
strengthened problem. Keep the conditions on $W$ and $C$. For the original input
compute~\eqref{eq:affine-A2} by first aligning rows and then using the full small-constituent
operation on $W_i$. Indeed $W_i$ on its stabilizer is both a quotient of $Y_i$ and a quotient of
the restricted $W$. It has the required smallness and source.

Whenever restricting to a subgroup $H$ and replacing the two points by $a_u^{-1}\cdot u$ for
$u=x,y$, the new entries are
\begin{equation}\label{eq:affine-A3}
              H\cap a_v^{-1}\,L^{uv}_{a_u i,a_v j}\,a_u .
\end{equation}
This follows by composition of the affine arrows. Use the intersection operation of
Section~\ref{sec:local}. The formula permits repeating or swapping the two points by simply
reusing their entries. It applies also after restricting the rows to an $H$-invariant subset and
projecting points there. Thus a proper restriction never requires
recomputing~\eqref{eq:affine-A2} by a new recursive call.

For the empty set of rows the comparison is full. For a singleton use~\eqref{eq:affine-A2}. For
more rows, if movement is primitive or trivial use the layer and mark tests. Otherwise use the
row division below.

\subsection{The first failing layer}

Assume the row image $P$ of $M$ is primitive or trivial. We seek either the full answer or a
coset of a proper subgroup containing every solution. For a proper return shift the problem by a
representative and use~\eqref{eq:affine-A3} on the same row set. Inspect the new movement anew,
allowing a transition to row division. No structural property of $P$ needs to persist to that stage.

Take a composition series of the $M$-module $C$ by finite-field module algorithms, for instance
\cite[Proposition~5.13]{YCL}. Write it as
\[
      0=C^0<C^1<\cdots<C^s=C,\qquad
      D^a=\bigoplus_{i\in I}\mathrm{pr}_i C^a,\qquad
      W^a=(D^a+C)/C\le W .
\]
The spaces $D^a$ and $W^a$ are invariant for the linear action. We allow equality at consecutive
terms of these two latter filtrations. A point comparison modulo $W^s$ is precisely simultaneous
comparison of all singleton projections. Use the compatible entries~\eqref{eq:affine-A2} and the
non-affine operation. If the result is empty or proper, return it as a necessary condition.

Otherwise every group element passes modulo $W^s$. At any $a$ the condition that all elements
pass modulo $W^a$ is checked on the identity and generators, since it is equality of an aligned
point and all its generator images in the quotient. If every element passes modulo $W^0=0$ the
full group is the answer. In the remaining case choose $a$ with every element passing modulo
$W^a$ and at least one failing modulo $W^{a-1}$.

Then $x+W^a$ is invariant for the affine action and contains $y$. Work in its quotient by
$W^{a-1}$ with origin given by $x$. Its direction is
\[
 \begin{aligned}
           W^a/W^{a-1}
            &\simeq D^a/\big(D^{a-1}+(C\cap D^a)\big)  \\
            &\simeq \left(\bigoplus_{i\in I} Z_i\right)/C',\\
         Z_i&=\mathrm{pr}_i C^a/\mathrm{pr}_i C^{a-1},
      \qquad
         C'=\operatorname{im}\big(C\cap D^a\longrightarrow D^a/D^{a-1}\big).
 \end{aligned}
\]
Compute the affine offsets by the differences $g\cdot x-x$ in that layer. The direction has a
source by subquotient of $W$. The correction $C'$ is small on $A$ by subquotient of $C$. Each
$Z_i$ is a quotient on the row stabilizer of the \emph{same simple} $M$-module
\begin{equation}\label{eq:affine-A6}
                            S=C^a/C^{a-1}.
\end{equation}
In particular each $Z_i$ is small on $A\cap M_i$. None of these properties requires smallness of
$Y_i$ itself.

\subsection{An auxiliary mark on a primitive action}

Choose a transitive auxiliary $M$-set $\Omega$ such that $O_2(P_\omega)=1$ for each
$\omega\in\Omega$. If $O_2(P)=1$, including the trivial action, use a singleton. Otherwise use
the original rows. Indeed in this latter primitive case a nontrivial elementary abelian
characteristic subgroup of the center of $O_2(P)$ is regular. A point stabilizer in $P$ acts
faithfully and irreducibly on that translation space, so has trivial normal $2$-subgroup by the
fixed vector property.

Write $K=\ker(M\to P)$ and fix one mark $\omega$. Use the graded selection at $M_\omega$, with
top kernel $A_\omega=A\cap M_\omega$, producing $D$ and its normal $2$-subgroup $U$ there. Since
$U\triangleleft M_\omega$ and $O_2(P_\omega)=1$, we have $U\le K$. In particular $U$ fixes the
row names. Moreover $U\triangleleft K$ since $K\le M_\omega$.

In characteristic two, $S$ of~\eqref{eq:affine-A6} is semisimple on the normal subgroup $K$ by
taking the sum of translates of a simple $K$-submodule. Therefore $U$ is trivial on $S$, again
by fixed vectors and normality. In odd characteristic the entire $D$ is trivial on $S$ by the
odd-characteristic calculation and smallness under $A_\omega$. Thus $U$ acts trivially on every
$Z_i$. Thus the layer satisfies the hypotheses for the moving sum test.

Write $M$ for the current full group, $\Omega$ for its transitive set of marks, $\omega$ for the
base mark, and $b_\nu\in M$ taking $\omega$ to $\nu$. Take $b_\omega=1$. At this step there are
two points $x,y$ of the affine layer, and \emph{some element fails} to carry $x$ to $y$. Use the
moving sum test with
\[
            H=M_\omega,\qquad
            \mathcal Q=\{b_\nu^{-1}\cdot x,\ b_\nu^{-1}\cdot y:
                                                \nu\in\Omega\}.
\]
The linear hypotheses hold by the argument on the simple module~\eqref{eq:affine-A6} above. Also
$Z\ne0$. Indeed $Z=0$ would make all normalized points equal and $H$-fixed. Every $g\in M$ then
carries $x$ to $y$, by using $b_{g\omega}^{-1}g\in H$.

Form the four tables on marks. At $\nu\to\nu'$ the element comparing the lists of the two
normalized points is $b_{\nu'}^{-1}g b_\nu\in H$. These entries are available as whole cosets by
the preceding list calculations, and are compatible by~\eqref{eq:affine-R1}. Every solution
passes. If every $g\in M$ passes the cross comparison, then for every $\nu,\nu'$ and every $h\in
H$, applying $g=b_{\nu'}h b_\nu^{-1}$ shows that the list of $h b_\nu^{-1}\cdot x$ equals that
of $b_{\nu'}^{-1}\cdot y$. Taking $h=1$ first shows all normalized points have a common list.
Then arbitrary $h$ shows the common list is $H$-fixed. Consequently all $H$-translates of all
points in $\mathcal Q$ have that list. This contradicts detection. The comparison of
Section~\ref{sec:local} on the marks thus rejects or gives a proper necessary coset. Return to
the original row set at that node and restart after a proper restriction.

This uses just one nonzero reading on the joint affine span. It does not require the list of
each point individually to have a proper stabilizer.

\subsection{Dividing the row set}

In an imprimitive transitive action choose a nontrivial block system on $I$ with $v$ blocks of
size $w$, where $w,v\ge2$. For each ordered block pair $B,B'$ and each $r,s\in\{x,y\}$ compute
\begin{equation}\label{eq:affine-A7}
          \{g\in M:gB=B',\ g\cdot r_B=s_{B'}\}.
\end{equation}
First choose $a$ with $aB=B'$. Compare the two projections to $W_B$ of $r$ and $a^{-1}\cdot s$
by recursion under $M_B$, here denoting the setwise stabilizer of the block. The correction
$C_B$ is an image of $C$ on $M_B$ and $W_B$ is a quotient of the restriction of $W$. Their
required smallness and source follow. The local entries are given by~\eqref{eq:affine-A3},
because restricting to a row after projecting to $B$ gives exactly the original singleton
projection. Restore the shift to obtain~\eqref{eq:affine-A7}.

Now solve the strengthened problem recursively on the $v$ block names with summands $V_B$,
\emph{original} correction $C$, original affine action on $W$, and the
entries~\eqref{eq:affine-A7}. This is the identical point comparison with a different grouping
of its rows. In particular~\eqref{eq:affine-A7} only aligns block projections. Their internal
choices of corrections across different blocks still have to agree globally, which is enforced
by retaining $C$ in this last call.

For an intransitive action with some row moving, divide $I$ into two nonempty invariant subsets
$B,B'$. Compute just one cross comparison of the two projections in each block under $M$. If
either fails there is no solution. A nonempty answer already gives all four entries for that
block since it determines both point stabilizers and the reverse coset. Distinct blocks have
empty mutual entries. Make the same last recursive call with two fixed rows and the original
$C$. Here $|I|\ge3$, so the number of rows again decreases.

\subsection{Cost and scope}

The weight of a node with $n$ current rows is $n^5$. In the transitive split
\[
                         4 v^2 w^5+v^5\le (wv)^5 .
\]
For the intransitive split into sizes $i,j$ with $i+j=n\ge3$, we have $i^5+j^5+2^5\le n^5$. Thus
at each depth the number of nodes is at most the initial weight. The depth is at most the
initial row count. The strict returns of the layer and mark tests precede the split at a node,
cost at most $\log |M|$ stages there and never branch.

All affine modules at descendant nodes are restrictions and projections to unions of original
rows, with possible regrouping. Store explicit matrices, projected offsets and bases in those
same dimensions. The subgroup, shifts and cached entries use the initial group presentation with
generator compression after every operation. Affine and auxiliary objects of the layer and mark
tests are discarded immediately after their return. Consequently data size stays bounded by a
fixed polynomial in the initial presentation and written length, independently of the depth of
the divisions. In particular the single-matrix sparse multiplier in a local operation occurs
only once per bottom call, and no exponent of the original written length is multiplied down the
row tree. This proves~\eqref{eq:local-L}.

For clarity, the tests introduce at most a fixed number of nested
lists and affine calls. Their additional domains have size at most
$2^{O(\Xi)}N^{O(1)}$. In particular the individual comparison
at a row of a detecting tuple uses the small-constituent algorithm,
which itself needs only the frame test with final calls in
Lemma~\ref{lem:hall}. No row recursion is invoked at these positions.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:slots}]
The common correction algorithm and Section~\ref{sec:local} supply
the two local operations in Section~\ref{sec:kernel}. The latter
section first obtains intersection and then general restricted
tables. These supply operations 2 and 3 of
Section~\ref{sec:projection}. Operation 1 is the one-matrix
problem itself. All local calculations have just one factor
$2^{\ut(O(k))}$ and return compressed answers, so the claimed
time follows from the count there.
\end{proof}

\techpart{B}{Shortening the list in one space}
\section{Short comparisons on explicit domains}\label{sec:structure}

In Appendices B and C we work with a single binary matrix group.
Whenever we invoke Appendix A its top action is trivial, with
external bound two. The variable $u$ below measures an index.
An explicit orbit can be as large as the written input. Even
one point of a sparse list can have a much larger orbit.
We use $t\ge2$ for the matrix dimension and $l=t\log t$.

\begin{proposition}[A chain with bounded successive indices]\label{prop:chain}
Let $G\le\GL_t(2)$ and $H\le G$ be supplied by generators, $u=\log_2[G:H]$. There is a
deterministic construction of
\begin{equation}\label{eq:structure-1}
                 G=G_0\ge G_1\ge\cdots\ge G_a\le H,\qquad
                 \log[G_j:G_{j+1}]=O(t),\qquad
                 \log[G:G_a]=O(l+u).
\end{equation}
This takes $2^{O(l+u)}$ times polynomial input length, with the classical group and permutation
algorithms indicated below. \end{proposition}
We do not require the last subgroup to equal $H$. This permits the use of~\eqref{eq:structure-1}
on explicit actions. Applying~\eqref{eq:structure-1} directly to every point of a sparse list of
unbounded index would have an unjustified cost.

Pull back a transitive string domain from $G/H$ to $G/G_a$.
Equivariance and surjectivity preserve the transporter. Apply
Lemma~\ref{lem:occupied} with every leaf present. Each sibling
table has at most $2^{O(t)}$ positions per side, so by
Lemma~\ref{lem:rect} it needs just one short comparison, padding
the dimension by identity blocks. Intersect the answers for the
original orbits by short comparisons with two tags. The tree
construction also works for a group mapping onto the row group
provided one can solve its sibling tables.
Consequently the cost of explicit string comparison is
$2^{O(l)+\sparse(Ct)}$ times polynomial written length. The
extension of ambient dimension to $Ct$ uses identity blocks.
Explicit tables, when needed for this same group, work by
imposing the supplied entries at the leaves, with the original
row movement. For repeated leaves over the same row the
condition on any allowed element is unchanged.

\subsection{Two choices of classical factors}\label{sec:cover}

Let $\pi_0:G\to Q$ act on the simple grades of a composition
flag and let $U=\ker\pi_0$. Write $J$ for the solvable radical
of $Q$ and $\prod_i T_i$ for the socle of $Q/J$. Take the
selection in Section~\ref{sec:selection} with trivial top. Put
$f_i=\log q_i$, $r_i$ equal to the natural dimension, and
$m_i=f_i r_i$, using the full field in the unitary case. For
large enough cutoffs the retained factors have characteristic
two, $r_i>C'\log t$ with $C'$ as large a fixed constant as
needed, and
\begin{equation}\label{eq:structure-2}
  \sum_i m_i=O(t),\qquad m_i=\Theta(\log\mu(T_i)),\qquad
                  \log|T_i|=\Theta(f_i r_i^2).
\end{equation}
The constants in the degree comparison do not grow when the
cutoffs increase. Write $D_i$ for the commuting quasisimple lifts
in $Q$. We now need their natural covers. By
\cite[Lemma~6.3]{GKKL} at these ranks the elementary natural
groups $E_i$ are the universal central covers, using the
symplectic model in type $B$. In particular the orthogonal
groups here have trivial universal center. There is a surjection
\[
          \eta:E=\prod_i E_i\longrightarrow D=\prod_i D_i
\]
onto with central kernel. The discarded orders sum in logarithm to $O(l)$. Hence
$G^0=\pi_0^{-1}(D)$ has log index $O(l)$. Use
\[
              \widetilde G=\{(g,e)\in G^0\times E:
                                      \pi_0(g)=\eta(e)\}.
\]
This has a faithful binary representation of dimension $O(t)$ and projects onto $E$ with kernel
$U$. The central kernel over $G^0$ acts trivially on the original data. Computations use the
ordinary permutation presentations on binary vectors and the recognition in
Section~\ref{sec:selection}, including the maps on generators. In particular for the universal
lift take the subgroup of the paired product agreeing in the simple quotient, then its perfect
residual. The paired group is the graph of the map to $D_i$ times the second central kernel, so
this gives the graph.

For a second form of this statement retain instead only the nonalternating factors of log order
greater than $L R$, where $R\ge l$ and $L$ is a sufficiently large constant. The same
description of $E,D$ and~\eqref{eq:structure-2} holds. We no longer assert a small index for $D$
alone. The commuting group $P=C_Q(D)$ satisfies
\[
              \log[Q:DP]=O(l),\qquad
              \log |S|\le O(LR)
\]
for every nonabelian simple composition factor $S$ of $P$. Indeed the first quotient uses only
outer actions and permutations of the retained factors. For the second, the image of $P$ in the
socle has no retained coordinates. Indeed the quotient above the socle has log order $O(l)$, and
an automorphism trivial on $D/Z(D)$ is trivial on $D$ by perfection.

\subsection{Paying for a large binary constituent}\label{sec:gap}

We give the representation estimate also for a product of elementary groups on residual natural
spaces of dimensions between $r_i/2$ and $r_i$, allowing an orthogonal refinement of a
symplectic group. Use $r_i$ in the proof for the actual dimensions. All constants are uniform.
Take a nonzero simple binary module $Z$ of dimension $z$ for this product. A factor occurs when
it acts nontrivially.

\emph{Claim.} All but at most one occurring factor have combined log order $O(z)$. If one has
been excepted, its action on restriction has only natural or dual natural constituents,
including twists, of binary dimension $O(m_i)$.

Use the finite-group parametrization by restricted highest weights
and Steinberg's tensor product theorem in the form
of~\cite[Theorems~2.1--2.3]{Luebeck}. We include the dimension
argument, since the field degree in it is important. For a single
group of natural dimension $n$ and field degree $f$ there are
$f_0$ binary digits, with $f_0=f/2$ for the unitary group and
$f_0=f$ otherwise.
A nonzero binary restricted weight has module dimension at least $c n$ for an absolute $c>0$,
and at least $c n^2$ unless natural or dual. Indeed its Weyl orbit is present in the weight set.
In type $A$, dominant coordinates in decreasing order have consecutive differences at most one.
Unless just one coordinate differs from all the others, the permutation orbit has at least
$\binom{n}{2}$ members for large rank. A single exception gives the natural or dual natural
weight. For types $C,D$ take absolute coordinates and signed permutations, with only even sign
changes if required. Two or more nonzero coordinates already give an orbit of size at least a
constant times the square of the rank, by choosing supports and signs. This includes
half-integral spin weights with every coordinate nonzero. A single nonzero coordinate in a
restricted dominant weight gives the natural weight.

Over the algebraic closure the module splits into a Frobenius orbit of tensor products over the
different factors. In one such tensor product let $a_i$ be the number of nonzero restricted
digits on a participating factor. Each digit has dimension at least $c r_i$ and a nonnatural,
nondual digit at least $c r_i^2$ for an absolute $c>0$. These lower bounds use sufficiently
large ranks. Frobenius rotates the digit support of length $f_i$ or $f_i/2$ in the unitary case.
By the defining Frobenius on the finite fixed-point group, the possible graph automorphism on
wrapping fixes the property of being nonzero. Thus the orbit length is at least $f_i/(2a_i)$,
since the nonempty support has at least this many distinct translates. With $b$ participating
factors we get, for each such $i$,
\[
           z\ \ge\ \frac{f_i}{2a_i}
                   (c r_i)^{a_i}\prod_{j\ne i} c r_j .
\]
Temporarily reserve a factor of maximum $r_i$. For every other factor use that maximum as one
term of the product on the right, and $c r_j\ge2$ for the others. Then $f_i r_i^2=O(2^{2-b}z)$
since $(c r_i)^{a_i-1}\ge a_i$ at these ranks. Their sum is $O(z)$. For the reserved factor
itself $f_i r_i^2=O(z)$ if $a_i\ge2$ or a digit is nonnatural and nondual. Otherwise only twists
of its natural or dual action occur. The restriction to that factor is semisimple by normality,
and the natural action is defined over the field of size $2^{f_i}$. Its binary constituents have
dimension $O(f_i r_i)$. This proves the claim, including the trivial case.

In the single-digit case the orbit of the natural action has length $f_i$. In the unitary case
the half turn gives the distinct dual, and otherwise distinct positions give distinct restricted
parameters. Thus binary descent gives exactly the restriction of scalars of the natural module
or its dual. Its endomorphism field is the full natural field, by the finite-field simple
algebra decomposition. In particular any other nontrivial simple binary module of one factor has
dimension $\Omega(f_i r_i^2)$.

The choices are effective without computing highest weights. Test each supplied factor for
trivial action. Drop all but a maximum-rank one. Refine the restriction to this last factor to a
binary composition series. If some dimension exceeds the bound for a natural restriction, drop
this factor as well. The bound just proved pays for every discarded group. All module
calculations here use finite-dimensional algebra operations on generated matrix algebras as in
\cite[Proposition~5.16]{YCL}. In particular the ambient module of a triangular layer can have
dimension quadratic in $t$, and no enumeration of its vectors is used.

A useful further consequence is that \emph{each simple binary grade of the original space}, upon
restriction to the product, has an invariant refinement whose individual grades see groups of
combined log order $O(t)$ together with at most one further factor. For this consequence use a
composition flag after restriction. It can be refined further for every subgroup of the covered
group, keeping this support bound from the full product.

\subsection{Building the chain}
\begin{proof}[Proof of Proposition~\ref{prop:chain}]
First refine $G\ge G^0$ above at total log cost $O(l)$. This can be done with jumps of log size
$O(t)$. Take a composition series of the quotient. A cyclic simple factor has order at most
$2^t$ by the faithful vector permutation model of $G$. For each nonabelian simple section take a
faithful permutation action of degree at most $2^t$ and refine by its point stabilizer chain. As
in Section~\ref{sec:selection}, follow a stabilizer chain until the image first drops in the
simple section and take the action on the cosets of this proper image. Take preimages. For the
remaining chain work in $\widetilde G$, writing $H_1$ for the preimage of $H\cap G^0$. Its log
index is at most $u$. Projecting a chain back does not increase successive indices.

Let $\pi:\widetilde G\to E$ be the projection. We first make
a chain in $E$ and take preimages.
Inside $\pi(H_1)$ take a product $D'=\prod D_i$, each $D_i$ either trivial or an elementary
group on a residual natural space of dimension at least $r_i/2$, fixing a complementary block.
Its log index in $E$ is $O(u+t)$, and
\[
           \sum_i m_i h_i=O(u+t),
\]
where $h_i$ counts the deleted dimensions including a possible extra one for a quadratic
refinement. A trivial group costs $h_i=r_i$.

Here is the index argument, using opposite projections. For $J=\pi(H_1)$ take $J_i^+$ to be the
projection to $i$ of members trivial on preceding factors and $J_i^-$ the analogous projection
for following factors. For either sign the log indices sum to $\log[E:J]\le u$. Put
$u_i=\log[E_i:J_i^+]+\log[E_i:J_i^-]$. The commutator subgroup of $J_i^+\cap J_i^-$ lies in $J$
on that factor alone, by lifting the two elements with opposite conditions. If $u_i\ge c f_i
r_i^2$ for an absolute small constant $c$, discard the factor. Otherwise
\cite[Theorem~E.2.5]{CL} gives a perfect residual group in this intersection with
$h_i=O(1+u_i/m_i)$. To see that its little-oh hypothesis suffices for a fixed sufficiently small
ratio, suppose no such ratio and uniform deletion bound worked even at growing ranks. Taking
failures at ratios tending to zero with required constants tending to infinity contradicts that
theorem. The explicit estimates in its proof, in particular (E.2.3), allow the ratio to be taken
small enough to leave half the dimension. Perfection puts the residual group in the supported
copy in $J$. This proves the claimed total charge. Enumerate deleted frames, complementary dual
frames where needed, and quadratic refinements, testing supported elementary generators for
membership. Their total log search size is $O(t+u)$. A refinement is specified by one field
value per basis vector. The supported groups may be generated using the short roots in E.2.2.

There is a chain from $E$ down to $D'$ with each log index $O(t)$. Fix any required quadratic
refinements and the deleted primal and dual frames one vector at a time. On the complements one
is between the supported elementary groups and their full groups, of joint log index $O(\sum
f_i)$. For discarded factors fix a whole basis. The total log index is the stated $O(u+t)$ by
this same construction. Use the preimages in $\widetilde G$.

Order the strictly upper off-diagonal matrix blocks on the original composition flag by
increasing distance from the diagonal, breaking ties arbitrarily. Killing successive blocks
defines a series
\[
                     U=U_0\ge U_1\ge\cdots\ge U_b=1
\]
of subgroups normal in $\widetilde G$. The factor $A_j=U_j/U_{j+1}$ embeds as a binary subspace
of a single space $\operatorname{Hom}_2(X_q,X_p)$ between simple layers. Conjugation acts there
through the two diagonal actions. This follows by multiplying block triangular matrices, since
all contributions from entries at smaller distance have already vanished. Compute kernels and
images by ordinary linear algebra with the generating matrices. In particular these elementary
abelian homomorphisms may be computed one bit at a time by permutation kernels of degree two.

Each $A_j$ is a binary module under $E$. In
\[
              W_j=A_j/\operatorname{im}(H_1\cap U_j)
\]
the denominator is invariant under $\pi(H_1)$, so take a composition series for $D'$. The sum of
the dimensions of all resulting simple terms is $\log[U:U\cap H_1]\le u$. Apply
Section~\ref{sec:gap} to every term of dimension greater than $C_0t$ for a sufficiently large
absolute $C_0$. Simultaneously discard from $D'$ the factors paid for by these terms. The total
additional log index is $O(u)$. Call the result $D''$ and put $H'=H_1\cap\pi^{-1}D''$. Reach the
preimage of $D''$ again by fixing one vector at a time on the discarded factors. On restriction
to $D''$ all $W_j$ have composition flags with jumps of size $O(t)$ in dimension, including the
refinements of the natural restrictions in Section~\ref{sec:gap}.

Finally $\pi^{-1}D''=H'U$. Between $H'U_j$ and $H'U_{j+1}$ adjoin to the latter the inverse
images in $U_j$ of the successive subspaces of the flag on $W_j$. These are subgroups by
invariance under $H'$ and the additive factor law. The indices are exactly two to the
corresponding dimension differences, because $H'\cap U_j=H_1\cap U_j$. The resulting chain ends
at $H'$. This proves~\eqref{eq:structure-1}.

The computations of the flags, kernels and preimages are polynomial on the covers of size
$2^{O(t)}$ and the binary matrix data. Enumeration of the residual frames takes $2^{O(u+t)}$
with the cost bound in the opposite projection argument. Searching through all coset-tree nodes,
even including the preliminary composition chain, fits the stated bound. When $t$ is bounded the
result follows directly.
\end{proof}

\section{Lists when the simple factors are bounded}\label{sec:passive}

\begin{proposition}\label{prop:passive}
Let $G\le\GL_t(2)$ and let each nonabelian simple composition factor $T$ of $G$ satisfy at least one of
\begin{equation}\label{eq:passive-1}
                     \log\mu(T)\le j,\qquad \log|T|\le b.
\end{equation}
Use $b\ge t\log t$. Write $n$ for written length, with arbitrary lengths and indices allowed.
Suppose first that $j=0$. We show that sparse tagged cosets, including compatible tables and
explicit strings, can be compared at cost
\begin{equation}\label{eq:passive-2}
                            2^{O(b)} n^{O(1)} .
\end{equation}
Only elementary group operations and the structural, intersection and local kernel-search inputs
given here are used.

Suppose instead $j$ is at least a fixed positive fraction of $t$, or both are on a common scale
with $t=O(X)$ and $j\ge\alpha X$ for fixed $\alpha>0$.
Then multiply~\eqref{eq:passive-2} by at most $2^{\ut(c_1j)}$ for an absolute
$c_1$ independent of $b$ and $\alpha$.
\end{proposition}

Here and below the cutoff for direct finite computation may depend
on the fixed fraction $\alpha$. Only the case $j=0$ is needed for
Theorem~\ref{thm:length}. We give the other case at the same time
to track the dimension of short recursive calls.

\proofpart{The coordinates}
Work first on the covered group $\widetilde G$ of Section~\ref{sec:cover}. The initial coset
trials and all transfers of the input have log overhead $O(t\log t)$. In a trial for $G^0$
translate one side, then intersect the original one-position transporters with $G^0$. The
resulting orbit tags and cosets are given by the equivalence classes of nonempty transporters.
Lift to the full preimages on $\widetilde G$. Retaining the union of all successful cosets on
return gives exactly the desired transporter. Use \cite[Theorem~7.3]{QZ} for intersections
throughout, in a bounded number of copies of an $O(t)$-dimensional representation.

We have an exact sequence
\[
                  1\to U\to\widetilde G\longrightarrow
                               E=\prod_i E_i\to 1,
\]
where $U$ is binary unitriangular. Call a collection of coordinates affordable if it consists of
a bounded number of coordinates of binary natural dimension $O(j)$ together with coordinates of
combined log order $O(b)$. In the first case $j=0$ the latter condition alone is used. Each
single coordinate qualifies by~\eqref{eq:passive-1}, the order of the center
and~\eqref{eq:structure-2} in Section~\ref{sec:cover}. Only constantly many unions of such
collections will occur in an individual request.

Take a composition flag of the original binary module refined on restriction to $\widetilde G$
as in Section~\ref{sec:gap}. Each grade action factors through an affordable collection.
Although a grade can have large binary dimension, the factors it sees other than one have
combined log order $O(t)$. The map to $E$ still has kernel $U$, which acts trivially on these
grades. Order the strictly upper triangular blocks on this flag by increasing distance to the
diagonal. Killing them in that order gives a series
\[
                       U=U_0\ge U_1\ge\cdots\ge U_a=1
\]
normal in $\widetilde G$. Each $U_i/U_{i+1}$ embeds as a binary submodule of the homomorphisms
between two grades. Its conjugation action therefore factors through an affordable collection,
with at most two of the exceptional coordinates. This is a fixed series for all subgroups used
in the proof. If two copies of the group are used, apply the construction separately to each copy.

\subsection{Compatible tables whose row movement uses few coordinates}

Let $J$ be a subgroup of the cover or its square. Suppose movement of all rows in a compatible
table factors through projection onto one specified affordable collection, with image $P$. The
number of rows is unrestricted. A compatible table gives the coset or emptiness for matching a
row and its value to another row and its value, including the two self comparisons, with
identity, inverse and composition laws. The same row movement is included in each transporter.
We compute its whole solution at cost~\eqref{eq:passive-2} with the stated additional factor
when needed. This statement remains true with arbitrary correlations across all hidden coordinates.

For any request in a subgroup of just an affordable product, try cosets of the kernel on the
coordinates charged by order. There are $2^{O(b)}$ such cosets. After a shift the group embeds
in a single binary linear group of dimension $O(j)$ by block sum. Use the unrestricted
one-matrix comparison for lists and compatible tables. For affine transport use
Section~\ref{sec:affine} with trivial top ($u=2$) in dimension $m=O(j)$, padded to at least $j$. Its
bound~\eqref{eq:local-L} uses the same one-matrix comparison on dimension at most $c_1j$ after
increasing the absolute $c_1$. Here we may cap $j$ at $t$ since all the simple sections have
degree at most $2^t$. Each correction and each individual summand below has dimension $O(t^2)\le
m^4$ for large enough $t$, and the permutation sources pass to restrictions. The additional
$O(m\log m)$ in the logarithm fits in $O(b)$. For $j=0$ test directly on the listed elements.
Lift each answer and combine all successful cosets. Such trials are local and do not initiate
separate continuing descents.

Here are details on the reductions to those operations. Use the kernel search
of~\cite[Chapters~8--10]{YCL} with the adjustments of Section~\ref{sec:kernel}. The original
entries can be rebuilt under restriction by matrix intersection. During one search keep the
original group $J$, kernel $K_0=\ker(J\to P)$ and the map to $P$. At a stage modulo
$R\triangleleft J$, $R\le K_0$, the kernel $K=K_0/R$ fixes the rows. The search either gives the
whole result or a single proper necessary coset in which to restart. A nonfull projected table
permits a single descent, while a full projection leads to the following tests. If the remaining
kernel is trivial use the table algorithm on $P$.

\emph{Elementary layer.} Let $S$ be a minimal nontrivial normal subgroup of $J/R$ in the
solvable radical of $K$. Write it as $B/R$ with $B\le K_0$. Conjugation on $S$ factors through
one affordable collection. Indeed intersect $B$ with the successive kernels killing the $E_i$
coordinates, then with the $U_i$ series above, and take images in $S$. The images are normal in
$J/R$ because the coordinates are named. They jump from $S$ to $1$ in a single step. For a
coordinate step conjugation factors through that coordinate, and for an additive step it factors
through the two grade actions. Moreover $\dim_{\mathbb F_p}S=O(t^2)$ by the order of the
original cover.

Use \cite[Lemmas~10.1--10.3]{YCL} before the simple-module reduction. When projection modulo $S$
is full, the lift equation is an affine transport problem on
\[
                   V=\left(\bigoplus_{i\in I} S/J_i\right)/\delta S
\]
where $J_i$ are the individual kernels and $\delta$ is the simultaneous map, with one common
sign. Both the row and conjugation actions factor through the union of the indicated
collections. Its kernel $F$ in $J$ can still act by translations in $V$. Let $L$ be their image.
It is an invariant subspace of dimension at most $\log|J|=O(t^2)$. Pass to $V/L$ and apply the
affordable product procedure. This is exactly the allowed module, with discarded space the
preimage of $L$, of dimension $O(t^2)$. The direction and single-row modules have permutation
sources, by the construction of Lemma 10.3 and restriction to the individual row stabilizer. The
prime is charged by value and is at most the faithful permutation degree. Correct the lifted
representative and generators by translations from $F$, and restore the whole translation kernel
using linear equations or prime-degree kernels. See Section~\ref{sec:input}. This computes the
affine step even if $F$ has a nonzero offset.

\emph{Nonabelian layer.} In the radical-free case the image of the intersection of $K_0$ with
the original triangular kernel is trivial in $K$, since that image is a normal $2$-group. For
the individual minimal normal subgroup $D$ of $K$ under inspection use the same filtration on
its preimage inside $K_0$. The images in $D$ are normal in $K$ and drop from $D$ to $1$ at one
of the coordinate steps. The kernel on that single coordinate inside $K_0$ centralizes $D$
modulo $R$, by taking commutators with preimages from the upper term at the drop. Thus inside
the stabilizer of $D$ the kernel on $P$ and that coordinate is contained in the preimage of
$C_K(D)$. This gives the local action required in \cite[Lemmas~9.2, 9.5, 9.11 and Proposition
9.13]{YCL} by a section of an affordable product. Use the link domains of
Section~\ref{sec:kernel} for the calculation with simple factors. Generators of a quotient
action can always be pulled back to the original stabilizer, then pushed to the specified
product with its kernel included. The table of the resulting individual comparisons moves through $P$.

These are the only changes to the kernel search. The number of elementary calculations and local
requests is polynomial in the cover size and the written tables. The degree bound for
bookkeeping in the search may be polynomial in the actual permutation cover, with the local
algorithms charged separately. There is no invocation of general intersection at the composition
width of that cover. A restart imposes a proper subgroup at the original level, so there are at
most $O(t^2)$ restarts. This proves the claimed table bound.

\subsection{Sparse comparison on the original extension}

Intersect the answers for the occupied orbits. In one such orbit
with base stabilizer $B$ apply Lemma~\ref{lem:occupied} to
\[
  \widetilde G=B N_0\ge B N_1\ge\cdots\ge B N_q=B ,
\]
where the $N_i$ first kill successive coordinates of $E$ and
then follow the $U_i$ series above. Each is normal in
$\widetilde G$. At level $i$ we compare the bare children in
$M/(B N_{i+1})$ under $M=B N_i$, then apply the preceding table
algorithm to the decorations. We need to see why the resulting
row action uses only an affordable product.

\proofpart{Coordinate step}

Let $e$ be the new coordinate and $A$ the preceding ones.
Apply Lemma~\ref{lem:fiber} with $L=\widetilde G$ and the given
projections $\pi_A,\pi_e$. The projection onto their union has
kernel $N_{i+1}$. Thus the child at $v\in N_i$ is represented by
$v_e C_e$ with $C_e=\pi_e(B\cap N_i)$, and~\eqref{eq:fiber}
is its exact movement. The two copies of $E_e$ form one
affordable product. Intersect the transporter of each pair with
the actual image in that product, then compare the bare keys.

Row movement still uses just this pair. Impose the decorations
on the first coordinate in the lifted subgroup of
$\widetilde G^2$ and project back to $M$.

\proofpart{Additive step}

Now write the current term as $U_i$ and put
\[
               W=(U_i/U_{i+1})/\operatorname{im}(B\cap U_i).
\]
The children are precisely an affine copy of $W$ and $M=U_i B$. The first factor acts by
translations, and $B$ acts by conjugation on the quotient. The linear part is well-defined on
$M$ since $U_i$ acts trivially on the additive layer. It factors through the two grade actions
above. Compute these coordinates and shifts by the projection to the additive layer, using the
factorization in $U_i B$, or by evaluating the affine generator actions in this generated group.

Choose an occupied child at the source. Try every occupied target child as its image, at most
the length of the list. The transporter for this individual pair is supplied by the two cosets
at the current chain level. After their alignment take the source child as origin. Now the bare
action is linear through an affordable projection. For individual vector pairs in $W$ its
transporters under the projected subgroup are given by the small-module affine algorithm, or by
enumeration when $j=0$. The dimension is at most $t^2$. This module is a quotient of an
elementary section of the original triangular kernel, so has the required source. The coherent
entries give the bare comparison by the sparse algorithm on that same projection. On success
apply the compatible-table algorithm to the original decorations in the resulting coset. Here
the row movement factors through the same linear projection because of the one fixed origin.
Combine successful origin trials. No factor for the number of images is carried to the
comparison at the next level.

\proofpart{Accounting}

The chain has polynomial length in $t$. Lemma~\ref{lem:occupied}
charges the origin trials only at their own level. Use shortened
answers on at most two copies of the original cover. All row tables in this algorithm and each individual local request have size at
most $2^{O(b)} n^{O(1)}$. Computations through a quotient on one of the selected coordinate
products always take the full preimages of point or subgroup constraints, including any kernel
over that quotient. The largest call with the additional algorithm of
Proposition~\ref{prop:passive} uses total binary dimension $O(j)$ independent of the number of
levels and of the order allowance. Together these prove Proposition~\ref{prop:passive}.

\section{Witnesses using vectors and covectors}\label{sec:witness}

A count table on a coset space can be too large to write down.
We will replace it by a table on a much smaller action. The next
lemma supplies this action when a subgroup of a classical product
has large index. Both primal and dual vectors are useful, even
when the ambient groups are special linear.

\begin{lemma}\label{lem:mixed}
Let $E=\prod_i E_i$ be a product as in Section~\ref{sec:cover},
with
\begin{equation}\label{eq:witness-1}
  \sum_i m_i\le Mt,\qquad \ell\ge t\log t,\qquad
                  f_i r_i^2>L\ell
\end{equation}
for a fixed $M$ and sufficiently large $L$. For any $H\le E$
either $\log[E:H]=O(\ell)$ or there is a tuple $\tau$ of vectors
and covectors in the indicated factors of total bit size
$O(\ell)$ such that
\begin{equation}\label{eq:witness-2}
                       |E\tau|>2^{2\ell}|H\tau|.
\end{equation}
The bounds are uniform for all large enough $L$. Such a witness,
when required, can be found in $2^{O(\ell)}$ time times polynomial
input length.
\end{lemma}

\subsection{Orbit sizes}

Write $s_i=r_i$ and temporarily use $t$ also for a local list
length in the next two counts.
We use the usual elementary groups $\operatorname{SL}$, $\operatorname{SU}$, $\operatorname{Sp}$
and $\Omega$. The orthogonal spaces have even dimension with nondegenerate polar form. For a
list of $t\le s/100$ independent vectors or independent covectors in a factor of field dimension
$s$, binary length $m=fs$, its log orbit is at least
\begin{equation}\label{eq:witness-3}
                          ft(s-t-1)\ge0.95mt .
\end{equation}
All logarithms in what follows are binary. Use the extension count for formed spaces. After $k$
entries, enclose them in a nondegenerate space of dimension at most $2k$ and take a hyperbolic
plane in its complement. Solve the cross pairings on the enclosure, vary the remaining
complement freely, put one coordinate on the plane equal to one, and choose the other for the
desired norm. This gives at least $|F|^{s-2k-2}$ independent extensions, admissible by
elementary frame extension~\cite[Section~E.2]{CL}. In this range the frame and its partners
still leave a complement of dimension at least $s-2t$, so the determinant or orthogonal coset
can be adjusted on the complement, as in the proof there. The alternating case has no norm
condition and follows also by allowing the full symplectic action in this count. The dual case
follows by the nondegenerate pairing. Special linear groups use the independent-vector count
with determinant adjustable off the list.

If $E_i=\operatorname{SL}$, the stronger bound for a list of $t$ independent vectors together
with $t$ independent covectors is
\begin{equation}\label{eq:witness-4}
                          ft(2s-t-2)\ge1.95mt .
\end{equation}
Indeed prescribe the matrix of pairings. Regard the vector list as an injection $u:F^t\to F^s$
and the covectors as a surjection $z:F^s\to F^t$. Pairs with the same $zu$ are equivalent by a
linear map. To see this send the given vector list to the other, extend on $\ker z$ to the
corresponding kernel using the prescribed map on $u(\ker(zu))$, then lift a basis complement of
$\operatorname{im}(zu)$ in $F^t$ on both sides. Adjust determinant on one free kernel coordinate
since $s>2t$. Each new vector has at least $|F|^{s-1}$ choices. After choosing the vector list,
at each covector there are $|F|^{s-t}$ choices with the prescribed values, and fewer than
$|F|^t$ are excluded by independence. This proves~\eqref{eq:witness-4}.

Choose an even integer for each factor,
\[
                       h_i=2\left\lceil C\ell/(2m_i)\right\rceil .
\]
Here $C$ will be large enough for the fixed constants below. We have
\[
               C\ell\le m_i h_i\le (C+2M)\ell,\qquad
               h_i\le s_i/100 ,\qquad m_i\ge\sqrt{L\ell}.
\]
Take $L$ large \emph{after} $C$. We may take $\ell$ sufficiently large. Smaller $\ell$ are
covered by increasing the index constant.

\subsection{A large irreducible section}

At one factor omit its index. Write $F$ for the scalar field,
$r=s$, $m=fr$ and $h=h_i$.
If any invariant space has dimension between $h$ and $r-h$ take independent vectors in it or in
its annihilator, whichever is smaller. This gives a witness by the orbit bound. Otherwise there
is a simple constituent $S=B_1/B_0$ over the original field $F$, with both $\dim_F B_0$ and
$\operatorname{codim}_F B_1$ less than $h$. Its binary dimension $n$ satisfies $0.98m\le n\le
m$. Write $J$ for the current image of $H$ on $S$. We give the following alternatives.

\begin{itemize}
\item An ordered tuple of $h$ independent $F$-vectors in $S$ has $J$-orbit of log size at most
$nh/2+C_2\ell$.
\item The image $J$ has a normal quasisimple group $D$ with nonalternating simple quotient $T$ satisfying
\begin{equation}\label{eq:witness-6}
             \log[J:D]\le c_1 n\log(2+n),
                \qquad \log|T|> C_0 \ell .
\end{equation}
The $D$-action on $S$ is binary irreducible, natural or dual natural up to twists and restriction of scalars.
\end{itemize}

Here $c_1$ is absolute, and $C_0$ can be taken as large as needed before fixing $C_2,C,L$. The
first alternative gives a witness for $C$ sufficiently large. Lifting the vectors adds at most
$fh^2\le 0.01mh$ to the log orbit, while the full orbit has log size at least $0.95mh$.

To prove the alternatives, if $S$ is reducible over the binary field choose a simple binary
summand. Its $F$-multiples span $S$ by $F$-irreducibility, so the summand has binary dimension
at most $n/2$ and spans over $F$. This gives the first assertion.

Otherwise use Section~\ref{sec:cover} on $J\le\GL_n(2)$. The normal $2$-group is trivial, by
irreducibility. The subgroup $D_*$ normally obtained as an image of the elementary product has
\[
                      \log[J:D_*]\le C_* n\log(2+n)
\]
with $C_*$ absolute, using just a fixed cutoff for this invocation. Restriction of $S$ to $D_*$
is semisimple and if reducible is spanned by simple submodules of common dimension at most
$n/2$. Indeed translates of one simple submodule span $S$. Choose $h$ vectors independent over
$F$ from the union of these submodules, possible since the union spans. Each vector has
$D_*$-orbit of size at most $2^{n/2}$, so the \emph{whole tuple} has $J$-orbit of log size at
most $nh/2+C_*n\log(2+n)$. The index is charged just once.

If restriction to $D_*$ is irreducible, apply Section~\ref{sec:gap} to this simple module for
its elementary product. All but at most one occurring factor have combined log order $O(n)$.
Every factor in that product occurs, by faithfulness on the image and the nontrivial simple
central quotient at each factor. If there is no exception we again obtain the first alternative
by the order bound. Otherwise take $D$ to be the image of the exceptional factor. Even without
normality in $J$ yet, $D$ is normal in $D_*$. If reducible, repeat the preceding small submodule
argument, using translates under $D_*$ and $\log[J:D]\le C_*n\log(2+n)+O(n)$. If irreducible,
its centralizer on $S$ consists of field scalars by Schur's lemma and finite division rings. The
other perfect factors would be trivial. Consequently $D=D_*$, which is normal in $J$. Its action
is natural or dual natural up to twists as in the constituent estimate. The scalar center has
log order at most $n$, so $\log |T|\le C_0\ell$ gives the first alternative. This
proves~\eqref{eq:witness-6}.

\subsection{The field and form on a surviving constituent}

In the second alternative the module for the universal cover
is a natural or dual module. Indeed $n\le Mt$ and $\log|T|>C_0\ell$,
so Section~\ref{sec:gap} excludes every other nontrivial simple
module for sufficiently large $C_0$. Its binary endomorphism field
is the full natural field $K$. This will also apply under an
isomorphism of two simple quotients, since the argument takes
place on their universal cover.
In particular $F$ embeds in $K$ through the given scalar maps, since $J$ acts $F$-linearly. If
$F\ne K$, fix $\alpha\in K\setminus F$. Choose $h/2$ pairs
\[
                                u_j,\alpha u_j
\]
jointly independent over $F$. If the earlier span is $W$, bad next $u$ belong to the union of
$(c+d'\alpha)^{-1}W$ over $[c:d']\in\mathbb P^1(F)$. This is proper by $\dim_F W<h$ and $\dim_F
S\ge 0.98s$. The log orbit under $D$ is at most $nh/2$. Under $J$ it increases by at most $c_1
n\log(2+n)$, paid once. This gives~\eqref{eq:witness-2} as before.

Thus $F=K$ on the surviving constituent. Put $\delta=s-\dim_F S<2h$. Let $\gamma=1$ for an
ambient special linear factor and $\gamma=1/2$ for the other ambient factors. In every case
except the one below we have
\begin{equation}\label{eq:witness-7}
              \log |D|\ge \gamma f(s-\delta)^2-O(m).
\end{equation}
Use the classical order formulas, in which the leading exponent in the dimension is one for
linear groups and one half for the other groups, including the unitary case with the full field.
This only compares orders, so we need no list of embeddings of one type of formed group in another.

The exception to be treated is an ambient $\operatorname{SL}$ and a formed action of $D$ on $S$.
Its nondegenerate alternating, polar or hermitian pairing gives a $D$-equivariant semilinear
bijection $\beta:S\to S^*$. Choose $h$ independent vectors $u_j$ of $S$ and use the whole list
\[
                    (u_1,\ldots,u_h,\beta u_1,\ldots,\beta u_h).
\]
Under $D$ this has log orbit at most $nh$, and~\eqref{eq:witness-6} adds at most $c_1
n\log(2+n)$ for $J$. Lifting both parts to the ambient vector and covector spaces adds at most
$2fh^2$. The full log orbit is at least $1.95mh$ by~\eqref{eq:witness-4}, proving~\eqref{eq:witness-2}.

\subsection{Ties between two factors}

Suppose no witness has been found. For each factor we have $S_i,J_i,D_i,T_i,n_i$ as
in~\eqref{eq:witness-6} and~\eqref{eq:witness-7}. In the image $\bar H\le\prod J_i$ take
\[
                        H'=\bar H\cap\prod D_i .
\]
Choose $C_3=C_3(M)$ so that $\sum_i c_1 n_i\log(2+n_i)\le C_3\ell$ by~\eqref{eq:witness-1}. Then
$H'$ is normal with $\log[\bar H:H']\le C_3\ell$. Choose $C_0>C_3+1$ in~\eqref{eq:witness-6}.
Then $H'$ surjects to every $D_i$. Its projection is normal in $J_i$ and contained in $D_i$. A
proper image would give a quotient of $J_i$ with $T_i$ as a section, exceeding the index bound.

The image of $H'$ on the product of the simple quotients is subdirect, so either it is the full
product or there are two factors $i,j$ whose projections are related by an isomorphism $T_i\to
T_j$. This elementary fact follows by induction. For the last factor take the kernel of
projection on the others. If it does not give the last simple group separately, the last
coordinate is a surjective homomorphism from the previous product when all earlier pairs were
independent. Since the factor images commute and are normal, exactly one maps onto that simple group.

In the linked case use a common universal central cover for $T_i,T_j$ with the two specified
maps. Apply Section~\ref{sec:gap} to its actions on $S_i,S_j$. Both have the same natural field
and the same natural dimension. After choosing $S_j$ or its dual, there is a semilinear
bijection intertwining the two cover actions. Indeed both modules pulled back to this cover are
natural up to twists and dualities. Equivalently a binary intertwiner between the indicated
modules transports their full commuting fields and so is semilinear. This applies to every
isomorphism between the simple quotients by pulling back the representations before invoking the
dimension gap.

Let $t=\min(h_i,h_j)$, $n=n_i=n_j$. Choose $t$ independent vectors of $S_i$ and the intertwined
vectors or covectors on the other factor. Under the common cover the log orbit is at most $nt$.
Any pair induced by $H'$ differs from the action of some common lift by central elements on the
two coordinates. This adds at most $f_i+f_j$ to the log orbit because the centers act by field
scalars. Passing to $\bar H$ adds at most $C_3\ell$. Lifting the lists adds at most
$0.01(m_i+m_j)t$ in the logarithm. The full log orbit is at least $0.95(m_i+m_j)t$
by~\eqref{eq:witness-3}, whereas $n\le (m_i+m_j)/2$. Since $(m_i+m_j)t\ge C\ell$, this
proves~\eqref{eq:witness-2} for sufficiently large $C$.

\subsection{The small-index alternative}

In the absence of a witness, $H'$ projects onto the whole product of the $T_i$. Hence
\begin{equation}\label{eq:witness-8}
   \log [E:H]\le \sum_i\big(\log |E_i|-\log |T_i|\big)
                       \le O\left(\sum_i m_i+\sum_i m_i\delta_i\right) .
\end{equation}
This uses~\eqref{eq:witness-7}, the matching upper bound $\log |E_i|\le\gamma_i f_i
s_i^2+O(m_i)$, and the field scalar center bound. Put $a=2$. Write $\delta_i=\dim
B_{0,i}+\operatorname{codim}B_{1,i}$. If $\sum_i m_i\delta_i>8a\ell$, choose independent vectors
from the larger of $B_{0,i}$ and $B_{1,i}^\perp$ on each factor, stopping as soon as the total
weight at $m_i$ per vector first exceeds $3a\ell$. The available weight exceeds $4a\ell$ and the
overshoot is at most $M\ell$. The log orbit under $H$ is at most $0.01$ times this weight since
every chosen subspace has dimension less than $h_i$. The full log orbit is at least $0.95$ times
the weight by~\eqref{eq:witness-3}, proving~\eqref{eq:witness-2}. Otherwise~\eqref{eq:witness-8}
gives the desired bound by~\eqref{eq:witness-1}.

The order of choices is as follows. Take the absolute index constant $c_1$ and the resulting
$C_3$, then $C_0$ large enough for the diagonal argument and the dimension gap at $M$. This
fixes $C_2$ in the first alternative. Choose $C$ larger than $100(a+C_2+C_3+2M+1)$, then $L$
large enough to give the dimension and list estimates above. All witness lengths and the index
bound in~\eqref{eq:witness-8} have constants independent of sufficiently large $L$.

All tuples can be searched in time $2^{O(\ell)}$ times polynomial input length. There are
$O(\sqrt\ell)$ named factors by~\eqref{eq:witness-1}, and at most $O(\sqrt\ell)$ entries per
tuple. Specifying all the names and directions costs $O(\sqrt\ell\log(\ell+2))$ bits, besides
their $O(\ell)$ binary vector bits. Orbit traversal for both groups is within the same bound.
The algorithm therefore needs no recognition of the auxiliary constituents in this proof.
This proves Lemma~\ref{lem:mixed}.

\section{Detecting nonconstant sparse data}\label{sec:detection}

Consider a binary matrix group $G$ of dimension $t$ and one sparse orbit $G/H$. The two nonempty
multisets have at most $s$ occurrences per side. Put
\[
                     R=t\log t+\log(2+s).
\]
All logs are binary. The algorithm seeks one necessary comparison on which the \emph{target} is
noninvariant, whenever its original counts are nonconstant. With a full answer for the necessary
comparison we can therefore reject or restrict to a single proper coset. The output need not
already decide the original comparison.

Suppose $\pi:G\to Q$ is given by the simultaneous action on a composition flag, with binary
triangular kernel $U$. In $Q$ suppose
\[
                  D,P\triangleleft Q,\quad [D,P]=1,\qquad
                  \log[Q:DP]=O(R)
\]
and there is a central cover $\eta:E=\prod E_i\to D$ by elementary classical groups in
characteristic two. Require their total natural binary dimension to be $O(t)$ and $f_i r_i^2>L
R$ separately, with the notation of Section~\ref{sec:cover} and $L$ a sufficiently large
absolute constant. Require sparse comparison on the preimage of $P$. The trivial $E$ is allowed.

Use the second selection of Section~\ref{sec:cover}, increasing the
cutoff by an absolute factor if needed. Proposition~\ref{prop:passive}
applies to $\pi^{-1}P$ with $j=0$ and $b=O(R)$. We show that
in $2^{O(R)}$ time times polynomial input size we can reject,
restrict to a proper coset, or produce a necessary explicit string
comparison of log domain size $O(R)$ on which the target is
noninvariant. Moreover the orbits of $U$ on that explicit domain
have size at most $2s^2$. These last bounds hold also with another
such $D,P$, charging separately the comparison on $\pi^{-1}P$.

\subsection{First project away the active product}

Write $J=\pi(H)$ and consider
\[
                  G/H\ \longrightarrow\ Q/J\
                             \longrightarrow\ Q/DJ .
\]
Coset counts at a level are obtained by aggregating occupied names, with equality by membership
in the respective subgroup. Compare total counts and check constancy by the group indices
without listing empty positions. At any level reject incompatible constancy or different
constant values.

If the counts on $Q/DJ$ are nonconstant, compare these projected multisets by the passive
algorithm on $\pi^{-1}P$, with shifts for cosets of $DP$. The group $D$ acts trivially there, so
include its whole preimage when restoring a trial. Individual transporters for the restricted
group are obtained by intersection with preimages of the projected position cosets. These are
matrix intersections on the original group, available by~\cite[Theorem~7.3]{QZ}. If necessary
use separate references for the restricted orbits. Unite the successful cosets \emph{at this
calculation}. They give a single proper restriction or rejection. This uses all the original
projected counts, so the resulting proper restriction is in $G$, even if the answer on some one
trial is full. There is no separate restart per outer coset.

Now $[Q:DJ]\le s$, so that level can be written explicitly. If counts at $Q/J$ are nonconstant
we next treat the fiber of the identity parent, of size $[D:D\cap J]$.

\subsection{Orbit incidence with a second coordinate}

Put $J_0=\eta^{-1}(D\cap J)$. Apply Lemma~\ref{lem:mixed} with $\ell=R$. If $\log[E:J_0]=O(R)$,
the entire $Q/J$ count table is explicit. Otherwise the lemma supplies a point $\tau$ in an
action of $E$, represented by a tuple of vectors and covectors of total bit size $O(R)$, such that
\[
                         |E\tau|>s|J_0\tau|.
\]
The orbit is explicit. Pass to the orbits of the central kernel of $\eta$ on it. All these
blocks have equal size, and $J_0$ contains the center kernel. The resulting transitive $D$-set
$Z$ has a point $z$ with
\begin{equation}\label{eq:detection-1}
                      |Z|>s |(J\cap D)z| .
\end{equation}

The following construction is useful when $J$ ties a quotient of the active group to one of the
passive group. Projecting $J$ separately to the two groups could destroy the gain
in~\eqref{eq:detection-1}. Set
\[
           J^+=J\cap DP,\qquad M=DJ^+,\qquad A=J\cap D.
\]
Work first with the covering product $D\times P\to DP$. Put $B$ equal to the projection on $D$
of the preimage of $J^+$. The subgroup $A$ is normal in $B$. Indeed conjugation by the first
coordinate equals conjugation by the product on $D$. Also $B$ contains $A$ and $Z_0=D\cap P$,
the latter central in $D$. Put
\[
                    Y=\{b A z : b\in B\}.
\]
These are disjoint $A$-orbits in $Bz$ of size $|Az|$. There is an action of the projection of
$J^+$ to the second coordinate of the covering product on $Y$. For $p$ in that projection choose
$(b,p)$ above $J^+$ and use $b$ on $Y$. Two choices differ by $A$, which fixes $Y$ pointwise as
a set of orbit names. This is a homomorphism by multiplication of lifts. On $Z\times Y$ let the
first coordinate act on $Z$ naturally and the second on $Y$ just described. This defines an
action of the full preimage of $M$ in the covering product.

For an element $(c,c^{-1})$ in the central kernel the two actions are both by $c$, so the relation
\[
                         \mathcal B=\{(x,Y'):\ x\in Y'\}
\]
is invariant under this kernel. It is also invariant under the preimage of $J^+$. Quotient the
domain by orbits of the central kernel and keep this marked subset. This gives a genuine
$M$-set. For any at most $s$ first-coordinate translates of the relation, the union is proper
already before quotienting, since over any $Y'$ it contains at most $s|Az|<|Z|$ points. This
remains true after quotienting, since every translate is saturated for the central kernel. In
fact on any transitive $D$-orbit of the quotient the union is nonempty and proper. Before
quotienting one can check this on $Z\times\{Y'\}$.

Now induce from $M$ to $DJ$ and mark the transported relation on all copies using
$J$-representatives, possible since $DJ=MJ$ and $M\cap J=J^+$. The mark is independent of
representatives by $J^+$-invariance. It is $J$-invariant. There are at most $[Q:DP]$ copies.
Finally induce to $Q$ and mark only the parent $DJ$. This gives a $Q$-set and a $J$-invariant
subset of size and construction cost $2^{O(R)}$. For each occupied point $qJ$ use the translate
of this subset by $q$. Color the union of the translates on each side.

This is an equivariant test. Over an occupied parent choose one parent representative. Every
point there is that representative times $dJ$ for some $d\in D$. In each copy at that parent we
therefore see at most $s$ translates by $D$ of the original relation, with conjugation by the
representative for the copy since $D$ is normal. By~\eqref{eq:detection-1} the union is
nonconstant on a $D$-orbit. In particular it is noninvariant under $Q$. This proves the claimed
necessary comparison with no independent action assumption on the two projections of $J$. All
these sets carry their action via $Q$, so $U$ fixes them. The case $D\cap P=1$ omits the second
central quotient.

\subsection{The first nonuniform additive fiber}

Suppose now that the counts on $Q/J$ are constant. They are positive and so there are at most
$s$ parents. Continue along $G/(HU_i)$ for the filtration of $U$ by individual blocks of
strictly upper triangular matrices as in Section~\ref{sec:structure}. Find the first nonconstant
count table. If there is none the original counts were constant. The parent of the first such
table again has at most $s$ positions. At the identity parent the children form an affine copy of
\[
                    W=(U_i/U_{i+1})/\operatorname{im}(H\cap U_i).
\]
The dimension is at most $t^2$. The group $H U_i$ acts affinely through conjugation on the
additive grade and all translations by $U_i$. As $U$ acts trivially on the grade, $U\cap H U_i$
acts only by translations. This last assertion is about the parent stabilizer, and holds also
for every conjugate parent by normality.

If $|W|\le s$ use the actual table. The number of parents and the
size of each fiber are at most $s$, so even the entire domain
has size at most $s^2$.
Otherwise the multiset in the identity fiber is nonuniform
and has at most $s$ occurrences. We use a binary histogram test.
Every nonzero quotient of $W^*$ under the parent stabilizer has
a computable nonzero vector of log orbit $O(t\log t)$.
Indeed apply the construction of Section~\ref{sec:frames}
directly to that stabilizer in dimension $t$ with trivial top.
The normal $2$-subgroup $D\cap J$ in the notation there has
a nonzero fixed space on the quotient by characteristic two.
The disjoint block argument applies since the entire quotient has
dimension at most $t^2$. The resulting vector is fixed by the
preimage in the perfect subgroup of the remaining blocks.
For a bound under the whole stabilizer, take first the fixed space
of the \emph{whole} triangular kernel, also a normal $2$-group.
It is nonzero and the same argument applies on it. The linear orbit
therefore has size bounded by the index in the graded image.

\emph{Detection.} Suppose a nonempty multiset on an affine copy of $W$ has at most $s<|W|$
occurrences. There is a nonzero $\lambda\in W^*$ of log orbit $O(t\log t+\log(2+s))$ under the
parent stabilizer with unequal counts on the two hyperplanes of $\lambda$. Here the group acts
on directions only. Changing origins exchanges or preserves the two hyperplanes.

Put $a=\lfloor\log s\rfloor+1$. Grow an invariant flag in $W^*$ by adjoining spans of the small
orbits just found modulo the preceding space, stopping at dimension at least $a$. Choose $a$
independent vectors successively from lifts of these orbits. Each has log orbit at most $O(t\log
t)+a$, since every preceding space has dimension less than $a$. Inspect their span in order of
increasing prefix length, truncating each orbit search after finding more than $s$ points. If
all orbits have size at most $s$, use the whole span as a set $Y$. Otherwise take the orbit of
the first vector exceeding that bound. Its size is at most $s2^{O(t\log t)+a}$ by writing it as
a vector over the preceding prefix plus the last chosen vector. Thus $|Y|>s$, and both its log
size and the log orbit of every element are $O(t\log t+\log(2+s))$.

Test the nonzero differences of members of $Y$. If every count pair were equal then the real
vectors $((-1)^{y(x)})_x$ indexed by $y\in Y$, with one coordinate per occurrence in any chosen
origin, would be nonzero and mutually orthogonal in dimension at most $s$. This is impossible. A
difference has orbit at most the product of the two orbit sizes. This proves detection and its
constructive bound.

The difference test now produces a functional on $W$ whose linear orbit has log size $O(R)$ and
whose complementary affine hyperplanes have different target counts. Take the entire $G$-orbit
of one such hyperplane remembering its parent, with colors the counts on these hyperplanes. The
number of positions is at most $2s$ times the size of the linear orbit. A translation
interchanges the complementary pair, hence the test is noninvariant. For the triangular kernel
the orbit size is at most $2s$, as its parent stabilizer does not change the direction.
Computations use the original sparse positions only, by testing each occupied child after moving
its parent back to the base. This proves both asserted size bounds.

\subsection{Whole comparison}

At a fresh visit with prescribed current group and initial coset shift, rebuild all occupied
orbit tags using matrix intersection. Split into these orbits, rejecting unequal masses. If each
target is constant on its whole orbit, use constancy on the source to finish. Otherwise work on
one nonconstant orbit. The preceding tests either reject, give a proper restriction, or give one
necessary explicit comparison noninvariant at the target. At no stage does a choice of one
tuple, one hyperplane or an ordering of grades have to be canonical. Its entire action domain is
used on both sides.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:length}]
Give the explicit test to Proposition~\ref{prop:chain} and its coset-tree algorithm. A success
imposes a proper restriction. Restart with all original data and the new coset. There are at
most $t^2$ proper restrictions. The log multiplier is $O(t\log t)+\sparse(Ct)$ for an absolute
$C$. In particular $C$ has no dependence on the written length, no recursive call receives the
large data, and there is no product of index trials along a chain of restrictions.
\end{proof}

\techpart{C}{Comparing short lists}
\section{Reducing the dimension}\label{sec:dimension}

For the sharper bound it remains to compare a short list of
length at most $2^X$ in $\GL_X(2)$. In the rest of the paper
use $\sparse$ for the cost of the new algorithm. Write
$M=2X$, $b=\lceil\log X\rceil$, $j=\lceil\alpha X\rceil$,
where $\alpha>0$ is a small fixed constant. We will permit calls
to Proposition~\ref{prop:passive} on groups in dimension $O(X)$
whose nonabelian simple factors $A$ all satisfy
\begin{equation}\label{eq:passive}
      \log\mu(A)\le c_0 j \qquad\text{or}\qquad
                    \log|A|\le \Lambda X b .
\end{equation}
Call such a group \emph{passive}. Here $c_0$ is absolute, and
$\Lambda$ can depend on $\alpha$. This class is closed under
extensions and sections, by the stabilizer chain argument of
Section~\ref{sec:selection} and inheritance of the order bound.
We also use the larger complete class in which a nonabelian
factor may additionally have no $A_{25}$ section.

\begin{theorem}\label{thm:short}
For sufficiently small fixed $\alpha$ we can solve the short
problem by at most $2^{O_\alpha(Xb)}$ passive comparisons of
written length at most $2^{O_\alpha(Xb)}$, and $2^{O_\alpha(Xb)}$
other bit operations.
\end{theorem}

Indeed, this suffices. Apply Proposition~\ref{prop:passive}
with degree parameter $c_0j$, then Theorem~\ref{thm:length}.
The call back to the short problem has dimension at most $Cj$
for an absolute $C$, since both dimension multipliers and $c_0$
are absolute. It has freshly compressed input. Therefore
\[
 \sparse(X)\le O_\alpha(X\log X)+\sparse(C\lceil\alpha X\rceil).
\]
Choose $C\alpha<1/3$, fix $\Lambda$ afterwards, and use direct
enumeration in the bounded initial range. The last argument
is at most $X/2$ thereafter. Summing gives $\sparse(X)=O(X\log X)$.
This explains the order in which the constants must be chosen.

\subsection{How the dimension reduction works}

It is useful to distinguish the dimension of a call from the
dimension on which its group may act freely. A subgroup of
$\GL_X(2)$ may still act on all $X$ coordinates after we have
determined the image of a subspace. We need to know what can
happen on the successive simple quotients. A large quotient
with a group as in~\eqref{eq:passive} is affordable even if the
quotient itself has dimension close to $X$. Call the remaining
directions active.

Here is the order of the argument. Each step is made on the
group still allowed by all previous comparisons.
\begin{enumerate}
\item Sections~\ref{sec:active} and~\ref{sec:code} test what the group
and the input can distinguish on tuples of vectors. If a necessary
test cuts the group down without branching, restart. Otherwise
we obtain a coloring on which a product of large classical groups
cannot act, although every solution must preserve the colors.
\item Sections~\ref{sec:entropy} and~\ref{sec:sets} give the two
tools for using these colors. One finds subspaces from sets with
few sums. The other computes the complete transporter of a small
set of vectors. Determining the image of such a set makes the
action on its span affordable.
\item Sections~\ref{sec:fields}--\ref{sec:phase} extract a restriction
from the coloring. The possibilities include matching a family
of small sets, aligning a subspace, and identifying two vector
spaces by a linear map. The last of these need not decrease
the dimension of either space. It makes the two actions equivalent,
so they count only once in the next comparison.
\item Section~\ref{sec:charge} bounds the number of trials. It
counts dimensions with multiplicity for the first kind of
restriction and without multiplicity for the last. The cost of
a path depends on the total decrease, even when the path returns
many times to the same original list.
\end{enumerate}
The test for a new restriction can use an auxiliary action. Only
the original list, with its acting group restricted, needs to be
carried to the next step.

\section{From matrices to vector colorings}\label{sec:active}

We prove Theorem~\ref{thm:short}. We use the strategy of
Chen and Li~\cite[Appendix~E]{CL} for explicit actions. We
describe which parts are invoked, since their numerical
hypotheses on dimension, field degrees and tuple lengths cannot
all hold at our cutoff. The work in this part is over characteristic
two. We need three changes. First we will pass to comparisons of
sparse point sets when many vectors have small color classes.
Second we will compare shifts of a code by restricting to points
fixed by large classical subgroups. Third we will count the cost
of a tuple by its total binary length. We charge a branch to
the dimensions of the modules it changes.

\subsection{The active directions}

At a visit to a subgroup undo the current coset shift.
Rebuild all tagged orbits by intersection~\cite[Theorem~7.3]{QZ},
reject discrepancies in masses or constancy, and return the
current coset if all multiplicities are constant with the same
values on both sides. Otherwise choose a nonconstant target orbit.
Use the original $X$ and the same ambient module throughout.
Take composition flags of the binary space and its dual, refining
inherited flags. Identify isomorphic simple factors and work with
one space $X_i$ per distinct type. Put
\[
   K_i=\operatorname{End}_G(X_i),\quad f_i=[K_i:\Ftwo],\quad
      r_i=\dim_{K_i}X_i,\quad n_i=f_i r_i .
\]
These data are computable by the finite-field algorithms above.
On successive restrictions keep all passive designations, including
on subquotients, repeated types and duals. Declare a direction
passive whenever $n_i\le c_0j$ or $n_i r_i\le\Lambda Xb$.
Indeed its general linear group over $K_i$ has a faithful action
on $2^{n_i}$ points and order at most $2^{n_i r_i}$.

On the remaining types compute the ambient classical groups as in \cite[Section~E.3.1]{CL}. More
explicitly, on two nonisomorphic dual types take one general linear factor with its dual action.
For a self-dual type use the induced nondegenerate form on the natural module, alternating,
Hermitian or symmetric. A symmetric nonalternating form in characteristic two would give the
square root of the diagonal as a nonzero invariant functional, impossible at the large
irreducible ranks here. For an alternating form in characteristic two use a preserved quadratic
refinement over the commuting field if there is one, found by linear equations on its difference
from a chosen refinement. Otherwise retain the symplectic group. On a type pair the selected
forms and coordinates serve the same group on both sides. Every element being considered respects them.
Write $P_i^0$ for these ambient classical groups and $E_i$
for their elementary groups. Test their simple central quotients
against~\eqref{eq:passive}, declaring the corresponding directions
passive when they pass. We can compute the orders and minimum
degrees as in Section~\ref{sec:selection}. These designations
are valid because $P_i^0/E_i$ is solvable of order $2^{O(f_i)}$.
Call the remaining directions active. Let $P$ denote the simultaneous
graded image of the current group, $N$ its triangular kernel,
$T$ the projection of $P$ on the active directions, and
$E=\prod E_i$ on them, counting a dual pair just once.
If there is no active direction, use a passive comparison on the
original data.

\subsection{The scales}

Use
\begin{equation}\label{eq:scales}
 \begin{gathered}
 w=\lceil w_0 b\rceil,\quad t_0=\lfloor w/100\rfloor,\quad
 J=\lfloor j/2000\rfloor,\quad h=\lfloor J/4\rfloor,\quad
 C=\lfloor \gamma j/w\rfloor .
 \end{gathered}
\end{equation}
Take $\gamma>0$ sufficiently small, for instance $10^{-12}$. Choose $c_0$ as a sufficiently
large absolute constant for the vector and sparse-point arguments. The constant $w_0$ is
sufficiently large for all the following absolute allowances.

\begin{itemize}
\item The frame conversion below fits weight $t_0/10$. So does the witness from Lemma~\ref{lem:mixed}.
\item The two-point process starting at $t_0$ ends by weight $w/64$. The linear and quotient
tests used in field alignment can take joins up to $w/8$.
\item The intermediate-cell argument and the last phase tests fit their stated logarithmic allowances.
\end{itemize}

Choose $\alpha$ as in Section~\ref{sec:dimension}. The arguments work at any sufficiently small
fixed $\alpha$. Take $\Lambda$ last, sufficiently large for the small-index estimates below and
greater than $32w_0/(\gamma\alpha)$. For all sufficiently large $X$,
\[
 \begin{gathered}
 C\asymp_\alpha X/b,\qquad C=o(J),\qquad 200 C(w+1)<h,\qquad
 j\gg b,\qquad n_i>4j,\qquad n_i/4>80J,\\
                r_i>\Lambda b/2>M/C,\qquad f_i\le M/r_i<C .
 \end{gathered}
\]
The limit $j/b\to\infty$ is taken for fixed $\alpha$. The ratios $Xb/(n_i r_i)$ are bounded by
$1/\Lambda$. We use sufficiently small fixed upper bounds for those ratios in place of little-oh
estimates.

\subsection{Testing whether the active product occurs}\label{sec:structural}

Write $P^0$ for the product of the ambient classical groups on the
active types, counting a dual pair once. Then $E\triangleleft P^0$,
$\log[P^0:E]=O(X)$ and $T\le P^0$. Test $E\le T$ by membership
on generators. If this succeeds, proceed to Section~\ref{sec:code}.

Otherwise we want a table on tuples of active vectors preserved by
$T$ but not by $E$. Use identical tables on source and target.
This condition loses no solution and lets us run exactly the same
refinement as for a table obtained from input data. The following
argument replaces the transitivity test in~\cite[Section~E.7]{CL}.

Put $H=E\cap T$ and $\ell=Xb$. The hypotheses of
Lemma~\ref{lem:mixed} hold with $t=X$ and dimension multiplier
two, since $\sum n_i\le 2X$ and $f_i r_i^2>\Lambda\ell$.
If $\log[E:H]$ exceeds the constant times $\ell$ in that lemma,
take its witness $\tau$. We have
\[
           |T\tau|\le[T:H]|H\tau|\le [P^0:E]|H\tau|<|E\tau| .
\]
Use the indicator of $T\tau$. Covectors are vectors on the named
dual type, identified by the given form on a self-dual type.
The total weight, charging $n_i/M$ per vector, is $O(b)$.

In the other case $\log[P^0:T]=O(\ell)$. Color the transitive
$P^0$-set $P^0/T$ by marking just the coset $T$. Its stabilizer
is $T$, so the coloring is not $E$-invariant. Convert it to a
vector table by the frame construction of
Section~\ref{sec:frames-back}, with $P^0$ in place of the group
there. Every element of $T$ preserves the resulting table, while
$E$ still fails to do so. The weight is again $O(b)$.
Both constants are absolute. We use $w_0$ large enough to put
the table within weight $t_0/10$. In either case we may now go
directly to Section~\ref{sec:fields}.

\section{Correction by a triangular kernel}\label{sec:code}

Suppose $T\ge E$. In the graded group $P$ put $D_0=\ker(P\to T)$.
Then $D_0$ is passive and $E$ occurs supported on the active
coordinates alone. Indeed the obstruction would be a common
quotient of $E$ and a subgroup of the passive projection, by
taking the preimage of $E$ and factoring by the two supported
kernels. A nontrivial quotient of $E$ contains a nonpassive
simple factor. Consequently
\[
 [E,D_0]=1,\qquad E\cap D_0=1,\qquad [P:ED_0]=2^{O(X)} .
\]
Apply Section~\ref{sec:detection} with $R=Xb+\log(2+s)$,
$s\le 2^X$, to the chosen orbit. In that section use $E$
in place of its $D$, the identity for the natural cover and
$D_0$ for its commuting group. The bounds there hold since
$n_i r_i>\Lambda Xb$ and $\sum n_i\le M$. The preimage of
$D_0$ is passive. On an explicit output $\Omega$ we have
\[
   \log|\Omega|=O(Xb),\qquad \max_{x\in\Omega}\log|Nx|=O(X).
\]
The constants are absolute. If the restriction is already proper,
restart on the original instance.

\subsection{Moving positions}

Use the moving part of~\cite[Sections~E.8.1--E.8.4 and E.8.6]{CL}
on this explicit test. For precision, we use the reduction on a
fiber, including the equality-of-characteristics difference
procedure. Its inputs are a transitive set of current positions,
a normal nilpotent kernel and functions with a shift satisfying
their (E.8.1). Initially compare the bits of the colors one at a
time with zero shift. This reduction passes to smaller kernel orbits
by comparing the quotient positions and successive differences
on elementary translation fibers. All characteristics are two.
Retain the actual subgroup after each exact comparison and shift
the remaining source data. Stop this calculation if a necessary
vector table is found. The stationary case below replaces the
terminal algorithm there. We justify the size bound separately.

Put $T_*=1+\lceil\log(2+|\Omega|)\rceil$. With $H=O(X^2)$
bounding $\log|N|$, the difference order $b'$ of their (E.8.3)
is $O(\log X)$. Give each position weight $|Nx|^a$ with
$a=b'+1+\lceil C'\log(2+T_*+b')\rceil$ for a large absolute $C'$.
In (E.8.10) a fiber of size $2^d$ gives at most
$O(1+T_*+b')2^{(b'+1)d}$ positions, with kernel orbit sizes
at most $|Nx|/2^d$. Thus the total weight does not increase.
The tree has polynomial depth in $T_*$ and initially has log weight
at most
\[
               \log|\Omega|+a\max_x\log|Nx|=O(Xb).
\]
In particular only the second term incurs the difference order.
Earlier exact restrictions can only decrease the kernel orbits.
Every stationary comparison below either supplies a necessary
noninvariant vector table or returns an exact coset retaining $E$
in the projection. Thus the same estimates apply to the entire
calculation. A return to the original sparse positions starts with
a new group and new tests.

\subsection{A local test for a linear code}

At a stationary leaf $N$ fixes all positions. The action on binary
strings has the form $v\mapsto gv+c_g$, with $g$ permuting positions
in the linear part. Continue to write $N,P,D_0$ for the current
groups. Take one transitive $P$-set $\Omega$ at a time, of log size
$U=O(Xb)$, and put $p=2$. The translations $c(N)$ on this set form
a $P$-invariant code $W\le\F_p^\Omega$. To compare modifications
modulo $W$ we will use restrictions to sets of fixed points.

For each active factor $E_i$ of $E$ use a geometric decomposition
as in~\cite[Section~E.2]{CL}, deleting $a_i<r_i/2$ dimensions.
Take the elementary group on the complement, acting trivially on
the deleted part. Use paired dual data for linear groups and a
hyperbolic quadratic refinement on the retained part for symplectic
groups. Test all products $K$ of these groups with
\[
           \sum_i n_i a_i\le a=C_*(U+M)
\]
for a sufficiently large absolute $C_*$. Put
\[
 F_K=\Omega^K,\qquad
 W_a=\{z\in\F_p^\Omega:z|_{F_K}\in W|_{F_K}
                              \text{ for every tested }K\}.
\]
This family includes all ambient isometry conjugates, so $W_a$
is $P$-invariant. There are $2^{O(U+M)}$ specifications, each
with $[E:K]\le 2^{O(U+M)}$. Indeed there are at most
$\prod_i(1+r_i)\le 2^{O(M)}$ deletion vectors and the deleted
frames, duals and possible refinements cost $O(\sum_i n_i(1+a_i))$
bits by~\cite[(E.2.4)]{CL}. The tests are explicit linear algebra.
We claim that
\begin{equation}\label{eq:correction-C1}
                             [E,W_a]\le W.
\end{equation}
Thus the part of the quotient invisible on every fixed set has
trivial $E$-action. The key is to take a difference in one factor
before looking for relations in the dual code.

\proofpart{The effect of one difference}
In each factor choose triples among the ordinary coordinates or
among the first halves of a hyperbolic basis, leaving at most two
such coordinates and the bounded anisotropic remainder unused.
Special linear transformations on these triples act by the inverse
adjoint on their partners in the form cases. Use a split reference
quadratic refinement for symplectic groups. On every triple $j$
take $t_j$ of order seven, using multiplication by a generator of
$\F_8^\times$ in a binary basis. It has determinant one and no
eigenvalue one. All $t_j$ together generate a group of odd order.

In $Y=W^*$, after scalar extension, each simultaneous character of
the $t_j$ is nontrivial on at most two triples \emph{in total}.
Indeed, for the strictly upper triangular block algebra $\mathcal J$
of the original flag, take the images of $N\cap(1+\mathcal J^d)$
in $W$ for successive $d$. Conjugation on translations is the linear
action. Each factor is a subquotient of sums of homomorphism
spaces between two grades. Each grade on $E$ is trivial, natural
or dual natural, allowing field twists. Each of its weights uses
at most one triple. Restriction to our odd-order group is
semisimple, giving the assertion also on the dual.

Fix a distinguished triple in any factor and call its element
$\tau$. On $Z=(\tau-1)Y$ every weight uses at most one
\emph{other} triple. Using averages over the other $t_j$ gives
a binary decomposition
\[
                Z=Z_\emptyset\oplus\bigoplus_j Z_j
\]
into their common fixed space and the parts nontrivial only on
$j$ among these triples. For any union of at least two other
triples in one factor, the supported special linear group fixes
$Z_\emptyset$ and all $Z_j$ outside the union, and preserves the
sum inside. In particular differences of elements on disjoint
such unions have zero product on $Z$.

To check this, consider the elementary abelian group of additions
from triple $k$ to triple $j$ within one factor. The augmentation
ideal $I$ in its binary group algebra is nilpotent, since it is
generated by commuting square-zero differences. The parameter
space of three-by-three matrices maps linearly onto $I/I^2$
by sending an addition $g$ to $g-1$. Under conjugation each
parameter weight is nontrivial on both $j,k$, since neither
triple has eigenvalue one. This remains true under restriction
of scalars. Lift a weight basis through $I\to I/I^2$ after
scalar extension. The lifts generate $I$ as a nonunital algebra
by nilpotence. Their weights force them to kill $Z_\emptyset$
and all parts outside $j,k$ and to send each of $Z_j,Z_k$ into
the other. Block additions generate the indicated special linear
group, since commutators through another triple supply additions
within a triple.

\proofpart{Supporting the positions}
Write $L_i$ for the natural coordinate space on the remaining
triples of factor $i$, using just the first halves for forms.
For one point in $\Omega$, apply the opposite projections of
Section~\ref{sec:structure} to its stabilizer in $E$. There is
a residual product fixing this point, with deletions
\[
             h_i=O(1+U/n_i),\qquad \sum_i n_i h_i=O(U+M).
\]
Since $P$ acts transitively and acts on each factor by ambient
isometries, the \emph{same} $h_i$ work at every point. Allow
all such choices at each point. Project the deleted frames
and any dual frames to lists in $L_i,L_i^*$, reading partners
as covectors via the form, with the field involution when needed.
For a symplectic factor extend the residual quadratic refinement
to the whole space with the same polar form. Its difference
from the reference refinement is the square of a covector.
Include the projections of this covector as well. Call the lists
a support. In factor $i$ their total length is at most
$b_i=O(1+h_i)$. A special linear change on $L_i$ transports
the support to an allowed one for the moved point.

Suppose the supports of any number of points lie in a common
pair of subspaces in $L_i,L_i^*$ of total dimension $O(b_i)$
in each factor. These points and their $\tau$-translates all
lie in one $F_K$. Indeed enlarge each pair to spaces in perfect
duality of dimension $O(b_i)$ by supplying vectors that detect
unmatched covectors and conversely. Delete these directions and
their partners, the distinguished triple with its partners
and the unused coordinates. The remaining elementary groups
fix the original frame data, including their translates. They
are contained in the individual residual groups by extension
by the identity, using the elementary roots on the surviving
complement. In the symplectic case all difference covectors
vanish there, so the reference refinement works simultaneously.
The same reasoning shows that the special linear group on
triples disjoint from a support fixes the point.

The constants suffice uniformly here. Only four support lists
at a time or at most $2(4b_i+8)+1$ coordinate triples per factor
will be needed below. Their deletion costs fit by increasing
$C_*$. The ratios $(1+U/n_i)/r_i$ are $O(1/\Lambda)$, since
$n_i r_i>\Lambda Xb$ and $U=O(Xb)$. Taking $\Lambda$ large
last leaves more than half of each factor available.

\proofpart{Local relations}
Let $\pi:\F_p[\Omega]\to Y$ send $[x]$ to evaluation at $x$ on
$W$, and put $D=(\tau-1)\pi$. A relation in $\ker D$ is local
if its points and their $\tau$-translates lie in a single $F_K$.
We prove that local relations span $\ker D$.

For a column $u=[x]$, if its support in some factor $i$ uses
more than $s_i=4b_i+8$ triples, split the used triples there
into two sets of size at least $2b_i+4$. In each choose a
supported special linear map $g_j$, $j=1,2$, carrying the
projected lists into at most $b_i+1$ triples. Use the same
extension to paired spaces and correct the determinant on an
unused coordinate of the set. These maps commute with $\tau$.
By the disjoint-union property on $Z$,
\[
                     D(1-g_1)(1-g_2)u=0.
\]
The four supports involved together fit the preceding test.
Modulo local relations replace $u$ by $g_1u+g_2u-g_1g_2u$.
Each new column uses strictly fewer triples in that factor
and no more elsewhere. Repeating leaves at most $s_i$ in each.

In a relation among such columns take one term $u$ supported
on triples $J$ across all factors. For $j\in J$ let $P_j$ average
over $\langle t_j\rangle$. These averages commute with $D$
in the respective actions. Replace $u$ by the sum of
\[
 u_\emptyset=\prod_{j\in J}P_j u,\qquad
 u_j=(1-P_j)\prod_{k\in J\setminus\{j\}}P_k u\quad (j\in J).
\]
The difference is local. Indeed $Du$ has at most one nontrivial
triple among the remaining ones and is fixed off $J$.
Averaging introduces no new triples. The images now lie in
separate summands of $Z$, so each label gives a relation.

For the empty label move each term independently into the same
$s_i$ triples per factor by block permutations. For label $j$
fix that triple pointwise and use the same $s_i$ other triples
per factor. The supported special linear groups used for these
moves leave the corresponding images under $D$ unchanged.
The difference from each moved term is local on at most $2s_i+1$
triples per factor. The resulting relation is itself local on
at most $s_i+1$ triples per factor. This proves the spanning claim.

For $z\in W_a$ and any local relation $u$, replace $z$ on the
tested set by a member of $W$. This gives
$\langle z,(\tau-1)u\rangle=0$ since $Du=0$. Hence the same
holds on all of $\ker D$, in particular on $\ker\pi$. Thus
$(\tau^{-1}-1)z\in W$. As $W_a$ is invariant and the conjugates
of $\tau$ generate its quasisimple factor, varying the distinguished
factor proves~\eqref{eq:correction-C1}. Only the fixed-set tests
are needed algorithmically.

\subsection{Comparing the remaining shifts}

In this calculation abbreviate $D_0$ by $D$ and let $\widehat P$
be the current group above $P$.
Let $\widehat D$ be the preimage of $D$ in $\widehat P$. This is a passive matrix group on
$O(M)$ dimensions since $N$ is a $p$-group. On any $D$-invariant subset $F\subseteq\Omega$ with
$W_F=W|_F$ we can compute both of the following transporters in $D$ by Proposition~\ref{prop:passive}.

\proofpart{One lift}
 Require $d x+c_g|_F-y\in W_F$ on $F$, where $g\in\widehat D$ is any lift of $d$. This is precisely the image of the ordinary transporter on the graph of $x$ to that of $y$ in $F\times\mathbb F_p$ for the actual shifted action of $\widehat D$. All errors in $W_F$ can be canceled by the kernel on the left.
\proofpart{Two lifts}
 Require $d x-y\in W_F$, with no affine shift. Use
  \[
           H=\{(g,h)\in\widehat D^2:\bar g=\bar h\text{ in }D\}.
  \]
  This group is generated by paired identical lifts and a copy of the kernel on one side. It is a passive matrix group on double the dimensions. Its affine action
  \[
              x\longmapsto d x+(c_g-c_h)|_F
  \]
  has the required cocycle law. Over each $d$ the possible shifts are exactly $W_F$, by taking $g=nh$. Thus the projection of the ordinary transporter of function graphs is the desired whole transporter. Explicitly the graph action takes $(a,u)$ to $(d a,u+c_g(d a)-c_h(d a))$.

The same assertions hold for subgroups of $D$ using full preimages. They work with arbitrary
chosen representatives of $x$ and $y$ modulo $W_F$.

On the quotient modulo $W$ the affine action factors through $P$. For the source and target
vectors use their displacement cocycles
\[
                         z_x(a)=a\cdot x-x\bmod W .
\]
For a transporter $g$ on this quotient, $z_t(gug^{-1})=g z_s(u)$, with the linear action on the right.

If $z_t(E)=0$ require $z_s(E)=0$ too. Work modulo $E$ by trying representatives $q_\tau$ modulo
$DE$ and pulling the target back by each one, including its shift. On $D$ use the one-lift test
above with $F=\Omega$. Each success reintroduces the full $E$. Combine these answers in $P$.
Lift to actual matches in $\widehat P$ by solving the additive correction in $N$ on the whole
orbit, for one representative and the stabilizer generators, adding the kernel of the correction
homomorphism too. Thus we reject or continue with the full $E$ on projection.

Suppose now that $z_t(E)\ne0$. Return to the notation $D_0$.
Choose a conjugation-stable generating list of $E$ by taking
elements of all adapted three-coordinate blocks. Include their
conjugates under the ambient isometries. These number $2^{O(X)}$
by specifying supported coordinates, partners and duals.
Take one reference for each $E$-conjugacy class of tested subgroups $K$ and $F_K=\Omega^K$. Use
outer representatives $q_\tau$ modulo $D_0E$. For each generator $u$ in a conjugation-stable
generating set and each coset $q_\tau e D_0 K$ store
\[
             \left(\tau,K,\ \left.(q_\tau e)^{-1}z(u)\right|_{F_K}
                                        \bmod W|_{F_K}\right).
\]
Here $K$ in the value tag denotes the fixed reference. The $e$ coordinate is used modulo right
multiplication by $K$, which does not affect the value. The value action through $P/E$ takes
$gq_\tau=q_{g\tau}e_0 d$ and acts by $d\in D_0$ on this restricted quotient. This works since
$D_0$ centralizes $E$, so preserves every $F_K$. It suffices also to use every tested $K$ as a
separate reference without checking conjugacy.

If the table is $E$-invariant, then $(u-1)z(s)$ vanishes in every restricted quotient for every
generator $u$ and every $s\in E$, by the cocycle identity for conjugation. Indeed the table
compares $(u,q_\tau e D_0 K)$ with $(sus^{-1},s q_\tau e D_0 K)$, giving the restrictions of
$s^{-1}z(sus^{-1})-z(u)=(u-1)z(s^{-1})$. At the identity outer tag these include all original
tests. Thus all the values of $z$ are fixed modulo $W_a/W$, and perfectness first gives
$z(E)\subseteq W_a/W$ and then gives $z=0$ by~\eqref{eq:correction-C1}.

Use the two-lift test on $F_K$ to compare individual values of
the same tag under $D_0$, conjugating by the indicated outer
representative. Compare their multisets first with the positions
forgotten, trying outer cosets and using Proposition~\ref{prop:passive}
on $D_0$. This group acts faithfully on the passive layers.
Take the full preimage on success, aligning by the chosen element.
The projection still contains $E$. Use the current groups for the
following step. The set $\mathcal A$ of occurring values is now
common and invariant under the value action. In particular we
can compute that action by matching on just the written support.

For every four positions, repetitions permitted, record the
$D_0$-orbit of the ordered four values. Its indicator on the
four positions times the set of orbit names is a binary table of
size at most the eighth power of the former position count. Its
movement factors through $T$, since $D_0$ fixes the positions and
the orbit names. If this table were $E$-invariant, each $e\in E$
would induce a permutation of $\mathcal A$ taking the value at
$i$ to that at $ei$. Indeed repeated entries force preservation
of equality and $e^{-1}$ supplies the inverse. The resulting
action lies in the four-closure of the action of $D_0$. By
\cite[Theorem~1.1]{PSV} this closure belongs to the enlarged
complete class of Section~\ref{sec:dimension}. No nontrivial image
of $E$ belongs to that class, since its large classical quotients
contain $A_{25}$ on split coordinates. The resulting action
would be trivial, contradicting noninvariance of the value table.

\subsection{Returning to the active directions}\label{sec:frames-back}

Take one transitive $T$-orbit witnessing noninvariance.
Apply the construction of~\cite[Lemma~E.2.6]{CL}. It converts
the table into necessary tables on named vectors, still
noninvariant on the target. Here are the size details for this
use. For a log orbit size $U'=O(Xb)$ use the opposite projection
argument in Section~\ref{sec:structure} on the intersection of
a point stabilizer with $E$. It supplies supported residual
groups with deletions $h_i=O(1+U'/n_i)$ and
$\sum n_i h_i=O(U'+X)$. In the proof of that lemma the frame
uses the deleted vectors, their partners or duals, at most
one vector coding a change of quadratic refinement per factor
and at most four additional vectors. The remaining blocks need
only stay of large rank with room for these frames. Equivalently,
if no sufficiently small fixed bound on $U'/(n_i r_i)$ sufficed
uniformly, a sequence of counterexamples with the ratios tending
to zero would contradict the cited lemma with this frame bound.
We choose $\Lambda$ large enough for these ratios.
Thus the total weight, charging $n_i/M$ per vector, is
$O(1+U'/M)=O(b)$. The constants through this conversion are
absolute, so we may choose $w_0$ to fit weight $t_0/10$.
This conversion also applies to the marked coset in
Section~\ref{sec:structural}, where the acting group is $P^0$.

If instead all exact tests
on the initial noninvariant coloring succeed, the resulting coset
is proper. Restart with the original sparse positions on the
smaller subgroup.

\section{An equivariant search for subspaces}\label{sec:entropy}

The vector argument needs to recognize sets whose sums have
small entropy growth. We need the algorithm also on conditional
distributions, with exact equivariance and bounded output length.
We adapt the four-variable argument of Gowers, Green, Manners
and Tao~\cite[Corollary~4.2 and Lemma~A.2]{GGMT} and keep track
of both the change of the distributions and the decrease in
distance.

\begin{lemma}\label{lem:entropy}
For a law $Z$ on $V=\mathbb F_2^m$ given by a rational table with a common denominator of bit
length $b$, use entropy in bits and put
\[
 d(X,Y)=H(X+Y)-\tfrac12(H(X)+H(Y))
\]
using \emph{independent} copies for the sum in the definition. Conditional laws in the arguments
of $d$ are individual probability measures. One can give an equivariant list of subspaces in
time $2^{O(m\log(2+m))}\operatorname{poly}(1+b)$ containing a $W$ with
\[
   2d(Z,U_W)=2H(Z\bmod W)+\dim W-H(Z)
                       \le 224\,d(Z,Z).
\]
Here $U_W$ is uniform on $W$. In particular $|\dim W-H(Z)|\le 224\,d(Z,Z)$. The list requires no
entropy comparisons or approximation. It works for all laws, which matters when a law is
obtained by conditioning on a cell or on a difference.

\end{lemma}
We use the following elementary facts. Entropy of an independent sum dominates either summand's
entropy, by conditioning. The distance is nonnegative, bounds half the absolute entropy
difference, obeys the triangle inequality and decreases under linear maps. For the triangle
inequality take independent $X,Y,Z$. Then
\[
 H(X+Y)+H(Y+Z)\ge H(X+Z)+H(X+Y\mid X+Z)\ge H(X+Z)+H(Y).
\]
For contraction use $H(X+Y)-H(X)=I(X+Y:Y)$ and its counterpart with $X,Y$ interchanged. For
independent $R,S,T$ we also have
\[
          H(R+S+T)-H(R+S)\le H(S+T)-H(S)
\]
by data processing of mutual information with $T$. Finally if $X$ is sampled independently of $(Y,B)$ then
\[
     \mathbb E_b d(X,(Y\mid B=b))\le d(X,Y)+\tfrac12 I(Y:B)
\]
by removing the conditioning on the sum. All these assertions hold for translates, since the
distances are unchanged by translating either law.

\subsection{A transition table}

Start with two laws $X,Y$ at distance $k$. Take four independent samples $X,Y,X',Y'$ where the
primes denote copies. Form
\[
 \begin{array}{lll}
 A=X+Y,& B=X'+Y', & S=A+B,\\
 C=X+Y',& D=X'+Y, & S=C+D,\\
 U=X+X',& V_0=Y+Y', & S=U+V_0.
 \end{array}
\]
In particular $A+C=V_0$. Write $I_1=I(A:C\mid S)$ and $I_2=I(A:V_0\mid S)=I(C:V_0\mid S)$, where
the last equality uses the symmetry interchanging $Y$ and $Y'$.

Choose one of seven positions uniformly from this table, using the indicated multiplicities.
When the position has conditioning labels take the labels with their joint distribution. Both
output laws in the last row use the \emph{same} label.

\begin{center}
\begin{tabular}{cll}
\toprule
Multiplicity & First law & Second law \\
\midrule
1 & $A$ & $B$ \\
1 & $X\mid A$ & $Y'\mid B$ \\
2 & $U$ & $V_0$ \\
2 & $X\mid U$ & $Y\mid V_0$ \\
1 & $A\mid S,V_0$ & $A\mid S,V_0$ \\
\bottomrule
\end{tabular}
\end{center}

For the first two positions the sum of expected distances is $2k-I_1$. Indeed the first distance
is $H(S)-H(A)$ and the second on average equals
\[
          H(C\mid A,B)-H(X)-H(Y)+H(A).
\]
Use $H(C\mid A,B)=H(C\mid S)-I_1$ and $H(C,S)=H(C,D)=2H(A)$. For the next two rows, ignoring the
multiplicities, the sum is $2k-I_2$. Here $H(A\mid U,V_0)=H(A\mid S)-I_2$, the marginal
correction terms in $H(U),H(V_0)$ cancel and $H(A,S)=2H(A)$.

For the last row we include the short argument behind the conditional distance estimate
of~\cite[Lemma~A.2]{GGMT}. For any pair $L,R$ with $T=L+R$, take two conditionally independent
copies $(L_i,R_i)$ given their common $T$. Then $J=L_1+R_2=L_2+R_1$ is a common function of the
two crossed pairs. Hence
\[
  H(J)+2H(L,R)-H(T)\le H(L_1,R_2)+H(L_2,R_1)\le 2H(L)+2H(R).
\]
The average distance of the two conditional laws given $T$ equals $H(J\mid T)-H(L\mid T)$, since
$R\mid T$ is a translate of $L\mid T$. This is at most
\[
           3I(L:R)+2H(T)-H(L)-H(R).
\]
Apply this within each value of $S$ to $(L,R,T)=(A,C,V_0)$. We have
\[
  H(V_0\mid S)-H(C\mid S)=I_2-I_1
\]
because $(A,C)$ and $(A,V_0)$ determine one another. The last row therefore contributes at most
$I_1+2I_2$. With the stated multiplicities the information terms cancel. Writing the output laws
as $X_+,Y_+$ gives
\begin{equation}\label{eq:entropy-1}
                     \mathbb E d(X_+,Y_+)\le 6k/7.
\end{equation}

\subsection{Movement and recovery}

For each of the seven positions the average of each individual movement $d(X,X_+)$ or $d(Y,Y_+)$
is at most $4k$. Here are bounds covering all positions.

Both $H(A)-H(X)$ and $H(A)-H(Y)$ are at most $2k$, and $d(X,X),d(Y,Y)\le2k$ by the triangle
inequality. The sum inequality above gives
\[
     d(X,A)\le H(A)-H(Y)+\tfrac12(H(A)-H(X))\le2k,\qquad
     d(X,U)\le\tfrac32 d(X,X)\le3k .
\]
The corresponding bounds for $Y$ follow by symmetry.
\par Conditioning a summand on its sum with an independent sample, as in the second and fourth
rows, has mutual information at most $2k$. Use the last inequality above with independent
reference law to bound each average movement by $3k$.
\par For the last row $I(A:S,V_0)=H(S)-H(A)+I_2\le4k$, using the first two identities in the
transition calculation and nonnegativity. The same conditioning inequality now gives $4k$.

Put $D=d(X,X_+)+d(Y,Y_+)$. The average of $d(X_+,Y_+)+D/112$ is at most $13k/14$
by~\eqref{eq:entropy-1}. Thus a path exists on which this bound holds at \emph{every} step. The
distances $k_i$ decrease geometrically, and from step $i$ onward the sum of all subsequent
movements is at most $112k_i$ by telescoping. This includes the case $k_i=0$.

On such an infinite path take a convergent subsequence of the pairs of laws in the two finite
simplices. By continuity its two limit laws are at distance zero. Such a pair consists of
uniforms on cosets of one common subspace $W$. Indeed an independent sum at distance zero is
independent of each summand, so each law is invariant under differences of support points of the
other. The subspaces generated by the two sets of differences contain one another, and
invariance gives uniformity. Passing to the limit in the triangle inequality gives
\[
                     d(X_i,U_W)\le 112 k_i
\]
at every step. With $X_0,Y_0$ both of law $Z$ this gives the assertion for the initial law.

At depth $T=200\lceil\log_2(2+m)\rceil$ we have $224 k_T\le 224m(13/14)^T<1/10$ for $m\ge1$. For
any binary linear functional $\ell$, the entropy of $\ell X_T$ differs from that of $\ell U_W$
by less than $1/10$, by contraction. Its heaviest atom therefore has probability at least $3/4$
if and only if $\ell$ vanishes on $W$, since binary entropy at $1/4$ is strictly between $1/10$
and $9/10$. Intersect the kernels of every functional passing this probability test. This
recovers $W$ exactly. The zero space as ambient space is immediate.

Enumerate \emph{all} transitions with positive label probability down to this depth, starting at
$(Z,Z)$. Each node uses $2^{O(m)}$ work on its rational tables, up to bit costs, by enumerating
the four samples. Only two labels are needed per row. The largest common denominator bit length
of either law grows by at most a fixed factor plus $O(m+1)$ at each step. This follows by
clearing the four input denominators before summing and using the integer mass of the
conditioned event as the new denominator. The final bit length is polynomial in $1+b+m$. Take
the kernel intersection at every final node. This proves Lemma~\ref{lem:entropy} and
equivariance. The proof uses a path chosen by real distances only for existence.

\subsection{One subspace for a uniform set}

For a uniform law $Z$ on a set $A$, $d(Z,Z)\le\log_2(|A+A|/|A|)$. In the energy application, one
needs just one subspace per pruned set. Among the output subspaces take all those minimizing
$2d(Z,U_W)$. This comparison is exact. With $a=|A|$ and coset counts $n_i>0$, exponentiating $a$
times this score gives $a^a2^{a\dim W}/\prod_i n_i^{2n_i}$. Its bit length is $2^{O(m)}$. Apply
the largest subspace median below to the minimizing list. The score of the result is at most
three times the minimum score. Indeed two minimizers have subspace distance at most twice that
minimum by the triangle inequality, and the median minimizes the average distance. Bound its
score by its average distance plus the minimum. Thus the loss in dimension for this
\emph{single} output is at most $672\log_2(|A+A|/|A|)$.

\proofpart{The largest median}
Use the distance on subspaces of an $r$-dimensional binary space $V$
\[
      \partial(U,W)=\dim U+\dim W-2\dim(U\cap W).
\]
It is a metric by the dimension inequality on the two intersections inside a third space. For a
nonempty multiset $\mathcal B$ of $m$ subspaces take a minimizer $C$ of $\sum_{U\in\mathcal
B}\partial(C,U)$, breaking ties by \emph{largest dimension}. This choice is unique and
transported by every linear bijection. Indeed the objective is submodular on the subspace
lattice, since intersection with fixed $U$ takes sums to superspaces of sums and preserves
intersections. The minimizers are closed under sums.

One can compute $C$ in polynomial time by the maximum shrunk subspace algorithm of Ivanyos, Qiao
and Subrahmanyam~\cite[Theorem~7 and Corollary~8(2)]{IQS}. With $L=r+1$ maximize
\[
           (Lm+1)\dim C-2L\sum_{U\in\mathcal B}\dim\pi_U C ,
\]
where $\pi_U:V\to V/U$ is the quotient. Up to a constant this is
$\dim C-L\sum_{U\in\mathcal B}\partial(C,U)$. Use $Lm+1$
copies of the source and $2L$ copies of each target quotient. Allow the maps $\pi_U$ from every
single source copy to every corresponding output copy with zero elsewhere. For any subspace of
the source with sum of projections $C$, the sum of its images is precisely the direct sum of the
indicated copies of $\pi_U C$. Taking the entire product of copies of $C$ therefore only
improves the dimension difference. Pad rectangular maps by zero rows or columns, which adds only
a constant to the maximum difference. This construction needs no optimization oracle on
arbitrary subspace lattices.

\section{Transporting small point sets}\label{sec:sets}

One kind of branch in the vector argument will identify whole
sets of vectors. This section shows how to impose such a condition
when the set has at most $2^j$ elements. The procedure can make
many calls on other point sets. Its final calls to the passive
algorithm are all made in the original range of dimensions.

\begin{proposition}\label{prop:set}
Let $S,S'$ be sets in binary spaces of the same dimension at most $M$, with $|S|,|S'|\le 2^j$
for $j\le M$. Compute every linear isomorphism carrying $S$ to $S'$ as an empty answer or a
complete coset.
This can be done in $2^{O(M\log M)}$ time with at most as many
additional passive comparisons in dimension at most $M$, of log
input length $O(M)$ each.
\end{proposition}

In these comparisons it suffices to admit indicator strings under
a group all of whose nonabelian simple factors have log minimum
permutation degree at most $2j$. Call such a group eligible.
Use Proposition~\ref{prop:passive} for these calls, and
\cite[Theorem~7.3]{QZ} for matrix intersection. We also use
Theorem~\ref{list:theorem}
for binary hypergraphs, as in Section~\ref{sec:names}. A
hypergraph on $n$ vertices with $e$ written edges then takes
$2^{O(\log^2(2+n))}(1+e)^{O(1)}$ time. We track the maximum
log cost $A$ of one indicator comparison.

\subsection{The form of the recursive calls}

Under these inputs the log cost is at most
\begin{equation}\label{eq:sparse-1}
                       O(M\log M)+A .
\end{equation}
This is for fresh point sets with no given group. An initial group restriction can be imposed by
one final matrix intersection. All groups here on a binary space can be treated as permutation
groups on the full vector domain. Keep a generating list with at most $M^2$ strict enlargements
by membership tests, also at returns. We include ordinary polynomial-time permutation group
operations on domains of size $2^{O(M)}$.

Check cardinalities, membership of zero and span dimensions. Remove zero and work on the spans.
Extension to the full space is by matching complements freely and including all shears to the
span. Empty sets are immediate. For any freshly compared set, its linear stabilizer \emph{on its
span} acts faithfully on the set, so is eligible for the indicator premise. In a call with
$N=2^h$ current nonzero points keep the original $M,j$. If $\lfloor h\rfloor^2\le M$, take the
points as vertices and the supports of all linear functionals evaluated on them as hyperedges.
The words are distinct by spanning. A permutation taking the edge sets to one another is linear
on the full word space and its restriction to the evaluation subspace induces an isomorphism of
dual spaces. Inverse transpose recovers the action on the points. With at most $2^h$ vertices
and $2^M$ listed edges the log cost is $O(h^2+M)$ by the hypergraph result.

We will use the following operations on larger sets.

\begin{enumerate}
\item For a designated auxiliary set $T$ of nonzero vectors in the current span and a trial
image $T'$, solve on their spans by a fresh call. Independently solve the transporter of the
\emph{supports} of $S,S'$ modulo these spans by a fresh call. Lift both cosets on complements,
including all shears. The resulting group's two diagonal projections are eligible and its extra
kernel is elementary abelian. Now filter by the original set using the indicator premise. No
membership of $T$ in $S$ is required.
\item For a designated subspace of dimension at most $2h$, allow its full linear group and use
only the quotient call in step 1. Its full group acts faithfully on at most $2^{2j}$ vectors.
\item At a proper intrinsic split by names, compare the nonempty parts separately and intersect
their freely extended cosets. Check that the part names and sizes agree. At a terminal one may
also prescribe matched blocks whose union contains a basis. For every possible block pair,
\emph{precompute} its transporter on its span before making any other terminal guesses. Extend
the chosen block cosets and intersect. Since the union spans, the resulting subgroup injects
into a product of the corresponding block groups. It is eligible for the final indicator filter
even if the spans intersect.
\end{enumerate}

\emph{Intrinsic} means transported by every linear bijection of the two sets. Only original sets
enter the final indicator tests in a given call. It is enough that each true map is covered by
one trial, and each map returned after filtering matches the sets. Extra trials without the
guessed marks cause no error. In particular one need not test the entire partition or a list of
auxiliary relations. This remains true when source choices depend on a private order. To merge
successes take one representative, all source stabilizer generators, and the differences of all
successful representatives from the chosen one. They generate within the true source stabilizer
by soundness and recover every answer by coverage.

\subsection{Scales and energy}

For $\lfloor h\rfloor^2>M$ put
\[
  G=\lfloor\varepsilon \lfloor h\rfloor\rfloor,\quad
  P=\lfloor\varepsilon'\lfloor h\rfloor\rfloor,\quad Q=2^P ,
\]
for fixed positive rational constants. First take $\varepsilon$ sufficiently small in the energy
estimate below. Then take $\varepsilon'$ sufficiently small relative to $\varepsilon$, in
particular below $\varepsilon/1000$. We work for sufficiently large $M$ and solve the bounded
range by enumeration. When the number of trials or experiments uses an upper bound involving a
real logarithm, one can round that logarithm up to the integral bit length. In particular
comparisons against $\sqrt M$ use the indicated integer test. A short assignment has $|T|\le
2^{h-P}$, rank at least $P$ and at most $2^{O(h)}$ images to try. A direct subspace assignment
has dimension in $[h/2,2h]$ with the same bound on image trials. Rank here is binary dimension.

We need the following energy consequence. Suppose a transported set $D$ given at the cost of at
most a fixed number of anchors satisfies
\[
       |\log |D|-h|\le K,\qquad
       \sum_z r_{D+D}(z)^2\ge 2^{3h-K} ,
\]
where $r$ counts ordered representations and $K=O(1+G+P)$ with the absolute constants in our two
uses. A direct subspace assignment follows with at most $|D|$ possible subspaces per anchor
list. We separate the multiplicity of the \emph{output} from the construction time.

Put $B=|D|$, let $E$ be this energy and put $\delta=E/(2B^3)$. Join two copies of $D$ at pairs
whose sum has multiplicity at least $\delta B$. At least $\delta B^2$ ordered pairs are edges,
by bounding the omitted energy by $\delta B^3$ and the contribution per retained pair by $B$.
The edge sums form a set of size $\le B/\delta$. Put $\zeta=\delta^3/1024$. In the neighborhood
of a uniform right vertex, the expected number of ordered pairs of left vertices with fewer than
$\zeta B$ common neighbors is at most $\zeta B^2$. A fraction at least $\delta/2$ of the
neighborhoods have size at least $\delta B/2$. Some such neighborhood has at most $4\zeta
B^2/\delta$ bad ordered pairs. Prune each neighborhood by discarding vertices bad with at least
$\delta B/16$ members. At the good choice we retain $|A_0|\ge\delta B/4$. For each retained pair
$a,b$, at least $\delta B/4$ vertices of the unpruned neighborhood are good with both. Each
gives at least $(\zeta B)^2$ walks of length four between $a,b$. With the initial endpoint
fixed, the four edge sums determine the walk, and their sum is $a+b$. Choosing one pair per
distinct $a+b$ proves
\[
             |A_0+A_0|\le 4(B/\delta)^4/(\delta\zeta^2 B^3).
\]
Hence $|\log|A_0|-h|+\log(|A_0+A_0|/|A_0|)=O(1+K)$.

For each nonempty pruned set keep the single median of Section~\ref{sec:entropy}. At the good
choice its dimension differs from $h$ by at most $O(1+K)$. Choosing $\varepsilon$ small enough
gives a direct assignment. All neighborhoods can be tried, discarding dimensions outside the
stated interval. Filter the source list in the same way, take any one successful designation
there and try all counterparts on the other side. Construction costs $2^{O(M\log M)}$ in one
visit. Only the short output list affects later branching.

First apply this to the multiplicities of nonzero sums in $S+S$. Take the intrinsic set of such
values of multiplicity $>N2^{-G}$. If nonempty and smaller than $N2^{-G}$, compare it and its
quotient as in the initial recursive rules without any guesses. Its span has positive dimension.
If at least that large then $S$ itself has energy at least $N^3 2^{-3G}$, so use the direct
assignment. From now on a nonzero sum with multiplicity greater than $Q$ gives a short
assignment on the first endpoints. Their number is the multiplicity and rank dominates log size.
At most $N^2$ images are possible. We are left with
\begin{equation}\label{eq:sparse-2}
                 r_{S+S}(z)\le Q\quad\text{for all }z\ne0 .
\end{equation}

\subsection{Finding a test on blocks}

Start with singleton blocks. Maintain a transported partition into $n$ equal blocks of size
$s\le Q$. For each nonzero sum let $q(z)$ count its ordered representations across two distinct
blocks. Put $k=\max_z q(z)$, which is positive and even. For ordered block tuples record the
following data.

\begin{itemize}
\item On distinct pairs, whether some actual pair in the two blocks attains $k$.
\item For two $l$-subsets $A,B$ of the blocks, where $l=\lceil 4M/\lfloor h\rfloor\rceil$, the
number of ways to select one actual point for each occurrence on each side so that the two sums
agree. Record these counts on the distinct blocks of the union with the two subsets designated
by positions. Overlapping sets are allowed.
\end{itemize}

On ordered tuples of distinct blocks up to arity $a=\max(10,2l)$ repeatedly refine colors. Keep
all subtuple colors with positions and permutations, and count the patterns of colors on all
these subtuples of arity at most $a$ after adjoining one or two new distinct blocks. Keep the
old color too. Use common sorted dictionaries in the two inputs and reject unequal color counts.
Enumerating all base tuples, extensions and realized patterns in every round is sufficient,
since there are at most the total number of tuples many strict refinements. The log cost,
including actual sums, is $O(ah+a\log(2+a))=O(M)$ using $h>\sqrt M$.

At distinct unary colors split the actual points into named parts. Otherwise each ordered pair
color has constant positive outdegree equal to its indegree. If some color has degree
$d<n2^{-P}$ choose one by name.

\begin{itemize}
\item At $d\ge Q$ the union of the outneighbor blocks of one fixed block is a short assignment
with at most $n$ images.
\item At $d<Q$, make cliques inside blocks and join whole blocks in either direction of the
color. The resulting undirected point graph has degree at most $3Q^2$. If some component has at
least $Q$ points, take one root there and the first closed ball reaching $Q$. It has size at
most $(1+3Q^2)Q\le 2^{h-P}$. Try all root images for a short assignment.
\item Otherwise split by component sizes if they differ. If they agree, merge each component to
a block and repeat the construction. Each merge at least doubles the block size, still below
$Q$, so at most $h$ merges occur.
\end{itemize}

It remains to consider a single unary color with every pair degree at least $n2^{-P}$. For
$k\ge4$ use the case of at least four representations below. For $k=2$ use the case of exactly
two representations. The block partition need not occur in any fresh comparison.

\subsection{A common histogram argument}

We give one criterion covering local rows, ternary links and the joint link estimates. A row $x$
is a block, possibly a single point. There are at most $N$ rows. Give a transported set $H_x$ of
edges, each a vector or an ordered pair of actual vectors. Select one or both coordinate roles
for using the old colors. In each selected role $i$ suppose that the supporting blocks $Y_{x,i}$
have size $d$ and each such block contributes at most $b$ edges in row $x$. Suppose
\[
          |H_x\triangle H_{x'}|\ge cdb\quad(x\ne x'),\qquad
          d\ge 2^g,\qquad g=\lfloor G/4\rfloor
\]
for an absolute $c\in(0,1]$. Each supporting block must itself be a row.

Give blocks arbitrary colors. For each selected role and row retain some of the colors. For
$\alpha,\beta$ two rows, possibly equal, let $m_{\alpha\beta}(v)$ count ordered pairs $u\in
H_\alpha,u'\in H_\beta$ with $u+u'=v$, kept at both ends and equal in block color in each
selected role. The full multiplicities without any constraints are $m^*_{\alpha\beta}(v)$.
Assume that whenever in every selected role there are at most $\theta d^2$ retained ordered
pairs of supporting blocks of equal color across $\alpha,\beta$, with $0\le\theta\le1$, we have
\begin{equation}\label{eq:sparse-3}
             \sum_{v\ne0}m_{\alpha\beta}(v)^2
                  \le K_0 (db)^2(\theta+2^{-g})
\end{equation}
for an absolute $K_0$. With all blocks the same color and all retained this bounds the full
off-origin energy by $2K_0(db)^2$. It suffices to prove~\eqref{eq:sparse-3} for the actual
retained pairs used below.

\emph{Claim.} With $O(\log M)$ binary linear forms we can give unique names to each member of
any fixed list of at most $M$ rows, against every other row. The list is used only to check
success. All names are transported if the forms are transported. The construction and the trial
of all target lists have log cost $O(M\log M)$ and do not require new recursive set comparisons
once the block transporters in the initial recursive rules are precomputed.

In each experiment histogram the edges of a row by a bucket together with the bit $\lambda(u)$
of a fresh uniform linear form on the edge space. A form on a pair costs two ordinary forms. For
the initial experiments the bucket is the image under a projection using $e_0=\lceil C_0\log
M\rceil$ uniform independent forms on the edge space. Later the bucket is the tuple of old block
colors in the selected roles. Always keep all old data in the new names. Also append, for each
selected role, the counts of old colors in its support $Y_{x,i}$, keeping the previous colors
for the current experiment. The constants below can be chosen for each fixed $c,K_0$.

Compare $x\ne x'$. For later buckets we may ignore entire old colors in a role on both sides.
Take the difference of the two edge sets after this discard, assigning signs $\sigma_u$
according to side. If at least $m\ge cdb/2$ signed edges remain, equality of histograms forces
\[
  0=\sum_{\text{buckets }B}
             \left|\sum_{u\in B}\sigma_u(-1)^{\lambda(u)}\right|^2
       =m+Z .
\]
In $Z$ only pairs with $u+u'\ne0$ occur. By character orthogonality the second moment in
$\lambda$ is the sum of squared displacement coefficients. Split into the four ordered choices
of rows from $x,x'$ and apply Cauchy. Each part is bounded by the appropriate left side
of~\eqref{eq:sparse-3}. In the initial experiment instead take the expectation in the projection
too. Each pair at nonzero displacement survives with probability $2^{-e_0}$, so for each
displacement its expected squared count is at most $2^{-e_0}(m^*_{\alpha\beta}(v))^2$ by
bounding one factor by the full count. This uses no joint independence among displacements.

At level $e\in[e_0,\lfloor g/8\rfloor]$, call $x$ good if in every selected role at most $cd/16$
supporting blocks lie in color classes of size $>d2^{-e}$ within that support. For good $x$ and
arbitrary $x'$ the support counts in the added data either already distinguish them or agree. In
the latter case discard the heavy colors of $x$ in the respective roles on both sides. At most
$4cdb/16$ edges are discarded counting both rows and both roles. Thus $m\ge cdb/2$. For all four
ordered choices of rows,~\eqref{eq:sparse-3} applies with $\theta=2^{-e}$. It follows by the
second moment calculation that the conditional probability of a collision in this experiment is at most
\[
          O_{c,K_0}(2^{-e}+2^{-g})\le 2^{-e/2}
\]
for large $M$, given the old data and goodness at $x$. The initial experiment gives the same
bound at $e_0$ without a goodness assumption. No discards are actually made by the algorithm.

Take sixteen independent experiments at each stage using the same previous data, with fresh
independent projections at the start. The corresponding collision probability is at most
$2^{-8e}$. After the first stage use level $e_0$, then from any level $e$ below $\lfloor
g/8\rfloor$ with its sixteen new experiments move to $e'=\min(2e,\lfloor g/8\rfloor)$. Let
$\delta_e$ be the largest probability over fixed rows of being bad at the indicated level. We have
\[
 \delta_{e_0}\le (32/c)2^{1-7e_0},\qquad
 \delta_{e'}\le (32/c)(\delta_e+2^{1-6e}).
\]
Indeed, in a specified support at row $x$, take one supporting block $y$. Given goodness of
\emph{row $y$} in the old data, the expected number of other blocks of that support still of its
color is at most $d2^{-8e}$. For a heavy class at the next level this number must be at least
$d2^{-e'}/2$, since $d\ge 2^g$. Pay separately for old badness of $y$, then apply Markov to the
fraction of heavy blocks at $x$, taking both roles into account. At the initial stage use the
unconditional estimate.

There are at most $2+\lceil\log_2(2+M)\rceil$ stages. The displayed recurrences give final bad
probability below $1/(4M)$ for sufficiently large absolute $C_0$. At the last level use $\lceil
128(h+\log M)/g\rceil$ independent fresh experiments, a bounded number. Conditional on the first
row being good in the past, each pair then collides with probability at most
$2^{-4h}(2+M)^{-4}$. A union bound over the chosen at most $M$ rows and their at most $MN$
comparisons proves existence. Enumerate the prescribed form lists on the source until the
required success occurs, then all target lists, requiring the chosen names to occur uniquely
there. Every genuine isomorphism transports the source choices to a successful trial. This
proves the claim.

\subsection{At least four cross-block representations}

Here is the binary difference-link argument supplying~\eqref{eq:sparse-3}. Use the actual points
$x$ as rows with singleton blocks in the histogram argument. The partition from the block test
is used to define
\[
 I_x=\{y\in S:y\text{ is outside the block of }x,\ q(x+y)=k\}.
\]
If the cardinalities vary split the actual points by these names. Otherwise their common value
$d$ is at least $N2^{-P}/s^2\ge N2^{-3P}$, since a witnessing block pair color occurs on at
least $n^2 2^{-P}$ pairs. For $y\in I_x$ put
\[
\begin{gathered}
 B_x(y)=\{z\in S:z+x+y\in S,\ z,z+x+y\text{ in different blocks},\
                          z\ne x,\ z\ne y\},\\
 H_x=\{(y,z): y\in I_x,\ z\in B_x(y)\}.
\end{gathered}
\]
A nonempty row of this relation at $y$ has size $k-2\ge k/2$. Columns have size at most $Q$
by~\eqref{eq:sparse-2} at $z+x\ne0$. For $x\ne x'$ at most $Q^2$ edges of $H_x,H_{x'}$ coincide.
The two values $z+x+y,z+x'+y$ sum to $x+x'\ne0$, then $z+y\ne0$ has at most $Q$ representations.
Use $b=k$, $c=1/2$ in the histogram argument, with only the first role selected.

Fix $\alpha,\beta$, including equal anchors. For each distinct label $i=(a,y)$ with
$a\in\{\alpha,\beta\}, y\in S\setminus\{a\}$ take
\[
 A_i=S\cap(S+a+y),\quad D_i=(A_i+A_i)\setminus\{0\},\quad D=\bigcup_i D_i .
\]
Thus $|A_i|\le Q$, $|D_i|\le Q^2$ and $|D|\le2NQ^2$. A nonzero value is in at most $2Q^2$ sets
$D_i$. Its representations $(z,z')$ and $(z+a+y,z'+a+y)$ determine $y$ once $a$ is fixed.

Declare a label pair bad if equal, if their $D_i$ meet, or if one member from each sums to an
element of $D$. If at least $N^2 2^{-G}$ pairs are bad, equality and intersections account for
only $O(NQ^4)$ of them by the incidence bound. Picking one witness per remaining pair gives at
least $N^2 2^{-G-O(P)}$ distinct ordered triples $u,v,u+v\in D$, since each $u,v$ occurs for at
most $4Q^4$ label pairs. Thus $\log|D|=h+O(1+G+P)$, and Cauchy over the possible third entries
gives energy $\ge N^3 2^{-O(1+G+P)}$. Use the energy calculation on this $D$, trying all target
anchors as well. Henceforth there are fewer bad pairs than this threshold for every pair of anchors.

Bound the left side of~\eqref{eq:sparse-3} by keeping one factor $m_{\alpha\beta}(v)$ and
bounding the other by $m^*_{\alpha\beta}(v)$. For first difference zero and second nonzero each
multiplicity is at most $Q^2$ by~\eqref{eq:sparse-2} and the column bound, and the total count
is at most $dk^2$. The contribution is at most $dk^2 Q^2$.

Now fix $y\in I_\alpha,u\in I_\beta$ with $y\ne u$. Count solutions on alternative pairs $y'\in
I_\alpha,u'\in I_\beta$ of
\[
          y+u=y'+u',\qquad z+w=z'+w'
\]
where $z,w,z',w'$ belong to the respective four sets $B_\alpha(y), B_\beta(u), B_\alpha(y'),
B_\beta(u')$. The first equality has at most $Q$ alternatives, each contributing at most $k^3$
solutions. Except for the original and swapped pairs, the four first positions are distinct, so
fixing any two leaves at most $Q$ possibilities by~\eqref{eq:sparse-2}.

Declare the initial pair exceptional if its two labels are bad, if $y,u$ are in the same
original block, or if any nonspecial alternative has $y',u'$ in the same original block or a bad
label pair anywhere on its four positions. There are at most
\[
             O\big((N^2 2^{-G}+Ns)Q\big)
\]
exceptional initial pairs, by first fixing the offending two positions in the nonspecial case.
Their total contribution is at most this bound times $Q k^3$.

At a nonexceptional pair the two special alternatives give at most $2k^2$ solutions. For fixed
$z',w'$ two possibilities for $z,w$ would give an intersection of their $D_i$. The remaining
alternatives number at most $k$, since $y',u'$ are across blocks. For each of them fixing $z$
leaves at most one solution. On subtracting two solutions, one nonzero difference is impossible,
two give a common member of two $D_i$, and three give two members summing to a third. The last
two events contradict goodness. Thus the contribution per retained regular pair is at most $3k^2$.

Since $d\ge N2^{-3P}$, $s\le Q$ and $k\le Q$, the diagonal-first and exceptional bounds together
are at most $(dk)^2 2^{-G/2}$ for sufficiently large $M$. The other pairs cost at most $3\theta
d^2 k^2$. This gives~\eqref{eq:sparse-3}. Name the actual points of a basis by the histogram
argument. Each successful trial determines a unique candidate linear map which is checked on the
given sets.

\subsection{Exactly two cross-block representations}

Some arity up to $2l$ has a nonconstant color on distinct tuples by the signed Gram test. Here
is a verification. Let $f_x$ indicate block $x$ on the ambient space of size $D_0\le 2^M$. For
an $l$-subset of blocks form the convolution of their indicators. The real Gram matrix of these
vectors has rank at most $D_0$. Under constant colors its entries depend only on the
intersection size of the two subsets, by the tests in the block test. Given $l$ disjoint ordered
pairs of blocks take the signed vector on the $l$-subsets choosing one from each pair with sign
given by parity of the number of second choices and zero elsewhere. It is an eigenvector with
the same eigenvalue for all such systems. At rows with a pair wholly present or absent the two
choices cancel. At the other rows relabeling and reversing pairs gives the prescribed sign times
a common value. Fixing $l$ second choices and varying the disjoint set of first choices gives
$\binom{n-l}l$ independent vectors, as seen on the all-first coordinates. Since $n\ge 2^{h-P}$,
$l=\lceil4M/\lfloor h\rfloor\rceil$ and $h>\sqrt M$, we have $\binom{n-l}l\ge((n-l)/l)^l>2^M$.
Thus the eigenvalue is zero.

Fourier transformation of the resulting zero linear combination of convolutions shows that at
every character the product of Fourier differences over the $l$ pairs vanishes. Hence the graph
of unequal evaluations on blocks has no matching of size $l$, so at most $2ln$ edges by the
endpoints of a maximal matching. On the other hand for each distinct block pair the unnormalized
Fourier difference has squared sum $2sD_0$ and magnitude at most $2s$. At least $D_0/(2s)$
characters distinguish the pair. Double counting contradicts $\binom n2/(2s)>2ln$. This proves
the claimed nonconstancy.

Use the least such arity $v\ge2$ and a smallest nonempty color by number of occurrences,
breaking ties by names.

\proofpart{Two roles}

If $v=2$, the chosen color has minimum pair valency $d$, where $n2^{-P}\le d\le (n-1)/2$. Write
$N(x)$ for the outneighbors. Join distinct blocks if $|N(x)\triangle N(y)|<d/4$. The relation is
a union of stable pair colors by the extension counts. If nonempty it has minimum degree at
least $d$. Every vertex within distance four of $x$ shares at least $d/2$ outneighbors with it.
As the sum of all common counts is $d^2$ by regularity, the ball has at most $2d$ vertices. A
geodesic of length three would give two disjoint closed neighborhoods of at least $d+1$ vertices
in the ball. Hence every component has size in $[d+1,2d]$ and is proper. At unequal sizes split
by sizes. Otherwise, of $u\ge2$ equal components take one and try all $u$ images for the
operation of the initial recursive rules on its actual points. The rank is at least $\log(ds)\ge
h-P$ and the log size drop on the subset branch is $\log u$.

If the graph is empty give row $x$ the point set formed from its neighbor blocks. Use $b=s$,
$c=1/4$. To see~\eqref{eq:sparse-3}, split edge pairs into those across distinct blocks and
those within one block, using $(a+b)^2\le2(a^2+b^2)$. Across blocks~\eqref{eq:sparse-2}
strengthens to the cap two for this part. The number of retained pairs there is at most $\theta
d^2s^2$. Within blocks the cap at nonzero displacement is $Q$ and the number of pairs at most
$ds^2$. This gives~\eqref{eq:sparse-3} since $Q/d\le 2^{3P-h}$. Use the histogram argument to
name a list of blocks containing a basis and the terminal rule above.

\proofpart{At least three roles}

Fix $v-3$ distinct source blocks as anchors and try all ordered lists of target anchors. These
trials occur only \emph{after} any precomputation of block transporters. The chosen color gives
a ternary relation on the remaining $n'$ blocks. Every ordered pair of distinct entries in any
two roles has the same number $D$ of completions. Indeed the colors up through arity $v-1$ are
constant and extension counts are fixed. The number is the same across choices of roles by
counting the total, and $1\le D\le(n'-2)/2$ by minimality of the color size. For distinct first
entries the number of common links in the other two roles is constant by the two-extension count
over the anchors and these two entries, again a base of size $v-1$. Counting by the two last
entries gives common count $D(D-1)$. Two different links therefore differ on $2D(n'-D)\ge n'D$
ordered block pairs.

For a remaining block $x$ take all actual ordered point pairs in its link. Use both roles for
old colors, $d=n'-1$, $b=Ds^2$, $c=1$. Both supports are all other blocks. There are at most
$Ds$ completions per actual point in either position. Here is a direct check
of~\eqref{eq:sparse-3} allowing one displacement component to vanish.

\begin{itemize}
\item If both components are nonzero and both pairs of corresponding points cross blocks, each
displacement occurs at most four times. First choose a retained ordered pair of blocks in the
first role, then actual points and their completions. This gives at most $\theta d^2 s^2(Ds)^2$
terms. For all other pairs with both components nonzero the multiplicity is at most $Q^2$. There
are at most $2n's^2(Ds)^2$ terms by choosing a same-block pair in one of the roles first.
\item Suppose only the second component is nonzero. For each fixed pair of second points there
are at most $Ds$ possible common first points. Across distinct blocks of the second role, the
number of second-point pairs is at most $\theta d^2 s^2$ with displacement multiplicity at most
two before this factor of $Ds$. Their contribution to the squared sum is at most $2(Ds)^2\theta
d^2s^2$. Within blocks there are at most $n's^2$ such pairs with nonzero displacement
multiplicity at most $Q$, giving at most $Q(Ds)^2 n's^2$. The other zero component is symmetric.
\end{itemize}

Adding parts costs an absolute factor by Cauchy. Since $Q^2/n'=O(2^{3P-h})$, these bounds
prove~\eqref{eq:sparse-3} even at $D=1$. Apply the histogram argument to a fixed list of at most
$M$ nonanchor blocks which, with the anchors, contains a basis. For every true map the correct
anchors and forms have been tried. Use the initial recursive rules to complete the comparison.

\subsection{Total cost and scope}

The fresh tree has $2^{O(M)}$ nodes. To check this give the root weight one and divide weight at
each branching.

\begin{itemize}
\item At short assignments split equally over the image trials and at most two calls per trial.
The log cost $O(h)$ is covered by the decrease $P=\Omega(h)$ in log size on the subset branch or
rank on the quotient branch. At direct subspace choices only the quotient is needed and the rank
drops by at least $h/2$.
\item For the smaller nonempty intrinsic set of popular sums in the energy calculation split
weight equally, paying one unit per loss of at least one in rank or log size. At a proper
intrinsic split by names use the actual fractions of points as weights. Negative log fractions
equal the losses in log size.
\item At $u$ equal components in the case of exactly two representations take at most $2u$
calls, losing $\log u$ on the subset or at least $h-P$ in rank on the quotient. Each rate is
bounded. Terminal block precomparisons take at most $n^2$ calls and their log sizes are at most
$P$. The form and anchor trials multiply no recursions.
\end{itemize}

Give an empty child log size zero. Rank and log size never increase. Hence every path has
negative log weight $O(M)$, so there are at most $2^{O(M)}$ leaves. Depth is at most $O(M+2^j)$
because each fresh edge strictly decreases rank or cardinality. Stopped or rejected trials can
be handled in their parent. This proves the claimed total node bound.

In a node the work beyond the comparison premise and the number of uses of that premise have log
size $O(M\log M)$. The form lists use at most $O(\log M)$ vectors in the dual, and any $O(M/h)$
block anchors cost $O(M)$ additional bits. Each indicator comparison has log input size $O(M)$,
with any cosets previously obtained already compressed. This proves~\eqref{eq:sparse-1}.

\section{Linear maps seen by small color classes}\label{sec:fields}

We have reached a table on tuples of named active vectors of
weight at most $t_0/10$. Every remaining solution carries the
source table to the target, and $E$ does not preserve the target.
When the table came from the test in Section~\ref{sec:structural}, every element of
the current group preserves it. Otherwise all earlier exact
restrictions have been imposed, and the current projection
contains $E$. We derive necessary restrictions in both situations.
The text describes the argument on the target. On the source
use the identical constructions and require the corresponding
results, rejecting failures of properties preserved by any
transporter.

\subsection{The refinement}

Use the refinement of \cite[Sections~E.6.1--E.6.2]{CL} on tuples of weight $L(u)\le w$. Here
$L(u)$ denotes weight, adding $n_i/M$ for each entry in $X_i$. Use the given dependencies,
names, pairings, forms and tables, retaining the previous names, reordered subtuples and
one-point extension counts in each round. The extra marks described below are read from the
previous round only. An unsuccessful dimension, algebra or count check for a mark at an
intermediate round makes that mark blank. The marks are functions of the old partitions and
given data with no private basis names. Their hypotheses are verified at stability before their
conclusions are used. Compare the joint color counts and reject discrepancies. A color equality
at stability gives all the required extension counts in either order, by using reordering on
extensions. A tuple has at most $Cw$ entries since $n_i>M/C$. The log work for all tuples,
reorderings, projections and rounds is $O(Mw+Cw\log(2+M))=O(Xb)$.

A cell over $u$ in direction $i$ consists of vectors $x\in X_i$ with a given color on $(u,x)$.
Over $u$, let $S_u^i$ be the $K_i$-span of all cells in $X_i$ of size at most $2^j$. Keep the
dimensions and membership bits as marks. Write $S_u$ for their direct sum and use binary
dimension $\nu$ throughout. When $d=\nu(S_u)>C L(u)$ with $L(u)\le w-10$, fix that target tuple
and try each identically named source tuple. For each small cell match the \emph{entire} set on
its binary span by Proposition~\ref{prop:set}. Include the images of each cell under the
elements of a basis of $K_i$ over the binary field. Use simultaneous intersection as described
in Section~\ref{sec:charge} with the actual group on the fixed matrix and its layers. One may
impose each condition singly, costing $2^{O(M)}$ times polynomial written length per
intersection by \cite[Theorem~7.3]{QZ}. The common subgroup on the combined span embeds into the
product of the actions on the matched cells. All factors are eligible for the small degree
threshold. Thus at least $d$ active binary dimensions counting multiplicities become passive.
The number of trials is at most $2^{M L(u)}$. The case $L(u)=0$ costs no branching.

Otherwise $S_\varnothing=0$. The spans are monotone under tuple extension by retention of
subtuple colors. The estimates below apply at weights $\le w/8$ with the required additional
extension room. Put $D_0=Cw$.

\proofpart{One more vector}
For a fixed $v\notin S_u^a$ and uniform $x$ on a cell of a direction over $u$, the probability
$v\in S_{u,x}^a$ is at most $2^{C(L(u)+1)-j}$. Count in both orders using the membership bit and
the size of the old cell of $v$. This holds for mixtures of uniform cell laws. Adding $x\in
S_u^i$ leaves \emph{all} the spans unchanged. Indeed its whole cell is inside the span and each
old cell touched by the new spans has size at most $2^{2C(w+1)}<2^j$, by the same two-way count.
Replacing two vectors of one direction by their sum and either one preserves the spans when the
intermediate weights fit.
Take $\lfloor L(u)\rfloor+1$ points of the same cell successively, avoiding any nonzero
intersection of their separate increments with the sum of the previous ones. The first estimate
allows this by the union bound over members of all already enlarged spans, whose total binary
dimension is at most $C(2L(u)+1)$. The increments have the same size in dimensions by the
records, so $\nu(S_{u,x}/S_u)\le 2C$. This checks the change from length to weight in
\cite[Sections~E.6.1--E.6.2]{CL}.

\subsection{A pair of quotient spaces}

We adapt~\cite[Sections~E.6.3--E.6.4]{CL}. Locally $b$ denotes a
tuple, $p_i=p=2$ and $i^*$ denotes the paired direction, possibly
$i$ itself. Put $D_{b,x}=S_{b,x}/S_b$.
Fix any $b$ of weight at most $w/8$. Write $V_i=S_b^i$ and use the primal and paired spaces
\[
        D_i=(V_{i^*})^\perp,\quad R_i=D_i\cap V_i,\quad
        Q_i=D_i/R_i .
\]
Here annihilators use the trace to the prime field. The spaces $V_i$ are $K_i$-linear, so their
trace annihilators are the ordinary annihilators for the full pairing. The $Q_i$ are paired
nondegenerately with $Q_{i^*}$. We identify $Q_i$ with its canonical image $(D_i+V_i)/V_i$ in
$X_i/V_i$. Both $\dim_{\mathbb F_{p_i}} V_i$ and $\operatorname{codim}_{\mathbb F_{p_i}}D_i$ are
at most $C L(b)$.

Take the space of \emph{all} $\mathbb F_p$-linear maps
\begin{equation}\label{eq:vectors-3}
       \mathcal F_{ia}(b)=
       \{F:D_i\to X_a/V_a:\ Fx\in S_{b,x}^a/V_a\text{ for all }x\in D_i\}.
\end{equation}
It is linear over the output field and computable by linear systems.

\emph{Rank and size.} If $F\ne0$, its prime-field rank exceeds $j/3$. Otherwise for a nonzero
attained value $v+V_a$ a uniform $x\in X_i$ satisfies $x\in D_i,\ Fx=v+V_a$ with probability at
least $p^{-C L(b)-j/3}$. This contradicts the preceding one-vector probability bound, applied to
a mixture of cells. Also
\begin{equation}\label{eq:vectors-4}
                 \dim_{\mathbb F_p}\mathcal F_{ia}(b)\le 2C .
\end{equation}
Indeed $k=\lfloor 2C/f_a\rfloor+1$ independent maps over $K_a$ would have independent values at
some $x\in D_i$. The union bound on all nonzero combinations uses $p^{f_a k-j/3}<1$. This would
contradict $\nu(D_{b,x})\le2C$. Crucially these are maps with the \emph{same} domain and
codomain. There is no concatenation of their witnesses.

\emph{Every map descends to the paired quotient.} It kills $R_i$ since adjoining an element of
$V_i$ does not change the spans. To prove that its image lies in $Q_a$, use the following unary
mark over $b$. For $z\in R_{a^*}$ the pairing with $z$ is defined on $X_a/V_a$. Record in
$X_{i^*}$ the union of \emph{all} lifts of the prime-field functionals
\[
               x\longmapsto \operatorname{Tr} B_a(z,Fx)
                           \quad(x\in D_i)
\]
over all such $z$ and all $F$ of~\eqref{eq:vectors-3}. Here $B_a$ is written with dual argument
first, and a lift represents this functional on $D_i$ by the corresponding trace pairing. Each
lift set is a coset of $V_{i^*}$. By~\eqref{eq:vectors-4} the union has at most $p^{2C+2C
L(b)}<p^j$ elements. At stability every member lies in $V_{i^*}$ because the union is a union of
cells over $b$ of total size at most $p^j$. Consequently all these functionals vanish. This puts
the image in
\[
                   R_{a^*}^\perp/V_a=(D_a+V_a)/V_a .
\]
From now on identify~\eqref{eq:vectors-3} with its maps $Q_i\to Q_a$ via these canonical quotients.

\emph{Kernels and images.} For the nonzero maps mark on $D_i$ the union of the inverse images of
their quotient kernels of dimension at most $h$. On $D_{a^*}$ mark the analogous lifts of the
annihilators of their quotient images of codimension at most $h$. The sizes are bounded by
$p^{2C+h+C L(b)}<p^j$. Thus the first union lies in $V_i$ and the second in $V_{a^*}$. Every
kernel of dimension at most $h$ is therefore zero in $Q_i$, and every image of codimension at
most $h$ is full in $Q_a$.

If a larger kernel or larger image codimension occurs, take as a target the inverse image of
that kernel in $D_i$, respectively of that image in $D_a$. In the original prime-field direction
its dimension and codimension are both at least $h$, using the rank lower bound. This is a
subspace exit. If no such exit occurs at any $b$, every nonzero map of~\eqref{eq:vectors-3} is
an isomorphism of its quotient spaces.

\subsection{Inverses, adjoints and fields}

For a fixed direction pair, over $b$ mark the union of graphs of inverses of invertible quotient
maps, lifted to $D_a\times D_i$. Explicitly a mark at $(b,y,x)$ means $F[x]=[y]$ for some
invertible $F$ of~\eqref{eq:vectors-3}, with $y\in D_a,x\in D_i$. For a fixed $y$ at most
$p^{2C+C L(b)}<p^j$ points $x$ occur. Thus all of them lie in $S_{b,y}^i$. This proves that
$F^{-1}$ lies in the reverse map space at the same $b$. Use also the analogous mark on
$D_{a^*}\times D_{i^*}$ for the graphs of the trace adjoints $F^\dagger:Q_{a^*}\to Q_{i^*}$. Its
forward fiber has the same size bound and gives closure under adjoints. Both binary marks need
only two further entries.

The maps are closed under composition. Indeed for $x\in D_i$ a representative $y\in D_a$ of
$F[x]$ belongs to $S_{b,x}^a$. For a further map with input $Q_a$ every representative of the
resulting value belongs to the appropriate $S_{b,y}$, contained in $S_{b,x}$. Therefore every
$\mathcal F_{ii}(b)$ is a finite division algebra containing $K_i$. It is a field by the finite
division ring theorem. A nonzero cross map identifies the corresponding fields by conjugation.

\subsection{Restricting to longer tuples}

The number of possible local maps is small, but a guess of
the tuple at which an extension field appears could be too
expensive. We align all such observations first. For one
direction suppress its subscript and use $X,K,n$ for its
space, field and binary dimension. Write $V_b,D_b,R_b,Q_b$
for the preceding spaces and $A_b=\mathcal F_{ii}(b)$. For
the paired space keep the direction index, as in $D_{i^*,b}$.
If $c$ extends or contains $b$ within the weight allowance, then $V_b\subseteq V_c$ and
$D_c\subseteq D_b$. For $F\in A_b$ restrict it to $D_c$ and project the values modulo $V_c$. The
result $F_c$ belongs to $A_c$ by monotonicity of the spans. This map $A_b\to A_c$ is a unital
$K$-algebra embedding.

For the product assertion fix $x\in D_c$ and choose a representative $y$ for $Fx$. We claim that
$y$ can be chosen in $D_c$, still representing the value modulo \emph{$V_b$}. Start with $y\in
D_b$. Every $z\in V_{i^*,c}\cap D_{i^*,b}$ pairs to zero with $y$. Indeed the corresponding
adjoint value at $z$ is represented in $S_{b,z}^{i^*}\subseteq V_{i^*,c}$, since adjoining $z$
does not change the spans over $c$. This representative pairs to zero with $x$. The annihilator
of $V_{i^*,c}\cap D_{i^*,b}$ is $D_c+V_b$, proving the claim. Consequently for any $G\in A_b$
one can evaluate $GF$ at $x$ using this same $y$ as intermediate representative for both tuples.
This proves $(GF)_c=G_c F_c$. Addition and the unit are immediate, and a unital map of fields is
injective. This also proves compatibility under successive restrictions.

\subsection{Align all observations of a fixed degree}

Suppose some tuple $b$ of weight at most $w/32$ has $[A_b:K]=e>1$. Use all such tuples of this
\emph{same} degree for the same direction. Choose a monic irreducible polynomial $P\in K[T]$ of
degree $e$. One may take the minimal polynomial of a field generator found by trying the
elements of the first such $A_b$. All group elements under consideration are $K$-linear in this
direction. Use the same $P$ on the two sides. There are exactly $e$ roots in each $A_b$.
Associate to each its graph relation
\[
      L(b,F)=\{(x,y)\in D_b^2: y+V_b=Fx\}\le X^2 .
\]
For two observations $b,b'$ use the joined tuple $c=(b,b')$. The images of $A_b$ and $A_{b'}$ in
$A_c$ are the same subfield by finite field uniqueness. So each root at $b$ has a unique mate at
$b'$ with the same image. All these assertions hold independently of orderings of the tuple
entries since the refinement includes permutations of tuples.

To measure the distances use
\[
             \partial(U,W)=\dim U+\dim W-2\dim(U\cap W).
\]
Each graph relation has dimension between $n-D_0$ and $n+D_0$. Its intersection with $L(c,F_c)$
projects onto $D_c$ by the restriction argument, giving distance at most $4D_0$. Matched roots
at two observations therefore have distance at most $8D_0$. For distinct images in $A_c$ their
joined graph relations intersect in precisely $R_c^2$, since a nonzero difference in a field
acts invertibly on $Q_c$. The joined distance is at least $2n-6D_0$, hence the original distance
is at least $2n-14D_0$. Thus distance below $n/2$ defines an equivalence relation by the
triangle inequality and the gap. It has exactly $e$ classes, because each fixed tuple
contributes one root to each. In particular one need not fix a corresponding tuple across the
comparison.

\subsection{A global scalar graph for each class}

Take the largest median of the subspaces in a class including multiplicities. This is the unique
greatest minimizer of their total distance. It is equivariant and computable in deterministic
polynomial time in dimension and list length by Section~\ref{sec:entropy}. Testing any class
member bounds the average distance of the median to the class by $8D_0$, so its distance to each
member is at most $16D_0$ by the triangle inequality.

Add the following marks to the stable refinement, reading the previous round only. For each
direction use all occurring degrees $e>1$ and all monic irreducibles of those degrees. One can
equivalently choose just one polynomial per degree by a fixed order in the given field. Mark the
union of vertical kernels of the medians on $X$ and the union of the annihilators of their first
projections on the paired direction. On $X^2$ mark the union of the medians which are graphs of
full maps. During refinement skip any input failing the preceding hypotheses or the numerical
checks on numbers and sizes of classes. The operations are equivariant at every round. They are
charged only in local work. The indicated bounds ensure they are applied at stability unless one
of the earlier exits applies.

For a median $B$, its projection codimension is at most $17D_0$ by comparison to a member, and
its vertical dimension is at most $17D_0$ for the same reason. Even using all polynomials the
total number of medians for this direction is at most $2C p^{2C}$ by counting roots in one field
for each degree. Thus each unary union has size at most $2C p^{2C+17D_0}<p^j$. It lies in the
empty tuple span, which is zero. Every median is now the graph of a full linear map. A fiber of
the binary mark has size at most $2C p^{2C}<p^j$, so at stability each such map belongs to
$A_\varnothing$ by definition. It is nonscalar over $K$ because the distance of each $L(b,F)$ to
the ordinary graph of any scalar is at least $2n-3D_0$ by invertibility of $F-\lambda$ on $Q_b$.
In fact the median map maps to $F$ under the restriction argument. Otherwise their two relations
would have distance at least $2n-14D_0$ by the distance estimate applied to their unequal
images, contrary to the distance bound.

It follows that $A_b=A_\varnothing$ under restriction for every tuple of weight at most $w/32$.
Indeed the existence of the generator of each local field in the image proves surjectivity. If
the empty field exceeds $K$, take a generator there and test at most $[A_\varnothing:K]\le M$
target images by aligning the corresponding graph in $X^2$. No root of any other minimal
polynomial can be the image. If the empty field equals $K$, all the local fields needed for the
two-point argument are already scalar.

\subsection{Maps between distinct directions}

Assume no enlarged field at the empty tuple. Fix an ordered pair $(i,a)$ in the same
characteristic. For every tuple $b$ through weight $w/64$ with nonzero map space $\mathcal
F_{ia}(b)$ defined above, use \emph{all} its nonzero maps. At any tuple having such maps, all of
them are quotient isomorphisms. Composition with one of them identifies the whole map space with
the endomorphism field of the input. Their number is therefore $|K_i|-1$, since the preceding
argument applies through weight $w/32$.

The proof of the restriction argument works for a map into a distinct direction by reading $y$
and $z$ on the output and its dual. Thus restriction to a join respects composition and inverses
and is injective on the map space. The set of nonzero maps at each observing tuple maps
bijectively to that at any pairwise join, by their common size. The distance proof of the
distance estimate now applies verbatim with $n=n_i$ for graph relations in $X_i\oplus X_a$. The
lifted vertical kernel is $R_{a,b}$ of dimension at most $D_0$, and two distinct maps at the
same tuple have intersection of graph relations exactly $R_{i,b}\oplus R_{a,b}$.

Take largest medians in the resulting classes and use the same unary and binary marks separately
for each ordered pair. There are at most $p^{2C}$ medians per pair. They are full linear maps at
stability and belong to $\mathcal F_{ia}(\varnothing)$. None is zero by the distance to the
horizontal subspace, at least $2n_i-3D_0$ for every observing relation. Hence each is an
isomorphism by the local tests at the empty tuple. In particular $n_i=n_a$. This branch can
impose a full graph of an isomorphism, trying at most $|K_i|-1$ targets. The two entire modules
are isomorphic after restriction. Failing to have the corresponding nonzero maps on the other
side rejects the comparison. One can do the same check in both directions.

All intermediate marks here use membership or dimensions on
explicit vector domains. For the restricted map spaces solve
the defining linear systems before enumerating, checking the
dimension bound first. Enumerating all elements of size at most
$2^{2C}$ per tuple and using polynomially many operations on the
graph lists is within $2^{O(Mw)}$.

\section{Why the small classes span just the given vectors}\label{sec:growth}

Assume none of the preceding restrictions applies. In particular
the only quotient endomorphisms are scalars and the cross maps
vanish through weight $w/64$. We show that through weight $t_0$
the spaces $S_u^i$ are exactly the $K_i$-spans of the entries
of $u$ in the corresponding direction. The proof uses a count
on pairs followed by an entropy argument.

\subsection{The count on pairs}

Fix a direction $X_i$ of dimension $n$ and field degree $f$, and a tuple $u$. Put $Q=2^n$,
$Y=\bigoplus_a X_a/S_u^a$, $Z(x)=S_{u,x}/S_u\le Y$ and $r_u(x)=\nu(Z(x))$. Write $I(x)$ for the
ordinary $K_i$-line on $x$ modulo the old spans (zero if $x$ was in the span). Put
\[
     F=\{(x,y):y\in Z(x)\}\subseteq X_i\oplus Y,\qquad
                  m=|F|\le 2^{2C}Q.
\]
This set has zero fiber $\{0\}$ at $x=0$. If $v=(t,z)\notin F$, a component of $z$ lifts outside
$S_{u,t}$. For $(x,y)\in F\cap(v+F)$ this component has a lift in $S_{u,t,x}$ by exchange. Thus
every such missing shift has overlap bounded by
\[
                    b_0=2^{2C}Q\,2^{-j+C(L(u)+2)} .
\]
Use $\ell=Q\,2^{-\lfloor j/8\rfloor}$. We have $\ell^2\ge 8mb_0$.

To see the effect of this bound consider the looped graph with difference set $F$. Outside a
maximal clique there are at most $b_0$ neighbors in it, since some member is a nonneighbor and
every neighbor in the clique is a common neighbor of that pair. Two distinct maximal cliques
thus meet in at most $b_0$ points. For a maximal clique of size $s\ge\ell$ summing intersections
with translates bounds $s^2$ by $s$ times its stabilizer size plus $mb_0$. The stabilizer has
size at least $7s/8$, so the clique is a single coset. Every such subgroup $H$ through zero is
recovered from at least $|H|/2$ anchors $v\in H$ by taking the shifts with overlap $>2/3$ of
$F\cap(v+F)$ with itself. Indeed at those anchors this set consists of $H$ and at most $|H|/4$
extras by averaging the outside-neighbor bound. Check the resulting subgroups and maximality,
leaving at most $2m/\ell$ of them. For the residual $v\in F$ with overlap at least $2\ell$, at
least one eighth of the ordered pairs in that overlap must be nonadjacent. Otherwise more than
half of it has at least three quarters of its size as neighbors, forming a clique since every
pair among these has more than $b_0$ common neighbors. It includes $0,v$. Summing nonadjacent
pairs over $v$ gives at most $m^2 b_0$. Consequently the sum of all residual overlaps, including
the small ones, is at most
\[
                      2\ell m + 2m^3 b_0/\ell^2\le Q^2 2^{-j/10}.
\]

Listed subgroups are graphs of linear maps on subspaces of $X_i$ by the zero fiber. The union of
annihilators of their domains has size $\le (2m/\ell)(Q/\ell)<2^j$. Marking it on the dual shows
every domain contains $D_i$. By Section~\ref{sec:fields} every graph sends $t\in D_i$ into
$I(t)$. A failure of
\[
             Z(t)\cap(Z(x)+Z(x+t))\subseteq I(t)\quad(t\in D_i)
\]
therefore gives a residual shift and a point of its overlap, determining $(t,x)$. Outside an
additional $Q^2 2^{-j/2}$ pairs we have $Z(x)\cap Z(x+t)=0$ by the one-point estimate. The three
spaces lie in $S_{u,t,x}/S_u$. Their sum has dimension at least $r_u(t)+r_u(x)+r_u(x+t)-f$.
Cancelling $r_u(t)$ gives, with at most $Q^2 2^{-j/11}$ exceptions in the \emph{whole product},
\begin{equation}\label{eq:growth-2}
      r_{u,t}(x)-f\ \ge\ (r_u(x)-f)+(r_u(x+t)-f)
                                \qquad(t\in D_i).
\end{equation}
This bound cannot simply be conditioned on a small cell.

\subsection{Controlling excess dimension}

Start at any tuple with weight $\le t_0$ and a rank level $r_u(x)=r>f$. Use the uniform law on
that level. More generally keep a law constant on cells supported on one such rank level. It has
entropy $H>j$ because no point in it lies in the old span. Use the value $e=r-f$, the deficit
$D=n-H$, and
\[
                  \Phi=\sqrt{(H+\eta)(D+\eta)},\qquad \eta=J/10 .
\]
At every transition separate the new rank levels with their actual probabilities. Stop at rank
$\le f$ with both value and potential zero. Separation costs at most $L_0=\log(2C+1)$ bits of
entropy on average. Extension counts, linear relations and rank marks ensure all child laws are
constant on the required cells.

\begin{itemize}
\item If $D>J$, take independent $x,y$ of the law and $t=x+y$. With equal probabilities keep the
law of $t$ at $u$ or condition on a sampled $t$ and keep the law of $x$ at $u,t$. Directness of
the two increments except with probability $2^{-\Omega(j)}$ follows from the one-point estimate
for cell mixtures. Since $S_{u,x,y}=S_{u,t,x}$, directness gives $r_u(t)+r_{u,t}(x)\ge
r_u(x)+r_u(y)$ outside this exception. Thus the expected new value is at least
$e-2^{-\Omega(j)}$. If the entropy of $t$ is below $H+\xi\min(H,D)$, Lemma~\ref{lem:entropy}
produces a subspace of dimension and codimension at least $h$ for sufficiently small absolute
$\xi>0$. Otherwise the mean entropies before rank separation are $H\pm s$ with
$s\ge\xi\min(H,D)$. On the interval $H\pm\xi\min(H,D)$,
$-\Phi''(z)=(n+2\eta)^2/(4\Phi(z)^3)\ge\Phi(H)/(20\min(H,D)^2)$ for $\xi<1/2$. Integrate and use
concavity for the larger spread. This gives a factor $1-\xi^2/40$ on the mean potential. By
Jensen and $|(\ln\Phi)'|\le 1/\eta$ rank separation multiplies the bound by at most
$\exp(L_0/\eta)=1+o(1)$.
\item If $D\le J$, replace the law by uniform on the full rank level, then draw two points
conditioned on $t=x+y\in D_i$. The rank level has size at least $2^{n-D}$, and the conditioning
has probability at least $2^{-\operatorname{codim}D_i}$ by summing squared coset masses. The
error in~\eqref{eq:growth-2} is multiplied by at most $2^{2J+D_0}$, retaining an exponentially
small bound. Stop with probability one half. Otherwise retain $x$ conditioned on $t$ at the
extended tuple. By~\eqref{eq:growth-2} its new value is at least $2e$ outside that error. The
entropy of the conditioned pair is at least $2(n-D)-\operatorname{codim}D_i$ and that of $t$ is
at most $n-\operatorname{codim}D_i$. Therefore the mean deficit in the continuing half after
separation is at most $2D+L_0$. By concavity of square root the mean new potential is at most
$\tfrac12\sqrt{(n+\eta)(2D+L_0+\eta)}\le0.8\Phi$, using $J/n<1/100$.
\end{itemize}

Thus in either case some live continuation reduces $\Phi/e$ by a fixed factor. It starts at most
$M+\eta$ and is bounded below by $\eta/(2C)$ whenever live. This is impossible within $K\log M$
steps for sufficiently large absolute $K$. With $w_0$ large enough the steps starting at $t_0$
all fit through $w/64$. The proof shows $r_u(x)\le f$ everywhere at the original weights. By
Section~\ref{sec:fields} and the ordinary contribution of an outside point, induction from zero
gives exactly the ordinary directionwise spans for these tuples.

One can test all entropy families without deciding which entropy case applies. From each initial
tuple and rank try both rules, every realized difference and resulting rank, stopping at the
indicated depth. The quadratic operations on rational probabilities increase denominator bit
length by at most a fixed factor plus $O(M)$ each. Thus the bit lengths are polynomial in $M$.
The outer tree and each list of Lemma~\ref{lem:entropy} have log size $O(M\log(2+M))$. The logs
add, since the inner family is computed at each node and does not branch into a fresh outer tree.

\section{Large cells and the last geometric test}\label{sec:phase}

We now complete the vector argument. We adapt the final Fourier
argument of Chen and Li~\cite[Sections~E.6.5--E.6.7]{CL}.
The two issues at our scales are the total dimension used by
several joined tuples and the number of times one can pass to
a smaller cell. Fix $X_i$ of binary dimension $n$ and field $K$
of degree $f$, and put $N=2^n$ locally. Call a cell over $u$
outside if it is disjoint from $S_u^i$. Every cell is either
outside or contained in that span. In the absence of the earlier
restrictions, $S_u^i$ is the ordinary span described in
Section~\ref{sec:growth} through weight $t_0$.

\subsection{An adaptive overlap threshold}

We claim that we either obtain a subspace of dimension and
codimension at least $h$, or every outside cell at weight at
most $t_0/2$ has size at least $N2^{-J}$. Indeed suppose $A$ is
smaller, with $H=\log|A|>j$ and $D=n-H>J$. Put
$v=\xi\min(H,D)$ for a sufficiently small absolute $\xi>0$.
Call a difference useful if it has a representation $x+y$ in $A$
with $x,y$ independent over $K$ modulo the old span.
If such a difference $a$ satisfies
$|A\cap(A+a)|<2^{-v}|A|$, append $a$ and take the new cell of
$x$. It remains outside, and lies in the intersection since the
old color of $x+a$ is determined by the linear relation and
extension counts. Recompute $v$. While $H\ge n/2$ the deficit
increases by a factor at least $1+\xi$, and thereafter $H$
decreases by a factor at most $1-\xi$. Hence only $O(\log M)$
steps are possible, fitting through weight $t_0$.

At termination the set of useful differences has size at most
$2^v|A|$. For each sum $x+y$ fix one representation. At least
$|A|/2$ choices of $z\in A$ give useful differences $x+z,y+z$,
since the two excluded spans each have size at most
$2^{C(t_0+1)}$. These ordered pairs recover the sum and then
$z$. Consequently $|A+A|\le 2^{2v+1}|A|$. The median construction
of Section~\ref{sec:entropy} gives dimension within $672(2v+1)$
of $H$, as required. Test the equivariant families over all
tuples and cells. It suffices to select one target subspace and
try all its possible source counterparts, including in the
entropy tests of Section~\ref{sec:growth}. The losses and
branch costs are counted below.

\subsection{Character marks and quadratic refinements}

For all cells $A$ at weight at most $t_0/5$ mark on the paired
direction the binary characters at which the normalized Fourier
coefficient of $\one_A$ has modulus at least $2^{-100J}$.
Use the trace pairing to identify characters with vectors. There
are at most $2^{200J}<2^j$ by Parseval. The mark is indexed by
the old cell color. Hence at stability all marked vectors are
in the paired span.

For a symplectic factor with no specified quadratic refinement,
write $B$ for the alternating form and
$\psi(c)=(-1)^{\operatorname{Tr}_{K/\Ftwo}(c)}$. At each
$0\ne\lambda\in K$ mark existence of a refinement $Q$ of $B$
such that
\[
           \left|\E_x\one_A(x)\psi(\lambda Q(x))\right|
                                  \ge 2^{-100J}.
\]
Differences of refinements are $B(v,-)^2$ for unique vectors $v$.
The trace identity $\operatorname{Tr}(\lambda z^2)=
\operatorname{Tr}(\sqrt\lambda z)$ shows that varying a refinement
multiplies any fixed phase by all binary characters exactly once.
Thus again there are at most $2^{200J}$ successes per test.
For each pair of tests on this factor, including a test with itself,
mark their set of difference vectors over the joined tuple.
The number is at most $2^{400J}<2^j$, so all these differences
lie in its span. The marks can be computed by exact integer
comparisons and enumeration on the vector domains. As before
each round uses the preceding cells.

A successful test specifies a unique coset of the tuple span in
the affine space of refinements containing all its successes.
Two such cosets meet by the difference marks and ordinary spans.
Moreover a tuple of a successful color can be realized with its
span disjoint from any given space of binary dimension at most
$5Ct_0$. Build the tuple entry by entry using the extension counts.
A dependent entry has the prescribed linear relation. For an
independent entry in this direction there are at least
$2^{n-J}$ choices, exceeding the bound $2^{6C(t_0+1)}$ on
the forbidden span. Other directions require only a valid
extension. Take three realizations with spans in direct sum.
Their three pairwise intersection points coincide because their
successive differences belong to these spans and sum to zero.
For an arbitrary fourth coset take two more realizations
independent of these four spans jointly and of each other.
Apply the same triple argument first with the first two cosets
and each auxiliary one, then with the two auxiliary cosets and
the fourth. There is therefore a unique common refinement. Find
it by linear equations. Transport of this single refinement is
necessary. It need not pass the character test itself.

\subsection{Squaring a relative density}

Assume all the quadratic tests fail. Fix a tuple of weight at
most $t_0/10$. For the next entry prescribe all its pairings
with that tuple and its quadratic value or Hermitian norm when
specified. Let $G$ be the resulting set, including possible
inside points. In a linear factor prescribe pairings only against
the dual direction. Suppose $G$ contains two outside cells.
Start with the smaller one and subsequently allow a nonempty
union $A$ of outside cells in $G$. Set
\[
             \delta=|A|/|G|,\qquad F=\one_A-\delta\one_G .
\]
Initially $2^{-J}\le\delta\le1/2$. Every Fourier coefficient of
$F$ has modulus at most $2^{-90J}$. In the paired span this
follows by constancy of the character on $G$. Outside it, sum
over at most $2^J$ outside cells and use the inside mass
$2^{Ct_0-n}$. In the unrefined symplectic case the same bound
holds after multiplying by any nonzero quadratic phase as above,
by failure of the tests.

For a shift $a$ impose $x,x+a\in G$ and in the self-paired case
also $B(a,x)=v$. A nonempty resulting set $G_{a,v}$ is one
geometry class over the extended tuple, by expansion of the form.
Omit $v$ for a linear direction. Expand
\[
 \one_A(x)\one_A(x+a)-\delta^2\one_G(x)\one_G(x+a)
               =F(x)\one_A(x+a)+\delta\one_G(x)F(x+a).
\]
After character expansion of the extra pairing condition the
relevant averages have the form
\[
  T_\lambda(a)=\E_x L_1(x)L_2(x+a)(-1)^{C_\lambda(a,x)},\quad
  C_\lambda(a,x)=\operatorname{Tr}(\lambda B(a,x)),
\]
using just the zero twist in the linear case. One of the two
functions is $F$ and the other is bounded by one.

By the correlation argument of~\cite[Lemma~E.6.6]{CL}, the root
mean square over $a$ is at most $2^{-80J}$. To recall why,
if $C_\lambda$ polarizes a binary quadratic function $q$, the
twist separates as the product of its signs at $x,x+a,a$.
Parseval on the resulting ordinary correlation bounds its norm
by the largest Fourier coefficient in modulus of $(-1)^q F$.
Use $q=0$, a trace of a specified quadratic form, or the trace
from the fixed field of the appropriate multiple of the
Hermitian norm for a fixed-field multiplier. These signs are
constant on $G$. The remaining symplectic case uses the failed
tests. For a Hermitian multiplier outside the fixed field
$C_\lambda-C_\lambda^\top$ is nondegenerate. In this case the
matrix with entries $N^{-1} L_2(x+a)(-1)^{C_\lambda(a,x)}$
has Frobenius norm at most one. Its Gram operator on the input
commutes with the signed translations
$f(x)\mapsto(-1)^{C_\lambda(t,x)}f(x+t)$ by substitution.
On the top eigenspace the restrictions of the $N$ translations
are linearly independent since under conjugation they have
distinct characters indexed by the nondegenerate difference.
Hence the eigenspace has dimension at least $\sqrt N$ and
the original operator norm is at most $N^{-1/4}$, sufficient
since $n/4>80J$.

The average intersection proportion $|G\cap(G+a)|/N$ is at
least $2^{-2J}$. At least $2^{-2J}/2$ of the shifts attain half
this lower bound. Discard shifts in the span or with either
correlation greater in modulus than $2^{-10J}$ for some multiplier.
The discarded fraction is at most
$2^{1+f-140J}+2^{Ct_0-n}=o(2^{-2J})$. Take a remaining shift
and a largest slice, of mass at least $2^{-2J-f}/2$.
The pairing expansion averages over the multipliers. Even after
deleting the new span from $A\cap(A+a)$ in this slice the
absolute error in mass is at most
\[
              2^{1-10J}+2^{Ct_0-n}
                   < 0.1\delta^2 2^{-2J-f}/2 .
\]
The remaining set is a union of new outside cells by the
linear relation for $x+a$. Its relative density $\delta'$ in
the new geometry class satisfies
$0.9\delta^2\le\delta'\le1.1\delta^2$. Thus it is nonempty, and $1.1\delta'\le(1.1\delta)^2$.
The initial value of $1.1\delta$ is at most $0.55$.
After $O(\log M)$ steps within weight $t_0/5$ this contradicts
the lower bound $2^{-J}$.

This proves uniqueness of the outside color for each geometry
class. An inside point is determined by its linear relation.
The extension counts give the same possible next colors at
equally colored prefixes. Induction therefore gives the same
color to tuples of identical geometry and linear relations
through the input weight. In particular $E$ preserves the
target, a contradiction. This proves that at least one of the
necessary restrictions must apply.

\section{Counting the branches}\label{sec:charge}

\subsection{Imposing restrictions}

Fix one necessary target object. Try all compatible source objects,
always intersecting with the actual group and imposing the
current shift. For subspaces and full graphs this is ordinary
subspace transport in the direct sum of the needed directions,
using two copies for an endomorphism. Extend bases to obtain
the unrestricted transporter and intersect with the actual
image. For a small cell use Proposition~\ref{prop:set}, extend
its transporter freely and intersect in the same way. To impose
many cells do this successively on the group still allowed
on the original module. A constraint on a quotient or subspace
can always be imposed on the graph of the corresponding generator
homomorphism in a direct sum of the original module and the
affected directions. Project back, retaining every lift. Thus
each call to~\cite[Theorem~7.3]{QZ} has dimension $O(M)$.
The calls on individual cells have linear group dimension at
most $M$, irrespective of the number of cells.

For the unique quadratic refinement use the isometry coset over
the named field as in~\cite[Appendix~E]{CL}. In the structural test of
Section~\ref{sec:structural} it would be fixed by the present group, contradicting
the choice of an unrefined symplectic group. In the action case
the projection still contains the full elementary symplectic
group, which preserves no such refinement. Hence this is a
strict restriction with no branching.

Each branch compares the \emph{original} sparse positions,
rebuilding the required auxiliary data using the current group.
No match is lost, since every true match induces the correspondence
on the chosen object. Only exact tests on the original positions
can conclude a successful branch. Differences of representatives
and the returned stabilizer generators recover the whole coset
even for overlapping branches.

\subsection{Changes in dimension and field degree}

Here $b=\lceil\log X\rceil$ again.
We use the dimension argument of~\cite[Lemma~E.3.2]{CL}, allowing additional
commuting scalars after an alignment. Let an $n$-dimensional
module over $\F_p$ admit a commuting copy of $\F_{p^d}$. In the successive socle filtration of
its restriction to a subgroup, these scalars act on each isotypic summand. Indeed any commuting
invertible map preserves the socle, all subsequent socle layers and the sums of simple modules
of any given type. For a nonzero summand consisting of $t$ copies of a simple type of dimension
$n'$ over the prime field and commuting degree $f'$, this gives a unital embedding of the
degree-$d$ field into $\operatorname{Mat}_t(\mathbb F_{p^{f'}})$. In particular $d$ divides
$tf'$ by restriction of scalars on the column space. Thus
\[
                          \frac{n'}{f'}\le\frac{t n'}{d}\le\frac{n}{d}.
\]
With $d=f_i$ this is the nonincrease of natural rank. With $d=e f_i$ from a full aligned field
graph this gives a factor $e$ drop on \emph{every} descendant occurring after restriction. This
proof includes nonsemisimple restrictions and repeated composition factors.

Charge the restrictions by
\[
 \Psi=\sum_{\text{active with multiplicity}} n_i,\qquad
 \Theta=\sum_{\text{active distinct types}}
           \left((n_i-h)_+ + b^{-1} n_i\log r_i\right).
\]
The sum starts at $O(M)$. Refinement never increases either term. Under each old distinct type
the sum of child dimensions is at most the parent dimension. Each new natural rank is at most
the old one by the preceding argument. Coincident children under different old types can only
help, and previously passive types have no active children. These statements compare the parent
with the final group after the current restrictions, so intermediate successful prefix
comparisons are included.

\begin{itemize}
\item A whole-cell step loses at least $d$ from $\Psi$, including the choice of passive
designations. Its log branching is at most $(M/C)d$.
\item A subspace with dimension and codimension at least $h$ loses at least $h$ in the first
part of $\Theta$. Indeed every child in that direction has dimension at most $n_i-h$ and the sum
of its truncated child dimensions is at most $n_i-2h$. A full graph between two directions makes
the entire modules isomorphic, so the first part loses at least $n_i-h$ from the duplicate. Both
log branching costs are $O(M w)$, which is $O((M/C)h)$ by \eqref{eq:scales}.
\item A full aligned generator of an extension field forces every new natural rank on that
direction to be at most $r_i/2$, by the same argument. The second part therefore drops by at
least $n_i/b$. There are at most $M$ choices for the image of the generator, hence log branching
$O(b)$, covered by $O((M/C)n_i/b)$ since $n_i>c_0j$ and $j/b\to\infty$.
\end{itemize}

The total log branching along a path is at most
\[
                          O(M^2/C)=O_\alpha(X b).
\]
Subgroup restrictions and propagated passive designations give polynomial depth. For a strict
subgroup the log order drops by at least one, starting at most $X^2$. A nonstrict whole-cell
restriction marks fresh layers of positive total dimension. Every other branching step reduces a
potential, and the unbranched comparison of the original orbits can be done successively. Hence
the log number of visited nodes is $O_\alpha(X b)$. The small point set procedures and the
stationary comparisons add $O(X b)$ to this log count. No passive request involves the
accumulated history of previous trials. The answers are compressed independently and used only
through the written cosets.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:short}]
The logarithm of both the number of passive calls and the work
outside them is $O_\alpha(Xb)$. The largest passive comparison
uses a single matrix action of dimension $O(X)$ and log data
length $O_\alpha(Xb)$. In particular no restriction made before a
continuation increases the dimension of that continuation. The
absolute constant $c_0$ can be chosen to cover the eligibility
condition of Section~\ref{sec:sets}. All frame and tuple estimates
preceding the choice of $\Lambda$ have absolute constants.
This proves the claimed reduction. Section~\ref{sec:dimension}
now gives the short-list bound, and~\eqref{eq:transfer} completes
the graph algorithm.
\end{proof}

\clearpage
\small\raggedright
\phantomsection
\addcontentsline{toc}{section}{References}
\apptocmd{\thebibliography}{\setlength{\itemsep}{3pt plus .5pt minus .4pt}}{}{}
\bibliographystyle{linkedtitles}
\bibliography{references}
\end{document}